\documentclass[11pt,reqno]{amsart}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\microtypesetup{expansion=false}
\usepackage[hidelinks]{hyperref}
\usepackage{xurl}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\calM}{\mathcal M}

\newcommand{\av}[2]{\langle #2\rangle_{#1}}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\bl}{\operatorname{bitlen}}
\newcommand{\off}{\operatorname{off}}
\newcommand{\Src}{\operatorname{Src}}
\newcommand{\src}{\operatorname{src}}
\newcommand{\Lint}{X_{\mathrm{int}}}
\newcommand{\cint}{c_{\mathrm{int}}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\pr}{\operatorname{pr}}
\newcommand{\lift}{\operatorname{lift}}

\newcommand{\tip}{\operatorname{tip}}
\newcommand{\row}{\operatorname{row}}
\newcommand{\Osc}{\operatorname{Osc}}
\newcommand{\mass}{\operatorname{mass}}
\newcommand{\C}{\mathbb C}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\FC}{\operatorname{FC}}
\newcommand{\term}{\mathrm{term}}

\title{Explicit positive lower density for the Collatz Conjecture}
\author{Kenny Lau}
\address{Axiom Math, 124 University Avenue, Palo Alto, CA 94301}
\email{kenny@axiommath.ai}
\date{}
\begin{document}
\begin{abstract}
Lech Mazur proved that a positive proportion of integers $n$ reach $1$ under the Collatz map in at most $10.46\log n$ steps.
We give a quantitative refinement of his construction.
For every $N$,
at least $\lfloor N/2^{2^{2^{163}}} \rfloor$ odd positive integers $n<N$
reach $1$ within $10.46\log n$ ordinary steps
and $3.4881\log n$ accelerated steps.
We also obtain results for paths that include any prescribed integer $t$ not divisible by $3$.
AxiomProver was used to obtain and formalize this result in Lean.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

For a positive integer $n$, define the Collatz map $T(n)$ with the rule
\[
T(n)=
\begin{cases}n/2,&n~\mathrm{even}
\\
3n+1,&n~\mathrm{odd}
\end{cases}.
\]

\begin{conjecture}[Collatz]\label{conj:collatz}
Every positive integer $n$ reaches $1$ under finitely many iterations of $T$.
\end{conjecture}

For example, using the starting value $17$ we obtain the orbit
\[
17 \to 52 \to 26 \to 13 \to 40 \to 20 \to 10 \to 5 \to 16 \to 8 \to 4 \to 2 \to 1.
\]

The Collatz map can be accelerated by focusing on only the odd values in an orbit. Given an odd number $n$, the next step $3n+1$ is even, and then we keep dividing by $2$ until we reach an odd value. In other words, the next odd number in the orbit after $n$ is
\[S(n) := \frac{3n+1}{2^a}\]
where $a = \ord_2(3n+1)$ is the exponent in the highest power of $2$ that divides $3n+1$. $S$ here is called the Syracuse map, or the accelerated Collatz map. For example, using the same starting value $17$, the accelerated orbit is now
\[17 \to 13 \to 5 \to 1\]
which picks out precisely the odd numbers from the original unaccelerated orbit.

Our main result establishes an \emph{explicit positive density} of starting values that reach $1$, with explicit control on number of steps:
\begin{corollary}
Let $D_A = 2^{2^{2^{163}}}$. Then, for every $N$, at least $\floor{N/D_A}$ odd starting values $n < N$ reach $1$ within $\floor{10.46 \log n}$ ordinary steps and $\floor{3.4881 \log n}$ accelerated steps.
\end{corollary}

We obtain this as a corollary of a more general theorem, which we also prove in this paper:
\begin{theorem}\label{thm:main}
Let $t$ be a positive integer not divisible by $3$, and let $c(t) = t^{-25/11} D_A^{-1}$. Then, for every $N$, at least $\floor{c(t)N}$ odd starting values $n < N$ reach $t$ within $\floor{10.46 \log(n/t)}$ ordinary steps using the Collatz map and reach the odd part of $t$ within $\floor{3.4881 \log(n/t)}$ accelerated steps using the Syracuse map.
\end{theorem}

\begin{remark}
If $t$ is additionally odd, i.e. $\gcd(t,6)=1$, then we can replace ``the odd part of $t$'' with just $t$.
\end{remark}

\begin{remark}\label{rem:three-nmid}
We require $t$ to be not divisible by $3$ because otherwise the only starting values that reach $t$ are $2^k t$, which has density $0$.
\end{remark}

As a corollary of the main result, we obtain a conditional theorem:
\begin{corollary}
If the Collatz conjecture holds for almost all positive integers, then it is universally true. More precisely, if we have
\[\lim_{X \to \infty} \frac{\#\{1 \le n \le X \mid \text{Collatz is true for $n$}\}}{X} = 1,\]
then the Collatz Conjecture is true.
\end{corollary}
\begin{proof}
Assume that almost all starting values reach $1$. Now let $t$ be a starting value that does not reach $1$. If $t$ is divisible by $3$, then after consecutive even steps followed by one odd step, $t$ will not be divisible by $3$. By the main theorem, a positive density of starting values reach $t$, which implies they do not reach $1$, and hence it is not true that almost all starting values reach $1$.
\end{proof}

We briefly describe some historical notes about the Collatz conjecture. Krasikov and Lagarias \cite{KL} proved that at least $X^{0.84}$ integers below $X$ reach $1$, for sufficiently large $X$. Tao \cite{Tao} proved that, for any function $f$ tending to infinity, for almost every starting value $n$, the Collatz orbit of $n$ eventually falls under $f(n)$. Here ``almost every'' is in the sense of logarithmic density.

From Tao's proof it follows that if $t$ is sufficiently large then a positive logarithmic density, namely $1-C_T (\log t)^{-c_t}$, of starting values eventually reach some value below $t$. We remark that using the proofs in this paper, the constants can be determined explicitly, but this is out of the scope of this paper. Then Mazur \cite{Mazur} proved:
\begin{theorem}
There exist $X_0$ and $c > 0$ with the property that for every $X \ge X_0$, at least $cX$ starting values $n < X$ reach $1$ within $10.46 \log n$ steps.
\end{theorem}

The pair of constants $(X_0, c)$ is not explicitly specified in Mazur's proof, but Appendix~\ref{app:mazur} reconstructs their values to be
\begin{equation}\label{eq:mazur-bounds}
(X_0, c) = \left(D_M, D_M^{-1}\right), \quad D_M = 2^{2^{2^{2^{2^{2^{2^{173}}}}}}}.
\end{equation}

Mazur also proved \cite{MazurPred} that, more generally, for any prescribed target $t$ with $3 \nmid t$, a positive proportion of integers eventually reach $t$, without a bound on the number of steps. Shaik \cite{Shaik}, building on Mazur's construction, obtains a positive proportion reaching $1$ within $c\log n$ steps for every $c>3/\log(4/3)\approx10.428$.

The paper is organized as follows: Section~\ref{sec:outline} provides a summary of the main argument in Sections~\ref{sec:words}--\ref{sec:steps}. Then Sections~\ref{sec:fb-black}--\ref{sec:fb-cases} establishes a key Fourier bound, while Sections~\ref{sec:est-families} and~\ref{sec:est-histogram} provide key estimates. Then Appendices~\ref{app:constants} and~\ref{app:mazur} contain numerical computations, Appendix~\ref{app:lean} produces the formal Lean certificate, and Appendix~\ref{app:ai} declares the AI usage in this paper.

\section{Outline of the proof}\label{sec:outline}

We provide a high-level overview of the argument in this paper. Recall that we require $3 \nmid t$ (Remark~\ref{rem:three-nmid}). We now further assume that:
\begin{equation}\label{hyp:odd}
\text{$t$ is odd}
\tag{H1}
\end{equation}
We will explain the minor modification to the argument for even $t$ in Section~\ref{sec:outline-seed}.

\subsection{Preliminaries}

We outline some basic facts about the Collatz problem.

\subsubsection{The random model}

Recall that the Syracuse map $S$, which is the accelerated Collatz map, sends an odd number $n$ to $\frac{3n+1}{2^a}$ where $a = \ord_2(3n+1)$. Given a random even number, there is a $\frac12$ chance that it is exactly divisible by $2$ once, then a $\frac14$ chance that it is exactly divisible by $2$ twice, and so on. Therefore, $a$ can be modeled by a geometric random variable $A$ where $\Prob(A=a) = 2^{-a}$. The average value of $a$ is
\[\E(A) = \sum_{a=1}^{\infty} a 2^{-a} = 2.\]

\subsubsection{The heuristic number of steps}

Since the expected value of $a$ is $2$, heuristically the Syracuse map is expected to send $n$ to $\frac{3n+1}{2^2} \approx \frac34 n$. This means that $n$ should reach $1$ in about
\[\log_{4/3}(n) \approx 3.476 \log n\]
accelerated steps using the Syracuse map. Since each Syracuse application with $a$ corresponds to $a+1$ ordinary steps using the Collatz map, and the expected value of $a$ is $2$, this means that $n$ should reach $1$ in about
\[(2+1)\log_{4/3}(n) \approx 10.428 \log n\]
ordinary steps. More generally, if we want $n$ to reach $t$ instead, then heuristically that would take $3.476 \log \frac{n}{t}$ accelerated steps and $10.428 \log \frac{n}{t}$ ordinary steps.

\subsection{First reduction: lower bound for total weight of words landing in a window}

In this section we explain the backward tree model and reduce the goal to obtaining a lower bound for the total weight of the words that result in a starting value in the window $[X, 32X)$.

\subsubsection{Walking backwards}\label{sec:backwards}

Instead of following the Syracuse map $S$ forwards, we analyze the preimages under $S$, in order to construct a large set of sources that will reach the given target $t$.

Suppose $S(n') = n$ for some odd $n$ and $n'$.  We know that for some $a \in \N_{>0}$ we have
\[n = \frac{3n'+1}{2^a},\]
which is equivalent to
\[n' = \frac{2^a n - 1}{3}.\]
This parametrizes the solutions $n'$ given $n$ in terms of $a$, provided the expression gives an integer.

The set of valid solutions depends on the residue class of $n$ modulo $6$. If $n \equiv 1 \pmod 6$, then the valid solutions are given by $a = 2, 4, 6, \cdots$. For example,
\[S^{-1}(7) = \{9, 37, 149, 597, 2389, \cdots\}.\]
If $n \equiv 5 \pmod 6$, then the valid solutions are given by $a = 1, 3, 5, \cdots$. For example,
\[S^{-1}(11) = \{7, 29, 117, 469, 1877, \cdots\}.\]
Finally, if $n \equiv 3 \pmod 6$ then there are no valid solutions.

\subsubsection{Letters and words}\label{sec:word}
Consider the Syracuse orbit $11 \to 17 \to 13 \to 5 \to 1$. The values of $a$ in each step are $(1, 2, 3, 4)$. So if we want to start from the target $1$ and describe the path backwards to reach the source $11$, we would write $w = (4, 3, 2, 1)$, which we call a \emph{word}. Each component is called a \emph{letter}. The example word here has $4$ letters.

As we have seen in Section~\ref{sec:backwards}, not all words correspond to valid integer-valued sources, but if the resulting source is an integer, then all of the intermediate steps are integers (Remark~\ref{rem:admissible}).

\subsubsection{Number of steps}\label{sec:outline-steps}

Given a word $w = (a_1, \cdots, a_d)$, we define its \emph{degree} to be
\[\deg(w) := a_1 + \cdots + a_d.\]
We also denote by $|w|$ the \emph{length} of the word, which is $d$. The constructed source then takes $|w|$ accelerated steps to reach the target $t$, and $|w| + \deg(w)$ ordinary steps (Section~\ref{sec:words}).

\subsubsection{Weight}

A backward step dictated by the letter $a$ causes the value to be multiplied by approximately $\frac{2^a}{3}$. As a result, if we go backwards through the whole word $w$, then the value will be multiplied by approximately $3^{-|w|} 2^{\deg(w)}$. For the example in Section~\ref{sec:word}, we verify that $11 \approx 3^{-4} 2^{4+3+2+1} \approx 12.642$. In fact this will always be an overestimate.

We now define the \emph{weight} of a word $w$ to be
\[\wt(w) := 3^{|w|} 2^{-\deg(w)},\]
which is the reciprocal of the previous value, so that the source is approximately the target divided by $\wt(w)$. We always have
\[\wt(w) \le \frac{t}{s}\]
where $t$ is the target and $s$ is the source.

\subsubsection{Window and reduction}\label{sec:outline-reduction}

To obtain the bound in the main theorem, we consider the window $[X, 32X)$ and try to construct many sources that land in the window. If $t$ is not part of a cycle, then two different words cannot produce the same source (Lemma~\ref{lem_distinct_sources}), so the problem reduces to a count of words. We record this constraint as an explicit hypothesis:
\begin{equation}\label{hyp:not-cycle}
\text{$t$ is not part of a cycle.}
\tag{H2}
\end{equation}

Given the target $t$ and a valid word $w$ with source $s \in [X, 32X)$, we have $\wt(w) \le \frac{t}{s} \le \frac{t}{X}$, which implies
\[\frac{X}{t} \wt(w) \le 1.\]
Summing this over all valid words whose source lands in $[X, 32X)$, we obtain that the count of such words is at least $X/t$ times the total weight $\beta_X(t)$ of these words, which is \eqref{eq:charge}.

Therefore, the main theorem reduces to obtaining an (explicit) constant lower bound of $\beta_X(t)$, with control over the lengths and degrees of the words, in view of Section~\ref{sec:outline-steps}.

\subsection{A mixing lemma}

In this section we explain an important lemma that relates to the stability of the set of valid words across different lengths.

\subsubsection{Residue and offset}

Consider words of length $3$, with target $t$. Say the word is $(a_1, a_2, a_3)$. This word is valid iff the source is an integer, where we recall the source is given by
\[\frac{2^{a_3} \frac{2^{a_2} \frac{2^{a_1} t - 1}{3} - 1}{3} - 1}{3} =
\frac{2^{a_1+a_2+a_3} t - 2^{a_2+a_3} - 2^{a_3} \cdot 3 - 9}{27}.\]
Noting that $2$ is invertible modulo any power of $3$, we conclude that this is an integer iff
\[t \equiv 2^{-a_1} + 2^{-a_1-a_2} \cdot 3 + 2^{-a_1-a_2-a_3} \cdot 9 \pmod{27}.\]

Generalizing this, we can define the offset $\off(w)$ of a word $w = (a_1, \cdots, a_d)$ to be
\[\off(w) := 2^{-a_1} + 2^{-a_1-a_2} \cdot 3 + \cdots + 2^{-a_1-\cdots-a_d} 3^{d-1}\]
so that $w$ is valid iff $t \equiv \off(w) \pmod{3^{|w|}}$, which is Remark~\ref{rem:admissible}. Furthermore, given any $q \in \N$, we denote by $\off_q(w)$ the residue of $\off(w)$ in $\Z/3^q\Z$.

\subsubsection{Residue density}

Recall our probabilistic model where each letter is modeled by a random variable $A$ with $\Prob(A=a) = 2^{-a}$. We form random words $W$ by combining independent letters. The probability of a particular word being chosen is $\Prob(W=w) = 2^{-\deg(w)}$, so $\wt(w) = 3^{|w|} \Prob(W=w)$.

Consider the distribution of $\off_d(W) \in \Z/3^d\Z$, i.e. the residue of the offset of a random word. Define the \emph{residue density} $\rho_d(y) := 3^d \Prob(\off_d(W) = y)$ for $y \in \Z/3^d\Z$. This value coincides with the total weight of length-$d$ words that are valid for $t$ (see \eqref{eq:rho-meaning}):
\[\sum_{w} \wt(w) \cdot 1_{\off_d(w)=t} = \sum_w 3^d \Prob(W=w) \cdot 1_{\off_d(w)=t} = 3^d \Prob(\off_d(W)=t) = \rho_d(t).\]

\subsubsection{Mixing}

The residue density $\rho_d$ depends on $d$ and could differ wildly across different $d$. However, we have a \emph{fine-scale mixing} lemma, in the sense of Tao \cite{Tao}, which states that for large enough $d$, the residue density $\rho_d$ is, on average over residues, well approximated by $\rho_m$ for much smaller $m$. More precisely,
\[3^{-d} \sum_{y \in \Z/3^d\Z} |\rho_d(y) - \rho_m(y \bmod 3^m)| \le 2^{96} m^{-1.45}\log m\]
for any $d \ge m \ge 2^{80}$, and the same average is also at most $2^{365} m^{-1.8693}\log m$. The first bound has the smaller constant and is used for the propagation estimate below, and the second has the larger exponent and is used for the census inequality. They come from two Fourier bounds with different parameters. This is Proposition~\ref{prop:mix}, proved in Section~\ref{sec:mix}.

\subsection{Constructing a large family of words}

Recall we need a constant lower bound of the total weight $\beta_X(t)$ of words whose source lands in $[X, 32X)$, so we need a controlled way to construct many such words to satisfy this constraint.

\subsubsection{Growing the family generation by generation}

We construct a family $L_j$ of words generation by generation (Section~\ref{sec:physical}). $L_0$ consists of only the empty word. At generation $j$, we take every word in the previous generation, and extend it by every element of a yet to be constructed set $\FC(\delta_j, R_j)$. We then keep the words $w$ that are valid for the target $t$ and that additionally satisfy an unspecified filter that among other things has the effect of forcing the inequality $0 \le \off(w) \le \frac34+2^{-8}$, whenever $j \ge 29$.

We choose $R_j = 29 + \floor{j/56}$ explicitly, but leave $\delta_j$ undefined here except that $\delta_0=16544$ and it behaves like $16544 \cdot 1.01^j$.

We now describe $\FC(\delta, R)$, the set of \emph{first crossings} with average length $\delta$ and allowed overshoot $R$. For any word $w = (a_1, \cdots, a_d)$, draw the word-graph $(i, \deg_i(w))$ where $\deg_i(w) := a_1 + \cdots + a_i$ is the partial degree. Then draw a straight line passing through $(\delta, 2\delta)$ with slope $\log_2(3) \approx 1.585$. Chop each word off at the \emph{first crossing} of the line, and keep the words with length in $(\delta - \lfloor 3\delta/5 \rfloor, \delta + \lfloor 3\delta/5 \rfloor]$ and overshoot $\le R$. Note that by the first crossing construction, these words are prefix-disjoint, meaning no word is a prefix of any other word. Recall that the average value of a letter is $2$, so almost all words eventually cross the line, and the expected place of crossing is $(\delta, 2\delta)$, so these words have expected length approximately $\delta$ and expected degree approximately $2\delta$.

\subsubsection{Weighted density}

We define the \emph{weighted density} $Z_j(t)$ at generation $j$ (Section~\ref{sec:physical}) to be
\[Z_j(t) := \sum_{w \in L_j} \wt(w) \rho_{\lfloor \frac14 \delta_j \rfloor}(s_w)\]
where $s_w$ is the source of the word $w$ from target $t$. Recall the residue density $\rho$ represents how well words can continue from $s_w$.

\subsubsection{Terminal extension}

We now construct a family $L_{j,X}$ of words that will finally have sources landing near $X$: take every word in $L_j$ and add every extension in $\FC^\term_X(w, \delta_j, R_j)$ so that the resulting word is valid, where $\FC^\term$ is a slight modification of $\FC$ that among other things forces the sources to be $\ge X$.

We will use a notion of $X$ being \emph{reachable} from $j$, which we do not define here (see Section~\ref{sec:physical}), but it roughly means that $X$ is not far away from a typical source of words in $L_j$.

\subsubsection{Terminal weighted density}

We then define the \emph{terminal weighted density} $Z^\term_{j,X}(t)$ to be
\[Z^{\term}_{j,X}(t) := \sum_{w \in L_{j,X}} \wt(w) \rho_{\lfloor \frac14 \delta_j \rfloor}(s_w),\]
with a similar interpretation as the weighted density.

\subsection{Key estimates and the final proof}

We now state several key estimates for the quantities above that are proved in this paper (Section~\ref{sec:census}), and explain how they lead to a proof of the main theorem.

\subsubsection{Key estimates}

The weighted density enjoys a propagation error bound from one generation to the next. Precisely, for any $j \ge 9853$, Proposition~\ref{prop:central-propagation} and Corollary~\ref{cor:geometric-propagation} state that
\begin{equation}\label{eqn:propagation-error}
|Z_{j+1}(t) - Z_j(t)| \le 0.007584\cdot0.990945^{j-9853}+2^{-90}\cdot0.995^{j-9853}.
\end{equation}
As a consequence, the sum of all these errors from generation $9853$ onwards is less than $6/7$ (Lemma~\ref{lem_Nstar_tail}), so it suffices that the main term at that generation exceeds $6/7$ by a margin.

We indeed have a large enough main term. Precisely, let $j_0 := 9853$ and $d_0 := 5\cdot2^{160}$. This $d_0$ is enough to dominate the subscript of every $\rho$ that appears in the definition of $Z_{j_0}$, so that $Z_{j_0}$ is periodic with period $3^{d_0}$. Because of the filter, the words of $L_{j_0}$ concentrate in one residue class modulo $3^8$, so we average over that class. The estimate we need is that the average value of $Z_{j_0}(t)$ across the residues $t \equiv 6275 \pmod{3^8}$ is greater than $\frac{13}{15}$, which is supplied by Proposition~\ref{prop:average}:
\begin{equation}\label{eqn:average-bound}
\frac{1}{3^{d_0-8}} \sum_{\substack{t \in \Z/3^{d_0}\Z\\ t\equiv6275 \pmod{3^8}}} Z_{j_0}(t) > \frac{13}{15}.
\end{equation}

Now we bring $X$ into the picture, and seek a large enough bound for $X$ such that it is reachable from some $j$ that is large enough for the estimates below. Proposition~\ref{prop:coverage} then tells us the following:
\begin{equation}\label{eqn:reachable}
\text{
Let $t \ge 2^{66176}$. Then every $X \ge 2^{2^{352}} t$ is reachable from some $j \ge 23000$.
}
\end{equation}
This requires another hypothesis on $t$:
\begin{equation}\label{hyp:bound}
t \ge 2^{66176}.
\tag{H3}
\end{equation}

We now provide an estimate to connect the weighted density to the terminal weighted density. Precisely, for $j \ge 23000$ and $X$ reachable from $j$, according to Proposition~\ref{prop:terminal-errors},
\begin{equation}\label{eqn:terminal-error}
|Z^\term_{j,X}(t) - Z_j(t)| \le 2^{169}\cdot0.993^{j}.
\end{equation}

And finally an inequality to connect the terminal weighted density to the total weight: for any $j$ and any $X$ reachable from $j$, \eqref{eq:census-short} provides us with the bound
\begin{equation}\label{eqn:terminal-total-ineq}
Z^\term_{j,X}(t) \le 2^{177} t^{14/11} \beta_X(t) + 2^{-32}.
\end{equation}

\subsubsection{Final proof}\label{sec:outline-final-fake}

We now combine the five estimates above. Firstly from the estimate on the average weighted density \eqref{eqn:average-bound}, we know that there is some residue $y_0 \in \Z/3^{d_0}\Z$ with
\[Z_{j_0}(y_0) > \frac{13}{15},\]
which leads to our final hypothesis on $t$:
\begin{equation}\label{hyp:residue}
t \equiv y_0 \pmod{3^{d_0}}
\tag{H4}
\end{equation}

Now following the reachability estimate \eqref{eqn:reachable}, we let $X \ge 2^{2^{352}} t$, with $j \ge 23000$ so that $X$ is reachable from $j$. This lets us use the estimate on propagation error \eqref{eqn:propagation-error}, which tells us that the errors from generation $j_0$ onwards (Lemma~\ref{lem_Nstar_tail}) sum to less than $\frac67$, so that we can obtain
\[Z_j(t) > 2^{-28},\]
at which point the estimate on terminal weighted density \eqref{eqn:terminal-error} gives us
\[Z^\term_{j,X}(t) > 2^{-29}.\]

Now the inequality linking terminal weighted density with total weight \eqref{eqn:terminal-total-ineq} gives us
\[\beta_X(t) > 2^{-207} t^{-14/11},\]
which we can substitute back into the reduction in Section~\ref{sec:outline-reduction} to obtain the count we desired, namely that
\[\#\{s \in [X, 32X) ~\text{maps to}~t\} > 2^{-207} t^{-25/11} X,\]
subject to the hypotheses \eqref{hyp:odd}, \eqref{hyp:not-cycle}, \eqref{hyp:bound}, \eqref{hyp:residue}. This is Proposition~\ref{prop:core}.

\subsubsection{Discharging the hypotheses: choosing a seed}
\label{sec:outline-seed}

Recall the hypotheses require that $t \ge 2^{66176}$ is odd, $t$ is not part of a cycle, and $t$ has a specific residue modulo $3^{d_0}$. We now describe the process of removing those hypotheses, which mirrors Proposition~\ref{prop:seed}. Starting with an arbitrary $t$ with $3 \nmid t$, we will obtain a seed $t_1$ that satisfies the hypotheses above, with some constraints between the seed $t_1$ and the original target $t$.

The seed $t_1$ will be chosen from $\frac{2^a t - 1}{3}$, so that $t_1$ will reach $t$ with only one odd step at the beginning, and the rest of the steps will be the even step where the value is divided by $2$. This discharges $t_1$ being odd (Hypothesis~\eqref{hyp:odd}). If $t$ is odd, then $t_1$ will reach $t$ in one Syracuse step; otherwise $t_1$ will still reach the odd part of $t$ in one Syracuse step.

Valid choices of $a$ that make $t_1$ an integer will always be either all the even numbers or all the odd numbers. By modular arithmetic, these choices of $t_1$ meet every residue class modulo any power of $3$ (Lemma~\ref{lem_repunit_residues}). This discharges the residue requirement (Hypothesis~\eqref{hyp:residue}).

The bound requirement (Hypothesis~\eqref{hyp:bound}) is discharged by simply choosing a larger $a$, which leaves us with the requirement that $t_1$ cannot be part of a cycle (Hypothesis~\eqref{hyp:not-cycle}), which is discharged by choosing \emph{two} potential candidates for $t_1$. They both map to (the odd part of) $t$ in one step under the Syracuse map, so they cannot both be part of a cycle.

The resulting seed $t_1$ can be bounded in terms of $t$ using Proposition~\ref{prop:seed}, which says that
\[t_1 \le D_A t.\]

\subsubsection{Final proof for general $t$}

Using Section~\ref{sec:outline-final-fake} for the seed $t_1$, we deduce that for $X \ge 2^{2^{352}} t_1$, we have
\[\#\{s \in [X, 32X) ~\text{maps to}~ t_1\} > 2^{-207} t_1^{-25/11} X.\]
Translating this back to $t$, using the bound $t_1 \le D_A t$, gives us that for $X \ge D_A t$, we have
\[\#\{s \in [X, 32X) ~\text{maps to}~ t\} \ge t^{-25/11} D_A^{-1} X.\]

The exact version of this bound is Proposition~\ref{prop:internal}. Note that there is some abuse of notation here considering that $D_A$ is a triple exponential and hence absorbs many smaller operations. This also covers replacing $X$ with $\frac1{32}X$ to align with the main theorem counting numbers $< X$. For $X < D_A t$ the count $\floor{t^{-25/11} D_A^{-1} X}$ in the main theorem is $0$, so no lower bound on $X$ is needed.

\subsection{The bound for the number of steps}

What remains is control on the length of the words involved, as well as their degrees (Section~\ref{sec:steps}). This follows from the construction since at each generation we pick the words at their first crossing with the line, which puts constraints on their expected lengths and degrees.

Recall that the heuristic number of steps is $3.476 \log \frac{n}{t}$ accelerated steps and $10.428 \log \frac{n}{t}$ ordinary steps. The extra slack in the main theorem allows the bounds on step count to hold. We also use the fact that the seed $t_1$ is chosen to reach (the odd part of) the target $t$ in one accelerated step, which provides a simple bound for also the number of ordinary steps for this part.

\section{Words and residue densities}\label{sec:words}
This section makes the objects of Section~\ref{sec:outline} precise: valid words, their weights and offsets, the reduction to a lower bound for the total weight, and the residue density with its branch transfers.

A \emph{word} $w=(a_1,\ldots,a_d)$ is a finite sequence of positive integers, of length $|w|=d$. It describes a walk backwards along the Syracuse map $S$: each letter $a$ picks the preimage $(2^an-1)/3$ of $n$ under $S$, as in Section~\ref{sec:backwards}. Starting from a positive odd $n$, the \emph{inverse trajectory} of $w$ is
\[
x_0=n,\qquad x_i=\frac{2^{a_i}x_{i-1}-1}{3}\quad(1\le i\le|w|).
\]
The word is \emph{valid at $n$} if all $x_i$ are positive odd integers. Then $3x_i+1=2^{a_i}x_{i-1}$ with $x_{i-1}$ odd, so $S(x_i)=x_{i-1}$: the Collatz map $T$ takes $x_i$ to $x_{i-1}$ in one step $x\mapsto3x+1$ followed by $a_i$ halvings. Hence the \emph{source} $\src(w,n)=x_{|w|}$ reaches $n$ in $|w|$ accelerated steps and $|w|+\deg(w)$ ordinary steps, where
\begin{gather*}
\deg_i(w)=a_1+\cdots+a_i,\qquad \deg(w)=\deg_{|w|}(w),\\
\wt(w)=3^{|w|}2^{-\deg(w)},\qquad\off(w)=\sum_{i=1}^{|w|}3^{i-1}2^{-\deg_i(w)}
\end{gather*}
are the \emph{partial degrees}, the \emph{degree}, the \emph{weight} and the \emph{offset} of $w$. Iterating $x_{i-1}=(3x_i+1)/2^{a_i}$ gives the basic identity
\begin{equation}\label{eq:affine}
n=\wt(w)\src(w,n)+\off(w),
\end{equation}
which defines $\src(w,n)=(n-\off(w))/\wt(w)$ for every word. For a concatenation $vw$,
\begin{equation}\label{eq:concat}
\wt(vw)=\wt(v)\wt(w),\qquad \off(vw)=\off(v)+\wt(v)\off(w).
\end{equation}
For example, $w=(3,2)$ at $n=5$ gives $x_1=13$ and $x_2=17$, and indeed $\frac9{32}\cdot17+\frac7{32}=5$.

\begin{remark}[Validity is a congruence; cf.~{\cite[Section~2]{Mazur}, \cite[Lemma~2.1]{Tao}}]\label{rem:admissible}
A word $w$ is valid at a positive odd $n$ if and only if $n\equiv\off(w)\pmod{3^{|w|}}$. Indeed $2^{\deg(w)}\off(w)$ is an integer, so validity and \eqref{eq:affine} give the congruence. Conversely, if it holds then $x_{|w|}$ is an integer; the forward relations put every $x_i$ in $\Z[1/2]$ and the backward relations put it in $\Z[1/3]$, so every $x_i$ is an integer, odd because $2^{a_i}x_{i-1}-1$ is odd, and positive.
\end{remark}

\subsection{Distinct sources and the reduction}
To count sources through the weights of their words, distinct words must have distinct sources; this holds unless the target lies on a cycle. A positive odd integer $y$ is \emph{$S$-periodic} if $S^{\circ j}(y)=y$ for some $j\ge1$ (that is, $y$ lies on a cycle of $S$), where $f^{\circ k}$ denotes the $k$-fold iterate of a map $f$.

\begin{lemma}[Periodic points]\label{lem_syr_periodic_fiber}\label{lem_orbit_hits_seed_once}
Let $y,y'$ be positive odd integers.
\begin{enumerate}
\item If $y$ and $y'$ are $S$-periodic and $S(y)=S(y')$, then $y=y'$.
\item If $y$ is not $S$-periodic, then for every positive odd $n$ there is at most one $r\in\N$ with $S^{\circ r}(n)=y$.
\end{enumerate}
\end{lemma}
\begin{proof}
For (1), let $S^{\circ j}(y)=y$ and $S^{\circ j'}(y')=y'$ with $j,j'\ge1$; then $r=jj'$ satisfies $S^{\circ r}(y)=y$ and $S^{\circ r}(y')=y'$, so $y=S^{\circ(r-1)}(S(y))=S^{\circ(r-1)}(S(y'))=y'$. For (2), if $S^{\circ r}(n)=y=S^{\circ r'}(n)$ with $r<r'$, then $S^{\circ(r'-r)}(y)=y$.
\end{proof}

\begin{lemma}[Distinct sources]\label{lem_distinct_sources}
Let $n$ be a positive odd integer that is not $S$-periodic. Then distinct words valid at $n$ have distinct sources.
\end{lemma}
\begin{proof}
Let $w$ be valid at $n$ with source $s$. Reading its inverse trajectory backwards from $s$, the value before a value $x'$ is $(3x'+1)/2^a$, where $a$ is the letter between them, and this is an odd integer only for $a=\ord_2(3x'+1)$, where $\ord_p(y)$ is the exponent of the prime $p$ in $y$. So $|w|$ and $s$ determine $w$, and $S^{\circ|w|}(s)=n$. By Lemma~\ref{lem_syr_periodic_fiber}(2), $s$ determines $|w|$.
\end{proof}

For real $X>0$ and a positive odd $n$, let $\beta_X(n)$ be the total weight of the words valid at $n$ whose source lies in $[X,32X)$. If $n$ is not $S$-periodic, these sources are distinct by Lemma~\ref{lem_distinct_sources}, and each such word has $\wt(w)\le n/\src(w,n)\le n/X$ by \eqref{eq:affine}, since $\off(w)\ge0$. Hence
\begin{equation}\label{eq:charge}
\#\{\src(w,n):w\text{ valid at }n,\ \src(w,n)\in[X,32X)\}\ge\frac Xn\,\beta_X(n).
\end{equation}

\subsection{The random model and the residue density}
By Remark~\ref{rem:admissible}, the total weight of the words of length $d$ valid at $n$ depends only on $n$ modulo $3^d$; the random model computes it as a function on residues. Write $G_d=\Z/3^d\Z$, call $d$ its \emph{level}, and write $[x]_d\in G_d$ for the reduction of $x\in\Z[1/2]$; a function on $G_d$ is evaluated at such $x$ through $[x]_d$. Take independent letters with $\Prob(a_i=a)=2^{-a}$ for $a\ge1$, and call $W$ the resulting random word; a word $w$ occurs as a prefix of $W$ with probability $2^{-\deg(w)}$. Let the \emph{offset law} $\mu_d$ be the probability mass function on $G_d$ of the offset residue $[\off(W_{\le d})]_d$ of the first $d$ letters, and put the \emph{residue density}
\begin{equation}\label{eq:rho}
\rho_d(y)=3^d\mu_d(y).
\end{equation}
Write $\av df=3^{-d}\sum_{y\in G_d}f(y)$ for $f:G_d\to\C$, and $\pr_{d,m}:G_d\to G_m$ ($m\le d$) for reduction; then $\av d{f\circ\pr_{d,m}}=\av mf$ and $\av d{\rho_d}=1$. Reduction modulo $3^m$ sends $\mu_d$ to $\mu_m$ (\emph{projectivity}). For $d\ge1$ the law lives on units, since $\off(W_{\le d})\equiv2^{-a_1}\pmod3$. By Remark~\ref{rem:admissible},
\begin{equation}\label{eq:rho-meaning}
\sum_{|w|=d}\wt(w)\,\mathbf 1[w\text{ valid at }n]=\rho_d(n),
\end{equation}
where $\mathbf 1[E]$ is $1$ if the statement $E$ holds and $0$ otherwise.

To average quantities such as $\rho_k(\src(w,n))$ over the residue of $n$, we transport functions along words as in \cite[Section~2]{Mazur}. For a word $w$, the map $\sigma_w:G_k\to G_{k+|w|}$, $\sigma_w(y)=\wt(w)y+\off(w)$, is well-defined and injective, since its linear coefficient is $3^{|w|}$ times a unit. For $f$ on $G_k$, the \emph{branch transfer} $\mathcal T_wf$ on $G_{k+|w|}$ equals $\wt(w)f(y)$ at $\sigma_w(y)$ and zero off the image. By \cite[Lemma~2.1]{Mazur},
\begin{equation}\label{eq:transfer-mean}
\av{k+|w|}{\mathcal T_wf}=2^{-\deg(w)}\av kf,\qquad \av{k+|w|}{|\mathcal T_wf|}=2^{-\deg(w)}\av k{|f|}.
\end{equation}
For positive odd $n$, Remark~\ref{rem:admissible} and injectivity of $\sigma_w$ give
\begin{equation}\label{eq:fiber-source}
(\mathcal T_wf)(n)=\begin{cases}\wt(w)f(\src(w,n)),&w\text{ valid at }n,\\0,&\text{otherwise}.\end{cases}
\end{equation}
By \eqref{eq:concat}, $\mathcal T_w\rho_k$ is $3^{k+|w|}$ times the law of the offset residue of $W_{\le k+|w|}$ restricted to the event that $W$ begins with $w$.

\section{Mixing}\label{sec:mix}
This section proves the mixing lemma of Section~\ref{sec:outline} (Proposition~\ref{prop:mix}) from the Fourier bound \eqref{eq:fourier}, and derives the transfer estimate used by propagation and by the terminal error (Lemma~\ref{lem:finite-transfer}). Here $n$ denotes a level.

The Fourier bound is proved for two parameter sets, indexed by $\iota\in\{\mathrm o,\mathrm b\}$ (Table~\ref{tab:fourier-params}): the original set $\mathrm o$, whose larger exponent serves the terminal error and the census, and the bootstrap set $\mathrm b$, whose much smaller threshold serves propagation. Put
\begin{equation}\label{eq:exponents}
A_{\mathrm o}=\frac{21193}{10000},\qquad A_{\mathrm b}=\frac{17}{10},\qquad a_\iota=A_\iota-\frac14,\qquad n_0=2^{80},
\end{equation}
so $a_{\mathrm o}=\frac{18693}{10000}$ and $a_{\mathrm b}=\frac{29}{20}$. Theorem~\ref{lem_ch_primitive_decay}, an explicit form of \cite[Proposition~1.17]{Tao} proved in Sections~\ref{sec:fb-black}--\ref{sec:fb-conclusion}, gives for each $\iota$, every $n\ge1$ and every frequency $\xi\in G_n$ prime to $3$ the \emph{Fourier bound}
\begin{equation}\label{eq:fourier}
|\widehat\mu_n(\xi)|\le\Bigl(\frac{D_F(\iota)}n\Bigr)^{A_\iota},\qquad \widehat\mu_n(\xi)=\sum_{y\in G_n}\mu_n(y)e^{-2\pi\mathrm i\xi y/3^n},
\end{equation}
with $D_F(\iota)$ and $B_F(\iota)$ as in Definition~\ref{def_Dstar}; by Lemma~\ref{lem_s02_Dstar_eq}(3), $\log_2B_F(\mathrm o)<325.7939550288$ and $\log_2B_F(\mathrm b)<88.1188851177$. Mixing is proved first between levels whose ratio is at most $\frac{27}{25}$ (Lemma~\ref{lem:shell-joint}) and then along a geometric chain of levels in ratio $c_{\mathrm{ch}}=\frac{1079}{1000}$. The chain is summed exactly by the \emph{mixing profile}
\begin{equation}\label{eq:mix-profile}
\mathfrak M_\iota(x)=18B_F(\iota)x^{-a_\iota}(\mathfrak c_\iota\log x+\mathfrak d_\iota)+\mathfrak sx^{-2}\qquad(x\ge n_0),
\end{equation}
where, with $\mathfrak z_\iota=c_{\mathrm{ch}}^{a_\iota}$,
\[
\mathfrak c_\iota=\frac1{\mathfrak z_\iota-1},\qquad\mathfrak d_\iota=\frac{\mathfrak z_\iota\log c_{\mathrm{ch}}}{(\mathfrak z_\iota-1)^2},\qquad\mathfrak s=\frac{15}{c_{\mathrm{ch}}^2-1}=\frac{15000000}{164241}.
\]

\begin{proposition}[Fine-scale mixing]\label{prop:mix}
Let $\iota\in\{\mathrm o,\mathrm b\}$. For integers $n_0\le m\le d$,
\begin{equation}\label{eq:mix}
\av d{|\rho_d-\rho_m\circ\pr_{d,m}|}\le\mathfrak M_\iota(m).
\end{equation}
The profile $\mathfrak M_\iota$ is nonincreasing on $[n_0,\infty)$, and for real $x\ge n_0$
\begin{equation}\label{eq:mix-power}
\mathfrak M_{\mathrm o}(x)\le126B_F(\mathrm o)x^{-a_{\mathrm o}}\log x+105x^{-2}\le2^{365}x^{-a_{\mathrm o}}\log x,\qquad\mathfrak M_{\mathrm b}(x)\le2^{96}x^{-a_{\mathrm b}}\log x.
\end{equation}
\end{proposition}

\subsection{Tail estimates}\label{sec:first-crossing}
Mixing discards the random words whose partial degrees or offsets are atypical; two tail bounds control them. The first is a Chernoff bound for partial degrees.

\begin{lemma}[Geometric tail]\label{lem:geometric-tail}
For real $\mathfrak t<\log2$ put $\mathsf M_{\mathrm{geo}}(\mathfrak t)=\E e^{\mathfrak t(a_1-2)}=e^{-\mathfrak t}/(2-e^{\mathfrak t})$. Then $0\le\log\mathsf M_{\mathrm{geo}}(\mathfrak t)\le8\mathfrak t^2$ for $|\mathfrak t|\le1/4$, and $\log\mathsf M_{\mathrm{geo}}(\mathfrak t)\le9\mathfrak t^2/8$ for $|\mathfrak t|\le1/32$. For integers $d\ge1$ and real $x\ge0$,
\begin{equation}\label{eq:geometric-tail}
\Prob(|\deg_d(W)-2d|\ge x)\le2\exp\left(-\min\{x^2/(32d),x/8\}\right).
\end{equation}
\end{lemma}
\begin{proof}
The formula for $\mathsf M_{\mathrm{geo}}$ is a geometric series. Its logarithm has value and derivative zero at $0$, and its second derivative $2e^{\mathfrak t}/(2-e^{\mathfrak t})^2$ is nonnegative and increasing, at most $6$ on $|\mathfrak t|\le1/4$ (as $e^{1/4}\le4/3$) and at most $\frac{496}{225}<\frac94$ on $|\mathfrak t|\le1/32$ (as $e^{1/32}\le32/31$); Taylor's formula gives the bounds. Since $\E e^{\mathfrak t(\deg_d(W)-2d)}=\mathsf M_{\mathrm{geo}}(\mathfrak t)^d$, the Cram\'er--Chernoff method \cite[Section~2.2]{BLM} for $\pm(\deg_d(W)-2d)$ with $\mathfrak t=\min(x/(16d),1/4)$ gives \eqref{eq:geometric-tail} (cf.~\cite[Section~3.1]{Mazur}).
\end{proof}

The second bounds the offset, which has a $1/x$ tail.

\begin{lemma}[Offset tail]\label{lem_mx_offset_tail}
For every $n\in\N$ and real $x\ge0$, $\Prob(\off(W_{\le n})\ge x)\le7/(x+2)$.
\end{lemma}
\begin{proof}
First, for real $x\ge5$,
\begin{equation}\label{eq:tail-step}
3\sum_{a\ge1}\frac{2^{-a}}{2^ax+5}\le\frac1{x+2}.
\end{equation}
Indeed $\frac{3\cdot2^{-a}}{2^ax+5}=\frac{3\cdot4^{-a}}x-\frac{15\cdot4^{-a}}{x(2^ax+5)}$; summing with $\sum_a4^{-a}=\frac13$ and keeping the terms $a=1,2$ of the subtracted series, it suffices that $\frac2{x+2}\le\frac{15(18x+25)}{16(2x+5)(4x+5)}$, that is $15(18x+25)(x+2)-32(2x+5)(4x+5)=14x^2-45x-50\ge0$, which holds for $x\ge5$.

Now induct on $n$. For $n=0$ the offset is $0$, and $1\le7/2$. For $x<5$ the bound exceeds $1$. For $x\ge5$, write $W_{\le n}=(a)v$; then $\off(W_{\le n})=2^{-a}(1+3\off(v))$, so the event is $\off(v)\ge x_a=(2^ax-1)/3\ge0$, where $v$ is a random word of length $n-1$ independent of $a$. By the induction hypothesis and \eqref{eq:tail-step}, the probability is at most $\sum_a2^{-a}\frac7{x_a+2}=21\sum_a\frac{2^{-a}}{2^ax+5}\le\frac7{x+2}$.
\end{proof}

\subsection{From the Fourier bound to mixing}\label{sec:fourier-to-mixing}
For $m\le n$, let $\operatorname{Av}_{n,m}$ average a function on each fiber of $\pr_{n,m}$, and put $\Osc_{n,m}(f)=\sum_y|f(y)-\operatorname{Av}_{n,m}f(y)|$. A frequency $\xi\in G_n$ \emph{factors through} $G_m$ if $3^{n-m}\mid\xi$. By projectivity, $\operatorname{Av}_{n,m}\mu_n=3^{-n}\rho_m\circ\pr_{n,m}$, so $\Osc_{n,m}(\mu_n)=\av n{|\rho_n-\rho_m\circ\pr_{n,m}|}$. For $m\le r\le n$, $\operatorname{Av}_{n,m}=\operatorname{Av}_{n,m}\operatorname{Av}_{n,r}$ and projectivity identifies $\Osc_{n,m}(\operatorname{Av}_{n,r}\mu_n)$ with $\Osc_{r,m}(\mu_r)$, so the triangle inequality gives
\begin{equation}\label{eq:osc-telescope}
\Osc_{n,m}(\mu_n)\le\Osc_{n,r}(\mu_n)+\Osc_{r,m}(\mu_r).
\end{equation}
For functions on $G_n$, $\|\cdot\|_1$ and $\|\cdot\|_\infty$ are the unnormalized $\ell^1$ and supremum norms, and $*$ is convolution in counting measure.

\begin{lemma}[Convolution oscillation]\label{lem:oscillation}
Let $0\le m\le n$ be integers and $\Lambda\ge0$. Suppose $f,\psi$ are complex-valued functions on $G_n$ and $|\widehat\psi(\xi)|\le\Lambda$ for all frequencies that do not factor through $G_m$. Then
\[
\Osc_{n,m}(f*\psi)^2\le\Lambda^23^n\sum_y|f(y)|^2.
\]
\end{lemma}
\begin{proof}
This is the computation of \cite[(6.10)--(6.11)]{Tao}. Fiber averaging keeps exactly the Fourier coefficients at frequencies factoring through $G_m$, so Cauchy--Schwarz and Parseval give
\[
\|f*\psi-\operatorname{Av}_{n,m}(f*\psi)\|_1^2\le\sum_{\xi\text{ not factoring through }G_m}|\widehat f(\xi)\widehat\psi(\xi)|^2\le\Lambda^23^n\sum_y|f(y)|^2.
\]
\end{proof}

\subsection{A fixed binary clock}\label{sec:adapted-cut}
Following \cite[Section~6]{Tao}, we cut a random word of length $n$ where its partial degree first exceeds a height $N$ with $2^{N+1}$ just above $3^n$. The part before the cut, the \emph{head}, has offset determined up to few collisions, and the part after it is a fresh random word, whose offset law inherits the Fourier bound. Throughout this subsection $n\ge n_0$ and
\begin{equation}\label{eq:shell-cut}
N=\ceil{n\log_23}-1,\quad h=\ceil{\sqrt{128n\log n}},\quad k_-=\floor{\tfrac{N+1}2-h},\quad k_+=\ceil{\tfrac{N+1}2+h},\quad\mathfrak j=\ceil{2\log_2n}.
\end{equation}
From $1.58<\log_23<1.585$, $\log n\ge80\log2>55$ and the monotonicity of $(\log n)/n$ on $[n_0,\infty)$ one gets
\begin{equation}\label{eq:shell-window}
64\log n\le h\le\frac n{21600},\qquad0<k_-,\qquad21600\,k_+<17119\,n+32400,\qquad \mathfrak j+1<3\log n.
\end{equation}

Realize the letters $a_1,a_2,\ldots$ as the waiting times between the successes of independent fair bits, so that the partial degrees are the positions of the successes. Expose the first $N$ bits, and let $D$ be their number of successes, at positions $s_1<\cdots<s_D$. Each pattern of these bits has probability $2^{-N}$, $D$ has the binomial law with parameters $N$ and $\frac12$, and given $D=d$ the set $\{s_1,\ldots,s_d\}$ is a uniform $d$-subset of $\{1,\ldots,N\}$. For a set $\mathcal C=\{s_1<\cdots<s_d\}$ put $O(\mathcal C)=\sum_{i\le d}3^{i-1}2^{-s_i}$; so $O(\{s_1,\ldots,s_D\})=\off(W_{\le D})$. After the last exposed success the remaining waiting times are fresh geometric variables, by memorylessness, so on $D<n$, by \eqref{eq:concat},
\begin{equation}\label{eq:binary-clock}
\off(W_{\le n})=O(\{s_1,\ldots,s_D\})+3^D2^{-N}\off(W'_{\le n-D}),
\end{equation}
where $W'$ is a random word independent of the exposed bits. Retaining $k_-\le D\le k_+-1$ means that the partial degrees first exceed $N$ at a letter in $(k_-,k_+]$; then $D<n$ by \eqref{eq:shell-window}. Split the head offset into the \emph{shells} $I_0=[0,1)$ and $I_j=[2^{j-1},2^j)$, $1\le j\le\mathfrak j$, of lengths $|I_0|=1$ and $|I_j|=2^{j-1}$. The \emph{slices} are the events $D=d$, $O(\{s_1,\ldots,s_D\})\in I_j$, for $k_-\le d\le k_+-1$ and $0\le j\le\mathfrak j$; they are disjoint. The rest has probability at most
\begin{equation}\label{eq:shell-complement}
4n^{-16}+7n^{-2}.
\end{equation}
Indeed $D<k_-$ forces $\deg_{k_-}(W)\ge N+1\ge2k_-+2h$, and $D\ge k_+$ forces $\deg_{k_+}(W)\le N\le2k_+-2h-1$; by \eqref{eq:geometric-tail} with $x=2h$ and $k_+<n$, whose exponent is at least $\min(h^2/(8n),h/4)\ge16\log n$ by \eqref{eq:shell-window}, each has probability at most $2n^{-16}$. And $O(\{s_1,\ldots,s_D\})\ge2^{\mathfrak j}\ge n^2$ forces $\off(W_{\le n})\ge n^2$, of probability at most $7n^{-2}$ by Lemma~\ref{lem_mx_offset_tail}.

For a slice let $\Gamma_{d,j}$ be the measure on $G_n$ of the residue of the head offset, $\Gamma_{d,j}(y)=2^{-N}\#\{\mathcal C:|\mathcal C|=d,\ O(\mathcal C)\in I_j,\ [O(\mathcal C)]_n=y\}$, and let $p_{d,j}=\|\Gamma_{d,j}\|_1$ and $p_d=\Prob(D=d)$. By \eqref{eq:binary-clock}, the restriction of $\mu_n$ to the slice is $\Gamma_{d,j}*\mathcal L_d$, where the \emph{tail law} $\mathcal L_d$ is the law of $3^d2^{-N}[\off(W'_{\le n-d})]_n$.

\begin{lemma}[Head packing]\label{lem:head-packing}
For every slice, $3^n\|\Gamma_{d,j}\|_\infty<|I_j|+2$ and $3^n\sum_y\Gamma_{d,j}(y)^2\le(|I_j|+2)p_{d,j}$.
\end{lemma}
\begin{proof}
Distinct $d$-subsets $\mathcal C$ have distinct offsets $O(\mathcal C)$, since offsets determine words of a fixed length \cite[Lemma~6.2]{Tao}. So the integers $2^NO(\mathcal C)$ in one slice are distinct and lie in an interval of length $2^N|I_j|$, and at most $2^N|I_j|3^{-n}+1$ of them lie in one residue class modulo $3^n$. Hence $3^n\Gamma_{d,j}(y)\le|I_j|+3^n2^{-N}<|I_j|+2$, as $3^n<2^{N+1}$. The second bound follows by multiplying by $\Gamma_{d,j}(y)$ and summing.
\end{proof}

The shell of the head offset is controlled by a tail bound for the offset of a uniform random subset, the conditional form of Lemma~\ref{lem_mx_offset_tail}.

\begin{lemma}[Offsets of random subsets]\label{lem:subset-tail}
Let $\mathcal R$ be a uniform $d$-subset of $\{1,\ldots,N'\}$.
\begin{enumerate}
\item If $N'\ge2$ and $100(d-1)\le51(N'-1)$, then $\E\sqrt{O(\mathcal R)}\le40$.
\item If $3n\le2N'$, $|2d-N'|\le2h+4$ and $0<x\le2n^2$, then $\Prob(O(\mathcal R)\ge x)<8/x$.
\end{enumerate}
\end{lemma}
\begin{proof}
For (1), let $p=(d-1)/(N'-1)$. For $s\le N'$, given $s\in \mathcal R$, the number $X_s$ of elements of $\mathcal R$ below $s$ has factorial moments $\E\binom{X_s}k=\binom{s-1}k\frac{(d-1)\cdots(d-k)}{(N'-1)\cdots(N'-k)}\le\binom{s-1}kp^k$, so $\E3^{X_s/2}\le(1+(\sqrt3-1)p)^{s-1}$. By subadditivity of the square root, $\sqrt{O(\mathcal R)}\le\sum_{s\in \mathcal R}3^{X_s/2}2^{-s/2}$, and $\Prob(s\in \mathcal R)=d/N'\le1$, so $\E\sqrt{O(\mathcal R)}\le2^{-1/2}\sum_{s\ge1}\mathfrak x^{s-1}$ with $\mathfrak x=2^{-1/2}(1+(\sqrt3-1)p)\le\frac{49+51\sqrt3}{100\sqrt2}<\frac{39}{40}$.

For (2), put $q=\ceil{2048\log n}$, and expose the membership of $1,\ldots,q$ in $\mathcal R$ one by one. Each conditional probability is at most $(N'/2+h+2)/(N'-q)$, so every pattern of these $q$ memberships has probability at most $2^{-q}(1+\frac{q+2h+4}{N'-q})^q<\frac{100}{99}2^{-q}$, the exponent $q(q+2h+4)/(N'-q)$ being below $\frac1{100}$ on $n\ge n_0$. Write $O(\mathcal R)=O_{\mathrm e}+3^{\mathfrak k}2^{-q}O_{\mathrm f}$, where $O_{\mathrm e}$ collects the $\mathfrak k$ elements of $\mathcal R$ at most $q$ and $O_{\mathrm f}$ is the offset of the rest, shifted by $q$. For fair bits $O_{\mathrm e}$ is the offset of at most $q$ letters of a random word, so the pattern bound and Lemma~\ref{lem_mx_offset_tail} give $\Prob(O_{\mathrm e}\ge\frac{99}{100}x)\le\frac{100}{99}\cdot\frac7{99x/100}=\frac{70000}{9801x}$. Given the exposed memberships, the rest of $\mathcal R$ is a uniform subset of $q+1,\ldots,N'$ satisfying the hypothesis of (1), so $\E\sqrt{O_{\mathrm f}}\le40$; the factorial moments of $\mathfrak k$ give, as in (1), $\E(3^{\mathfrak k/2}2^{-q/2})\le(39/40)^q\le n^{-256/5}$. By Markov's inequality and $x\le2n^2$, $\Prob(3^{\mathfrak k}2^{-q}O_{\mathrm f}\ge\frac x{100})\le400n^{-256/5}x^{-1/2}<\frac1{100x}$. Finally $\frac{70000}{9801}+\frac1{100}<8$.
\end{proof}

\begin{lemma}[Local mixing]\label{lem:shell-joint}
Let $\iota\in\{\mathrm o,\mathrm b\}$ and let $n_0\le m\le n$ be integers with $25n\le27m$. Then
\[
\Osc_{n,m}(\mu_n)\le\mathfrak M^{\mathrm{loc}}_\iota(n),\qquad\mathfrak M^{\mathrm{loc}}_\iota(x)=18B_F(\iota)x^{-a_\iota}\log x+15x^{-2}.
\]
\end{lemma}
\begin{proof}
Let $\xi\in G_n$ not factor through $G_m$, of order $3^s$ in $G_n$, so $s\ge m+1$. The Fourier coefficient of $\mathcal L_d$ at $\xi$ is that of $\mu_{n-d}$ at $2^{-N}\xi$ reduced into $G_{n-d}$, of order $3^{s-d}$; by projectivity it is $\widehat\mu_{s-d}(\xi')$ for some $\xi'$ prime to $3$. For $d\le k_+-1$, \eqref{eq:shell-window} and $m\ge\frac{25}{27}n$ give $s-d>\frac{2n}{15}$, so \eqref{eq:fourier} bounds it by $(15D_F(\iota)/(2n))^{A_\iota}=B_F(\iota)n^{-A_\iota}$. Lemmas~\ref{lem:oscillation} and~\ref{lem:head-packing} give
\[
\Osc_{n,m}(\Gamma_{d,j}*\mathcal L_d)\le B_F(\iota)n^{-A_\iota}\sqrt{(|I_j|+2)p_{d,j}}.
\]
For $k_-\le d\le k_+-1$, $N\ge\frac{3n}2$ and $|2d-N|\le2h+4$, so Lemma~\ref{lem:subset-tail}(2) with $x=2^{j-1}\le2n^2$ gives $p_{d,j}\le p_dq_j$ with $q_0=1$ and $q_j=\min(1,2^{4-j})$. The values $\sqrt{(|I_j|+2)q_j}$ for $j\le4$ are $\sqrt3,\sqrt3,2,\sqrt6,\sqrt{10}$, with sum below $12$, and for $j\ge5$ they are at most $3$; as $\mathfrak j\ge4$, their sum over $j\le\mathfrak j$ is below $3\mathfrak j$. With the weights $\varpi_d=1+4(d-N/2)^2/N$, whose mean under the binomial law is $2$, and $\sum_{d\in\Z}\varpi_d^{-1}\le2+\frac\pi2\sqrt N$ (comparison with the integral), Cauchy--Schwarz gives $(\sum_d\sqrt{p_d})^2\le4+\pi\sqrt N<4\sqrt n$. Summing over the slices, the retained part of $\mu_n$ has oscillation at most
\[
B_F(\iota)n^{-A_\iota}\cdot2n^{1/4}\cdot3\mathfrak j<18B_F(\iota)n^{-a_\iota}\log n,
\]
by \eqref{eq:shell-window}. Fiber averaging is an $\ell^1$ contraction, so the rest adds at most twice its probability, $8n^{-16}+14n^{-2}\le15n^{-2}$, by \eqref{eq:shell-complement}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:mix}]
Fix $\iota$ and write $a=a_\iota$, $c=c_{\mathrm{ch}}$, $\mathfrak z=\mathfrak z_\iota$, $\mathfrak c=\mathfrak c_\iota$, $\mathfrak d=\mathfrak d_\iota$, $\mathfrak M=\mathfrak M_\iota$ and $\mathfrak M^{\mathrm{loc}}=\mathfrak M^{\mathrm{loc}}_\iota$. As $1\le a\le2$, $1<\mathfrak z\le c^2<2$, so $\mathfrak c\ge1$, $\mathfrak d>0$ and $\mathfrak s\ge15$; hence $\mathfrak M^{\mathrm{loc}}\le\mathfrak M$ on $[1,\infty)$. For $x\ge n_0$, $a\log x\ge1$, and then $x^{-a}\log x$ is nonincreasing (its logarithmic derivative is $(1-a\log x)/x$); so $\mathfrak M$ and $\mathfrak M^{\mathrm{loc}}$ are nonincreasing on $[n_0,\infty)$. Since $(cx)^{-a}=x^{-a}/\mathfrak z$, $\log(cx)=\log x+\log c$, $(\mathfrak c+1)/\mathfrak z=\mathfrak c$, $((\mathfrak c+1)\log c+\mathfrak d)/\mathfrak z=\mathfrak d$ and $(\mathfrak s+15)/c^2=\mathfrak s$, the profile satisfies the exact identity
\[
\mathfrak M(cx)+\mathfrak M^{\mathrm{loc}}(cx)=\mathfrak M(x)\qquad(x>0).
\]
We prove $\Osc_{n,m}(\mu_n)\le\mathfrak M(m)$ for $n_0\le m\le n$ by induction on $n-m$; this is \eqref{eq:mix}. Let $q=\floor{27m/25}$; as $m\ge1000$, $q\ge cm>m$. If $n\le q$, Lemma~\ref{lem:shell-joint} gives $\Osc_{n,m}(\mu_n)\le\mathfrak M^{\mathrm{loc}}(n)\le\mathfrak M^{\mathrm{loc}}(m)\le\mathfrak M(m)$. Otherwise \eqref{eq:osc-telescope} with $r=q$, the induction hypothesis for $(n,q)$, Lemma~\ref{lem:shell-joint} for $(q,m)$ and monotonicity give
\[
\Osc_{n,m}(\mu_n)\le\mathfrak M(q)+\mathfrak M^{\mathrm{loc}}(q)\le\mathfrak M(cm)+\mathfrak M^{\mathrm{loc}}(cm)=\mathfrak M(m).
\]

For \eqref{eq:mix-power} let $x\ge n_0$, so $\log x\ge80\log2>\frac{160}3$. For $\iota=\mathrm o$: the series $\log\frac{1+y}{1-y}=2\sum_{k\ge0}y^{2k+1}/(2k+1)$ at $y=\frac{79}{2079}$ and $\log(1+y)\le y$ give $\frac{158}{2079}\le\log c\le\frac{79}{1000}$, so $a_{\mathrm o}\log c\ge\frac{71}{500}$ and $\mathfrak z_{\mathrm o}\ge1+\frac{71}{500}+\frac12(\frac{71}{500})^2>\frac{23}{20}$. Hence $\mathfrak c_{\mathrm o}\le\frac{20}3$, and since $\mathfrak z/(\mathfrak z-1)^2$ decreases for $\mathfrak z>1$, $\mathfrak d_{\mathrm o}\le\frac{79}{1000}\cdot\frac{460}9=\frac{1817}{450}$. So
\[
18(\mathfrak c_{\mathrm o}\log x+\mathfrak d_{\mathrm o})\le18\Bigl(\frac{20}3+\frac3{160}\cdot\frac{1817}{450}\Bigr)\log x=\Bigl(120+\frac{49059}{36000}\Bigr)\log x<126\log x,
\]
and $\mathfrak s\le105$ as $15\cdot10^6\le105\cdot164241$. Then $x^{-2}\le x^{-a_{\mathrm o}}\le x^{-a_{\mathrm o}}\log x$ and $126B_F(\mathrm o)+105<2^{333}\le2^{365}$. For $\iota=\mathrm b$: the same series and the partial sum of order $8$ of the exponential series give $0.076034686275<\log c<0.076034686276$ and $\mathfrak z_{\mathrm b}>1.116557504$, hence $\mathfrak c_{\mathrm b}<8.5794562$ and $\mathfrak d_{\mathrm b}<6.24902664$; so $\mathfrak c_{\mathrm b}\log x+\mathfrak d_{\mathrm b}\le(\mathfrak c_{\mathrm b}+\frac3{160}\mathfrak d_{\mathrm b})\log x<8.7\log x$. With $B_F(\mathrm b)<2^{88.12}<1.09\cdot2^{88}$ and $\mathfrak s<92$, $\mathfrak M_{\mathrm b}(x)\le(18\cdot8.7\cdot1.09\cdot2^{88}+92)x^{-a_{\mathrm b}}\log x<2^{96}x^{-a_{\mathrm b}}\log x$.
\end{proof}

\subsection{Transfer through a prefix-disjoint family}
Each generation of Section~\ref{sec:physical} appends one word from a family and then continues randomly; if the family captures almost all of the probability, the residue density after the appended word is close to the residue density of the unconditioned random word. For a finite family $\mathcal V$ of words write $\mass(\mathcal V)=\sum_{w\in\mathcal V}2^{-\deg(w)}$ for its \emph{mass} and call $1-\mass(\mathcal V)$ its \emph{deficit}. The family is \emph{prefix-disjoint} if no word is a proper prefix of another; then the events that $W$ begins with $w$ ($w\in\mathcal V$) are disjoint and $\mass(\mathcal V)\le1$. For $k\in\N$ and $Q\ge k+|w|$, write $\mathcal T_{w,Q}\rho_k=\mathcal T_w(\rho_k\circ\pr_{Q-|w|,k})$.

\begin{lemma}[Finite transfer]\label{lem:finite-transfer}
Let $\iota\in\{\mathrm o,\mathrm b\}$ and $d,k,m\in\N$, put $Q=d+k$, and suppose $k\ge n_0$ and $n_0\le m\le Q$. If $\mathcal V$ is a finite prefix-disjoint family whose words have length at most $d$, then
\[
\av Q{\Bigl|\sum_{w\in\mathcal V}\mathcal T_{w,Q}\rho_k-\rho_m\circ\pr_{Q,m}\Bigr|}\le\mathfrak M_\iota(k)+\mathfrak M_\iota(m)+1-\mass(\mathcal V).
\]
\end{lemma}
\begin{proof}
This is \cite[(3.7)]{Mazur} in our normalization. Put $A^*=\sum_{w\in\mathcal V}\mathcal T_w\rho_{Q-|w|}$. Since $Q-|w|\ge k$, \eqref{eq:mix} bounds $\av{Q-|w|}{|\rho_k\circ\pr_{Q-|w|,k}-\rho_{Q-|w|}|}$ by $\mathfrak M_\iota(k)$, and \eqref{eq:transfer-mean} multiplies it by $2^{-\deg(w)}$; summing, the first sum differs from $A^*$ by at most $\mass(\mathcal V)\mathfrak M_\iota(k)\le\mathfrak M_\iota(k)$ in mean. By \eqref{eq:concat} and the disjointness of the events, $A^*$ is $3^Q$ times the restriction of $\mu_Q$ to the event that $W$ begins with a word of $\mathcal V$, so $0\le A^*\le\rho_Q$ and $\av Q{\rho_Q-A^*}=1-\mass(\mathcal V)$. Finally \eqref{eq:mix} bounds $\av Q{|\rho_Q-\rho_m\circ\pr_{Q,m}|}$ by $\mathfrak M_\iota(m)$.
\end{proof}

\section{The family of words}\label{sec:physical}
This section constructs the families $L_j$ and $L_{j,X}$ of Section~\ref{sec:outline} and the weighted densities $Z_j$ and $Z^\term_{j,X}$. The estimates on scales, first-crossing families and the histogram are proved in Sections~\ref{sec:est-families}--\ref{sec:est-histogram}.

\subsection{Scales and first crossings}
Generation $j$ appends to each word a \emph{block}, a word of length about the \emph{scale} $\delta_j$ whose overshoot (defined below) is at most the \emph{cap} $R_j$. With $e_\delta=\ceil{\delta/100}$, the scales are $\delta_0=16544$ and $\delta_{j+1}=\delta_j+e_{\delta_j}$, and the caps are
\[
R_j=29+\floor{j/56}.
\]
The first scale is large enough that the first block family is nearly complete (Lemma~\ref{lem_fc_first_deficit}); the increments make the sources of generation $j$ exceed $16^{\delta_j}$ (Lemma~\ref{lem_endpoint_large}); and the caps grow so that the losses $2^{-(R_j+1)}$ decay geometrically \eqref{eq:cap-rate}. Put $g=101/100$; the scales grow geometrically and linearly (Lemma~\ref{lem_scales_growth}(1)). The integer comparisons $101^{70}>2\cdot100^{70}$ and $101^{69}<2\cdot100^{69}$ give $1/70<\log_2g<1/69$. The \emph{levels} are $k_j=\floor{\delta_j/4}$. Put $R_\Sigma=\sum_{i<j}(R_i+3)$, suppressing $j$; it bounds the spread of the sources of a generation (Lemma~\ref{lem_endpoint_ratio}). Since $R_i+3\le32+i/56$, $R_\Sigma+1\le1+32j+j(j-1)/112$, and $j^2/82$ exceeds the right side by $j(\frac{15}{4592}j-\frac{3583}{112})-1$, which is positive for $j\ge9853$ (at $j=9853$ the bracket is $\frac{223}{1148}$). Hence
\begin{equation}\label{eq:Rsum}
R_\Sigma+1<\frac{j^2}{82}\qquad(j\ge9853).
\end{equation}

For an integer scale $\delta\ge256$, put $\ell_\delta=\floor{3\delta/5}$, $d^{\mathrm{lo}}_\delta=\delta-\ell_\delta$, $d^{\mathrm{hi}}_\delta=\delta+\ell_\delta$, and, with $B_0(n)=\ceil{n\log_23}$, the \emph{shift radius} $r_\delta=2\ell_\delta-B_0(\ell_\delta)-2e_\delta$. For an integer shift $u$ define the \emph{line}
\[
H_{\delta,u}(d)=2\delta+B_0((d-\delta)_+)-B_0((\delta-d)_+)+u-r_\delta,
\]
where $x_+=\max(x,0)$. For $n\in\N$, $n\log_23\le B_0(n)<n\log_23+1$, and $B_0(n)=\bl(3^n)$ for $n\ge1$, where the \emph{bit length} $\bl(x)$ of $x\in\N$ is the least $k\in\N$ with $x<2^k$. Hence, for all integers $\delta\ge256$, $u$ and $d\ge0$,
\begin{equation}\label{eq:hist-barrier}
\bigl|H_{\delta,u}(d)-\bigl(2\delta+(d-\delta)\log_23+u-r_\delta\bigr)\bigr|<1,
\end{equation}
so $H_{\delta,r_\delta}$ is the line of Section~\ref{sec:outline} through $(\delta,2\delta)$ of slope $\log_23$, rounded to integers, and $H_{\delta,u}$ is that line raised by $u-r_\delta$. A word $w$ of length $d$ and degree $H_{\delta,u}(d)+o$ has $2^{\deg(w)}3^{-d}\approx(4/3)^\delta2^{u-r_\delta+o}$: by \eqref{eq:affine} it enlarges the source by a factor that does not depend on its length. The shift radius is chosen so that, for every shift $0\le u\le2r_\delta$, most random words cross the line at a length in $(d^{\mathrm{lo}}_\delta,d^{\mathrm{hi}}_\delta]$ (Lemma~\ref{lem_deficit_family}); blocks use $u=r_\delta$, the terminal extension all $u\in[0,2r_\delta]$.

\begin{lemma}[Shift radius]\label{lem_rb_bounds}
For $\delta\ge256$, $\frac{229}{1000}\delta-4<r_\delta\le\frac{23}{100}\delta$.
\end{lemma}
\begin{proof}
Since $B_0(\ell_\delta)\ge\ell_\delta\log_23\ge\frac{19}{12}\ell_\delta$ (as $3^{12}>2^{19}$), $\ell_\delta\le3\delta/5$ and $e_\delta\ge\delta/100$, $r_\delta\le\frac5{12}\cdot\frac{3\delta}5-\frac\delta{50}=\frac{23\delta}{100}$. Also $B_0(\ell_\delta)<\ell_\delta\log_23+1$, $2-\log_23>\frac{83}{200}$ (Lemma~\ref{lem_s03_log3_bounds}(1)), $\ell_\delta\ge3\delta/5-1$ and $e_\delta<\delta/100+1$ give
\[
r_\delta>\frac{83}{200}\Bigl(\frac{3\delta}5-1\Bigr)-1-\frac\delta{50}-2=\frac{229}{1000}\delta-\frac{683}{200}.
\]
\end{proof}

A word $w$ belongs to the \emph{first-crossing family} $\FC_u(\delta,R)$, where $R\in\N$, if $d^{\mathrm{lo}}_\delta<|w|\le d^{\mathrm{hi}}_\delta$, its partial degrees stay strictly below the line at lengths $d^{\mathrm{lo}}_\delta,\ldots,|w|-1$ (so $|w|$ is the \emph{first crossing}), and $H_{\delta,u}(|w|)\le\deg(w)\le H_{\delta,u}(|w|)+R$. Its \emph{overshoot} is $\deg(w)-H_{\delta,u}(|w|)\in[0,R]$. Such a family is finite and prefix-disjoint (Lemma~\ref{lem_first_crossing_prefix_disjoint}). The \emph{block family} $\FC(\delta,R)$, from which the blocks are drawn, is the subfamily of the first crossings of Section~\ref{sec:outline}, that is of $\FC_{r_\delta}(\delta,R)$, with length in $[\delta-\ell^{\mathrm c}_\delta,\delta+\ell^{\mathrm c}_\delta]$ (the \emph{length restriction}), where
\[
\ell^{\mathrm c}_\delta=\min\left(\ceil{\sqrt{32\delta\ceil{\log_2\delta}}},\ell_\delta-1\right);
\]
it narrows the length spread for the histogram estimate \eqref{eq:histogram} and the step bounds at a deficit of order $\delta^{-3/2}$ (Lemma~\ref{lem_deficit_central}). For $\delta\ge2^{40}$,
\begin{equation}\label{eq:width-late}
20000\,\ell^{\mathrm c}_\delta\le\delta.
\end{equation}
Indeed, with $k=\floor{\log_2\delta}\ge40$, $\ceil{\log_2\delta}\le k+1$, $2^k\le\delta$ and $(k+1)/2^k$ nonincreasing,
\[
\frac{\ell^{\mathrm c}_\delta}\delta<\sqrt{\frac{32(k+1)}{2^k}}+\frac1\delta\le\sqrt{\frac{1312}{2^{40}}}+\frac1{2^{40}}\le\frac1{20000},
\]
the last being the rational comparison $1312/2^{40}\le(1/20000-2^{-40})^2$.

\begin{lemma}[Weight, offset and source of a first-crossing word]\label{lem_s05_block_weight}
Let $\delta\ge256$, $u$ and $R\ge0$ be integers, and let $w\in\FC_u(\delta,R)$. Then
\begin{enumerate}
\item $2^{-R-1+r_\delta-u}(3/4)^\delta<\wt(w)<2^{1+r_\delta-u}(3/4)^\delta$;
\item $0<\off(w)<2^\delta$;
\item if $u=r_\delta$, then $16^{e_\delta}\wt(w)<\frac12$;
\item for every odd $n\ge16^\delta$,
\begin{equation}\label{eq:word-source}
2^{u-r_\delta-2}(4/3)^\delta n<\src(w,n)<2^{R+1+u-r_\delta}(4/3)^\delta n.
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
For (1), $\wt(w)=3^{|w|}2^{-\deg(w)}$ and $H_{\delta,u}(|w|)\le\deg(w)\le H_{\delta,u}(|w|)+R$; insert \eqref{eq:hist-barrier}. For (2), as in \cite[proof of Proposition~3.1]{Mazur}: every summand of $\off(w)$ is positive and, since the letters are at least $1$, the $i$th summand is at most $3^{i-1}2^{-i}$; as $|w|\le d^{\mathrm{hi}}_\delta\le8\delta/5$ and $(3/2)^8<2^5$, $0<\off(w)<(3/2)^{|w|}<2^\delta$. For (3), $e_\delta\ge3$ and $\delta>100(e_\delta-1)$; the integer inequality $4^{100}>4096\cdot3^{100}$ says $(4/3)^{100}>16^3$, so $(4/3)^\delta>16^{3(e_\delta-1)}\ge4\cdot16^{e_\delta}$, and with (1), $16^{e_\delta}\wt(w)<\frac14(4/3)^\delta\cdot2(3/4)^\delta=\frac12$. For (4), which is \cite[(3.5)]{Mazur} for general $u$, (2) gives $0<\off(w)<2^\delta\le n/2$, so $\wt(w)\src(w,n)=n-\off(w)\in(n/2,n)$; insert (1).
\end{proof}

\subsection{The selector and the family \texorpdfstring{$L_j$}{Lj}}
Consider the words $w=v_0\cdots v_{j-1}$ with $v_i\in\FC(\delta_i,R_i)$. Since each $\FC(\delta_i,R_i)$ is prefix-disjoint, such a word determines its \emph{blocks} $v_i$: if $v_0\cdots v_{j-1}w=v'_0\cdots v'_{j-1}w'$ with $v_i,v'_i\in\FC(\delta_i,R_i)$, then one of $v_0,v'_0$ is a prefix of the other, so $v_0=v'_0$, and cancelling and inducting gives $v_i=v'_i$ and $w=w'$. For $i\le j$ write $w_{<i}=v_0\cdots v_{i-1}$.

By \eqref{eq:concat}, the offset of a long word is dominated by its first block, since later blocks enter with tiny weights. The \emph{selector} bounds the offset of the first block, which sharpens the histogram estimate \eqref{eq:histogram}, and the offsets of the next $28$ blocks, which are otherwise only bounded by $2^{\delta_i}$: it retains $w$ if
\begin{equation}\label{eq:selector}
\off(v_0)\le\tfrac34\quad(j\ge1),\qquad\off(v_i)\le2^{600}\quad(0<i<\min(j,29)).
\end{equation}
These words form the set $\bar L_j$ of \emph{selected words}; $\bar L_0$ consists of the empty word. The selector involves only the first $29$ blocks, so for $j\ge29$ every word of $\bar L_j$ extended by a word of $\FC(\delta_j,R_j)$ lies in $\bar L_{j+1}$, and every word of $\bar L_j$ has
\begin{equation}\label{eq:offset-window}
0\le\off(w)\le\tfrac34+2^{-8}
\end{equation}
(Lemma~\ref{lem_s05_selected_offset}). Lemma~\ref{lem_s05_tuple_mass} shows that the selector keeps a large mass on a residue class of the first eight letters.

For a positive odd integer $t$, let $L_j=L_j(t)$ be the set of words of $\bar L_j$ valid at $t$, and for $w\in L_j$ write $s_w=\src(w,t)$ for its source; the empty word has $s_w=t$. A prefix of a valid word is valid, so $w_{<i}\in L_i$ for $w\in L_j$ and $i\le j$; the block $v_i$ is valid at $s_{w_{<i}}$, with source $s_{w_{<i+1}}$ from there, so by \eqref{eq:affine}
\begin{equation}\label{eq:hist-step}
s_{w_{<i+1}}=\frac{s_{w_{<i}}-\off(v_i)}{\wt(v_i)}\qquad(i<j).
\end{equation}

\begin{lemma}[Growth of sources]\label{lem_endpoint_large}
Let $t\ge16^{16544}$ be odd, $j\in\N$ and $w\in L_j$. For every $i<j$,
\[
s_{w_{<i}}\ge16^{\delta_i},\qquad16^{e_{\delta_i}}s_{w_{<i}}<s_{w_{<i+1}},\qquad\tfrac14(4/3)^{\delta_i}s_{w_{<i}}\le s_{w_{<i+1}}\le2^{R_i+1}(4/3)^{\delta_i}s_{w_{<i}}.
\]
In particular $s_w\ge16^{\delta_j}$.
\end{lemma}
\begin{proof}
We prove $s_{w_{<i}}\ge16^{\delta_i}$ by induction on $i$; the case $i=0$ is $t\ge16^{\delta_0}$. If $s_{w_{<i}}\ge16^{\delta_i}$, then Lemma~\ref{lem_s05_block_weight}(2) gives $0<\off(v_i)<2^{\delta_i}\le s_{w_{<i}}/2$, and by \eqref{eq:hist-step} and Lemma~\ref{lem_s05_block_weight}(3),
\[
s_{w_{<i+1}}>\frac{s_{w_{<i}}}{2\wt(v_i)}>16^{e_{\delta_i}}s_{w_{<i}}\ge16^{\delta_i+e_{\delta_i}}=16^{\delta_{i+1}}.
\]
The third claim is \eqref{eq:word-source} with $u=r_{\delta_i}$ and $R=R_i$.
\end{proof}

The \emph{weighted density} is
\[
Z_j(t)=\sum_{w\in L_j}\wt(w)\rho_{k_j}(s_w).
\]
By \eqref{eq:rho-meaning}, it weighs each word of $L_j$ by the total weight of its valid continuations of length $k_j$. The \emph{histogram estimate} (Proposition~\ref{lem_histogram_bound}) says that the weighted sources do not concentrate on few residues: for $j\ge9853$, $0\le q\le2\delta_j$, any $f:G_q\to\R$, and any subset of $L_j$,
\begin{equation}\label{eq:histogram}
\sum_w\wt(w)|f(s_w)|\le344\,j^{5/2}g^{j/2}\av q{|f|}.
\end{equation}

\subsection{The terminal extension}
To bring the sources into $[X,32X)$, each $w\in L_j$ receives a last word whose line is shifted according to $s_w$. Let $X>0$ be real. For an integer scale $\delta\ge256$ and a real $n>0$, set, as in \cite[Section~5]{Mazur},
\[
X^{\mathrm{lo}}_\delta(n)=\frac{(4/3)^\delta n}{4\cdot2^{r_\delta}},\qquad X^{\mathrm{hi}}_\delta(n)=2^{2r_\delta}X^{\mathrm{lo}}_\delta(n).
\]
By \eqref{eq:word-source}, every $v\in\FC_u(\delta,R)$ and every odd $n\ge16^\delta$ satisfy $2^uX^{\mathrm{lo}}_\delta(n)<\src(v,n)<2^{R+3+u}X^{\mathrm{lo}}_\delta(n)$. The real $X$ is \emph{reachable} at generation $j$ if $X^{\mathrm{lo}}_{\delta_j}(s_w)<X\le X^{\mathrm{hi}}_{\delta_j}(s_w)$ for every $w\in L_j$. For $w\in L_j$ let the \emph{terminal shift} $u_w$ be the least integer $u\ge0$ with $2^uX^{\mathrm{lo}}_{\delta_j}(s_w)\ge X$. If $X$ is reachable at $j$, then
\[
X\le2^{u_w}X^{\mathrm{lo}}_{\delta_j}(s_w)<2X,\qquad0\le u_w\le2r_{\delta_j}.
\]
For $R\in\N$, let $\FC^\term_X(w,\delta_j,R)$ be the words $v\in\FC_{u_w}(\delta_j,R)$ that are valid at $s_w$ and satisfy the \emph{mask}
\begin{equation}\label{eq:mask}
2|v|\le H_{\delta_j,u_w}(|v|)+\floor{\delta_j/8},
\end{equation}
the terminal restriction of \cite[(5.2)]{Mazur}, which bounds the length of $v$ by its degree and is used only in Lemma~\ref{lem_orbit_large}(3). The \emph{terminal extension} $L_{j,X}$ consists of the words $wv$ with $w\in L_j$ and $v\in\FC^\term_X(w,\delta_j,R_j)$; its sources are at least $X$. Define the \emph{terminal weighted density} and the \emph{terminal weight}, which uses only the cap $1$ (the census in Section~\ref{sec:census} reduces the cap $R_j$ to $1$),
\begin{align*}
Z^\term_{j,X}(t)&=\sum_{w\in L_j}\wt(w)\sum_{v\in\FC^\term_X(w,\delta_j,R_j)}\wt(v)\rho_{k_j}(\src(v,s_w)),\\
\beta^\term_{j,X}(t)&=\sum_{w\in L_j}\wt(w)\sum_{v\in\FC^\term_X(w,\delta_j,1)}\wt(v),
\end{align*}
and let $\Src_{j,X}(t)$ be the set of sources $\src(v,s_w)$ of the words $wv$, $w\in L_j$, $v\in\FC^\term_X(w,\delta_j,1)$. If $t\ge16^{16544}$ and $X$ is reachable at $j$, these sources lie in $[X,32X)$ \cite[Lemma~6.1]{Mazur}, since $s_w\ge16^{\delta_j}$ (Lemma~\ref{lem_endpoint_large}): the factor $2$ comes from the rounding of $u_w$, and the factor $16$ from overshoot at most $1$ and the slack $3$ above. The words $wv$ are valid at $t$ and distinct, since $v_0\cdots v_{j-1}v$ determines $v_0,\ldots,v_{j-1}$ and $v$ as for the blocks of $L_j$; so $\beta^\term_{j,X}(t)\le\beta_X(t)$. If moreover $t$ is not $S$-periodic, their sources are distinct (Lemma~\ref{lem_distinct_sources}) and $\wt(wv)\le t/X$, so the argument of \eqref{eq:charge} gives
\begin{equation}\label{eq:charge-term}
X\beta^\term_{j,X}(t)\le t\,\#\Src_{j,X}(t).
\end{equation}

\section{Key estimates}\label{sec:census}
This section proves the key estimates of Section~\ref{sec:outline}: propagation (Proposition~\ref{prop:central-propagation}, with the geometric form \eqref{eq:geometric-propagation} and the tail Lemma~\ref{lem_Nstar_tail}), the average at generation $j_0$ (Proposition~\ref{prop:average}), reachability (Proposition~\ref{prop:coverage}), the terminal error (Proposition~\ref{prop:terminal-errors}) and the census inequality \eqref{eq:census} with its short form \eqref{eq:census-short}. Apart from the average and the census, the arguments are Mazur's \cite[Proposition~3.1, Sections~4--6 and~8]{Mazur}. Throughout, $t$ is a positive odd integer, and
\begin{equation}\label{eq:thresholds}
j_0=9853,\qquad J_{\mathrm c}=23000:
\end{equation}
propagation runs from $j_0$, and the count uses the generations $j\ge J_{\mathrm c}$.

\subsection{Propagation}
Passing from $Z_j$ to $Z_{j+1}$ appends a block and moves the level from $k_j$ to $k_{j+1}$; the resulting transfer errors (Lemma~\ref{lem:finite-transfer}) are summed over $L_j$ by the histogram estimate. For $j\ge j_0$ the level is large enough for Proposition~\ref{prop:mix} and the block family has small deficit:
\begin{equation}\label{eq:physical-deficits}
k_j\ge\max(n_0,2^{12}g^j),\qquad1-\mass(\FC(\delta_j,R_j))\le\tfrac12g^{-3j/2}+2^{-29-j/56}.
\end{equation}
The first bound is Lemma~\ref{lem_scales_growth}(2) and the second is Lemma~\ref{lem_central_deficit_decay}. Define, with the bootstrap profile $\mathfrak M_{\mathrm b}$ of \eqref{eq:mix-profile},
\begin{equation}\label{eq:variation-majorant}
E_j=344\,j^{5/2}g^{j/2}\Bigl(2\mathfrak M_{\mathrm b}(2^{12}g^j)+\tfrac12g^{-3j/2}+2^{-29-j/56}\Bigr).
\end{equation}

\begin{proposition}[Propagation]\label{prop:central-propagation}
For every $j\ge j_0$,
\begin{equation}\label{eq:variation}
|Z_{j+1}(t)-Z_j(t)|\le E_j.
\end{equation}
\end{proposition}
\begin{proof}
This is \cite[Proposition~3.1]{Mazur} with explicit constants. Put $Q=d^{\mathrm{hi}}_{\delta_j}+k_{j+1}$. Since $\delta_{j+1}\le(51/50)\delta_j$, $Q\le(8/5+51/200)\delta_j<2\delta_j$. Define on $G_Q$
\[
\mathcal D_j=\sum_{v\in\FC(\delta_j,R_j)}\mathcal T_{v,Q}\rho_{k_{j+1}}-\rho_{k_j}\circ\pr_{Q,k_j}.
\]
Since $j\ge29$, the words of $L_{j+1}$ are exactly the words $wv$ with $w\in L_j$ and $v\in\FC(\delta_j,R_j)$ valid at $s_w$, so \eqref{eq:fiber-source} gives
\[
Z_{j+1}(t)-Z_j(t)=\sum_{w\in L_j}\wt(w)\mathcal D_j(s_w).
\]
Lemma~\ref{lem:finite-transfer} with $\iota=\mathrm b$ at the levels $k_{j+1},k_j\ge2^{12}g^j\ge n_0$, the monotonicity of $\mathfrak M_{\mathrm b}$ and \eqref{eq:physical-deficits} bound $\av Q{|\mathcal D_j|}$ by the bracket in \eqref{eq:variation-majorant}. Apply \eqref{eq:histogram}.
\end{proof}

The majorant decays geometrically from $j_0$ on.

\begin{corollary}[Geometric form of propagation]\label{cor:geometric-propagation}
For every $j\ge j_0$,
\begin{equation}\label{eq:geometric-propagation}
E_j\le0.007584\cdot0.990945^{\,j-j_0}+2^{-90}\Bigl(\frac{199}{200}\Bigr)^{j-j_0}.
\end{equation}
\end{corollary}
\begin{proof}
Write $a=a_{\mathrm b}=\frac{29}{20}$ and $\mathfrak y=g^{1/2}2^{-1/56}$. Inserting \eqref{eq:mix-profile} with $x=2^{12}g^j$, $\log x=12\log2+j\log g$, into \eqref{eq:variation-majorant} splits $E_j$ into three parts. The first is
\[
E^{\mathrm{mx}}_j=36\cdot344\,B_F(\mathrm b)2^{-12a}j^{5/2}g^{-(a-\frac12)j}\bigl(\mathfrak c_{\mathrm b}(12\log2+j\log g)+\mathfrak d_{\mathrm b}\bigr).
\]
The second, from $\mathfrak sx^{-2}$ and $\frac12g^{-3j/2}$, is at most $344(\mathfrak s/2^{23}+\frac12)j^{5/2}g^{-j}<2^8j^{5/2}g^{-j}$. The third is at most $2^{-20}j^{5/2}\mathfrak y^j$, as $344<2^9$. We bound each by a geometric sequence from $j_0$; the bounds below for the ratios of consecutive terms decrease in $j$, so it suffices to check them at $j_0$.

The ratio $E^{\mathrm{mx}}_{j+1}/E^{\mathrm{mx}}_j$ is at most $(1+\frac1j)^{7/2}g^{-19/20}$, because the affine factor grows by at most the factor $1+\frac1j$. As $\frac72\log(1+\frac1{j_0})\le\frac7{19706}$ and $\log g>0.009950330853168$, this is at most $e^{-9097/10^6}<0.990945$. Evaluating $E^{\mathrm{mx}}_{j_0}$ with $\log_2B_F(\mathrm b)<88.1188851177$, $\mathfrak c_{\mathrm b}<8.5794562$, $\mathfrak d_{\mathrm b}<6.24902664$ (proof of Proposition~\ref{prop:mix}) and rational enclosures of $\log2$, $\log g$ and $e^x$ from partial sums of their series gives $E^{\mathrm{mx}}_{j_0}<0.007583$.

For the second part the ratio is $(1+\frac1j)^{5/2}\frac{100}{101}\le0.990945$, by the integer comparison $(j_0+1)^5\cdot10^{16}\le j_0^5\cdot100085445^2$; and $2^8j_0^{5/2}g^{-j_0}<2^{8+34-140}<10^{-6}$, by $j_0^5<2^{68}$ and $g^{j_0}>2^{140}$.

For the third part the ratio is $(1+\frac1j)^{5/2}\mathfrak y\le\frac{199}{200}$, by the comparison of $56$th powers $(j_0+1)^{140}\cdot101^{28}\cdot200^{56}\le2\cdot j_0^{140}\cdot100^{28}\cdot199^{56}$. As $\mathfrak y<1$, $\mathfrak y^{56}=g^{28}/2$ and $j_0\ge56\cdot175$, $\mathfrak y^{j_0}\le(g^{28}/2)^{175}\le2^{-104}$, by $101^{4900}\cdot2^{104}\le2^{175}\cdot100^{4900}$; so $2^{-20}j_0^{5/2}\mathfrak y^{j_0}<2^{-20+34-104}=2^{-90}$. Adding the three geometric bounds gives \eqref{eq:geometric-propagation}.
\end{proof}

\begin{lemma}[Propagation tail]\label{lem_Nstar_tail}
$\sum_{j\ge j_0}E_j<\frac{7584}{9055}+2^{-82}<0.8376<\frac67$. Consequently, if $Z_{j_0}(t)>\frac67+2^{-28}$, then $Z_j(t)>2^{-28}$ for every $j\ge j_0$.
\end{lemma}
\begin{proof}
Sum the two geometric series of \eqref{eq:geometric-propagation}: $0.007584/(1-0.990945)=\frac{7584}{9055}$ and $2^{-90}\cdot200<2^{-82}$. The consequence follows by summing \eqref{eq:variation} from $j_0$ to $j-1$.
\end{proof}

\subsection{Average at generation \texorpdfstring{$j_0$}{j0}}
At generation $j_0$ the words are short enough that $Z_{j_0}(t)$ depends only on $t$ modulo $3^{d_0}$, where
\begin{equation}\label{eq:endpoint}
d_0=5\cdot2^{160}\ge1668728\,g^{j_0},
\end{equation}
by the integer comparison $1668728\cdot101^{j_0}\le5\cdot2^{160}\cdot100^{j_0}$. So $2^{162}<d_0$ and, as $317\cdot5<1600$,
\begin{equation}\label{eq:conductor-gate}
4+\tfrac{317}{200}d_0<2^{163}.
\end{equation}
The mean of $Z_{j_0}$ on a residue class modulo $3^8$ is the selected mass with a prescribed offset residue of the first eight letters, which is computed through the joint law of the offset and that residue.

\begin{lemma}[Period of $Z_{j_0}$]\label{lem_ph_conductor}\label{lem_s04_qstar_ge}\label{lem_ph_h0_large}
Every word of $\bar L_{j_0}$ has length at most $d_0-k_{j_0}$. Consequently, as a function of $t$, $Z_{j_0}(t)$ depends only on $t\bmod3^{d_0}$, and on $G_{d_0}$
\[
Z_{j_0}=\sum_{w\in\bar L_{j_0}}\mathcal T_{w,d_0}\rho_{k_{j_0}}.
\]
\end{lemma}
\begin{proof}
Block $i$ has length at most $\delta_i+\ell^{\mathrm c}_{\delta_i}\le\frac85\delta_i$, and at most $\frac{20001}{20000}\delta_i$ if $\delta_i\ge2^{40}$, by \eqref{eq:width-late}. By Lemma~\ref{lem_scales_growth}(1), $\delta_i\le g^{-(i'-i)}\delta_{i'}$ for $i\le i'$, so the scales below $2^{40}$ sum to less than $2^{40}\sum_{k\ge0}g^{-k}=101\cdot2^{40}$, and all scales $\delta_i$, $i<j_0$, sum to less than $100\delta_{j_0}$. As $\delta_{j_0}\ge16544g^{j_0}>2^{55}>200\cdot\frac85\cdot101\cdot2^{40}$ and $k_{j_0}\le\delta_{j_0}/4$, the length plus $k_{j_0}$ is less than
\[
\Bigl(\frac14+100\cdot\frac{20001}{20000}+\frac1{200}\Bigr)\delta_{j_0}=\frac{20052}{200}\delta_{j_0}<\frac{20052}{200}\cdot16644\,g^{j_0}\le1668728\,g^{j_0}\le d_0.
\]
For $w\in\bar L_{j_0}$, \eqref{eq:fiber-source} shows that the term of $w$ in the displayed sum, at a positive odd $t$, is $\wt(w)\rho_{k_{j_0}}(s_w)$ if $w$ is valid at $t$ and zero otherwise, so the sum is $Z_{j_0}(t)$.
\end{proof}

For integers $D\ge q\ge0$, $r\in G_q$ and real $x$, the \emph{joint law} of the offset and the offset residue of the first $q$ letters is
\begin{equation}\label{eq:joint-law}
F_{D,q}(r,x)=\Prob\bigl(\off(W_{\le D})\le x,\ [\off(W_{\le q})]_q=r\bigr).
\end{equation}

\begin{lemma}[Joint law]\label{lem_s05_joint_cert_exists}
For every $D\ge8$, $F_{D,8}([6275]_8,\frac34)\ge617014680840434\cdot2^{-62}$.
\end{lemma}
\begin{proof}
Conditioning on the first letter $a$ and writing $W=(a)W'$, \eqref{eq:concat} gives $\off(W_{\le D})=2^{-a}(1+3\off(W'_{\le D-1}))$, and for $q\ge1$, $[\off(W_{\le q})]_q=r$ holds if and only if $3\mid2^a\tilde r-1$ and $[\off(W'_{\le q-1})]_{q-1}$ is the residue of $(2^a\tilde r-1)/3$, where $\tilde r$ is any integer representing $r$. Hence
\[
F_{D,q}(r,x)=\sum_{a\ge1,\ 3\mid2^a\tilde r-1}2^{-a}F_{D-1,q-1}\Bigl(\Bigl[\frac{2^a\tilde r-1}3\Bigr]_{q-1},\frac{2^ax-1}3\Bigr),
\]
and the level $q=0$ satisfies the same recursion without the residue condition and $F_{D,0}(0,x)\ge\max(0,1-7/(x+2))$ by Lemma~\ref{lem_mx_offset_tail}. Lemma~\ref{lem:joint-tables} gives tables of integers, read as nonnegative step functions of the offset on a finite grid, times $2^{-62}$: a nondecreasing one at level $0$, at most the maximum of $1-7/(x+2)$ and the right side of the recursion evaluated on it, and ones at levels $1\le q\le8$, at most the right side of the recursion evaluated on the tables of level $q-1$. Induction on $D$, using the monotonicity of $F_{D,q}$ in $x$, shows that the tables are below the joint laws for every $D$; the entry of the level-$8$ table at $([6275]_8,\frac34)$ is $617014680840434$.
\end{proof}

\begin{lemma}[Selected mass in a residue class]\label{lem_s05_tuple_mass}\label{lem_survival_product}
For every $j\ge29$, the mass of the words of $\bar L_j$ whose first eight letters have offset residue $[6275]_8$ exceeds
\[
\mathfrak m_8=\Bigl(\frac{617014680840434}{2^{62}}-\frac1{20000000}\Bigr)\Bigl(\frac{199}{200}-2^{-592}\Bigr).
\]
\end{lemma}
\begin{proof}
Every block of scale $\delta_0$ has length greater than $d^{\mathrm{lo}}_{16544}=6618\ge8$, so the offset residue of the first eight letters is that of $v_0$. The degree is additive under concatenation and the conditions of \eqref{eq:selector} concern separate blocks, so the mass in question is $m'_0\prod_{0<i<j}m_i$, where $m'_0$ is the mass of the $v\in\FC(\delta_0,R_0)$ with $\off(v)\le\frac34$ and $[\off(v_{\le8})]_8=[6275]_8$, $m_i$ is the mass of the $v\in\FC(\delta_i,R_i)$ with $\off(v)\le2^{600}$ for $0<i<29$, and $m_i=\mass(\FC(\delta_i,R_i))$ for $i\ge29$. Offsets of prefixes increase, and the events that $W$ begins with a word of a prefix-disjoint family are disjoint. So if $D=d^{\mathrm{hi}}_{\delta_0}$, $\off(W_{\le D})\le\frac34$, $[\off(W_{\le8})]_8=[6275]_8$ and $W$ begins with some $v\in\FC(\delta_0,R_0)$, then $v$ is counted in $m'_0$; by Lemmas~\ref{lem_s05_joint_cert_exists} and~\ref{lem_fc_first_deficit},
\[
m'_0\ge F_{D,8}([6275]_8,\tfrac34)-(1-\mass(\FC(\delta_0,R_0)))>\frac{617014680840434}{2^{62}}-\frac1{20000000}.
\]
Likewise Lemma~\ref{lem_mx_offset_tail} gives $m_i\ge \bar m_i-c_i$ with $\bar m_i=\mass(\FC(\delta_i,R_i))$, $c_i=7/(2^{600}+2)$ for $0<i<29$ and $c_i=0$ otherwise. As $0\le m_i\le \bar m_i\le1$, telescoping gives $\prod_{0<i<j}\bar m_i-\prod_{0<i<j}m_i\le\sum_ic_i=196/(2^{600}+2)<2^{-592}$, and $\prod_{0<i<j}\bar m_i\ge\prod_{i<j}\bar m_i>\frac{199}{200}$ by Lemma~\ref{lem_fc_late_survival}.
\end{proof}

\begin{proposition}[Average at generation $j_0$]\label{prop:average}
The mean of $Z_{j_0}$ over the residues $y\in G_{d_0}$ with $y\equiv6275\pmod{3^8}$ is at least $6561\mathfrak m_8>\frac{13}{15}+2^{-28}$. In particular some $y_0\in G_{d_0}$ has $Z_{j_0}(y_0)>\frac{13}{15}$.
\end{proposition}
\begin{proof}
Let $w\in\bar L_{j_0}$, so $|w|\ge8$. By \eqref{eq:concat}, $\wt(w)\equiv0$ and $\off(w)\equiv\off(w_{\le8})\pmod{3^8}$ in $\Z[1/2]$, so the image of $\sigma_w$ lies in the residue class of $\off(w_{\le8})$ modulo $3^8$, and $\mathcal T_{w,d_0}\rho_{k_{j_0}}$ vanishes off it. By \eqref{eq:transfer-mean} and $\av k{\rho_k}=1$, its sum over $G_{d_0}$ is $3^{d_0}2^{-\deg(w)}$. By Lemma~\ref{lem_ph_conductor}, the sum of $Z_{j_0}$ over the class of $6275$ is therefore $3^{d_0}$ times the mass in Lemma~\ref{lem_s05_tuple_mass}, which exceeds $3^{d_0}\mathfrak m_8$ as $j_0\ge29$. The class has $3^{d_0-8}$ elements, and $6561\mathfrak m_8-\frac{13}{15}-2^{-28}>0.0064$ by Lemma~\ref{lem:joint-tables}.
\end{proof}

\subsection{Reachability}
The \emph{generation-$j$ ranges} $(X^{\mathrm{lo}}_{\delta_j}(s_w),X^{\mathrm{hi}}_{\delta_j}(s_w)]$, $w\in L_j$, with \emph{lower ends} $X^{\mathrm{lo}}_{\delta_j}(s_w)$ and \emph{upper ends} $X^{\mathrm{hi}}_{\delta_j}(s_w)$, intersect in the set of $X$ reachable at $j$; consecutive intersections overlap and move to infinity. The overlap holds because the sources of $L_j$ differ by a factor at most $2^{R_\Sigma}$ (Lemma~\ref{lem_endpoint_ratio}), which \eqref{eq:Rsum} bounds.

\begin{lemma}[Consecutive generations overlap]\label{lem_overlap}
Let $t\ge16^{16544}$ be odd and $j\ge J_{\mathrm c}$. For all $w'\in L_j$ and $w\in L_{j+1}$, $X^{\mathrm{lo}}_{\delta_{j+1}}(s_w)<X^{\mathrm{hi}}_{\delta_j}(s_{w'})$.
\end{lemma}
\begin{proof}
Let $k=\floor{j/70}\ge328$. By Lemma~\ref{lem_scales_growth}(1) and $g^{70}>2$, $\delta_j\ge16544\cdot2^k\ge16544\binom k3\ge148896k^2$, as $(k-1)(k-2)\ge54k$; and $j<71k$, so $\frac{37}{1000}\delta_j\ge5041k^2>j^2$. Also $\delta_j\le\delta_{j+1}\le\frac{101}{100}\delta_j+1$. Lemmas~\ref{lem_endpoint_large} and~\ref{lem_endpoint_ratio} give $s_w\le2^{R_j+1}(4/3)^{\delta_j}s_{w_{<j}}\le2^{R_j+1+R_\Sigma}(4/3)^{\delta_j}s_{w'}$. Since $X^{\mathrm{hi}}_{\delta_j}(s_{w'})=2^{r_{\delta_j}}(4/3)^{\delta_j}s_{w'}/4$, it suffices that $(4/3)^{\delta_{j+1}}2^{R_j+1+R_\Sigma}<2^{r_{\delta_j}+r_{\delta_{j+1}}}$. The inequality $2^{19}\le3^{12}$ gives $(4/3)^\delta\le2^{5\delta/12}$, so $(4/3)^{\delta_{j+1}}\le2^{505\delta_j/1200+5/12}$. By Lemma~\ref{lem_rb_bounds}, $r_{\delta_j}+r_{\delta_{j+1}}\ge\frac{458}{1000}\delta_j-8$. As $\frac{458}{1000}-\frac{505}{1200}=\frac{223}{6000}>\frac{37}{1000}$, it suffices that $R_j+R_\Sigma+10<\frac{37}{1000}\delta_j$, and indeed, by \eqref{eq:Rsum}, $R_j+R_\Sigma+10<38+\frac j{56}+\frac{j^2}{82}\le j^2$.
\end{proof}

\begin{proposition}[Reachability]\label{prop:coverage}
Let $t\ge16^{16544}$ be odd. Every real $X\ge2^{2^{352}}t$ is reachable at some generation $j\ge J_{\mathrm c}$.
\end{proposition}
\begin{proof}
We follow \cite[Lemma~6.2]{Mazur} in the effective form of \cite[Section~8.5]{Mazur}. Put $\operatorname{gr}(\delta)=2\delta-\floor{19\delta/12}$, $\mathfrak l_0=0$ and $\mathfrak l_{j+1}=\mathfrak l_j+R_j+1+\operatorname{gr}(\delta_j)$ (cf.~\cite[Section~8.2]{Mazur}). The inequality $2^{19}\le3^{12}$ gives $(4/3)^\delta\le2^{\operatorname{gr}(\delta)}$, so Lemma~\ref{lem_endpoint_large} and induction give $s_w\le2^{\mathfrak l_j}t$ for $w\in L_j$. By Lemma~\ref{lem_rb_bounds} and $\operatorname{gr}(\delta)<\frac{5\delta}{12}+1$, $X^{\mathrm{hi}}_\delta(n)=2^{r_\delta}(4/3)^\delta n/4\le2^{r_\delta+\operatorname{gr}(\delta)-2}n$ with $r_\delta+\operatorname{gr}(\delta)-2<\frac{97\delta}{150}-1<\floor{2\delta/3}$. Hence every upper end at generation $J_{\mathrm c}$ is at most $2^Bt$, where $B=\mathfrak l_{J_{\mathrm c}}+\floor{2\delta_{J_{\mathrm c}}/3}$. Using $R_j+1\le30+j/56$, Lemma~\ref{lem_scales_growth}(1) and $\sum_{j<J}g^j<100g^J$, with $J=J_{\mathrm c}$,
\[
B<31J+\frac{J^2}{112}+\frac5{12}\cdot1664400\,g^J+11096\,g^J<2^{30}+2^{20}g^J.
\]
As $101^{348}<2^5\cdot100^{348}$, $g^{69}<2$ and $J=348\cdot66+32$, $g^J<2^{330}\cdot2$, so $B<2^{30}+2^{351}\le2^{352}$, and every upper end at generation $J_{\mathrm c}$ is below $X$.

For $i\ge J_{\mathrm c}$ and $w\in L_i$, Lemma~\ref{lem_endpoint_large} gives $s_w\ge16^{\delta_i}$, so $X^{\mathrm{hi}}_{\delta_i}(s_w)\ge2^{\delta_i}\to\infty$. Let $j\ge J_{\mathrm c}$ be least such that every upper end at generation $j$ is at least $X$. If $j=J_{\mathrm c}$, then $L_{J_{\mathrm c}}$ is empty and $X$ is reachable vacuously. Otherwise some upper end at generation $j-1\ge J_{\mathrm c}$ is below $X$, and by Lemma~\ref{lem_overlap} every lower end at generation $j$ is below it, hence below $X$.
\end{proof}

\subsection{The terminal error}
The terminal extension appends to $w$ words of $\FC_{u_w}(\delta_j,R_j)$, a family that depends on $w$ only through its terminal shift; grouping $L_j$ by shift reduces the terminal error to transfer errors, at the cost of a factor equal to the number of shifts.

\begin{lemma}[Few terminal shifts]\label{lem_shift_count}
Let $t\ge16^{16544}$ be odd, $j\ge j_0$ and $X>0$. Then the terminal shifts $u_w$, $w\in L_j$, take fewer than $j^2/82$ values.
\end{lemma}
\begin{proof}
We follow \cite[proof of Proposition~5.2]{Mazur}. Assume $L_j\ne\emptyset$ and let $w_{\min}\in L_j$ have the least source. Since $X^{\mathrm{lo}}_{\delta_j}(n)$ is positive and linear in $n$, $u_w$ is nonincreasing in $s_w$, so $u_w\le u_{w_{\min}}$. By Lemma~\ref{lem_endpoint_ratio}, $s_w\le2^{R_\Sigma}s_{w_{\min}}$, so $2^{u_w+R_\Sigma}X^{\mathrm{lo}}_{\delta_j}(s_{w_{\min}})\ge X$ and $u_{w_{\min}}\le u_w+R_\Sigma$. Thus all shifts lie in a set of at most $R_\Sigma+1<j^2/82$ integers, by \eqref{eq:Rsum}.
\end{proof}

\begin{proposition}[Terminal error]\label{prop:terminal-errors}
Let $t\ge16^{16544}$ be odd. For $j\ge j_0$ and every $X$ reachable at $j$,
\[
|Z^\term_{j,X}(t)-Z_j(t)|\le T_j=5j^{9/2}g^{j/2}\Bigl(2\mathfrak M_{\mathrm o}(2^{12}g^j)+(2^{32}+2^{29})g^{-6j}+2^{-29-j/56}\Bigr),
\]
and for $j\ge J_{\mathrm c}$
\begin{equation}\label{eq:terminal-geometric}
T_j\le2^{169}\cdot0.993^{j};
\end{equation}
in particular, for $j\ge J_{\mathrm c}$,
\begin{equation}\label{eq:terminal-small}
|Z^\term_{j,X}(t)-Z_j(t)|<2^{-29}.
\end{equation}
\end{proposition}
\begin{proof}
We follow \cite[Proposition~5.2]{Mazur}. Put $Q=d^{\mathrm{hi}}_{\delta_j}+k_j<2\delta_j$, and group the words of $L_j$ by their terminal shift; by Lemma~\ref{lem_shift_count} there are fewer than $j^2/82$ groups. For each shift $0\le u\le2r_{\delta_j}$ define on $G_Q$
\[
\mathcal D^\term_u=\sum_{v\in\FC_u(\delta_j,R_j)}\mathcal T_{v,Q}\rho_{k_j}-\rho_{k_j}\circ\pr_{Q,k_j},\qquad\tilde{\mathcal D}^\term_u=\sum_{\substack{v\in\FC_u(\delta_j,R_j)\\v\text{ fails \eqref{eq:mask}}}}\mathcal T_{v,Q}\rho_{k_j}.
\]
By \eqref{eq:fiber-source}, $Z^\term_{j,X}(t)-Z_j(t)=\sum_u\sum_{w:u_w=u}\wt(w)\bigl(\mathcal D^\term_u-\tilde{\mathcal D}^\term_u\bigr)(s_w)$. Lemma~\ref{lem:finite-transfer} with $\iota=\mathrm o$ at the levels $k_j,k_j$ and Lemma~\ref{lem_deficit_family} give $\av Q{|\mathcal D^\term_u|}\le2\mathfrak M_{\mathrm o}(k_j)+2^{116}\delta_j^{-6}+2^{-(R_j+1)}$; also $\tilde{\mathcal D}^\term_u\ge0$ and, by \eqref{eq:transfer-mean}, its mean is the mass of the words failing the mask, at most $2^{113}\delta_j^{-6}$ by the same lemma. Apply \eqref{eq:histogram} to each group and sum over fewer than $j^2/82$ shifts; as $344/82<5$,
\[
|Z^\term_{j,X}(t)-Z_j(t)|\le5j^{9/2}g^{j/2}\Bigl(2\mathfrak M_{\mathrm o}(k_j)+(2^{116}+2^{113})\delta_j^{-6}+2^{-(R_j+1)}\Bigr).
\]
This is at most $T_j$: $\mathfrak M_{\mathrm o}(k_j)\le\mathfrak M_{\mathrm o}(2^{12}g^j)$ by \eqref{eq:physical-deficits} and monotonicity, $\delta_j\ge2^{14}g^j$ by Lemma~\ref{lem_scales_growth}(1), and $R_j+1\ge29+j/56$.

Let $j\ge J_{\mathrm c}$ and $x_j=2^{12}g^j$. By \eqref{eq:mix-power}, $T_j\le\tau_1(j)+\tau_2(j)+\tau_3(j)+\tau_4(j)$ with
\begin{gather*}
\tau_1=1260\,j^{9/2}g^{j/2}B_F(\mathrm o)x_j^{-a_{\mathrm o}}\log x_j,\qquad\tau_2=1050\,j^{9/2}g^{j/2}x_j^{-2},\\
\tau_3=5(2^{32}+2^{29})j^{9/2}g^{-11j/2},\qquad\tau_4=5\cdot2^{-29}j^{9/2}g^{j/2}2^{-j/56}.
\end{gather*}
Each $\tau_i(j+1)/\tau_i(j)$ is below $0.993$. Indeed $(1+1/j)^{9/2}\le(23001/23000)^{9/2}$; $\log x_{j+1}/\log x_j\le1+1/j$ since $\log x_j\ge j\log g$; and $g^{1/2-a_{\mathrm o}}<\frac{100}{101}$, $g^{-3/2}<\frac{100}{101}$. So the four ratios are at most $\frac{100}{101}(\frac{23001}{23000})^{11/2}$, $\frac{100}{101}(\frac{23001}{23000})^{9/2}$, $(\frac{100}{101})^{11/2}(\frac{23001}{23000})^{9/2}$ and $(\frac{101}{100})^{1/2}2^{-1/56}(\frac{23001}{23000})^{9/2}$, and each is below $0.993$; after raising to the powers $2$, $2$, $2$ and $56$ these are comparisons of rationals. At $j=J_{\mathrm c}$, with $\log_2B_F(\mathrm o)<325.7939550288$ (Lemma~\ref{lem_s02_Dstar_eq}(3)), interval arithmetic gives $\tau_1<2^{-65.35}$, $\tau_2<2^{-444}$, $\tau_3<2^{-1716}$ and $\tau_4<2^{-207}$, so $T_{J_{\mathrm c}}<2^{-65.3}<2^{169}\cdot0.993^{J_{\mathrm c}}$, the right side being above $2^{-64.1}$. Hence \eqref{eq:terminal-geometric} holds for every $j\ge J_{\mathrm c}$, and \eqref{eq:terminal-small} follows from $2^{169}\cdot0.993^{23000}<2^{-64}$.
\end{proof}

\subsection{The census}
The terminal weighted density weighs each source by $\rho_{k_j}$, which might be large on a few residues; the census bounds it by the terminal weight, splitting $\rho_{k_j}$ into a bounded part at a lower level and a remainder $\Phi$ of small average, on which distinct sources cannot concentrate. As in \cite[Proposition~5.3]{Mazur}, it is applied through the maps $\lift_i(s)=4^is+(4^i-1)/3$, $i\ge0$.

\begin{proposition}[Census]\label{prop:census}
Let $0\le m\le q$ be integers and let $X\ge3^q$ be real. Let $\mathcal S$ be a set of integers in $[X,32X)$ with nonnegative weights $\upsilon_s\le t/X$. Suppose $\mathfrak w,\Phi\ge0$ on $G_q$, $0\le\underline{\mathfrak w}\le U$ on $G_m$, and $\mathfrak w\le\underline{\mathfrak w}\circ\pr_{q,m}+\Phi$. Then
\begin{equation}\label{eq:census-unfold}
\sum_{s\in\mathcal S}\upsilon_s\sum_{i\ge0}4^{-i}\mathfrak w(\lift_i(s))\le\frac43U\sum_{s\in\mathcal S}\upsilon_s+44t\av q\Phi.
\end{equation}
\end{proposition}
\begin{proof}
The contribution from $\underline{\mathfrak w}$ is at most $U\sum_s\upsilon_s\sum_{i\ge0}4^{-i}=\frac43U\sum_s\upsilon_s$. For each fixed $i$, $\lift_i$ is a permutation of $G_q$ because $4^i$ is a unit. Each residue class contains at most $31X/3^q+1\le33X/3^q$ integers of $[X,32X)$, since $X\ge3^q$. As the elements of $\mathcal S$ are distinct and $\Phi\ge0$,
\[
\sum_{s\in\mathcal S}\upsilon_s\Phi(\lift_i(s))\le\frac tX\frac{33X}{3^q}\sum_{y\in G_q}\Phi(y)=33t\av q\Phi.
\]
Summing against $4^{-i}$ gives $44t\av q\Phi$. This counting is that of \cite[Proposition~5.3]{Mazur}.
\end{proof}

The bounded part is obtained by clipping the residue density: discarding the words of atypical degree or large offset leaves a subdensity bounded by packing, at a cost that is small on average.

\begin{lemma}[Finite clipping]\label{lem:clipping}
Let $n\ge3$ and $1\le m\le n$ be integers and $B>0$ real. There is $\underline\rho_m:G_m\to\R$ with
\[
0\le \underline\rho_m\le\rho_m,\qquad \underline\rho_m\le\frac B2,\qquad\av m{\rho_m-\underline\rho_m}\le2n^{-8}+\frac{2^{13}\sqrt{n\log n}}B.
\]
\end{lemma}
\begin{proof}
Put $\ell_{\mathrm{cl}}=\ceil{\sqrt{256m\log n}}+\ceil{64\log n}$, $l_{\mathrm{cl}}=\ceil{\log_2(8\cdot3^m/B)}$ and $x_{\mathrm{cl}}=B/(4(2\ell_{\mathrm{cl}}+1))$, and let $\mathcal V$ be the set of words $u$ of length $m$ with $|\deg(u)-2m|\le\ell_{\mathrm{cl}}$, $\deg(u)\ge l_{\mathrm{cl}}$ and $\off(u)\le x_{\mathrm{cl}}$. Let $\underline\rho_m(y)=3^m\Prob(W_{\le m}\in\mathcal V,\ [\off(W_{\le m})]_m=y)$, so $0\le \underline\rho_m\le\rho_m$. Fix $y$ and a degree $l\ge l_{\mathrm{cl}}$. The integers $2^l\off(u)$, for the words $u\in\mathcal V$ of degree $l$ with offset residue $y$, are distinct, since offsets determine words of a fixed length \cite[Lemma~6.2]{Tao}, lie in $[0,2^lx_{\mathrm{cl}}]$ and are congruent modulo $3^m$; so there are at most $2^lx_{\mathrm{cl}}3^{-m}+1$ of them, each of probability $2^{-l}$. Summing over the at most $2\ell_{\mathrm{cl}}+1$ degrees $l\ge l_{\mathrm{cl}}$,
\[
\underline\rho_m(y)\le(2\ell_{\mathrm{cl}}+1)x_{\mathrm{cl}}+3^m\sum_{l\ge l_{\mathrm{cl}}}2^{-l}=\frac B4+2\cdot3^m2^{-l_{\mathrm{cl}}}\le\frac B2.
\]
The mean $\av m{\rho_m-\underline\rho_m}$ is the probability that $W_{\le m}\notin\mathcal V$. By \eqref{eq:geometric-tail}, whose exponent is at least $8\log n$ at $x=\ell_{\mathrm{cl}}$, $\Prob(|\deg_m(W)-2m|>\ell_{\mathrm{cl}})\le2n^{-8}$. Next $\Prob(\deg_m(W)<l_{\mathrm{cl}})\le2^{l_{\mathrm{cl}}-1}\E2^{-\deg_m(W)}=2^{l_{\mathrm{cl}}-1}3^{-m}<8/B$. By Lemma~\ref{lem_mx_offset_tail}, $\Prob(\off(W_{\le m})>x_{\mathrm{cl}})<7/x_{\mathrm{cl}}=28(2\ell_{\mathrm{cl}}+1)/B$, and $2\ell_{\mathrm{cl}}+1<32\sqrt{n\log n}+128\log n+5\le165\sqrt{n\log n}$, as $\log n\ge1$ and $\log n\le\sqrt{n\log n}$. Finally $8+28\cdot165<2^{13}$.
\end{proof}

Let $t\ge16^{16544}$ be odd and not $S$-periodic, let $X$ be reachable at $j$, and let $w\in L_j$. A word $v\in\FC^\term_X(w,\delta_j,R_j)$ with overshoot $o$ gives, after subtracting $2i$ from its last letter, $i=\floor{o/2}$, a word $v'\in\FC^\term_X(w,\delta_j,1)$ with the same length, the same earlier letters and the mask, and with $\src(v,s_w)=\lift_i(\src(v',s_w))$ and $\wt(v)=4^{-i}\wt(v')$, since adding $2$ to the last letter turns a source $s'$ into $4s'+1$ \cite[proof of Proposition~5.3]{Mazur}; and $(v',i)$ determines $v$. So $Z^\term_{j,X}(t)$ is at most the left side of \eqref{eq:census-unfold} for $\mathfrak w=\rho_{k_j}$, $\mathcal S=\Src_{j,X}(t)$ and the weights $\upsilon_s=\wt(wv')\le t/X$ of the sources $s=\src(v',s_w)$, whose total is $\beta^\term_{j,X}(t)$.

If $L_j$ is empty, $Z^\term_{j,X}(t)=0$ and \eqref{eq:census} below is trivial; otherwise reachability, $s_w\ge16^{\delta_j}$ and $r_{\delta_j}\le3\delta_j/10$ give $X>16^{\delta_j}/(4\cdot3^{\delta_j})>3^{k_j}$. Let $n\ge n_0$ be an integer and $B>0$, and put $m=\min(k_j,n)$. Apply Proposition~\ref{prop:census} with $q=k_j$, $\underline{\mathfrak w}=\underline\rho_m$ of Lemma~\ref{lem:clipping}, $U=B/2$ and $\Phi=(\rho_m-\underline\rho_m)\circ\pr_{k_j,m}+|\rho_{k_j}-\rho_m\circ\pr_{k_j,m}|$, which is nonnegative with $\rho_{k_j}\le \underline\rho_m\circ\pr_{k_j,m}+\Phi$. The second term of $\Phi$ vanishes if $k_j\le n$, and otherwise has mean at most $\mathfrak M_{\mathrm o}(n)\le2^{365}n^{-a_{\mathrm o}}\log n$ by \eqref{eq:mix} and \eqref{eq:mix-power}. Hence, for every integer $n\ge n_0$ and real $B>0$,
\begin{equation}\label{eq:census}
Z^\term_{j,X}(t)\le\frac23B\beta^\term_{j,X}(t)+44t\Bigl(2n^{-8}+\frac{2^{13}\sqrt{n\log n}}B+2^{365}n^{-a_{\mathrm o}}\log n\Bigr).
\end{equation}
With $n$ and $B$ chosen from $t$, the error term becomes negligible:
\begin{equation}\label{eq:census-short}
Z^\term_{j,X}(t)\le2^{177}t^{14/11}\beta^\term_{j,X}(t)+2^{-32}.
\end{equation}
Indeed, write $a=a_{\mathrm o}$ and $\mathfrak f=1+\log t$, and take $n=\ceil{x_t}$ with $x_t=(2^{420}t\mathfrak f)^{1/a}\ge2^{420/a}>n_0$, and $B=2^{52}t\sqrt{n\log n}$. Then $n<2x_t$ and $\log n\le\log2+\frac1a(420\log2+\log t+\log\mathfrak f)\le256\mathfrak f$, using $\log\mathfrak f\le\log t$ and $1+\frac{420}a<256$. So $2^{365}n^{-a}\log n\le2^{365+8-420}/t$, $2n^{-8}\le2/x_t^8\le2^{-419}/t$ and $2^{13}\sqrt{n\log n}/B=2^{-39}/t$; and $44(2^{-47}+2^{-419}+2^{-39})<2^{-32}$. Moreover
\[
\sqrt{n\log n}\le2^{\frac92+\frac{210}a}t^{\frac1{2a}}\mathfrak f^{\frac12+\frac1{2a}}<2^{117}t^{\frac{5000}{18693}}\mathfrak f^{\frac{28693}{37386}},
\]
and, as $t^{1079/205623}\ge1+\frac{1079}{205623}\log t$, $\mathfrak f^{28693/37386}\le\mathfrak f\le\frac{205623}{1079}t^{1079/205623}<2^8t^{1079/205623}$. Since $1+\frac{5000}{18693}+\frac{1079}{205623}=\frac{14}{11}$, $B<2^{52+117+8}t^{14/11}$, and \eqref{eq:census} gives \eqref{eq:census-short}. Since $\beta^\term_{j,X}(t)\le\beta_X(t)$, the same bound holds with $\beta_X(t)$.

\section{Proof of the main theorem}\label{sec:finish}
This section combines the key estimates into a count for a target $t$ satisfying the hypotheses of Section~\ref{sec:outline} (Proposition~\ref{prop:core}), chooses a seed that satisfies them (Proposition~\ref{prop:seed}), and deduces Theorem~\ref{thm:main}, using the step bounds of Section~\ref{sec:steps}.

\subsection{The count under the hypotheses}

\begin{proposition}[Count under the hypotheses]\label{prop:core}\label{prop:unmarked}
Let $t\ge16^{16544}$ be odd and not $S$-periodic, with $Z_{j_0}(t)>\frac67+2^{-28}$. Then every real $X\ge2^{2^{352}}t$ is reachable at some generation $j\ge J_{\mathrm c}$, and at every such $j$
\begin{equation}\label{eq:unmarked}
\beta^\term_{j,X}(t)>2^{-207}t^{-14/11},\qquad\#\Src_{j,X}(t)>2^{-207}t^{-25/11}X.
\end{equation}
\end{proposition}
\begin{proof}
Proposition~\ref{prop:coverage} gives $j$. As $j\ge J_{\mathrm c}>j_0$, Lemma~\ref{lem_Nstar_tail} gives $Z_j(t)>2^{-28}$, and \eqref{eq:terminal-small} gives $Z^\term_{j,X}(t)>2^{-28}-2^{-29}=2^{-29}$. By \eqref{eq:census-short},
\[
\beta^\term_{j,X}(t)>(2^{-29}-2^{-32})2^{-177}t^{-14/11}=7\cdot2^{-209}t^{-14/11}>2^{-207}t^{-14/11},
\]
and the second bound follows by \eqref{eq:charge-term}.
\end{proof}
These hypotheses follow from \eqref{hyp:odd}--\eqref{hyp:residue}: \eqref{hyp:bound} is $t\ge2^{66176}=16^{16544}$, not being $S$-periodic is \eqref{hyp:not-cycle}, and \eqref{hyp:residue} gives $Z_{j_0}(t)=Z_{j_0}(y_0)>\frac{13}{15}>\frac67+2^{-28}$ by Lemma~\ref{lem_ph_conductor}, as $\frac{13}{15}-\frac67=\frac1{105}$.

\subsection{Choosing a seed}
A general target need not satisfy the hypotheses of Proposition~\ref{prop:core}, so we apply it to a \emph{seed} $t_1$ that does, chosen among the integers that reach the target in one odd step. Let $t$ be a positive integer with $3\nmid t$. As $2^{66178}=4^{33089}\equiv1\pmod3$, exactly one $a^\circ\in\{66178,66179\}$ has $2^{a^\circ}t\equiv1\pmod3$, and the \emph{candidate seeds} are the integers $(2^at-1)/3$ with $a\equiv a^\circ\pmod2$ and $a\ge a^\circ$. They increase with $a$, and $3\cdot(2^at-1)/3+1=2^at$, so a candidate reaches $t$ after one odd step and $a$ halvings.

\begin{lemma}[Candidate residues]\label{lem_repunit_residues}
Let $t'$ be an integer with $t'\equiv1\pmod3$, and let $q,i_0\in\N$. Then the integers $(4^it'-1)/3$, $i_0\le i<i_0+3^q$, meet every residue class modulo $3^q$ exactly once.
\end{lemma}
\begin{proof}
For $t'=1$ this is \cite[Lemma~4.1]{Mazur}. First, $\ord_3(4^e-1)=1+\ord_3(e)$ for every integer $e\ge1$, by induction on $\ord_3(e)$. If $3\nmid e$, then $(4^e-1)/3=\sum_{i<e}4^i\equiv e\not\equiv0\pmod3$. If $e=3e'$, put $x=4^{e'}=1+3z$; then $4^e-1=(x-1)(x^2+x+1)$ with $x^2+x+1=3+9z+9z^2$, so $\ord_3(4^e-1)=\ord_3(4^{e'}-1)+1$. Now let $i_0\le i<i'<i_0+3^q$ and $e=i'-i$, so $\ord_3(e)<q$. The difference of the two integers is $4^it'(4^e-1)/3$, and since $3\nmid4^it'$ its $3$-adic order is $\ord_3(e)<q$. So the $3^q$ integers are pairwise incongruent modulo $3^q$.
\end{proof}

With $D_A$ as in Section~\ref{sec:intro}, the integer comparison $3^{200}<2^{317}$ and \eqref{eq:conductor-gate} give
\begin{equation}\label{eq:tower}
\log_2D_A=2^{2^{163}}>2^{4+\frac{317}{200}d_0}>16\cdot3^{d_0}.
\end{equation}

\begin{proposition}[The seed]\label{prop:seed}
Let $t$ be a positive integer with $3\nmid t$. There is a candidate seed $t_1=(2^at-1)/3$ with $a<66180+4\cdot3^{d_0}$ that is odd, not $S$-periodic, satisfies
\[
2^{66176}t<t_1<2^{5\cdot3^{d_0}}t<D_At\qquad\text{and}\qquad Z_{j_0}(t_1)>\frac{13}{15},
\]
and reaches $t$ in $1+a$ ordinary steps; $S(t_1)$ is the odd part of $t$.
\end{proposition}
\begin{proof}
By Proposition~\ref{prop:average} there is $y_0\in G_{d_0}$ with $Z_{j_0}(y_0)>\frac{13}{15}$. Apply Lemma~\ref{lem_repunit_residues} with $t'=2^{a^\circ}t$ and $q=d_0$, once with $i_0=0$ and once with $i_0=3^{d_0}$: this gives two candidate seeds $(4^it'-1)/3$, $i<2\cdot3^{d_0}$, congruent to $y_0$ modulo $3^{d_0}$, with $a=a^\circ+2i\le66177+4\cdot3^{d_0}$. Each is odd, as $2^at-1$ is odd, satisfies $Z_{j_0}=Z_{j_0}(y_0)$ by Lemma~\ref{lem_ph_conductor}, and lies between $(2^{66178}t-1)/3>2^{66176}t$ and $2^at/3<2^{5\cdot3^{d_0}}t<D_At$, as $66177<3^{11}\le3^{d_0}$ and by \eqref{eq:tower}. Since $3t_1+1=2^at$, $S(t_1)$ is the odd part of $t$, so the two candidates have the same image under $S$, and by Lemma~\ref{lem_syr_periodic_fiber}(1) at most one of them is $S$-periodic.
\end{proof}

\subsection{General targets}\label{sec:tower}
Every integer that reaches the seed reaches $t$, so Proposition~\ref{prop:core} for the seed counts integers reaching $t$. Let $t$ be a positive integer with $3\nmid t$, fix $t_1$ as in Proposition~\ref{prop:seed}.

\begin{proposition}\label{prop:internal}
For every real $X\ge D_At$, at least $X/(t^{25/11}D_A)$ odd $n<X$ reach $t$ within $\floor{10.46\log(n/t)}$ ordinary steps and reach the odd part of $t$ within $\floor{3.4881\log(n/t)}$ accelerated steps.
\end{proposition}
\begin{proof}
As $d_0\ge352$, $2^{352}\le2^{d_0}<3^{d_0}$, so \eqref{eq:tower} gives $5+2^{352}+5\cdot3^{d_0}<16\cdot3^{d_0}<\log_2D_A$ and $212+\frac{125}{11}3^{d_0}<\log_2D_A$. Hence $X/32\ge2^{2^{352}+5\cdot3^{d_0}}t>2^{2^{352}}t_1$. The seed $t_1$ is odd, not $S$-periodic, at least $2^{66176}=16^{16544}$, and has $Z_{j_0}(t_1)>\frac{13}{15}>\frac67+2^{-28}$, so Proposition~\ref{prop:core} applies to it at $X/32$: at some $j\ge J_{\mathrm c}$ with $X/32$ reachable,
\[
\#\Src_{j,X/32}(t_1)>2^{-212}t_1^{-25/11}X>2^{-212-\frac{125}{11}3^{d_0}}t^{-25/11}X\ge\frac X{t^{25/11}D_A}.
\]
Every source in $\Src_{j,X/32}(t_1)$ is odd, lies in $[X/32,X)$, and satisfies both step bounds by Proposition~\ref{prop:clocks}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $c(t)$ be as in Section~\ref{sec:intro} and $X>0$. If $X\ge D_At$, Proposition~\ref{prop:internal} gives at least $c(t)X\ge\floor{c(t)X}$ odd $n<X$ with both step bounds. If $X<D_At$, then $c(t)X<t^{-14/11}\le1$, so $\floor{c(t)X}=0$.
\end{proof}

\section{The number of steps}\label{sec:steps}
This section proves the step bounds used in Proposition~\ref{prop:internal} (Proposition~\ref{prop:clocks}), following \cite[Section~7]{Mazur}: the steps beyond the heuristic $\log(s/t)/\log(4/3)$ of Section~\ref{sec:outline} are paid by the deviation of the degree from twice the length, which the lines, the length restriction and the mask bound, and by the steps from the seed to the target.

Throughout, $t$ and $t_1$ are as in Section~\ref{sec:tower}; only $t_1$ odd, $3t_1+1=2^at$ and $t_1>2^{66176}t$ are used. For a generation $j$ define, suppressing $j$,
\[
\delta_\Sigma=\sum_{i\le j}\delta_i,\qquad\ell^{\mathrm c}_\Sigma=\sum_{i<j}\ell^{\mathrm c}_{\delta_i},\qquad c_{\mathrm{step}}=\log\Bigl(3+\frac1{4096}\Bigr),\qquad c_{\mathrm{src}}=\frac{28559}{100000}.
\]
$c_{\mathrm{step}}$ bounds each step $\log(3+1/y)$ of an inverse trajectory with values $y\ge4096$, and $c_{\mathrm{src}}$ is the rate in Lemma~\ref{lem_log_source_lower}. We use $(2-\log_23)\log2=\log(4/3)$ and
\begin{equation}\label{eq:stop-logs}
\frac{287682}{10^6}<\log\frac43,\qquad\log2<\frac{347}{500}<\frac7{10},\qquad c_{\mathrm{step}}-\log3<\frac1{12288};
\end{equation}
the first two are Lemma~\ref{lem_s03_log3_bounds}(3), and the last is $\log(1+1/12288)<1/12288$.

\begin{lemma}[Scale sums]\label{lem_width_sum}
Let $j\ge J_{\mathrm c}$. Then (1) $\delta_j\ge2^{40}j$, and hence $2^{22}(j+1)\le\delta_\Sigma$; (2) $\delta_j\le16544+\delta_\Sigma/100+j$; and (3) $9000\,\ell^{\mathrm c}_\Sigma\le\delta_\Sigma$.
\end{lemma}
\begin{proof}
For (1), let $k=\floor{j/70}\ge328$; by Lemma~\ref{lem_scales_growth}(1) and $g^{70}>2$, $\delta_j\ge16544\cdot2^k\ge2^{14+k}$, and $2^{k-26}\ge70(k+1)>j$ by induction on $k\ge328$; so $\delta_j\ge2^{40}j$ and $2^{22}(j+1)\le2^{23}j\le\delta_j\le\delta_\Sigma$. For (2), $e_\delta<\delta/100+1$, so
\[
\delta_j=16544+\sum_{i<j}e_{\delta_i}\le16544+\frac{\delta_\Sigma}{100}+j.
\]
For (3), as in \cite[(7.1)]{Mazur}, $\ell^{\mathrm c}_\delta\le\ell_\delta\le\delta$, and $20000\ell^{\mathrm c}_\delta\le\delta$ for $\delta\ge2^{40}$ by \eqref{eq:width-late}. The scales below $2^{40}$ sum to less than $101\cdot2^{40}$ (proof of Lemma~\ref{lem_ph_conductor}), and the other terms contribute at most $\delta_\Sigma/20000$. By (1), $\delta_\Sigma\ge\delta_j\ge2^{342}$, hence $9000\,\ell^{\mathrm c}_\Sigma\le9000\cdot101\cdot2^{40}+\frac9{20}\delta_\Sigma\le\delta_\Sigma$, as $9000\cdot101\cdot2^{40}<2^{60}$.
\end{proof}

Let $j\ge J_{\mathrm c}$, let $X$ be reachable at $j$ for the target $t_1$, and let $s\in\Src_{j,X}(t_1)$ be the source of $wv$, with $w=v_0\cdots v_{j-1}\in L_j(t_1)$ and $v\in\FC^\term_X(w,\delta_j,1)$; we call $s$ a \emph{counted source}. The word $wv$ is valid at $t_1$. Its inverse trajectory from $t_1$ has one value after each number $k=0,1,\ldots,|wv|$ of letters, the first being $t_1$ and the last $s$; for $i\le j$ the value after $|w_{<i}|$ letters is $s_{w_{<i}}\ge16^{\delta_i}$ (Lemma~\ref{lem_endpoint_large}, as $t_1>16^{16544}$).

\begin{lemma}[Inverse trajectory of a counted source]\label{lem_orbit_large}
In this notation, (1) every value of the inverse trajectory of $wv$ is at least $4096$; (2) $\deg(wv)\log2\le\log s-\log t_1+|wv|\,c_{\mathrm{step}}$; and (3) $\deg(wv)\ge2|wv|-(2-\log_23)\ell^{\mathrm c}_\Sigma-j-\delta_j/8$.
\end{lemma}
\begin{proof}
For (1), we follow \cite[Section~7]{Mazur}. The first value is $t_1>2^{66176}$. Let $y$ be the value after $k$ letters, where either $|w_{<i}|<k\le|w_{<i+1}|$ with $i<j$, or $|w|<k\le |wv|$ and $i=j$. Then $S^{\circ(k-|w_{<i}|)}(y)=s_{w_{<i}}$, and $S$ at most doubles every positive odd integer, so $s_{w_{<i}}\le2^{k-|w_{<i}|}y$, where $k-|w_{<i}|\le d^{\mathrm{hi}}_{\delta_i}\le8\delta_i/5$; hence $y\ge16^{\delta_i}2^{-8\delta_i/5}=2^{12\delta_i/5}>4096$.

For (2), write $wv=(a_1,\ldots,a_{|wv|})$. If $y$ and $y'$ are the values after $k$ and $k-1$ letters, then $3y+1=2^{a_k}y'$, so $a_k\log2=\log y-\log y'+\log(3+1/y)$. Summing over $k$, the first two terms telescope to $\log s-\log t_1$, and by (1) each last term is at most $c_{\mathrm{step}}$; this is \cite[(7.4)]{Mazur}.

For (3), which is \cite[(7.3)]{Mazur} with $\ell^{\mathrm c}_\delta$ in place of his width, let $i<j$. By \eqref{eq:hist-barrier} with $u=r_{\delta_i}$, $\deg(v_i)\ge H_{\delta_i,r_{\delta_i}}(|v_i|)>2|v_i|-(2-\log_23)(|v_i|-\delta_i)-1$, and $|v_i|-\delta_i\le\ell^{\mathrm c}_{\delta_i}$ by the length restriction. As $2-\log_23>0$, $\deg(v_i)\ge2|v_i|-(2-\log_23)\ell^{\mathrm c}_{\delta_i}-1$. For $v$, the first crossing and the mask \eqref{eq:mask} give $\deg(v)\ge H_{\delta_j,u_w}(|v|)\ge2|v|-\delta_j/8$. Summing proves (3).
\end{proof}

\begin{lemma}[Size of a counted source]\label{lem_log_source_lower}
Every $s\in\Src_{j,X}(t_1)$ satisfies $\log(s/t)\ge c_{\mathrm{src}}\delta_\Sigma$.
\end{lemma}
\begin{proof}
This is \cite[(7.2)]{Mazur} with this paper's scales. Apply \eqref{eq:word-source} to $v_i$ at $s_{w_{<i}}\ge16^{\delta_i}$ with $u=r_{\delta_i}$ for $i<j$, and to $v$ at $s_w$ with $u=u_w\ge0$: each word of scale $\delta$ multiplies the value by more than $2^{u-r_\delta-2}(4/3)^\delta$. Hence $\log(s/t)\ge\log(t_1/t)+\delta_\Sigma\log\frac43-(r_{\delta_j}+2j+2)\log2$. By Lemmas~\ref{lem_rb_bounds} and~\ref{lem_width_sum}(2), $r_{\delta_j}\le\frac3{10}\delta_j\le\frac{24816}5+\frac3{1000}\delta_\Sigma+\frac3{10}j$, and $2j+2+\frac3{10}j\le\frac{26}{10}(j+1)$. Since $\log(t_1/t)>66176\log2>\frac{24816}5\log2$ and $j+1\le\delta_\Sigma/2^{22}$ by Lemma~\ref{lem_width_sum}(1),
\[
\log(s/t)\ge\delta_\Sigma\Bigl(\log\frac43-\log2\Bigl(\frac3{1000}+\frac{26}{10\cdot2^{22}}\Bigr)\Bigr),
\]
and by \eqref{eq:stop-logs} the bracket exceeds $\frac{287682}{10^6}-\frac{347}{500}\bigl(\frac3{1000}+\frac{26}{10\cdot2^{22}}\bigr)=\frac{598945709}{2097152000}=c_{\mathrm{src}}+\frac{501733}{52428800000}$.
\end{proof}

\begin{proposition}[Step bounds]\label{prop:clocks}
Let $t_{\mathrm{odd}}$ be the odd part of $t$. Each $s\in\Src_{j,X}(t_1)$ reaches $t$ within $\floor{\frac{523}{50}\log(s/t)}$ ordinary steps and $t_{\mathrm{odd}}$ within $\floor{\frac{34881}{10000}\log(s/t)}$ accelerated steps.
\end{proposition}
\begin{proof}
As $j\ge J_{\mathrm c}$, Lemmas~\ref{lem_width_sum} and~\ref{lem_log_source_lower} apply. For the accelerated steps we follow the proof of \cite[Lemma~7.2]{Mazur}. Put $c_{\mathrm{gain}}=2\log2-c_{\mathrm{step}}$; by \eqref{eq:stop-logs}, $\log(4/3)-1/12288<c_{\mathrm{gain}}<\log(4/3)$. Lemma~\ref{lem_orbit_large}(2) and (3), multiplied out with $(2-\log_23)\log2=\log(4/3)$, give
\[
c_{\mathrm{gain}}(|wv|+1)\le\log s-\log t_1+c_{\mathrm{gain}}+\log\frac43\,\ell^{\mathrm c}_\Sigma+\Bigl(j+\frac{\delta_j}8\Bigr)\log2.
\]
By Lemma~\ref{lem_width_sum}(3), $\log\frac43\,\ell^{\mathrm c}_\Sigma\le\log\frac43\,\delta_\Sigma/9000$. By Lemma~\ref{lem_width_sum}(2), $j+\delta_j/8\le2068+\frac{\delta_\Sigma}{800}+\frac98j$, and by $\log2<347/500<7/10$ and Lemma~\ref{lem_width_sum}(1), $\frac98j\log2<\delta_\Sigma/10^6$ and $\frac{\delta_\Sigma}{800}\log2<\frac{7\delta_\Sigma}{8000}$. Finally $c_{\mathrm{gain}}+2068\log2<2069\log2<\log(t_1/t)$. As $1/10^6+7/8000=219/250000$, we obtain, as in \cite[(7.6)]{Mazur},
\begin{equation}\label{eq:accclock}
c_{\mathrm{gain}}(|wv|+1)\le\log(s/t)+\Bigl(\frac{\log(4/3)}{9000}+\frac{219}{250000}\Bigr)\delta_\Sigma.
\end{equation}
Put $c_{\mathrm{acc}}=34881/10000$, the constant of \cite[(7.7)]{Mazur}. Since $0\le\delta_\Sigma\le\log(s/t)/c_{\mathrm{src}}$, it suffices for $|wv|+1\le c_{\mathrm{acc}}\log(s/t)$ that $c_{\mathrm{src}}+\frac{\log(4/3)}{9000}+\frac{219}{250000}\le c_{\mathrm{src}}c_{\mathrm{acc}}c_{\mathrm{gain}}$. Using $c_{\mathrm{gain}}>\log(4/3)-1/12288$ and $\log(4/3)>287682/10^6$, the right side minus the left side exceeds the rational residual
\begin{equation}\label{eq:accres}
\Bigl(c_{\mathrm{src}}c_{\mathrm{acc}}-\frac1{9000}\Bigr)\frac{287682}{10^6}-\frac{c_{\mathrm{src}}c_{\mathrm{acc}}}{12288}-c_{\mathrm{src}}-\frac{219}{250000}=\frac{25365007801}{192000000000000000}>0.
\end{equation}
Hence $|wv|+1\le c_{\mathrm{acc}}\log(s/t)$. Since $s$ reaches $t_1$ in $|wv|$ accelerated steps and $S(t_1)=t_{\mathrm{odd}}$, $s$ reaches $t_{\mathrm{odd}}$ within $|wv|+1$ accelerated steps.

For the ordinary steps we follow the proof of \cite[Lemma~7.3]{Mazur}. By Section~\ref{sec:words}, $s$ reaches $t_1$ in $|wv|+\deg(wv)$ ordinary steps, and $t_1$ reaches $t$ in $1+a$ more, where $3t_1+1=2^at$; so $s$ reaches $t$ within $N_{\mathrm{ord}}=|wv|+1+\deg(wv)+a$ ordinary steps. As $t_1>4096$, $a\log2=\log(3t_1+1)-\log t\le\log t_1+c_{\mathrm{step}}-\log t$, and adding Lemma~\ref{lem_orbit_large}(2) gives $(\deg(wv)+a)\log2\le\log(s/t)+(|wv|+1)c_{\mathrm{step}}$. With $|wv|+1\le c_{\mathrm{acc}}\log(s/t)$,
\[
N_{\mathrm{ord}}\log2\le(|wv|+1)(\log2+c_{\mathrm{step}})+\log(s/t)\le\bigl(c_{\mathrm{acc}}(\log2+c_{\mathrm{step}})+1\bigr)\log(s/t).
\]
It remains to prove the inequality \cite[(7.9)]{Mazur},
\begin{equation}\label{eq:ordres}
c_{\mathrm{acc}}(\log2+c_{\mathrm{step}})+1\le\frac{523}{50}\log2.
\end{equation}
By \eqref{eq:stop-logs} and Lemma~\ref{lem_s03_log3_bounds}(1), $c_{\mathrm{step}}<(317/200)\log2+1/12288$, so it suffices that
\[
\Bigl(\frac{523}{50}-\frac{517}{200}c_{\mathrm{acc}}\Bigr)\log2\ge\frac{c_{\mathrm{acc}}}{12288}+1.
\]
The bracket is $2886523/2000000>0$, and by $\log2>693147180/10^9$ (Lemma~\ref{lem_s03_log3_bounds}(3)) the difference of the two sides exceeds
\[
\frac{693147180}{10^9}\cdot\frac{2886523}{2000000}-\frac{c_{\mathrm{acc}}}{12288}-1=\frac{43510569153}{400000000000000}>0.
\]
Both step counts are integers, so both bounds may be floored.
\end{proof}
\section{The Fourier bound: black points and triangles}\label{sec:fb-black}
This section and the next five prove the Fourier bound \eqref{eq:fourier} for both indices $\iota\in\{\mathrm o,\mathrm b\}$ at once, following Tao's argument \cite[Section 7]{Tao} with explicit constants; the index enters only through the parameters of Table~\ref{tab:fourier-params}. Section~\ref{sec:fb-charsum} bounds $|\widehat\mu_n(\xi)|$ by the expected penalty of a random walk, which gains a factor below $1$ at the white points of Definition~\ref{def_bk_points}, and reduces its decay to a descent step proved in three cases in Sections~\ref{sec:fb-trace}--\ref{sec:fb-cases}; Section~\ref{sec:fb-renewal} supplies the laws of the walk. Here we describe the geometry of the points at which the character sum gains no cancellation: these \emph{black} points form disjoint triangles, every point bordering a triangle is \emph{white}, and the angles of the points just above a triangle are close to odd dyadic fractions. In Sections~\ref{sec:fb-black}--\ref{sec:fb-conclusion} the letter $j$ denotes the first coordinate of a point and $J$ is as in Definition~\ref{lem_bk_eps_star_range}, and from Section~\ref{sec:fb-renewal} on $b$ (also $b^k$) denotes a hold word and $\mathbf b$ a list of hold words; the generations, scales and families of Sections~\ref{sec:physical}--\ref{sec:finish} do not occur there.

\begin{definition}[Standing conventions]\label{lem_bk_eps_star_range}
From now on, $n\ge1$, $J=\floor{n/2}$, $\xi\in G_n$ is a frequency prime to $3$, and $\varepsilon=37037/10^6$ is the constant of Definition~\ref{def_eps_star}. The objects defined below depend on $n$ and $\xi$; this dependence is suppressed from the notation.
\end{definition}
The arguments of this section use only $0<\varepsilon<1/27$, which holds as $27\varepsilon=999999/10^6$.

\subsection{Points, angles, white and black points}
In the character sum, the cancellation contributed by the $j$th pair $(a_{2j-1},a_{2j})$ of letters of the random word $W$ is governed by the angle, defined next, of the point $(j,\deg_{2j}(W))$ (see Lemma~\ref{lem_ch_front_pascal}).

\begin{definition}[Points and angles]\label{def_bk_points}\label{def_bk_signed_frac}\label{def_bk_theta_residue}\label{def_bk_theta}\label{def_bk_black}\label{def_bk_white}
A \emph{point} is an element $p=(j,l)$ of $\mathcal P=\Z_{\ge1}\times\Z$; we write $j(p)=j$ and $l(p)=l$, the \emph{raw length} and \emph{height} of $p$, and add points coordinatewise. Points $p\ne v$ are \emph{cardinal neighbours} if $|j(p)-j(v)|+|l(p)-l(v)|=1$. For $y\in G_n$, let $\tilde y\in\Z$ be the representative of $y$ with $|\tilde y|<3^n/2$ (it is unique, as $3^n$ is odd) and put $\operatorname{sfr}(y)=\tilde y/3^n$, the \emph{signed fractional part}. The \emph{angle} of $p=(j,l)$ is
\[
\vartheta(p)=\operatorname{sfr}\bigl(\operatorname{res}(p)\bigr),\qquad
\operatorname{res}(p)=\bigl[3^{2(j-1)}2^{1-l}\bigr]_n\,\xi .
\]
A point $p$ is \emph{white} if $j(p)\le J$ and $|\vartheta(p)|>\varepsilon$, and \emph{black} if $j(p)\le J$ and $|\vartheta(p)|\le\varepsilon$. Points with $j(p)>J$ are neither.
\end{definition}

Since the numerator of $\operatorname{sfr}(y)$ is the representative of least modulus,
\begin{equation}\label{eq:fb-sfr}
y'\in\Z,\ y'\equiv y,\ |y'|<3^n/2\ \Longrightarrow\ \operatorname{sfr}(y)=\frac{y'}{3^n};
\qquad
|\operatorname{sfr}(ky)|\le k|\operatorname{sfr}(y)|\quad(k\in\N),
\end{equation}
the second because $k\cdot3^n\operatorname{sfr}(y)$ represents $ky$.

Moving a point one step right multiplies its residue by $9$, and one step down by $2$; the southeast distance measures the resulting growth of the angle (Lemma~\ref{lem_bk_se_bound}).

\begin{definition}[Southeast distance and the constant $\lambda$]\label{def_bk_se_weight}\label{def_bk_slope}\label{def_bk_drift}\label{lem_bk_alpha_bounds}
For points $u,v$ with $j(u)\le j(v)$ and $l(v)\le l(u)$ put the \emph{southeast distance}
\[
\operatorname{se}(u,v)=(j(v)-j(u))\log9+(l(u)-l(v))\log2,
\]
so that $e^{\operatorname{se}(u,v)}=9^{j(v)-j(u)}2^{l(u)-l(v)}$ is a positive integer. Let $\lambda=\log2/\log9$, the slope of the hypotenuse of a triangle (Definition~\ref{def_bk_triangle}).
\end{definition}

\begin{lemma}[Southeast transport]\label{lem_bk_se_bound}\label{lem_bk_se_exact}\label{lem_bk_residue_shift}
Let $u,v\in\mathcal P$ with $j(u)\le j(v)$ and $l(v)\le l(u)$, and put $k=e^{\operatorname{se}(u,v)}$. Then $\operatorname{res}(v)=k\,\operatorname{res}(u)$ and $|\vartheta(v)|\le k|\vartheta(u)|$. If moreover $k|\vartheta(u)|<1/2$, then $\vartheta(v)=k\vartheta(u)$.
\end{lemma}
\begin{proof}
As in \cite[(7.12)]{Tao}, $3^{2(j(v)-1)}2^{1-l(v)}=k\cdot3^{2(j(u)-1)}2^{1-l(u)}$ in $\Z[1/2]$; apply $[\cdot]_n$ and multiply by $\xi$. The bound follows from the second part of \eqref{eq:fb-sfr}, and the equality, as in \cite[(7.18)]{Tao}, from its first part with $y'=k\cdot3^n\vartheta(u)$.
\end{proof}

\begin{lemma}[Angles are bounded below]\label{lem_bk_strip}
If $j(p)\le J$, then $3^{\,n+1-2j(p)}|\vartheta(p)|\ge1/3$; in particular $\vartheta(p)\ne0$.
\end{lemma}
\begin{proof}
This is the proof of \cite[(7.16)]{Tao} with $\varepsilon$ replaced by $|\vartheta(p)|$: for $p=(j,l)$ and $k=n+1-2j\ge1$, $3^k\operatorname{res}(p)=3^{n-1}[2^{1-l}]_n\xi$ is represented by $\pm3^{n-1}$, so $1/3=|\operatorname{sfr}(3^k\operatorname{res}(p))|\le3^k|\vartheta(p)|$ by \eqref{eq:fb-sfr}.
\end{proof}

\subsection{Angles of neighbouring points}
The proof of \cite[Lemma 7.4]{Tao} assumes $0<\varepsilon<1/100$; our $\varepsilon$ is larger, which is why we reprove its ingredients with explicit thresholds. The next lemma is a quantitative form of the claims (ii) and (iii) of that proof, which concern points with $|\vartheta|\le1/100$: it recovers the angle of a point exactly from the angles of two cardinal neighbours.

\begin{lemma}[Quantitative claims (ii) and (iii)]\label{lem_bk_claim_ii}\label{lem_bk_claim_iii}
Let $p=(j,l)\in\mathcal P$ and let $\bar\vartheta_1,\bar\vartheta_2$ be real numbers with $|\vartheta(j,l-1)|\le \bar\vartheta_2$. Each of the following implies $2\vartheta(p)=\vartheta(j,l-1)$:
\begin{enumerate}
\item[(ii)] $|\vartheta(j+1,l)|\le \bar\vartheta_1$ and $2\bar\vartheta_1+9\bar\vartheta_2<1$;
\item[(iii)] $j\ge2$, $|\vartheta(j-1,l)|\le \bar\vartheta_1$ and $18\bar\vartheta_1+\bar\vartheta_2<1$.
\end{enumerate}
\end{lemma}
\begin{proof}
Write $y_2=3^n\vartheta(j,l-1)$; by Lemma~\ref{lem_bk_se_bound} it represents $2\operatorname{res}(p)$. In each case $\bar\vartheta_1\ge0$, so $\bar\vartheta_2<1$.

(ii) Let $y_1=3^n\vartheta(j+1,l)$, which represents $9\operatorname{res}(p)$. Then $2y_1-9y_2\equiv18\operatorname{res}(p)-18\operatorname{res}(p)=0$ and $|2y_1-9y_2|<3^n$, so $2y_1=9y_2$. The integer $y_1-4y_2$ represents $9\operatorname{res}(p)-8\operatorname{res}(p)=\operatorname{res}(p)$ and equals $y_2/2$, of modulus at most $\bar\vartheta_2\,3^n/2<3^n/2$. By \eqref{eq:fb-sfr}, $\vartheta(p)=y_2/(2\cdot3^n)$.

(iii) Let $y_3=3^n\vartheta(j-1,l)$, which represents $\operatorname{res}(j-1,l)$; then $\operatorname{res}(p)=9\operatorname{res}(j-1,l)$ and $y_2$ represents $18\operatorname{res}(j-1,l)$. As before $|18y_3-y_2|<3^n$ forces $y_2=18y_3$, and $9y_3=y_2/2$ represents $\operatorname{res}(p)$ with modulus less than $3^n/2$, so $\vartheta(p)=y_2/(2\cdot3^n)$.
\end{proof}

\begin{corollary}[Small angles along a row or column]\label{lem_bk_prop_left}\label{lem_bk_prop_right}\label{lem_bk_prop_up}
Let $(j,l)\in\mathcal P$ and $m\in\N$.
\begin{enumerate}
\item[(a)] If $|\vartheta(j+m,l)|\le\varepsilon$ and $|\vartheta(j+k,l-1)|\le\varepsilon$ for $0\le k<m$, then $|\vartheta(j+k,l)|\le\varepsilon$ for $0\le k\le m$.
\item[(b)] If $|\vartheta(j,l)|\le\varepsilon$ and $|\vartheta(j+k,l-1)|\le\varepsilon$ for $1\le k\le m$, then $|\vartheta(j+k,l)|\le\varepsilon$ for $0\le k\le m$.
\item[(c)] If $|\vartheta(j,l)|\le\varepsilon$ and $|\vartheta(j+1,l+k)|\le\varepsilon$ for $1\le k\le m$, then $|\vartheta(j,l+k)|\le\varepsilon$ for $0\le k\le m$.
\end{enumerate}
\end{corollary}
\begin{proof}
Take $\bar\vartheta_1=\bar\vartheta_2=\varepsilon$, so that $2\bar\vartheta_1+9\bar\vartheta_2=11\varepsilon<1$ and $18\bar\vartheta_1+\bar\vartheta_2=19\varepsilon<1$. In (a), induct downwards on $k$ using Lemma~\ref{lem_bk_claim_ii}(ii) at $(j+k,l)$: $|\vartheta(j+k,l)|=|\vartheta(j+k,l-1)|/2\le\varepsilon$. In (b), induct upwards on $k$ using Lemma~\ref{lem_bk_claim_ii}(iii) at $(j+k,l)$, where $j+k\ge2$. In (c), induct on $k$ using Lemma~\ref{lem_bk_claim_ii}(ii) at $(j,l+k)$, whose right neighbour is $(j+1,l+k)$ and lower neighbour $(j,l+k-1)$.
\end{proof}

\subsection{Column tops and canonical triangles}
To make the decomposition of the black points canonical, each black point is assigned the triangle whose corner is reached by moving up through black points of its column as far as possible and then left through black points of that row, as in the proof of \cite[Lemma 7.4]{Tao}. Moving up stops: if $p=(j,l)$ is black, then $(j,l+k)$ is white for some $1\le k\le2n$. Otherwise $(j,l+k)$ is black for $0\le k\le2n$, since $j\le J$. Moving down one step doubles the angle exactly, by Lemma~\ref{lem_bk_se_bound} and $2\varepsilon<1/2$; hence $|\vartheta(p)|=4^n|\vartheta(j,l+2n)|$. By Lemma~\ref{lem_bk_strip} and $3^{n+1-2j}\le3^{n-1}<4^n$, this is at least $1/3>\varepsilon$, contradicting blackness of $p$. As every point $v$ with $j(v)\le J$ is either black or white, the following objects are well defined.

\begin{definition}[Column top, gap, row start]\label{def_bk_col_top}\label{def_bk_row_start}\label{lem_bk_coltop_spec}\label{lem_bk_rowstart_spec}\label{lem_bk_column_ends}
Let $p=(j,l)$ be black. Its \emph{column top} $l_*(p)$ is the unique $l''\ge l$ such that $(j,l')$ is black for $l\le l'\le l''$ and $(j,l''+1)$ is white. Its \emph{gap} is $\operatorname{gap}(p)=l_*(p)-l(p)\in\N$. Its \emph{row start} $j_*(p)$ is the unique $j'\in[1,j]$ such that $(i,l_*(p))$ is black for $j'\le i\le j$ and either $j'=1$ or $(j'-1,l_*(p))$ is white.
\end{definition}

\begin{definition}[Triangles and the canonical family]\label{def_bk_triangle}\label{def_bk_canon_triangle}\label{def_bk_family}
A \emph{triangle} is a triple $\Delta=(j_\Delta,l_\Delta,S_\Delta)\in \Z_{\ge1}\times\Z\times\R$, with \emph{corner} $p_\Delta=(j_\Delta,l_\Delta)$ and \emph{size} $S_\Delta$. A point $v$ \emph{lies in} $\Delta$, written $v\in\Delta$, if
\[
j(v)\ge j_\Delta,\qquad l(v)\le l_\Delta,\qquad
\operatorname{se}(p_\Delta,v)\le S_\Delta .
\]
The \emph{top edge} of $\Delta$ is the row $l=l_\Delta$, and its \emph{left edge} is the column $j=j_\Delta$. For a black point $p$, the \emph{canonical triangle} is
\[
\Delta(p)=\Bigl(j_*(p),\ l_*(p),\
\log\frac{\varepsilon}{|\vartheta(j_*(p),l_*(p))|}\Bigr),
\]
and the \emph{canonical family} is $\mathfrak T=\{\Delta(p):p\text{ black}\}$.
\end{definition}

Thus $v\in\Delta$ means that $v$ lies weakly southeast of the corner and weakly left of the hypotenuse $j-j_\Delta=\lambda(l-l_\Delta)+S_\Delta/\log9$. Membership is \emph{closed to the northwest}: if $v\in\Delta$ and $j_\Delta\le j(v')\le j(v)$, $l(v)\le l(v')\le l_\Delta$, then $v'\in\Delta$, since $\operatorname{se}(p_\Delta,\cdot)$ decreases. Also every $v\in\Delta$ satisfies $j(v)\le j_\Delta+S_\Delta/\log9$.

\begin{lemma}[Canonical triangles]\label{lem_bk_corner_value}\label{lem_bk_canon_edge}\label{lem_bk_size_nonneg}\label{lem_bk_black_on}\label{lem_bk_right_edge}
Let $p$ be black and $\Delta=\Delta(p)$. Then
\begin{enumerate}
\item[(a)] $p_\Delta$ is black, $|\vartheta(p_\Delta)|=\varepsilon e^{-S_\Delta}$ and $S_\Delta\ge0$;
\item[(b)] (the \emph{right-end bound})
\begin{equation}\label{eq:fb-right-edge}
j_\Delta+S_\Delta/\log9\le n/2+1-\log(1/\varepsilon)/\log9<n/2-1/2\le J;
\end{equation}
\item[(c)] every $v\in\Delta$ is black.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The corner is black by Definition~\ref{def_bk_col_top}, so $j_\Delta\le J$, $\vartheta(p_\Delta)\ne0$ by Lemma~\ref{lem_bk_strip}, and the size is defined by the stated formula; $S_\Delta\ge0$ as $|\vartheta(p_\Delta)|\le\varepsilon$.

(b) Lemma~\ref{lem_bk_strip} gives $\log(1/|\vartheta(p_\Delta)|)\le(n+2-2j_\Delta)\log3= (n/2+1-j_\Delta)\log9$. Subtract $\log(1/\varepsilon)$ to obtain the first inequality. The second follows from $\log(1/\varepsilon)>\log27=\frac32\log9$, and the third from $J=\floor{n/2}$.

(c) By Lemma~\ref{lem_bk_se_bound} and (a), $|\vartheta(v)|\le e^{\operatorname{se}(p_\Delta,v)}\varepsilon e^{-S_\Delta}\le\varepsilon$. By (b), $j(v)\le j_\Delta+S_\Delta/\log9<n/2-1/2$, so $j(v)\le J$.
\end{proof}

\subsection{The neighbourhood of a triangle and the partition of the black points}
The \emph{cardinal neighbourhood} of a triangle $\Delta$ consists of the points not in $\Delta$ that are cardinal neighbours of a point of $\Delta$. Tao's claim $(*)$ in the proof of \cite[Lemma 7.4]{Tao} makes every point within distance $\frac1{10}\log\frac1\varepsilon$ of a triangle white, for small $\varepsilon$. The next lemma is its cardinal-neighbour case, proved for $\varepsilon<1/27$ by Tao's three cases.

\begin{lemma}[White neighbourhood]\label{lem_bk_claim_star}\label{lem_bk_star_case1}\label{lem_bk_star_case2}\label{lem_bk_star_case3}\label{lem_bk_white_near}
Let $p$ be black. Every point of the cardinal neighbourhood of $\Delta(p)$ is white.
\end{lemma}
\begin{proof}
We follow the proof of claim $(*)$ in \cite[Lemma 7.4]{Tao}, with distance $1$ in place of $\frac1{10}\log\frac1\varepsilon$; since $v$ below is itself black, Corollary~\ref{lem_bk_prop_left} replaces Tao's claims (i)--(iii) and weakly black points. Write $\Delta=\Delta(p)$, and let $v\notin\Delta$ be a cardinal neighbour of $x\in\Delta$. As $j(x)\le j_\Delta+S_\Delta/\log9<J$ by Lemma~\ref{lem_bk_corner_value}(b), $j(v)\le J$, so it suffices to show that $v$ is not black. Recall $j_\Delta\le j(p)$, that $(i,l_\Delta)$ is black for $j_\Delta\le i\le j(p)$, and that $p'=(j(p),l_\Delta+1)$ is white. Tao's three cases are exhaustive.

\emph{Case 1:} $j(v)\ge j_\Delta$, $l(v)\le l_\Delta$. Then $S_\Delta<\operatorname{se}(p_\Delta,v)\le S_\Delta+\log9$, as a cardinal step changes $\operatorname{se}(p_\Delta,\cdot)$ by at most $\log9$. Since $9\varepsilon<1/2$, Lemma~\ref{lem_bk_se_bound} and Lemma~\ref{lem_bk_corner_value}(a) give $|\vartheta(v)|=\varepsilon e^{\operatorname{se}(p_\Delta,v)-S_\Delta}>\varepsilon$.

\emph{Case 2:} $j(v)\ge j_\Delta$, $l(v)>l_\Delta$. Then $v=x+(0,1)$ and $l(x)=l_\Delta$; suppose $v$ is black. If $j(v)<j(p)$, Corollary~\ref{lem_bk_prop_left}(b), started at $v$ along the black points $(j(v)+k,l_\Delta)$, $1\le k\le j(p)-j(v)$, gives $|\vartheta(p')|\le\varepsilon$. If $j(v)>j(p)$, the points $(j(p)+k,l_\Delta)$, $0\le k<j(v)-j(p)$, lie in $\Delta$ by northwest closure from $x$ and are black by Lemma~\ref{lem_bk_corner_value}(c), and Corollary~\ref{lem_bk_prop_left}(a), ending at $v$, gives the same. If $j(v)=j(p)$, then $p'=v$. So $p'$ is black, as $j(p')\le J$; but it is white.

\emph{Case 3:} $j(v)<j_\Delta$. Then $v=x-(1,0)$, $j_\Delta\ge2$ and $l(v)\le l_\Delta$, so $v'=(j_\Delta-1,l_\Delta)$ is white; suppose $v$ is black. The points $(j_\Delta,l(v)+k)$, $1\le k\le l_\Delta-l(v)$, lie between $x$ and $p_\Delta$, hence in $\Delta$, and are black; Corollary~\ref{lem_bk_prop_left}(c), started at $v$, gives $|\vartheta(v')|\le\varepsilon$, so $v'$ is black, a contradiction.
\end{proof}

\begin{lemma}[Membership and coherence]\label{lem_bk_source_mem}\label{lem_bk_coherent_top}\label{lem_bk_coherent}
Let $p$ be black. Then $p\in\Delta(p)$. If $v\in\Delta(p)$ is black, then $l_*(v)=l_*(p)$ and $\Delta(v)=\Delta(p)$.
\end{lemma}
\begin{proof}
As in the last paragraph of the proof of \cite[Lemma 7.4]{Tao}, with Lemma~\ref{lem_bk_claim_star} in place of claim $(*)$. Write $\Delta=\Delta(p)$. By Lemma~\ref{lem_bk_claim_star}, a black cardinal neighbour of a point of $\Delta$ lies in $\Delta$. The corner lies in $\Delta$ because $S_\Delta\ge0$. Walking right through the black points $(i,l_\Delta)$, $j_\Delta\le i\le j(p)$, and then down through the black points $(j(p),l')$, $l(p)\le l'\le l_\Delta$, every point lies in $\Delta$; the last one is $p$.

Let $v\in\Delta$ be black. By northwest closure and Lemma~\ref{lem_bk_corner_value}(c), the points $(j(v),l')$ with $l(v)\le l'\le l_\Delta$ are black. The point $(j(v),l_\Delta+1)$ is not in $\Delta$ and is a cardinal neighbour of $(j(v),l_\Delta)\in\Delta$, so it is white by Lemma~\ref{lem_bk_claim_star}. Hence $l_*(v)=l_\Delta$ by Definition~\ref{def_bk_col_top}. Similarly the points $(i,l_\Delta)$, $j_\Delta\le i\le j(v)$, lie in $\Delta$ and are black, and either $j_\Delta=1$ or $(j_\Delta-1,l_\Delta)$ is white, so $j_*(v)=j_\Delta$. The corners agree, and the size depends only on the corner.
\end{proof}

\begin{proposition}[Partition of the black points]\label{lem_bk_cover}\label{lem_bk_disjoint}
A point is black if and only if it lies in some $\Delta\in\mathfrak T$. Two members of $\mathfrak T$ with a common point are equal.
\end{proposition}
\begin{proof}
A black $p$ lies in $\Delta(p)$, and points of canonical triangles are black, by Lemmas~\ref{lem_bk_source_mem} and~\ref{lem_bk_corner_value}(c). If $x\in\Delta(p)\cap\Delta(p')$, then $x$ is black and Lemma~\ref{lem_bk_source_mem} gives $\Delta(p)=\Delta(x)=\Delta(p')$.
\end{proof}

\subsection{Exit points above a triangle}
In Section~\ref{sec:fb-trace} a random walk leaves a triangle $\Delta\in\mathfrak T$ from a point $p\in\Delta$ at height $l_\Delta-l(p)$ below the top edge and first lands above that edge, at an \emph{exit point} $(j(p)+r,l_\Delta+o)$ with $r,o\ge1$. When $r$ is not too large, the exit point lies before the horizon $j=J$ and its angle is an odd dyadic fraction up to a small error, which the packet envelopes of Lemma~\ref{lem_ch_odd_packets} turn into cancellation.

\begin{lemma}[Exit points]\label{lem_bk_exit_strip}\label{lem_bk_exit_width}\label{lem_bk_exit_width_pow}\label{lem_bk_exit_width_bound}\label{lem_ch_coltop_angle}\label{lem_ch_coltop_odd}\label{lem_ch_odd_dyadic_exit_strip}\label{lem_ch_odd_dyadic_exit}\label{lem:odd-dyadic-exit}
For $\omega\in\N$ put $f_{\omega}=\floor{(5\omega+16)/16}$. Let $\Delta\in\mathfrak T$, $p\in\Delta$ and $\omega=l_\Delta-l(p)$, which is $\operatorname{gap}(p)$ by Lemmas~\ref{lem_bk_corner_value}(c) and~\ref{lem_bk_source_mem}, and let $\hat p=(j(p),l_\Delta)$.
\begin{enumerate}
\item[(a)] $j(p)+r\le J$ for every integer $0\le r\le f_\omega$.
\item[(b)] Let $1\le r\le f_\omega$ and $o\ge1$ be integers and $e=(j(p)+r,\,l_\Delta+o)$. Then
\[
\vartheta(e)=\frac{m+\beta}{2^o}
\]
for an odd integer $m$ and a real $\beta$ with $|\beta|\le9^r\varepsilon2^{-\omega}\le9\varepsilon<\frac13$.
\item[(c)] $3^n\vartheta(\hat p)$ is an odd integer and $|\vartheta(\hat p)|\le\varepsilon2^{-\omega}$.
\end{enumerate}
\end{lemma}
\begin{proof}
Since $f_{\omega}\le1+5\omega/16$ and $9^5\le2^{16}$, $9^r\le9^{f_{\omega}}\le9\cdot2^{\omega}$ for $0\le r\le f_\omega$. Hence $3\varepsilon\,9^r\le27\varepsilon\,2^{\omega}<2^{\omega}$.

(a) Membership of $p$ gives $j(p)\le j_\Delta+S_\Delta/\log9-\lambda \omega$, so Lemma~\ref{lem_bk_corner_value}(b) gives $j(p)\le n/2+1-\log(1/\varepsilon)/\log9-\lambda \omega$. Taking logarithms in $9^r<2^{\omega}/(3\varepsilon)$ gives $r<\lambda \omega+\log(1/\varepsilon)/\log9-1/2$. Adding, $2(j(p)+r)<n+1$, so $j(p)+r\le J$.

(c) The point $\hat p$ lies in $\Delta$ by northwest closure; let $N=3^n\vartheta(\hat p)$. By Lemma~\ref{lem_bk_se_bound}, Lemma~\ref{lem_bk_corner_value}(a) and $S_\Delta\ge(j(p)-j_\Delta)\log9+\omega\log2$,
\[
|\vartheta(\hat p)|\le9^{j(p)-j_\Delta}\varepsilon e^{-S_\Delta}\le\varepsilon2^{-\omega}.
\]
The integer $N$ is odd. Otherwise $N/2$ represents $\operatorname{res}(\hat p+(0,1))$, since $\operatorname{res}(\hat p)=2\operatorname{res}(\hat p+(0,1))$ by Lemma~\ref{lem_bk_se_bound} and $2$ is invertible modulo $3^n$; as $|N/2|<3^n/2$, \eqref{eq:fb-sfr} gives $|\vartheta(\hat p+(0,1))|=|\vartheta(\hat p)|/2\le\varepsilon/2$. But $\hat p+(0,1)\notin\Delta$ is a cardinal neighbour of $\hat p\in\Delta$, hence white by Lemma~\ref{lem_bk_claim_star}, a contradiction.

(b) By Lemma~\ref{lem_bk_se_bound}, the point $(j(p)+r,l_\Delta)$ has residue $9^r\operatorname{res}(\hat p)=2^o\operatorname{res}(e)$, so $2^o3^n\vartheta(e)=9^rN+m\,3^n$ for an integer $m$. Here $2^o3^n\vartheta(e)$ is even and $9^rN$ and $3^n$ are odd, so $m$ is odd. Dividing by $2^o3^n$ gives $\vartheta(e)=(m+\beta)/2^o$ with $\beta=9^r\vartheta(\hat p)$, and $|\beta|\le9^r\varepsilon2^{-\omega}\le9\varepsilon<1/3$ by (c), the first paragraph and $27\varepsilon<1$.
\end{proof}

\section{The renewal process}\label{sec:fb-renewal}
This section splits the raw letters (sums of consecutive pairs of letters) of a random word after each raw letter $4$ or $5$, where \cite[\S7.3]{Tao} splits after each raw letter $3$; the pieces are independent, so their hold points form a random walk with independent steps, the \emph{renewal process} or hold walk of Lemma~\ref{lem_rn_hold_mass}, along which the penalty of Section~\ref{sec:fb-charsum} factorizes. In place of the local limit bounds of \cite[Lemmas~2.2, 7.6, 7.7]{Tao}, we prove exact laws, exponential moments and explicit tail bounds for it, used in Sections~\ref{sec:fb-charsum}--\ref{sec:fb-cases}.

Nothing here depends on $n$ or $\xi$. Throughout, $a_1,a_2,\ldots$ are the independent random letters of the random word $W$, and $\deg_i=\deg_i(W)$ are its partial degrees (Section~\ref{sec:words}), and $\binom Nk=0$ unless $0\le k\le N$.

\subsection{Raw letters and holds}
\begin{definition}[Raw letters]\label{def_rn_pascal}\label{def_rn_raw_mass}
The \emph{raw letters} of a word are the pair sums $c_i=a_{2i-1}+a_{2i}$ $(i\ge1)$, so that $c_1+\cdots+c_k=\deg_{2k}$ ($\deg_0=0$). For $c\in\Z$ put $\mathfrak q(c)=(c-1)2^{-c}$ if $c\ge2$ and $\mathfrak q(c)=0$ otherwise. Since exactly $c-1$ pairs of positive integers have sum $c$, each of probability $2^{-c}$, the raw letters are independent with law $\Prob(c_i=c)=\mathfrak q(c)$. Below, a \emph{word of raw letters} is a deterministic word $\mathbf c=(\mathbf c_1,\ldots,\mathbf c_k)\in\Z^k$. For $k\in\N$ and $l\in\Z$ put
\[
\mathsf R(k,l)=\Prob(\deg_{2k}=l)
=\sum_{\substack{\mathbf c\in\Z^k,\ \mathbf c_i\ge2\\ \mathbf c_1+\cdots+\mathbf c_k=l}}\
 \prod_{i=1}^k\mathfrak q(\mathbf c_i).
\]
The raw letters $4$ and $5$ are called \emph{closing}.
\end{definition}

All exact formulas below come from one classical observation \cite[Section~VI.8]{Feller}: the letters are the waiting times between successes in a sequence of independent fair Bernoulli trials, so the set $\mathcal A=\{\deg_1,\deg_2,\ldots\}$ of success times contains each positive integer independently with probability $1/2$, and $|\mathcal A\cap[1,l]|$ is binomial with parameters $l$ and $1/2$.

\begin{lemma}[Sums of raw letters]\label{lem_rn_raw_mass_formula}
\label{lem_rn_pascal_total}\label{lem_rn_pascal_tail}
\label{lem_rn_raw_odd_sum}\label{lem_rn_straddle}
\begin{enumerate}
\item $\sum_c\mathfrak q(c)=1$, and $\sum_{c>m}\mathfrak q(c)=(m+1)2^{-m}$ for $m\in\N$.
\item $\mathsf R(0,l)=\mathbf 1[l=0]$; for $k\ge1$, $\mathsf R(k,l)=\binom{l-1}{2k-1}2^{-l}$ if $l\ge1$ and $\mathsf R(k,l)=0$ if $l\le0$.
\item $\sum_{k\ge1}\mathsf R(k,l)=\frac14$ for every integer $l\ge2$.
\item For $l,k\in\N$, $\Prob(\deg_{2k}\le l<\deg_{2k+2})=\binom{l+1}{2k+1}2^{-l}$.
\end{enumerate}
\end{lemma}
\begin{proof}
The raw letters are almost surely finite, so $\sum_c\mathfrak q(c)=1$, and $c_1>m$ means $|\mathcal A\cap[1,m]|\le1$, of probability $(1+m)2^{-m}$. Part (2) is the negative binomial law \cite[Section~VI.8]{Feller}: for $k,l\ge1$, $\deg_{2k}=l$ means $l\in\mathcal A$ and $|\mathcal A\cap[1,l-1]|=2k-1$. Summing over $k\ge1$, $\sum_k\mathsf R(k,l)$ is the probability that $l\in\mathcal A$ and $|\mathcal A\cap[1,l-1]|$ is odd, which is $\frac12\cdot\frac12$ when $l-1\ge1$. Finally $\deg_{2k}\le l<\deg_{2k+2}$ means $|\mathcal A\cap[1,l]|\in\{2k,2k+1\}$, of probability $(\binom l{2k}+\binom l{2k+1})2^{-l}=\binom{l+1}{2k+1}2^{-l}$.
\end{proof}

We split the sequence of raw letters after each closing letter; the possible pieces are the hold words below.

\begin{definition}[Hold words]\label{def_rn_hold_words}\label{def_rn_hold}
\label{def_rn_geom4}\label{def_rn_hold_list}\label{def_ch_block_weight}
\label{def_ch_block_point}\label{def_ch_block_path}\label{def_ch_raw}
For $(j,l)\in\mathcal P$, let $\mathfrak B_{j,l}$ be the set of \emph{hold words} $b=(\mathbf c_1,\ldots,\mathbf c_j)\in\Z^j$ with all $\mathbf c_i\ge2$, with $\mathbf c_i\notin\{4,5\}$ for $i<j$, with $\mathbf c_j\in\{4,5\}$, and with $\mathbf c_1+\cdots+\mathbf c_j=l$; such a $b$ has \emph{length} $|b|=j$ and \emph{hold point} $\operatorname{pt}(b)=(j,l)$, its raw length and height. Let $\mathfrak B=\bigcup_{(j,l)\in\mathcal P}\mathfrak B_{j,l}$, a countable set. For a list $\mathbf b=(b^1,\ldots,b^K)\in\mathfrak B^K$ put $\operatorname{pt}_k(\mathbf b)=\operatorname{pt}(b^1)+\cdots+\operatorname{pt}(b^k)$ for $0\le k\le K$, so that $\operatorname{pt}_0(\mathbf b)=(0,0)\notin\mathcal P$ and $j(\operatorname{pt}_k(\mathbf b))\ge k$; the \emph{raw word} of $\mathbf b$ is the concatenation $b^1b^2\cdots b^K$. For a word of raw letters $\mathbf c=(\mathbf c_1,\ldots,\mathbf c_k)$ put $\mathfrak q(\mathbf c)=\prod_{i=1}^k\mathfrak q(\mathbf c_i)$, and for a list let $\mathfrak q$ be $\mathfrak q$ of its raw word. Put
\begin{equation}\label{eq:fbc-eta}
\eta(y)=\sum_{b\in\mathfrak B:\ \operatorname{pt}(b)=y}\mathfrak q(b)\quad(y\in\mathcal P),\qquad
\eta^{\otimes N}(\mathbf y)=\prod_{i=1}^N\eta(y_i)\quad(\mathbf y\in\mathcal P^N),
\end{equation}
with $\eta^{\otimes0}=1$, and $\nu_{45}(r)=\frac5{16}(\frac{11}{16})^{r-1}$ for $r\ge1$, $\nu_{45}(r)=0$ for $r\le0$.
\end{definition}

The pieces of the random raw letters are the \emph{random holds}. A hold word is also called a \emph{hold}.

\begin{lemma}[Holds are independent]\label{lem_rn_hold_mass}
\label{lem_rn_hold_jmarginal}\label{lem_rn_hold_support}
\label{lem_rn_hold_finite}\label{lem_rn_list_marginal}
\label{lem_ch_raw_law}\label{lem_ch_block_hold}\label{lem_ch_block_list_mass}
Almost surely infinitely many raw letters are closing. The successive random holds are independent, each equal to a given hold word $b$ with probability $\mathfrak q(b)$. Consequently:
\begin{enumerate}
\item the hold points $\mathsf h_1,\mathsf h_2,\ldots$ are independent with law $\eta$, the \emph{hold law}, so $\sum_{y\in\mathcal P}\eta(y)=1$ and $\eta^{\otimes N}$ is the law of $(\mathsf h_1,\ldots,\mathsf h_N)$;
\item the raw length $j(\mathsf h_1)$ of the first hold point has the law
\begin{equation}\label{eq:hold-law}
\Prob(j(\mathsf h_1)=r)=\sum_l\eta(r,l)=\nu_{45}(r)\quad(r\ge1);
\end{equation}
\item each $\mathfrak B_{j,l}$ is finite, and $\eta(j,l)\ne0$ implies $l\ge2j+2\ge4$;
\item $\mathsf W_N=\mathsf h_1+\cdots+\mathsf h_N$, the \emph{hold walk}, equals $(i,\deg_{2i})$, where $i$ is the index of the $N$th closing raw letter; it is $\operatorname{pt}_N(\mathbf b)$ for the list $\mathbf b$ of the first $N$ random holds;
\item for every $K\in\N$, $\sum_{\mathbf b\in\mathfrak B^K}\mathfrak q(\mathbf b)=1$, and if $0\le m\le K$ and $\mathbf c\in\Z^m$, then
\begin{equation}\label{eq:fbc-raw-law}
\sum_{\mathbf b\in\mathfrak B^K}\mathfrak q(\mathbf b)\,
\mathbf 1[\text{the raw word of }\mathbf b\text{ begins with }\mathbf c]
=\prod_{i=1}^m\mathfrak q(\mathbf c_i).
\end{equation}
\end{enumerate}
\end{lemma}
\begin{proof}
Each raw letter is closing with probability $\mathfrak q(4)+\mathfrak q(5)=\frac3{16}+\frac18=\frac5{16}$, independently, so almost surely infinitely many are. Since a hold word has exactly one closing letter, at its end, the first $N$ holds are given hold words $b^1,\ldots,b^N$ if and only if the raw letters begin with their concatenation, an event of probability $\prod_{i=1}^N\mathfrak q(b^i)$. Summing $\mathfrak q(b)$ over the hold words $b$ of length $r$ factorizes as
\[
\Bigl(\sum_{c\notin\{4,5\}}\mathfrak q(c)\Bigr)^{r-1}
\bigl(\mathfrak q(4)+\mathfrak q(5)\bigr)
=\left(\frac{11}{16}\right)^{r-1}\frac5{16}=\nu_{45}(r),
\]
by Lemma~\ref{lem_rn_raw_mass_formula}(1). Summing over $r\ge1$ gives $\sum_b\mathfrak q(b)=1$, the sum running over all hold words, so the holds are independent with law $\mathfrak q$ on hold words. This proves (1) and (2). In (3), the raw letters of a word in $\mathfrak B_{j,l}$ lie in $[2,l]$, and $l\ge2(j-1)+4$. Part (4) holds because the $N$th hold ends at the $N$th closing letter. In (5), the first $K$ random holds equal $\mathbf b$ with probability $\mathfrak q(\mathbf b)$, which gives the total mass $1$; their concatenation, the raw word of $\mathbf b$, has length at least $K\ge m$, so the event in \eqref{eq:fbc-raw-law} is that the first $m$ raw letters equal $\mathbf c$, of probability $\prod_{i=1}^m\mathfrak q(\mathbf c_i)$.
\end{proof}

\subsection{First passage over a height}
The exit from a triangle in Section~\ref{sec:fb-black} is modelled by the first time the hold walk, started at gap $\omega$ below the top edge, rises above that edge.

\begin{definition}[First passage]\label{def_rn_fp_word}\label{def_rn_fp_law}
Let $\omega\in\N$. The \emph{first-passage index} $N_{\omega}$ is the least $N\ge1$ with $l(\mathsf W_N)>\omega$. Since every $l(\mathsf h_i)\ge4$, it exists and $N_{\omega}\le\floor{\omega/4}+1$. The \emph{first-passage law} is $\mathsf F_{\omega}(x)=\Prob(\mathsf W_{N_{\omega}}=x)$ for $x\in\Z\times\Z$, where, as for points, $j(x)$ and $l(x)$ denote the coordinates of $x$. Equivalently, call $\mathbf y\in\mathcal P^K$ a \emph{first-passage list over height $\omega$} if $l(y_1)+\cdots+l(y_k)\le \omega$ for $k<K$ and $l(y_1)+\cdots+l(y_K)>\omega$; then $\mathsf F_{\omega}(x)$ is the sum of $\eta^{\otimes K}(\mathbf y)$ over $K\ge1$ and the first-passage lists $\mathbf y$ with $y_1+\cdots+y_K=x$.
\end{definition}

The \emph{first-passage overshoot} over height $\omega$ is $l(\mathsf W_{N_{\omega}})-\omega\ge1$. The \emph{horizontal first-passage coordinate} over height $\omega$ is $j(\mathsf W_{N_{\omega}})$, and its law $r\mapsto\sum_{x:\ j(x)=r}\mathsf F_{\omega}(x)$ is the \emph{horizontal first-passage law}.

\begin{lemma}[First-passage law]\label{lem_rn_fp_mass}
\label{lem_rn_fp_support}
\label{lem_rn_fp_finite}\label{lem_rn_fp_raw}
Let $\omega\in\N$.
\begin{enumerate}
\item $\mathsf F_{\omega}$ is a probability on $\Z\times\Z$, and $\mathsf F_{\omega}(x)\ne0$ implies $x\in\mathcal P$ (that is, $j(x)\ge1$) and $l(x)>\omega$.
\item $\mathsf W_{N_{\omega}}=(i,\deg_{2i})$ for the least index $i$ with $c_i$ closing and $\deg_{2i}>\omega$.
\end{enumerate}
\end{lemma}
\begin{proof}
Part (1) holds since $N_{\omega}$ is finite, $j(\mathsf W_{N_{\omega}})\ge N_{\omega}\ge1$, and $l(\mathsf W_{N_{\omega}})>\omega$. Part (2) follows from Lemma~\ref{lem_rn_hold_mass}(4): the points $\mathsf W_N$, $N\ge1$, are the points $(i,\deg_{2i})$ at the closing indices $i$, in increasing order.
\end{proof}

\subsection{Exponential moments}
Chernoff bounds for sums of hold points need the exponential moments of one hold point.
\begin{definition}\label{def_rn_mgf}\label{def_rn_vpgf}\label{def_rn_joint_pgf}
For real $\mathfrak t$ and real $X,y>0$ put
\[
\mathsf M_{45}(\mathfrak t)=\sum_{r\ge1}\nu_{45}(r)e^{\mathfrak t r}=\E e^{\mathfrak t j(\mathsf h_1)},\qquad
\mathsf G(X,y)=\sum_{(j,l)\in\mathcal P}\eta(j,l)X^jy^l=\E X^{j(\mathsf h_1)}y^{l(\mathsf h_1)},
\]
with values in $[0,\infty]$, and $\mathsf V(y)=\mathsf G(1,y)=\E y^{l(\mathsf h_1)}$.
\end{definition}

\begin{lemma}[Moments of one hold point]\label{lem_rn_mgf_bound}
\label{lem_rn_mgf_summable}\label{lem_rn_mgf_finite}
\label{lem_rn_mgf_sixteenth}\label{lem_rn_hold_vpgf}\label{lem_rn_joint_pgf_value}
\label{lem_rn_vpgf_tilt}
\begin{enumerate}
\item If $11e^{\mathfrak t}<16$, then $\mathsf M_{45}(\mathfrak t)=5e^{\mathfrak t}/(16-11e^{\mathfrak t})<\infty$.
\item If $0\le \mathfrak t\le1/1024$, then $\mathsf M_{45}(\mathfrak t)\le e^{13\mathfrak t/4}$.
\item $\mathsf M_{45}(1/16)\le5/4$.
\item Let $X>0$ and $0<y<2$, and put $\mathsf V_{\mathrm{nc}}(y)=\frac{y^2}{(2-y)^2}-\frac3{16}y^4-\frac18y^5$. If $X\mathsf V_{\mathrm{nc}}(y)<1$, then
\[
\mathsf G(X,y)=\frac{X(\frac3{16}y^4+\frac18y^5)}{1-X\mathsf V_{\mathrm{nc}}(y)}<\infty.
\]
\item $\mathsf V(27/25)<8$.
\end{enumerate}
\end{lemma}
\begin{proof}
Part (1) is a geometric series. For (2), $e^{-\mathfrak t}\ge1-\mathfrak t$ gives $16e^{-\mathfrak t}-11\ge5-16\mathfrak t>0$, so $\mathsf M_{45}(\mathfrak t)=5/(16e^{-\mathfrak t}-11)$, and it suffices that $5-16\mathfrak t\ge5e^{-13\mathfrak t/4}$. Since $e^{-13\mathfrak t/4}\le1-\frac{13}4\mathfrak t+\frac12(\frac{13}4\mathfrak t)^2$ for $\mathfrak t\ge0$, the right side is at most $5-\frac{65}4\mathfrak t+\frac{845}{32}\mathfrak t^2$, which is at most $5-16\mathfrak t$ because $\mathfrak t\le1/1024<8/845$. For (3), $e^{1/16}\le16/15$ by $e^{-1/16}\ge15/16$, and by (1) $\mathsf M_{45}(\mathfrak t)=5e^{\mathfrak t}/(16-11e^{\mathfrak t})$ increases with $e^{\mathfrak t}$ on $(0,16/11)$, with value $5/4$ at $e^{\mathfrak t}=16/15$.

For (4), $X^jy^l=\prod_{i=1}^jXy^{\mathbf c_i}$ for $b=(\mathbf c_1,\ldots,\mathbf c_j)\in\mathfrak B_{j,l}$, so the factorization in the proof of Lemma~\ref{lem_rn_hold_mass} gives $\mathsf G(X,y)=\sum_{j\ge1}(X\mathsf V_{\mathrm{nc}}(y))^{j-1}X(\frac3{16}y^4+\frac18y^5)$. Here $\sum_c\mathfrak q(c)y^c=\sum_{c\ge2}(c-1)(y/2)^c=y^2/(2-y)^2$, so $\mathsf V_{\mathrm{nc}}(y)$ is the sum of $\mathfrak q(c)y^c$ over $c\notin\{4,5\}$, a nonnegative number. Sum the geometric series.

For (5), exact evaluation gives $\mathsf V_{\mathrm{nc}}(27/25)=77640184719/82656250000<1$ and, by (4) with $X=1$, $\mathsf V(27/25)=36266065281/5016065281<8$.
\end{proof}

\begin{lemma}[Sums of hold points]\label{lem_rn_list_hor_tail}
\label{lem_rn_list_hor_mgf}\label{lem_rn_list_tilt_split}\label{lem_rn_fp_mgf}\label{lem_rn_fp_mgf_summable}
Let $N\in\N$.
\begin{enumerate}
\item For real $\mathfrak t$, $\E e^{\mathfrak t(j(\mathsf h_1)+\cdots+j(\mathsf h_N))}=\mathsf M_{45}(\mathfrak t)^N$ in $[0,\infty]$.
\item For real $X,y>0$, an integer $0\le u\le N$ and an event $E$ determined by $\mathsf h_1,\ldots,\mathsf h_u$,
\[
\E\bigl[\mathbf 1_EX^{j(\mathsf W_N)}y^{l(\mathsf W_N)}\bigr]=\mathsf G(X,y)^{N-u}\,\E\bigl[\mathbf 1_EX^{j(\mathsf W_u)}y^{l(\mathsf W_u)}\bigr]
\]
in $[0,\infty]$, with $\mathsf W_0=(0,0)$ and $0\cdot\infty=0$.
\item For real $\mathsf m$, $\displaystyle\Prob\Bigl(\mathsf m\le10\sum_{i\le N}j(\mathsf h_i)\Bigr)\le\exp\left(\frac N2-\frac{\mathsf m}{160}\right)$.
\item For $\omega\in\N$ and real $\mathfrak t\ge0$ with $11e^{\mathfrak t}<16$, $\sum_{x\in\mathcal P}\mathsf F_{\omega}(x)e^{\mathfrak t j(x)}\le \mathsf M_{45}(\mathfrak t)^{\omega+1}<\infty$.
\end{enumerate}
\end{lemma}
\begin{proof}
Parts (1) and (2) are independence (Lemma~\ref{lem_rn_hold_mass}(1)): $\mathsf W_N=\mathsf W_u+\mathsf h_{u+1}+\cdots+\mathsf h_N$, with $\mathsf h_{u+1},\ldots,\mathsf h_N$ independent of $\mathsf h_1,\ldots,\mathsf h_u$. Part (3) is the exponential Markov inequality: the probability is at most $e^{-\mathsf m/160}\mathsf M_{45}(1/16)^N$; apply Lemma~\ref{lem_rn_mgf_bound}(3) and $5/4<1+\frac12+\frac18\le e^{1/2}$. In (4) the sum is $\E e^{\mathfrak t j(\mathsf W_{N_{\omega}})}$; since $N_{\omega}\le \omega+1$ and $\mathfrak t\ge0$, $\mathfrak t j(\mathsf W_{N_{\omega}})\le \mathfrak t\sum_{i\le \omega+1}j(\mathsf h_i)$, so (1) and Lemma~\ref{lem_rn_mgf_bound}(1) apply.
\end{proof}

\subsection{First-passage overshoot}
The first passage over a height does not overshoot it by much.
\begin{lemma}[First-passage overshoot tail]\label{lem_rn_overshoot_tail}
\label{def_rn_occupation}\label{lem_rn_occupation_value}\label{def_rn_green}\label{lem_rn_green_formula}\label{lem_rn_terminal_split}
For integers $\omega\ge64$ and $\mathsf k\ge1$,
\[
\sum_{x:\ l(x)\ge \omega+\mathsf k}\mathsf F_{\omega}(x)
 <9\left(\frac{25}{27}\right)^{\mathsf k}.
\]
\end{lemma}
\begin{proof}
Put $\mathsf W_0=(0,0)$ and, for $m\in\Z$, let $\mathsf u(m)=\sum_{N\ge0}\Prob(l(\mathsf W_N)=m)$ be the expected number of $N\ge0$ with $l(\mathsf W_N)=m$. By Lemma~\ref{lem_rn_hold_mass}(4), the heights $l(\mathsf W_N)$, $N\ge1$, are the $\deg_{2i}$ at the closing indices $i$. Since $c_{k+1}$ is independent of $\deg_{2k}$,
\[
\mathsf u(m)=\mathbf 1[m=0]+\sum_{k\ge0}\bigl(\mathfrak q(4)\mathsf R(k,m-4)
+\mathfrak q(5)\mathsf R(k,m-5)\bigr).
\]
By Lemma~\ref{lem_rn_raw_mass_formula}(2),(3), $\sum_{k\ge0}\mathsf R(k,l)$ is $1$ at $l=0$, is $1/4$ for $l\ge2$, and vanishes otherwise. With $\mathfrak q(4)=3/16$ and $\mathfrak q(5)=1/8$, for $m\in\N$,
\[
\mathsf u(m)=\mathbf 1[m=0]+\tfrac3{16}\mathbf 1[m=4]+\tfrac18\mathbf 1[m=5]
+\tfrac3{64}\mathbf 1[m\ge6]+\tfrac1{32}\mathbf 1[m\ge7],
\]
so $\mathsf u(m)\le\frac5{64}+\mathbf 1[m=0]+\frac3{16}\mathbf 1[m=4]+\frac18\mathbf 1[m=5]$.

The left side of the claim is $\Prob(l(\mathsf W_{N_{\omega}})\ge \omega+\mathsf k)$. On this event, $N=N_{\omega}-1$ is the unique $N\ge0$ with $l(\mathsf W_N)\le \omega$ and $l(\mathsf h_{N+1})\ge \omega+\mathsf k-l(\mathsf W_N)$; conversely, any such $N$ equals $N_{\omega}-1$. Since $\mathsf h_{N+1}$ is independent of $\mathsf W_N$, with $y=27/25$,
\[
\Prob(l(\mathsf W_{N_{\omega}})\ge \omega+\mathsf k)
=\sum_{m=0}^{\omega}\mathsf u(m)\Prob(l(\mathsf h_1)\ge \omega+\mathsf k-m)
\le\mathsf V(y)y^{-\mathsf k}\sum_{m=0}^{\omega}\mathsf u(m)y^{m-\omega},
\]
and
\[
\sum_{m=0}^{\omega}\mathsf u(m)y^{m-\omega}
\le\frac5{64}\sum_{i\ge0}y^{-i}
+y^{-\omega}\left(1+\frac3{16}y^4+\frac18y^5\right)
\le\frac{135}{128}+\frac9{128}=\frac98.
\]
The last step uses the exact rational comparison $(25/27)^{64}\cdot224805889/156250000<9/128$ (the left side is $0.0104\ldots$), where $224805889/156250000=1+\frac3{16}y^4+\frac18y^5$. Lemma~\ref{lem_rn_mgf_bound}(5) gives $\mathsf V(y)<8$.
\end{proof}

\subsection{The horizontal first-passage law}
The horizontal first-passage law is a mixture of two binomial rows (Lemma~\ref{lem_rn_cross_law}), whose tails give the horizontal tail of the first passage (Lemma~\ref{lem_rn_hor_tail}). We first bound binomial rows.
\begin{lemma}[Binomial bounds]\label{lem_rn_binom_row}
\label{lem_rn_binom_central}\label{lem_rn_hoeffding}
For $N\in\N$ and $k\in\Z$, $(\binom Nk2^{-N})^2\le2/(3N+2)$; in particular $\mathsf R(k,l)\le(2(3l-1))^{-1/2}$ for all $k\in\N$ and integers $l\ge1$. For $N\ge1$ and real $u\ge0$,
\[
\sum_{|k-N/2|\ge u}\binom Nk2^{-N}\le2e^{-2u^2/N}.
\]
\end{lemma}
\begin{proof}
We have $(3m+1)\bigl(\binom{2m}m4^{-m}\bigr)^2\le1$ by induction on $m$: it holds at $m=0$, and $\binom{2m+2}{m+1}4^{-m-1}=\binom{2m}m4^{-m}(2m+1)/(2m+2)$ with $(3m+4)(2m+1)^2=12m^3+28m^2+19m+4\le(3m+1)(2m+2)^2$. The largest coefficient of row $N$ is the middle one. For $N=2m$ this gives the claim; for $N=2m+1$, $\binom{2m+1}m2^{-N}=\binom{2m+2}{m+1}4^{-m-1}$, whose square is at most $1/(3m+4)=2/(3N+5)$. By Lemma~\ref{lem_rn_raw_mass_formula}(2), $\mathsf R(k,l)$ is $0$ or $\frac12\binom{l-1}{2k-1}2^{-(l-1)}\le\frac12(2/(3l-1))^{1/2}$.

The last bound is Hoeffding's inequality \cite[Theorem~2]{Hoeffding} for a sum of $N$ independent fair Bernoulli variables, applied to each of the two tails.
\end{proof}

\begin{definition}[Binomial masses]\label{def_rn_cross_p}\label{def_rn_cross_e}
For $l\in\N$ and $i\in\Z$ put
\[
\mathsf p_l(i)=\binom{l+1}{2i+1}2^{-l},\qquad
\mathsf p^{\mathrm{cl}}_l(i)=\frac18\binom{l-1}{2i-1}2^{-l}\quad(l,i\ge1),
\]
and $\mathsf p^{\mathrm{cl}}_l(i)=0$ otherwise.
\end{definition}

By Lemma~\ref{lem_rn_raw_mass_formula}, $\mathsf p_l(i)$ is the probability that $\deg_{2i}\le l<\deg_{2i+2}$, and for $l\ge2$, $\mathsf p^{\mathrm{cl}}_l(i)=\mathfrak q(5)\mathsf R(i,l)$ is the probability that $\deg_{2i}=l$ and $c_{i+1}=5$. Odd-index sums of binomial rows give $\sum_i\mathsf p_l(i)=1$ and, for $l\ge2$, $\sum_i\mathsf p^{\mathrm{cl}}_l(i)=1/32$.

\begin{lemma}[Exact horizontal first-passage law]\label{lem_rn_cross_law}
Let $\omega\ge6$ and $r\ge1$ be integers, and $l=\omega-4$. Then
\[
\sum_{x:\ j(x)=r}\mathsf F_{\omega}(x)=\mathsf p^{\mathrm{cl}}_l(r-1)
+\sum_{k=0}^{r-2}\bigl(\mathsf p_l(k)-\mathsf p^{\mathrm{cl}}_l(k)\bigr)\nu_{45}(r-1-k).
\]
\end{lemma}
\begin{proof}
By Lemma~\ref{lem_rn_fp_mass}(2), the left side is $\Prob(i_1=r)$, where $i_1=j(\mathsf W_{N_{\omega}})$. Let $i_0$ be the largest $i\ge0$ with $\deg_{2i}\le l$; then $i_0<i_1$. Closing indices $i\le i_0$ have $\deg_{2i}\le l\le \omega$. If $c_{i_0+1}=5$ and $\deg_{2i_0}=l$, then $\deg_{2i_0+2}=\omega+1$ and $i_1=i_0+1$. Otherwise a closing letter at $i_0+1$ gives $\deg_{2i_0+2}\le \omega$, while every closing index $i\ge i_0+2$ has $\deg_{2i}\ge \deg_{2i_0+2}+4>\omega$; so $i_1$ is the first closing index after $i_0+1$. Therefore $\{i_1=r\}$ is the disjoint union of $\{\deg_{2r-2}=l,\ c_r=5\}$, of probability $\mathsf p^{\mathrm{cl}}_l(r-1)$ (zero for $r=1$, since $l\ne0$), and, for $0\le k\le r-2$, of the events
\[
\bigl(\{\deg_{2k}\le l<\deg_{2k+2}\}\setminus\{\deg_{2k}=l,\ c_{k+1}=5\}\bigr)
\ \cap\ \{c_{k+2},\ldots,c_{r-1}\text{ not closing},\ c_r\text{ closing}\}.
\]
The two parts are independent, with probabilities $\mathsf p_l(k)-\mathsf p^{\mathrm{cl}}_l(k)$ and $\nu_{45}(r-1-k)$.
\end{proof}

\begin{lemma}[Horizontal tail of the first passage]\label{lem_rn_hor_tail}\label{lem_rn_hor_tail_sharp}
For $\omega\in\N$ and real $u\ge2$,
\[
\sum_{x:\ |j(x)-\omega/4|\ge u}\mathsf F_{\omega}(x)
\le\begin{cases}
4e^{-u/256}&\text{if }\omega\le5,\\[2pt]
4\exp\Bigl(-\dfrac{u^2}{2(\omega-4)}\Bigr)+2e^{-u/256}&\text{if }\omega\ge6.
\end{cases}
\]
\end{lemma}
\begin{proof}
\emph{Case 1.} Suppose $\omega\le5$. A nonzero term has $j(x)\ge1$, so $j(x)-\omega/4\ge-\frac14>-u$; hence $j(x)-\omega/4\ge u$ and $j(x)\ge u$. Markov's inequality, Lemma~\ref{lem_rn_fp_mgf}(4) with exponent $1/16$ and Lemma~\ref{lem_rn_mgf_bound}(3) bound the left side by $(5/4)^{\omega+1}e^{-u/16}\le(5/4)^6e^{-u/16}\le4e^{-u/256}$, as $(5/4)^6=15625/4096$.

\emph{Case 2.} Suppose $\omega\ge6$. Put $l=\omega-4\ge2$; then $r-\omega/4=(r-1)-l/4$ for $r=j(x)$. Let $\mathcal J=\{i\ge0:|i-l/4|\ge u/2\}$. By Pascal's rule $\mathsf p_l(i)=(\binom l{2i}+\binom l{2i+1})2^{-l}\ge\mathsf p^{\mathrm{cl}}_l(i)$. For $i\in\mathcal J$ and $i'\in\{2i,2i+1\}$ we have $|i'-l/2|\ge2|i-l/4|-1\ge u-1\ge u/2$, so Lemma~\ref{lem_rn_hoeffding} gives $\sum_{i\in\mathcal J}\mathsf p_l(i)\le2e^{-u^2/(2l)}$. Sum Lemma~\ref{lem_rn_cross_law} over the $r$ with $|(r-1)-l/4|\ge u$. The $\mathsf p^{\mathrm{cl}}_l$-part is at most $\sum_{i\in\mathcal J}\mathsf p_l(i)$. In the remaining part, with $k=r-1-i\ge1$, $|i+k-l/4|\ge u$ forces $i\in\mathcal J$ or $k\ge u/2$, so it is at most
\[
\sum_{i\in\mathcal J}\mathsf p_l(i)+\sum_{k\ge u/2}\nu_{45}(k)
\le2e^{-u^2/(2l)}+\left(\frac{11}{16}\right)^{u/2-1}
\le2e^{-u^2/(2l)}+2e^{-u/256},
\]
using $\log(16/11)\ge5/16$. The total is at most $4e^{-u^2/(2l)}+2e^{-u/256}$.
\end{proof}

\section{The character sum and the weighted maxima}\label{sec:fb-charsum}
This section bounds $|\widehat\mu_n(\xi)|$ by the expectation $\sum_y\eta(y)\mathsf Q(y)$ of the expected penalty $\mathsf Q$ (Proposition~\ref{lem_ch_front_end}, used in Theorem~\ref{lem_ch_primitive_decay}), following \cite[\S\S7.1, 7.3]{Tao}, but with cancellation at every raw letter up to $16$ (Lemma~\ref{lem_ch_white_cancel} and the paid rewards of Definition~\ref{def_ch_paid_reward}). It then introduces the weighted maxima $\mathsf Q_m$, whose descent step $\mathsf Q_m\le\mathsf Q_{m-1}$ is proved in Sections~\ref{sec:fb-trace}--\ref{sec:fb-conclusion}.

The constants $z=\frac{133}{3125}$ and $\kappa=\frac{3187}{20000}$ are those of Definition~\ref{def_eps_star}; $\kappa z=\frac{423871}{62500000}$. Every series below is indexed by a countable set and has nonnegative terms or converges absolutely, so it may be rearranged and regrouped freely. For $p\in\mathcal P$ and $k\in\Z$ write $p-(0,k)=(j(p),l(p)-k)$.

\subsection{Pairing}\label{sec:fb-characters}
Grouping the letters in pairs, as in \cite[\S7.1]{Tao}, bounds $|\widehat\mu_n(\xi)|$ by an average of products of the following factors, one for each raw letter $\mathbf c_i$ at its point $(i,\mathbf c_1+\cdots+\mathbf c_i)$. For an integer $t\ge1$ and real $\theta$, and for $p\in\mathcal P$ and an integer $c$, put
\begin{equation}\label{eq:fbc-pair-factor}
\Phi_t(\theta)=\frac1t\Bigl|\sum_{a=0}^{t-1}e^{2\pi\mathrm i(2^a-1)\theta}\Bigr|,\qquad
\varphi_c(p)=\Phi_{c-1}\bigl(\vartheta(p)\bigr)\quad(c\ge2),
\end{equation}
and $\varphi_c(p)=1$ for $c\le1$. By the triangle inequality, $0\le\varphi_c(p)\le1$.

\begin{lemma}[Pairing]\label{lem_ch_front_pascal}\label{lem_fx_character_sum}\label{lem_fx_offset_law}\label{lem_ch_fp_formula}
\begin{equation}\label{eq:fbc-pascal}
|\widehat\mu_n(\xi)|\le\sum_{\mathbf c\in\Z^J}\ \prod_{i=1}^J
 \mathfrak q(\mathbf c_i)\,\varphi_{\mathbf c_i}\bigl(i,\,\mathbf c_1+\cdots+\mathbf c_i\bigr).
\end{equation}
\end{lemma}
\begin{proof}
Let $\mathbf e(y)=e^{-2\pi\mathrm i\xi y/3^n}$ for $y\in G_n$, evaluated at elements of $\Z[1/2]$ after reduction (Section~\ref{sec:words}). Then $\widehat\mu_n(\xi)=\E\mathbf e(\off(W_{\le n}))$ is the sum of \cite[(7.2)]{Tao} for the character $\mathbf e$, since the expression in \cite[(1.29)]{Tao} is $\off(W_{\le n})$ letter for letter. Tao's pair sums $a_{2i-1}+a_{2i}$ are the raw letters, with law $\mathfrak q$ (Definition~\ref{def_rn_pascal}), and given $a_{2i-1}+a_{2i}=c$ the letter $a_{2i}$ is uniform on $\{1,\ldots,c-1\}$. So, with $p_i=(i,\mathbf c_1+\cdots+\mathbf c_i)$ and $x_i=3^{2(i-1)}2^{-l(p_i)}$, \cite[(7.4)--(7.5)]{Tao} read
\[
|\widehat\mu_n(\xi)|\le\sum_{\mathbf c\in\Z^J}\ \prod_{i=1}^J\mathfrak q(\mathbf c_i)\,
|f(x_i,\mathbf c_i)|,\qquad f(x,c)=\frac1{c-1}\sum_{k=1}^{c-1}\mathbf e\bigl((2^k+3)x\bigr),
\]
where the terms with some $\mathbf c_i\le1$ vanish. Since $2^k+3=5+2(2^{k-1}-1)$ and $\mathbf e(2x_i)=e^{-2\pi\mathrm i\vartheta(p_i)}$ (Definition~\ref{def_bk_points}), we have $\mathbf e((2^k+3)x_i)=\mathbf e(5x_i)\,e^{-2\pi\mathrm i(2^{k-1}-1)\vartheta(p_i)}$. The sum over $k$ of the last factors is the complex conjugate of the sum in \eqref{eq:fbc-pair-factor} with $t=\mathbf c_i-1$ and $a=k-1$, so $|f(x_i,\mathbf c_i)|=\varphi_{\mathbf c_i}(p_i)$.
\end{proof}

\subsection{Cancellation at white points}
At a white point the factors $\varphi_3$, $\varphi_4$, $\varphi_5$ are bounded away from $1$.

\begin{lemma}[White cancellation]\label{lem_ch_white_cancel}
\label{lem_ch_white_cancel_four}\label{lem_ch_white_cancel_five}\label{lem_ch_raw3_numeric}\label{lem_ch_fiber4_numeric}\label{lem_ch_fiber5_numeric}\label{def_ch_v0}\label{def_ch_u0}\label{lem_ch_v0_lower}
If $p\in\mathcal P$ is white, then
\[
\varphi_3(p)<e^{-\kappa z},\qquad
\varphi_4(p)<e^{-z},\qquad\varphi_5(p)<e^{-z}.
\]
\end{lemma}
\begin{proof}
Put $x=\pi|\vartheta(p)|\in(\pi\varepsilon,\frac\pi2]$, $\mathfrak a=e^{2\mathrm ix}$ and $x_\circ=3.1415\,\varepsilon=\frac{232703471}{2\cdot10^9}$. Replacing $\vartheta(p)$ by $-\vartheta(p)$ conjugates the sum in \eqref{eq:fbc-pair-factor}, so $\varphi_c(p)=\frac1{c-1}\bigl|\sum_{a=0}^{c-2}\mathfrak a^{2^a-1}\bigr|$. Since $\pi>3.1415$,
\[
0<x_\circ<\pi\varepsilon<x\le\frac\pi2.
\]
We use the Taylor bounds $\sin y\ge y-y^3/6$ for $y\ge0$, $\cos y\le1-y^2/2+y^4/24$, and $e^{-y}\ge1-y+y^2/2-y^3/6$ for $y\ge0$. The exponents $2^a-1$ in \eqref{eq:fbc-pair-factor} are $0,1,3,7$ for $a=0,1,2,3$.

\emph{The raw letter $3$.} As in \cite[Lemma~7.2]{Tao}, $\varphi_3(p)=\frac12|1+\mathfrak a|=\cos x$. As $\cos$ decreases on $[0,\pi]$, $\cos x<\cos x_\circ\le 1-x_\circ^2/2+x_\circ^4/24$. The exact rational comparison
\[
1-\frac{x_\circ^2}2+\frac{x_\circ^4}{24}
 <1-\kappa z+\frac{(\kappa z)^2}2-\frac{(\kappa z)^3}6\le e^{-\kappa z}
\]
(decimal values $0.9932387\ldots$ and $0.9932410\ldots$) proves the first bound.

\emph{The raw letter $4$.} Here $\varphi_4(p)=\frac13|1+\mathfrak a+\mathfrak a^3|$, and since $|\mathfrak a|=1$,
\[
|1+\mathfrak a+\mathfrak a^3|^2=3+2\cos2x+2\cos4x+2\cos6x=9-4\mathfrak h(\mathfrak u),
\qquad \mathfrak h(\mathfrak u)=14\mathfrak u-28\mathfrak u^2+16\mathfrak u^3,
\]
by the multiple-angle formulas in $\mathfrak u=\sin^2x$. As $\sin$ increases on $[0,\frac\pi2]$, $\sin x>\sin x_\circ\ge x_\circ-x_\circ^3/6>0$, so $\mathfrak u>\mathfrak u_\circ=(x_\circ-x_\circ^3/6)^2$. If $\mathfrak u\le\frac14$, then $\mathfrak h$ is nondecreasing on $[0,\frac14]$ (as $\mathfrak h'(y)\ge14-56y$), so $\mathfrak h(\mathfrak u)\ge \mathfrak h(\mathfrak u_\circ)$. If $\mathfrak u>\frac14$, then $\mathfrak h(\mathfrak u)-\frac74\mathfrak u=16\mathfrak u(\mathfrak u-\frac78)^2\ge0$ gives $\mathfrak h(\mathfrak u)>\frac7{16}$. Exact rational arithmetic gives $\mathfrak u_\circ<\frac14$, $\frac{18362}{100000}<\mathfrak h(\mathfrak u_\circ)<\frac7{16}$ and
\[
9-4\cdot\frac{18362}{100000}<9\Bigl(1-2z+2z^2-\frac43z^3\Bigr)\le9e^{-2z}
\]
(decimal values $8.26552$ and $8.26559\ldots$; the last step is the Taylor bound at $y=2z$). In both cases $\mathfrak h(\mathfrak u)>\frac{18362}{100000}$, hence $9\varphi_4(p)^2=9-4\mathfrak h(\mathfrak u)<9e^{-2z}$.

\emph{The raw letter $5$.} By the triangle inequality and $|1+e^{2\mathrm iy}|=2|\cos y|$,
\[
\varphi_5(p)=\tfrac14|1+\mathfrak a+\mathfrak a^3+\mathfrak a^7|\le\tfrac14\bigl(|1+\mathfrak a|+|1+\mathfrak a^4|\bigr)
=\tfrac12\bigl(|\cos x|+|\cos4x|\bigr).
\]
If $x\le\frac\pi8$, then $4x_\circ<4x\le\frac\pi2$, so $0\le\cos4x<\cos4x_\circ$, and $\varphi_5(p)< 1-(4x_\circ)^2/4+(4x_\circ)^4/48$, which is less than $0.947$. If $\frac\pi8<x<\frac\pi6$, then $|\cos4x|<\frac12$ and $\varphi_5(p)<\frac34$. If $x\ge\frac\pi6$, then $0\le\cos x\le\frac{\sqrt3}2<\frac{87}{100}$ and $\varphi_5(p)<\frac{187}{200}$. All three bounds are below $1-z=\frac{2992}{3125}\le e^{-z}$.
\end{proof}

\subsection{Packets}
A raw letter $c\ge5$ need not sit at a white point to cancel: a block of consecutive terms of the sum defining $\varphi_c(p)$ is the sum defining $\varphi_4$ or $\varphi_5$ at a point below $p$, and cancels if that point is white or if its angle is near an odd dyadic fraction.

\begin{lemma}[Disjoint packets]\label{lem_ch_packet_bound}\label{lem_ch_angle_shift}
Let $c\ge2$ be an integer, $\theta$ real, and let $S$ be a finite set of pairs $(k,t)\in\N\times\Z_{\ge1}$ with $k+t\le c-1$ whose \emph{packets} $\{k,k+1,\ldots,k+t-1\}$ are pairwise disjoint. Then
\[
(c-1)\,\Phi_{c-1}(\theta)\le(c-1)-\sum_{(k,t)\in S}t+\sum_{(k,t)\in S}t\,\Phi_t(2^k\theta).
\]
In particular $(c-1)\,\varphi_c(p)\le(c-1)-\sum_{(k,t)\in S}t+\sum_{(k,t)\in S}t\,\varphi_{t+1}(p-(0,k))$ for $p\in\mathcal P$.
\end{lemma}
\begin{proof}
Split the sum $(c-1)\Phi_{c-1}(\theta)=|\sum_{a=0}^{c-2}e^{2\pi\mathrm i(2^a-1)\theta}|$ into the packets of $S$ and the remaining $c-1-\sum_St$ terms, each of modulus $1$, and apply the triangle inequality. For $(k,t)\in S$, $2^{k+a}-1=(2^k-1)+2^k(2^a-1)$, so the packet has modulus $t\Phi_t(2^k\theta)$. For the second claim take $\theta=\vartheta(p)$: $\vartheta(p-(0,k))-2^k\vartheta(p)\in\Z$, since $\operatorname{res}(p-(0,k))=2^k\operatorname{res}(p)$ (Lemma~\ref{lem_bk_se_bound}), and $\Phi_t$ has period $1$.
\end{proof}

The angles of exit points are odd dyadic fractions up to an error at most $1/3$ (Lemma~\ref{lem_bk_exit_strip}(b)). At such angles $\Phi_t$ is bounded away from $1$.

\begin{definition}[Packet envelope table]\label{def_ch_packet_table}
Let $T_U$ be the set of the $21$ pairs $(s,t)$ for which the following table has an entry $U_{s,t}$; each entry is an exact terminating decimal.
\[
\begin{array}{c|llllll}
 s\backslash t&2&3&4&5&6&7\\\hline
1&0.5&0.590&0.504&&&\\
2&0.867&0.579&0.626&&&\\
3&0.96593&0.800&0.535&&&\\
4&0.992&0.94741&0.775&&&\\
5&0.99786&0.98672&0.93963&&&\\
6&0.999465&0.996672&0.984682&0.939&&\\
7&&&&&0.940&\\
8&&&&&&0.943
\end{array}
\]
\end{definition}

\begin{lemma}[Packet envelopes]\label{lem_ch_odd_packets}\label{lem:odd-packets}
For every $(s,t)\in T_U$, every odd integer $m$ and every real $\beta$ with $|\beta|\le\frac13$, $\Phi_t\bigl((m+\beta)/2^s\bigr)\le U_{s,t}$.
\end{lemma}
\begin{proof}
Expanding the square,
\[
t^2\Phi_t(\theta)^2=g_t(\theta):=t+2\sum_{0\le i<j\le t-1}\cos\bigl(2\pi(2^j-2^i)\theta\bigr).
\]
For $(s,t)=(1,2)$, $\Phi_2(\theta)=|\cos(\pi\theta)|$ and $\theta=(m+\beta)/2$ lies within $\frac16$ of an odd multiple of $\frac12$, so $\Phi_2(\theta)\le\cos\frac\pi3=\frac12$. For the other $20$ pairs we show $g_t<t^2U_{s,t}^2$ on the set of $\theta$ in question by a finite computation in exact integer arithmetic. The function $g_t$ is even, $1$-periodic, and Lipschitz with constant $L_t=\frac{88}7\sum_{i<j<t}(2^j-2^i)$, as $\pi<\frac{22}7$. Reducing $m$ modulo $2^s$ and replacing $\theta$ by $-\theta$ if necessary, $\theta$ lies in a cell $[(m'-\frac13)/2^s,(m'+\frac13)/2^s]$ with $m'$ odd and $1\le m'\le2^{s-1}$. All points used below are multiples of $1/(3\cdot2^{s+20})$. At such a point the turn $\phi=(2^j-2^i)\theta$ of each cosine is reduced to $\alpha=|\phi-\floor{\phi+\frac12}|\in[0,\frac12]$; if $\alpha\le\frac14$, $\cos(2\pi\phi)$ is at most the Taylor polynomial of degree $14$ of $\cos$ at $2\pi_0\alpha$, $\pi_0=3.141592654$, plus $10^{-9}$, and if $\alpha>\frac14$, $\cos(2\pi\phi)=-\cos(2\pi(\frac12-\alpha))$ is bounded in the same way; here $10^{-9}$ exceeds $2(8/5)^{16}/16!+\frac12|\pi-\pi_0|$, a bound for the Lagrange remainder of Taylor's formula plus the error from $\pi_0$, since $2\pi_0\alpha\le8/5$ and $|\pi-\pi_0|<5\cdot10^{-10}$. These upper bounds, rounded up to multiples of $2^{-64}$, give an upper bound for $g_t$ at the point. A segment $[\theta_0,\theta_1]$ is accepted if the larger of the bounds at its ends plus $L_t(\theta_1-\theta_0)/2$ is less than $t^2U_{s,t}^2$, which bounds $g_t$ on the segment; otherwise it is split at $\floor{(N_0+N_1)/2}/Q$, where $\theta_i=N_i/Q$ and $Q=3\cdot2^{s+20}$, and each part is treated in the same way. Starting from the cells and splitting at most $20$ times, every segment is accepted, for each of the $20$ pairs; at most $831$ segments are tested per pair.
\end{proof}

\subsection{Paid rewards and the penalty}
The descent step needs the cancellation of every raw letter, not only of the raw letters $3$, $4$, $5$ at white points. The paid reward $R_c(p)$ below records it: $e^{-zR_c(p)}$ bounds $\varphi_c(p)$, with the bounds of Lemmas~\ref{lem_ch_white_cancel} and~\ref{lem_ch_packet_bound} as a floor and the actual value of $\varphi_c(p)$, capped at $2^{-16}$, for $3\le c\le16$.

\begin{definition}[Paid rewards]\label{def_ch_paid_reward}\label{def:paid-reward}\label{def_ch_packets}\label{def_ch_packet_coverage}\label{def_ch_old_reward}\label{def_ch_residual_reward}
Let $c$ be an integer and $p\in\mathcal P$. A pair $(k,t)\in\N\times\{3,4\}$ with $k+t\le c-1$ is \emph{admissible} if $p-(0,k)$ is white, and the \emph{coverage} $M_c(p)$ is the largest value of $\sum_{(k,t)\in S}t$ over the sets $S$ of admissible pairs with pairwise disjoint packets (with $M_c(p)=0$ for $S=\emptyset$). The \emph{baseline reward} is
\[
R^{\mathrm{old}}_c(p)=\begin{cases}
\kappa\,\mathbf 1[p\text{ white}],& c=3,\\
\mathbf 1[p\text{ white}],& c=4,\\
\mathbf 1[p\text{ white}]+\frac{18351}{25000}\,\mathbf 1[p\text{ not white},\ p-(0,1)\text{ white}],& c=5,\\
\frac{M_c(p)}{c-1}\bigl(1-\frac z2\bigr),& 6\le c\le16,\\
0&\text{otherwise}.
\end{cases}
\]
The \emph{paid reward} is $R_c(p)=\max\bigl\{R^{\mathrm{old}}_c(p),-z^{-1}\log\max(\varphi_c(p),2^{-16})\bigr\}$ if $3\le c\le16$ and $j(p)\le J$, and $R_c(p)=R^{\mathrm{old}}_c(p)$ otherwise. The \emph{residual reward} is $R^{\mathrm{res}}_c(p)=R_c(p)-\mathbf 1[c\in\{4,5\}]\,\mathbf 1[p\text{ white}]$.
\end{definition}
Here $\frac{18351}{25000}=\frac34(1-\frac z2)$.

\begin{lemma}[Paid rewards]\label{lem_ch_paid_reward_bound}\label{lem_ch_reward_beyond}\label{lem_ch_paid_reward_ge_old}\label{lem_ch_paid_reward_nonneg}\label{lem_ch_residual_nonneg}\label{lem_ch_old_reward_bound}\label{lem_ch_paid_reward_cap}
Let $c$ be an integer and $p\in\mathcal P$.
\begin{enumerate}
\item $R_c(p)\ge R^{\mathrm{old}}_c(p)\ge0$ and $R^{\mathrm{res}}_c(p)\ge0$; if $j(p)>J$, then $R_c(p)=0$.
\item $\varphi_c(p)\le e^{-zR^{\mathrm{old}}_c(p)}$ and $\varphi_c(p)\le e^{-zR_c(p)}$.
\item If $3\le c\le16$ and $j(p)\le J$, then $e^{-zR_c(p)}\le\max(\varphi_c(p),2^{-16})$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) The first inequality holds by definition, and each case of $R^{\mathrm{old}}_c$ is nonnegative. If $c\in\{4,5\}$ and $p$ is white, then $R^{\mathrm{old}}_c(p)=1$, so $R^{\mathrm{res}}_c(p)\ge0$; otherwise $R^{\mathrm{res}}_c(p)=R_c(p)$. If $j(p)>J$, no point $p-(0,k)$ is white, so $M_c(p)=0$ and $R_c(p)=R^{\mathrm{old}}_c(p)=0$.

(2) The second bound follows from the first, since also $\varphi_c(p)\le\max(\varphi_c(p),2^{-16})$ and $y\mapsto e^{-zy}$ decreases. For the first we may assume $R^{\mathrm{old}}_c(p)>0$, as $\varphi_c\le1$. If $c\in\{3,4,5\}$ and $p$ is white, apply Lemma~\ref{lem_ch_white_cancel}. If $c=5$, $p$ is not white and $p-(0,1)$ is white, Lemma~\ref{lem_ch_packet_bound} with $S=\{(1,3)\}$ and Lemma~\ref{lem_ch_white_cancel} give $\varphi_5(p)\le\frac14(1+3e^{-z})\le1-\frac34z(1-\frac z2)\le e^{-zR^{\mathrm{old}}_5(p)}$, using $e^{-z}\le1-z+z^2/2$ and $1-y\le e^{-y}$. If $6\le c\le16$, take $S$ attaining $M=M_c(p)$; as $t+1\in\{4,5\}$ for $(k,t)\in S$, Lemmas~\ref{lem_ch_packet_bound} and~\ref{lem_ch_white_cancel} give
\[
\varphi_c(p)\le1-\frac M{c-1}\bigl(1-e^{-z}\bigr)\le1-z\frac M{c-1}\Bigl(1-\frac z2\Bigr)\le e^{-zR^{\mathrm{old}}_c(p)}.
\]

(3) By definition $R_c(p)\ge-z^{-1}\log\max(\varphi_c(p),2^{-16})$.
\end{proof}

\begin{definition}[White factor and penalty]\label{def_ch_white_factor}\label{def_ch_penalty}
For $p\in\mathcal P$ the \emph{white factor} is $\mathsf w(p)=e^{-z}$ if $p$ is white, and $\mathsf w(p)=1$ otherwise. For a word of raw letters $\mathbf c=(\mathbf c_1,\ldots,\mathbf c_j)\in\Z^j$, the \emph{penalty} is
\[
\operatorname{Pen}(\mathbf c)=\prod_{i=1}^je^{-zR_{\mathbf c_i}(i,\,\mathbf c_1+\cdots+\mathbf c_i)}\in(0,1].
\]
\end{definition}

\subsection{Splitting the penalty into holds}
Splitting the raw letters into holds turns the penalty into a product along the hold walk: the white factors $\mathsf w$ at the hold points carry the reward $\mathbf 1[\text{white}]$ of the closing letters, and the internal factor carries the residual rewards of all letters of a hold (Lemma~\ref{lem_ch_raw_penalty}).

\begin{definition}[Internal factors]\label{def_ch_internal_weight}
For $x\in\N\times\Z$ and a hold $b=(\mathbf c_1,\ldots,\mathbf c_{|b|})$ (Definition~\ref{def_rn_hold_words}), the \emph{internal factor} is
\[
\mathsf I(x;b)=\prod_{i=1}^{|b|}e^{-zR^{\mathrm{res}}_{\mathbf c_i}(x+(i,\,\mathbf c_1+\cdots+\mathbf c_i))}\in(0,1].
\]
\end{definition}

\begin{lemma}[Penalty along holds]\label{lem_ch_raw_penalty}\label{lem_ch_block_reward}\label{lem_ch_internal_range}\label{lem_ch_factor_penalty}
Let $K\ge J$, let $\mathbf b\in\mathfrak B^K$, and let $\mathbf c$ be the first $J$ raw letters of its raw word. Then
\[
\operatorname{Pen}(\mathbf c)=\prod_{k=1}^K\mathsf w\bigl(\operatorname{pt}_k(\mathbf b)\bigr)
\prod_{k=1}^K\mathsf I\bigl(\operatorname{pt}_{k-1}(\mathbf b);b^k\bigr).
\]
\end{lemma}
\begin{proof}
For a hold $b=(\mathbf c_1,\ldots,\mathbf c_r)$ and $x\in\N\times\Z$, the letters $\mathbf c_i$, $i<r$, are not closing, so $R^{\mathrm{res}}_{\mathbf c_i}=R_{\mathbf c_i}$, while the closing letter sits at $y=x+\operatorname{pt}(b)$, where $\mathsf w(y)e^{-zR^{\mathrm{res}}_{\mathbf c_r}(y)}=e^{-zR_{\mathbf c_r}(y)}$. Hence
\[
\mathsf w\bigl(x+\operatorname{pt}(b)\bigr)\,\mathsf I(x;b)=\prod_{i=1}^re^{-zR_{\mathbf c_i}(x+(i,\,\mathbf c_1+\cdots+\mathbf c_i))}.
\]
The raw letters $\mathbf c^k_1,\ldots,\mathbf c^k_{|b^k|}$ of $b^k$ occupy positions $j(\operatorname{pt}_{k-1}(\mathbf b))+1,\ldots,j(\operatorname{pt}_k(\mathbf b))$ of the raw word, and the sum of the raw letters of the raw word up to $\mathbf c^k_i$ is $l(\operatorname{pt}_{k-1}(\mathbf b))+\mathbf c^k_1+\cdots+\mathbf c^k_i$. Hence, with $x=\operatorname{pt}_{k-1}(\mathbf b)$, the right side of the claim is $\prod_ie^{-zR_{\mathbf c'_i}(i,\mathbf c'_1+\cdots+\mathbf c'_i)}$ over the entire raw word $\mathbf c'$, whose length is at least $K\ge J$. The raw letters beyond position $J$ have points of raw length greater than $J$, where the rewards vanish (Lemma~\ref{lem_ch_paid_reward_bound}(1)), so their factors are $1$.
\end{proof}

\subsection{Reduction to the expected penalty}
The character sum is bounded by the average penalty of the hold walk (Proposition~\ref{lem_ch_front_end}), the analogue of \cite[(7.34)]{Tao}. We truncate Tao's infinite product after $K$ holds, so that $\mathsf U_K$ below is a sum over finite lists of holds, with no infinite product of random factors.

\begin{definition}[The expected penalty]\label{def_ch_Qfinite}\label{def_ch_Q}
For $K\in\N$ and $p\in\mathcal P$ let
\[
\mathsf U_K(p)=\sum_{\mathbf b\in\mathfrak B^K}
 \mathfrak q(\mathbf b)
 \prod_{k=0}^K\mathsf w\bigl(p+\operatorname{pt}_k(\mathbf b)\bigr)
 \prod_{k=1}^K\mathsf I\bigl(p+\operatorname{pt}_{k-1}(\mathbf b);b^k\bigr),
\]
and call $\mathsf Q(p)=\mathsf U_J(p)$ the \emph{expected penalty} of a hold walk started at $p$, counting the white factor at $p$ itself.
\end{definition}

\begin{lemma}[Properties of the expected penalty]\label{lem_ch_Q_range}
\label{lem_ch_Qfinite_range}\label{lem_ch_Qfinite_step}
\label{lem_ch_Qfinite_beyond}\label{lem_ch_Qfinite_stable}
\label{lem_ch_Q_horizon}\label{lem_ch_Q_beyond}
\label{lem_ch_Q_recursion}\label{lem_ch_Q_recursion_le}
Let $p\in\mathcal P$.
\begin{enumerate}
\item $0\le\mathsf U_K(p)\le1$ for all $K$, and $\mathsf U_K(p)=\mathsf Q(p)$ whenever $j(p)+K\ge J$. If $j(p)>J$, then $\mathsf Q(p)=1$.
\item $\displaystyle\mathsf Q(p)=\mathsf w(p)\sum_{b\in\mathfrak B} \mathfrak q(b)\,\mathsf I(p;b)\,\mathsf Q\bigl(p+\operatorname{pt}(b)\bigr)$.
\item $\displaystyle\mathsf Q(p)\le\mathsf w(p)\sum_{y\in\mathcal P}\eta(y)\,\mathsf Q(p+y)$.
\end{enumerate}
\end{lemma}
\begin{proof}
Part (2) is the analogue of \cite[(7.35)]{Tao}, with internal factors and truncated sums. All factors in Definition~\ref{def_ch_Qfinite} lie in $(0,1]$ and the lists have total mass $1$ (Lemma~\ref{lem_rn_hold_mass}(5)), so $0\le\mathsf U_K\le1$. Writing a list in $\mathfrak B^{K+1}$ as $(b,\mathbf b')$ with $\operatorname{pt}_i(b,\mathbf b')=\operatorname{pt}(b) +\operatorname{pt}_{i-1}(\mathbf b')$ for $i\ge1$ gives the one-step identity
\begin{equation}\label{eq:fbc-step}
\mathsf U_{K+1}(p)=\mathsf w(p)\sum_{b\in\mathfrak B}\mathfrak q(b)\,
\mathsf I(p;b)\,\mathsf U_K\bigl(p+\operatorname{pt}(b)\bigr).
\end{equation}
Splitting off the last hold instead shows that $\mathsf U_{K+1}(p)=\mathsf U_K(p)$ when $j(p)+K\ge J$: the new factors $\mathsf w(p+\operatorname{pt}_{K+1}(\mathbf b))$ and $\mathsf I(p+\operatorname{pt}_K(\mathbf b);b^{K+1})$ are evaluated at points of raw length at least $j(p)+K+1>J$, which are not white and where the rewards vanish, so they equal $1$, and the last hold then sums to mass $1$. By induction, $\mathsf U_K(p)$ does not depend on $K$ once $j(p)+K\ge J$; as $K=J$ qualifies, the common value is $\mathsf Q(p)$. If $j(p)>J$, the same reasoning makes every factor equal to $1$, and $\mathsf Q(p)=1$. This proves (1). For (2), apply \eqref{eq:fbc-step} with $K=J$, noting $\mathsf U_{J+1}(p)=\mathsf Q(p)$ by (1). For (3), drop $\mathsf I\le1$ in (2) and group the holds by their point using \eqref{eq:fbc-eta}.
\end{proof}

\begin{proposition}[Character sum and expected penalty]\label{lem_ch_front_end}
\begin{equation}\label{eq:fbc-front}
|\widehat\mu_n(\xi)|\le\sum_{y\in\mathcal P}\eta(y)\,\mathsf Q(y).
\end{equation}
\end{proposition}
\begin{proof}
If $J=0$, then $\mathsf Q(y)=1$ for every $y\in\mathcal P$ (Lemma~\ref{lem_ch_Q_range}(1)), so the right side is $1$, while $|\widehat\mu_n(\xi)|\le\sum_x\mu_n(x)=1$.

Let $J\ge1$. By Lemma~\ref{lem_ch_paid_reward_bound}(2), $\varphi_c(p)\le e^{-zR_c(p)}$ for every integer $c$ and every $p\in\mathcal P$, so \eqref{eq:fbc-pascal} gives
\[
|\widehat\mu_n(\xi)|\le\sum_{\mathbf c\in\Z^J}\ \prod_{i=1}^J\mathfrak q(\mathbf c_i)\,
 \operatorname{Pen}(\mathbf c).
\]
By \eqref{eq:fbc-raw-law} with $m=K=J$, the mass $\prod_i\mathfrak q(\mathbf c_i)$ is the total mass of the lists $\mathbf b\in\mathfrak B^J$ whose raw word begins with $\mathbf c$. Summing over $\mathbf c$ first and applying Lemma~\ref{lem_ch_raw_penalty}, the right side becomes
\[
\sum_{\mathbf b\in\mathfrak B^J}\mathfrak q(\mathbf b)
 \prod_{k=1}^J\mathsf w\bigl(\operatorname{pt}_k(\mathbf b)\bigr)
 \prod_{k=1}^J\mathsf I\bigl(\operatorname{pt}_{k-1}(\mathbf b);b^k\bigr).
\]
Write $\mathbf b=(b^1,\mathbf b')$ and $y=\operatorname{pt}(b^1)$, so that $\operatorname{pt}_k(\mathbf b)=y+\operatorname{pt}_{k-1}(\mathbf b')$ for $k\ge1$. Summing over $\mathbf b'\in\mathfrak B^{J-1}$ turns the summand into $\mathfrak q(b^1)\,\mathsf I((0,0);b^1)\,\mathsf U_{J-1}(y)$, by Definition~\ref{def_ch_Qfinite}. Since $j(y)\ge1$, Lemma~\ref{lem_ch_Q_range}(1) gives $\mathsf U_{J-1}(y)=\mathsf Q(y)$. Finally drop $\mathsf I\le1$ and group the holds $b^1$ by their point, using \eqref{eq:fbc-eta}.
\end{proof}

\subsection{Weighted maxima near the horizon}
To show that $\mathsf Q(p)$ decays like a power of the distance to the horizon $j=J$, we follow \cite[(7.38)--(7.41)]{Tao} and track the largest weighted value $d_J^{A}\mathsf Q$ within distance $m$ of the horizon; a bound on it that does not grow with $m$ is the decay we need.

\begin{definition}[Weighted maxima]\label{def_ch_Qm}\label{def_ch_dist}
For $p\in\mathcal P$ let $d_J(p)=\max(J-j(p),1)$, the \emph{distance to the horizon} $j=J$. For an integer $m\ge1$, a \emph{boundary point} for $m$ is a $p\in\mathcal P$ with $j(p)+m=J$. For a real exponent $A\ge0$, suppressed from the notation, and an integer $m\ge0$, the \emph{weighted maxima} are
\[
\mathsf Q_m=\sup\bigl\{d_J(p)^{A}\,\mathsf Q(p):\ p\in\mathcal P,\
 j(p)\ge J-m\bigr\}.
\]
\end{definition}

\begin{lemma}[Basic properties of the weighted maxima]\label{lem_ch_Qm_bounded}
\label{lem_ch_Qm_nonempty}\label{lem_ch_Qm_set_bound}\label{lem_ch_Qm_le_pow}
\label{lem_ch_Qm_dominate}
Let $A\ge0$ and let $m\ge0$ be an integer.
\begin{enumerate}
\item $0\le\mathsf Q_m\le\max(m,1)^{A}$.
\item If $j(p)\ge J-m$, then $d_J(p)^{A}\,\mathsf Q(p)\le\mathsf Q_m$.
\end{enumerate}
\end{lemma}
\begin{proof}
As in \cite[(7.39)]{Tao}: if $j(p)\ge J-m$, then $1\le d_J(p)\le\max(m,1)$ and $0\le\mathsf Q(p)\le1$ (Lemma~\ref{lem_ch_Q_range}(1)), and the set in Definition~\ref{def_ch_Qm} contains the point $(J+1,0)$.
\end{proof}

\begin{lemma}[Boundary reduction]\label{lem_ch_boundary_suffices}
\label{lem_ch_boundary_step}
Let $A\ge0$ and let $m\ge1$ be an integer.
\begin{enumerate}
\item If $r\ge1$ and $j(p)+m=J+r$, then $\mathsf Q(p)\le\max(m-r,1)^{-A}\mathsf Q_{m-1}$.
\item If $\mathsf Q(p)\le m^{-A}\mathsf Q_{m-1}$ for every boundary point $p$ for $m$, then $\mathsf Q_m\le\mathsf Q_{m-1}$.
\end{enumerate}
\end{lemma}
\begin{proof}
As in \cite[\S7.4]{Tao} (the bound opening Case~1, and the reduction of (7.40) to (7.41)), by Lemma~\ref{lem_ch_Qm_bounded}(2): in (1), $j(p)\ge J-(m-1)$ and $d_J(p)=\max(m-r,1)$; in (2), a point with $j(p)\ge J-m$ either has $j(p)\ge J-(m-1)$ or is a boundary point for $m$, where $d_J(p)=m$.
\end{proof}

For the index $\iota$ take $A=A_\iota$. By Lemma~\ref{lem_ch_boundary_suffices}(2), the descent step $\mathsf Q_m\le\mathsf Q_{m-1}$ (Proposition~\ref{lem_mo_monotonicity}) reduces to the bound $\mathsf Q(p)\le m^{-A_\iota}\mathsf Q_{m-1}$ at every boundary point $p$ for $m$, which is white or black as $j(p)<J$. We prove it in three cases, with the Case-2 split $\mathsf s_\iota$ of Table~\ref{tab:fourier-params}: \emph{Case~1}, $p$ is white; \emph{Case~2}, $p$ is black with $\operatorname{gap}(p)\le\mathsf s_\iota m$; and \emph{Case~3}, $p$ is black with $\operatorname{gap}(p)>\mathsf s_\iota m$. Case~1 needs one hold (Section~\ref{sec:fb-cases}); Cases~2 and~3 follow the hold walk through the trace of Section~\ref{sec:fb-trace}, and are completed in Sections~\ref{sec:fb-cases} and~\ref{sec:fb-case3}.
\section{The trace}\label{sec:fb-trace}
This section proves the explicit form of \cite[Lemma~7.9]{Tao} used in Case~3 (Section~\ref{sec:fb-case3}): from any starting point, the average of the discounted reward $e^{-z\operatorname{Rw}}$ at the $(k+1)$st trace time is at most $(\frac{77}{100})^k$ (Lemma~\ref{lem_tr_lemma79}). It rests on the bound $\frac{77}{100}$ for one step of the entry kernel (Proposition~\ref{lem_tr_kernel_two}). At most gaps this bound comes from the reward collected at the first raw crossing of the top edge of a triangle, whose angle is an odd dyadic fraction (Lemma~\ref{lem:odd-dyadic-exit}); at six gaps it comes from finite trees of raw prefixes. The same crossing bounds give the bound $1-d_{\mathrm{pass}}$ for one passage at every gap, used in Case~2 (Lemma~\ref{lem_mo_case2}). The discount rate of the trace is the cancellation $z$ at a white point (Lemma~\ref{lem_ch_white_cancel}). All sums below have nonnegative terms and values in $[0,\infty]$ unless stated otherwise, and are rearranged freely.

\subsection{Paths and rewards}
A path follows the hold walk for a fixed number of holds. Its reward adds the paid raw rewards $R_c$ of Definition~\ref{def:paid-reward}, which can be positive at black as well as white points; each white closing point contributes at least $1$.

\begin{definition}[Paths and rewards]
\label{def_tr_list_weight}\label{def_tr_path}\label{def_tr_reward}\label{def_tr_count}
For a list $\mathbf b=(b^1,\ldots,b^L)\in\mathfrak B^L$, $L\in\N$, write $|\mathbf b|=L$, $\mathbf b_{[i,i']}=(b^i,\ldots,b^{i'})$, and $\mathbf w\mathbf w'$ for the concatenation of lists. The \emph{path} of $\mathbf b$ from $\bar o\in\mathcal P$ is $\mathsf y_u(\bar o,\mathbf b)=\bar o+\operatorname{pt}_{\min(u,L)}(\mathbf b)$, $u\in\N$. The \emph{reward} of a hold $b=(\mathbf c_1,\ldots,\mathbf c_{|b|})$ at a point $x$ is
\[
\operatorname{rw}(x,b)=\sum_{i=1}^{|b|}R_{\mathbf c_i}\bigl(x+(i,\mathbf c_1+\cdots+\mathbf c_i)\bigr),
\]
and the \emph{accumulated reward} is $\operatorname{Rw}(\bar o,\mathbf b;u)=\sum_{i=1}^{\min(u,L)}\operatorname{rw}(\mathsf y_{i-1}(\bar o,\mathbf b),b^i)$. The \emph{raw word} of $\mathbf b$ is the concatenation of its holds, of length $M=j(\operatorname{pt}_L(\mathbf b))$; $\sigma_i(\mathbf b)$, $0\le i\le M$, denotes the sum of its first $i$ raw letters.
\end{definition}

The raw letters of a hold other than its closing letter lie outside $\{4,5\}$, so Definitions~\ref{def_ch_white_factor} and~\ref{def_ch_internal_weight} give
\begin{equation}\label{eq:tr-wI}
\mathsf w(x+\operatorname{pt}(b))\,\mathsf I(x;b)=e^{-z\operatorname{rw}(x,b)}.
\end{equation}

\begin{lemma}[Elementary properties]\label{lem_tr_concat}
Let $\bar o\in\mathcal P$, $\mathbf w\in\mathfrak B^{L_1}$, $\mathbf w'\in\mathfrak B^{L_2}$ and $\mathbf b\in\mathfrak B^L$.
\begin{enumerate}
\item For $\Psi\ge0$ on $\mathfrak B^{L_1}\times\mathfrak B^{L_2}$,
\[
\sum_{\mathbf b\in\mathfrak B^{L_1+L_2}}\mathfrak q(\mathbf b)\Psi(\mathbf b_{[1,L_1]},\mathbf b_{[L_1+1,L_1+L_2]})=\sum_{\mathbf w,\mathbf w'}\mathfrak q(\mathbf w)\mathfrak q(\mathbf w')\Psi(\mathbf w,\mathbf w').
\]
\item $\mathsf y_u(\bar o,\mathbf w\mathbf w')=\mathsf y_u(\bar o,\mathbf w)$ for $u\le L_1$, $\mathsf y_{L_1+u}(\bar o,\mathbf w\mathbf w')=\mathsf y_u(\mathsf y_{L_1}(\bar o,\mathbf w),\mathbf w')$ and $\operatorname{Rw}(\bar o,\mathbf w\mathbf w';L_1+u)=\operatorname{Rw}(\bar o,\mathbf w;L_1)+\operatorname{Rw}(\mathsf y_{L_1}(\bar o,\mathbf w),\mathbf w';u)$ for $u\in\N$.
\item For $u\le u'$, with $\mathsf y_u=\mathsf y_u(\bar o,\mathbf b)$ and $k=\min(u',L)-\min(u,L)$, we have $j(\mathsf y_{u'})-j(\mathsf y_u)\ge k$, and $l(\mathsf y_{u'})-l(\mathsf y_u)\ge4k$ if $\mathfrak q(\mathbf b)\ne0$.
\item For $L'\in\N$, the masses of the lists in a prefix-disjoint set of lists of length at most $L'$ sum to at most $1$.
\item For $u\le L$, $\operatorname{Rw}(\bar o,\mathbf b;u)\ge\#\{1\le i\le u:\mathsf y_i(\bar o,\mathbf b)\text{ white}\}$, and $u\mapsto\operatorname{Rw}(\bar o,\mathbf b;u)$ is nondecreasing.
\item With $\mathbf c$ the raw word of $\mathbf b$ and $M$ its length, $\operatorname{Rw}(\bar o,\mathbf b;L)=\sum_{i=1}^MR_{\mathbf c_i}(\bar o+(i,\sigma_i(\mathbf b)))$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) Concatenation is a bijection $\mathfrak B^{L_1}\times\mathfrak B^{L_2}\to\mathfrak B^{L_1+L_2}$ and the mass is multiplicative. (2) follows from $\operatorname{pt}_{L_1+u}(\mathbf w\mathbf w')=\operatorname{pt}_{L_1}(\mathbf w)+\operatorname{pt}_u(\mathbf w')$. (3) Every hold point $(j,l)$ has $j\ge1$, and $l\ge4$ if the hold has positive mass (Lemma~\ref{lem_rn_hold_mass}(3)). (4) Extend every list $\mathbf w$ of the set by all lists of length $L'-|\mathbf w|$; by (1) the extensions of $\mathbf w$ carry mass $\mathfrak q(\mathbf w)$, and the extensions of distinct lists are disjoint subsets of $\mathfrak B^{L'}$, which has mass $1$ (Lemma~\ref{lem_rn_hold_mass}(5)). (5) Rewards are nonnegative, and the closing letter of the $i$th hold sits at $\mathsf y_i$ and has reward at least $1$ there if $\mathsf y_i$ is white (Definition~\ref{def:paid-reward}). (6) The $i$th raw letter of the $k$th hold has index $q=j(\operatorname{pt}_{k-1}(\mathbf b))+i$ in the raw word, and the point attached to it in Definition~\ref{def_tr_reward} is $\bar o+(q,\sigma_q(\mathbf b))$.
\end{proof}

\subsection{Gaps and the trace times}
The trace times mark the successive entries of a path into triangles. Each new entry lies above the top edge of the triangle entered before, so between two entries the path makes a full passage over that edge. A black point $p$ lies in $\Delta(p)$ and $l_{\Delta(p)}=l_*(p)$ (Lemma~\ref{lem_bk_source_mem} and Definition~\ref{def_bk_triangle}), so its gap $\operatorname{gap}(p)=l_*(p)-l(p)\ge0$ (Definition~\ref{def_bk_col_top}) is the distance from $p$ up to the top edge of $\Delta(p)$.

Call the path $\mathsf y_u=\mathsf y_u(\bar o,\mathbf b)$ of $\mathbf b\in\mathfrak B^L$ \emph{complete} if $j(\bar o)+L>J$. If $\mathsf y_u$ is black on a complete path, then $u<L$ and $j(\bar o)+u\le J$, since otherwise $j(\mathsf y_u)\ge j(\bar o)+\min(u,L)>J$ by Lemma~\ref{lem_tr_concat}(3). A time $u$ is a \emph{hit} if $\mathsf y_u$ is black.

\begin{definition}[Trace times]\label{def_tr_trace}
The \emph{trace times} $u_1<u_2<\cdots$ of a complete path are defined as follows: $u_1$ is the least hit, if there is one; once $u_i$ is defined, $u_{i+1}$ is the least hit $u>u_i$ with $l(\mathsf y_u)>l_*(\mathsf y_{u_i})$, if there is one. Since hits are less than $L$, the sequence is finite.
\end{definition}

For $p\in\mathcal P$ and a list $\mathbf w$ write $p_{\mathbf w}=\mathsf y_{|\mathbf w|}(p,\mathbf w)$, and $p_b=p+\operatorname{pt}(b)$ for a hold $b$. For $\bar o\in\mathcal P$ let $\mathcal U(\bar o)$, the \emph{bridge lists}, be the set of lists $\mathbf w$ of positive mass such that $\bar o_{\mathbf w}$ is black and $\mathsf y_u(\bar o,\mathbf w)$ is not black for $u<|\mathbf w|$. For a black $v$ let $\mathcal E(v)$, the \emph{entry lists}, be the set of nonempty lists $\mathbf w$ of positive mass such that $v_{\mathbf w}$ is black with $l(v_{\mathbf w})>l_*(v)$, and no $\mathsf y_u(v,\mathbf w)$ with $1\le u<|\mathbf w|$ has these two properties. Both sets are prefix-disjoint, and their lists $\mathbf w$ satisfy $j(\bar o)+|\mathbf w|\le j(\bar o_{\mathbf w})\le J$. The path of a list agrees with the path of each of its prefixes up to the prefix's length. So, for the complete path of a list $\mathbf b\in\mathfrak B^L$ of positive mass from $\bar o$, $u_1$ exists and equals $\tilde u$ if and only if $\tilde u\le L$ and $\mathbf b_{[1,\tilde u]}\in\mathcal U(\bar o)$; and if $\bar o=v$ is black, then $u_1=0$, and $u_2$ exists and equals $\tilde u$ if and only if $1\le\tilde u\le L$ and $\mathbf b_{[1,\tilde u]}\in\mathcal E(v)$.

\begin{lemma}[Restart at a trace time]
\label{lem_tr_restart}\label{lem_tr_first_stop_prefix}\label{lem_tr_entry_prefix}
Let $\mathsf y_u=\mathsf y_u(\bar o,\mathbf b)$ be the complete path of $\mathbf b\in\mathfrak B^L$ from $\bar o$. Suppose $u_i=\tilde u$ exists, and let $\mathsf y'_u=\mathsf y_u(\mathsf y_{\tilde u},\mathbf b_{[\tilde u+1,L]})$. Then $j(\mathsf y_{\tilde u})+(L-\tilde u)>J$, and for every $k\ge1$, $u_{i-1+k}$ exists if and only if the $k$th trace time $u'_k$ of $\mathsf y'$ does, and then $u_{i-1+k}=\tilde u+u'_k$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem_tr_concat}(3),(2), $j(\mathsf y_{\tilde u})\ge j(\bar o)+\tilde u$ and $\mathsf y'_u=\mathsf y_{\tilde u+u}$. Since $\mathsf y'_0=\mathsf y_{\tilde u}$ is black, $u'_1=0$, matching $u_i=\tilde u$, and both sequences are continued by the same rule applied to the same points.
\end{proof}

\subsection{One passage}
Between two trace times the path climbs from a black point $v$ above its column top. For $\omega\in\N$ let $\Pi_\omega$ be the set of nonempty lists $\mathbf f$ of positive mass with $l(\operatorname{pt}_i(\mathbf f))\le\omega$ for $i<|\mathbf f|$ and $l(\operatorname{pt}_{|\mathbf f|}(\mathbf f))>\omega$, that is, the lists whose hold points form a first-passage list over height $\omega$ (Definition~\ref{def_rn_fp_word}). Grouping lists by their hold points and using \eqref{eq:fbc-eta} gives, for $\Psi\ge0$,
\begin{equation}\label{eq:tr-passage-law}
\sum_{\mathbf f\in\Pi_\omega}\mathfrak q(\mathbf f)\,\Psi(\operatorname{pt}_{|\mathbf f|}(\mathbf f))=\sum_{x\in\mathcal P}\mathsf F_\omega(x)\Psi(x).
\end{equation}
In particular $\sum_{\mathbf f\in\Pi_\omega}\mathfrak q(\mathbf f)=1$. The reward of a passage is bounded below at the place where its raw word first exceeds $\omega$.

\begin{lemma}[First raw crossings]\label{lem_tr_passage_raw3}\label{lem_c3_crossing_partition}
Let $\omega\in\N$. For integers $c\ge2$, $1\le o\le c$ and $r\ge1$ let $\mathcal X_\omega(c,o,r)$ be the set of $\mathbf f\in\Pi_\omega$ whose raw word has length at least $r$, $r$th raw letter $c$, and $\sigma_r(\mathbf f)=\omega+o$.
\begin{enumerate}
\item The sets $\mathcal X_\omega(c,o,r)$ partition $\Pi_\omega$; for $\mathbf f\in\mathcal X_\omega(c,o,r)$, $r$ is the least index with $\sigma_r(\mathbf f)>\omega$, and the position $r$ lies in the last hold of $\mathbf f$.
\item For $\Psi\ge0$ on finite words,
\[
\sum_{\mathbf f\in\mathcal X_\omega(c,o,r)}\mathfrak q(\mathbf f)\Psi(\mathbf c(\mathbf f))=\mathfrak q(c)\sum_{\mathbf a}\sum_{\mathbf s}\mathfrak q(\mathbf a)\mathfrak q(\mathbf s)\Psi(\mathbf a\,c\,\mathbf s),
\]
where $\mathbf c(\mathbf f)$ is the raw word, $\mathbf a$ runs over the words of $r-1$ raw letters with sum $\omega+o-c$, and $\mathbf s$ is empty if $c\in\{4,5\}$ and runs over the hold words if $c\notin\{4,5\}$. In particular the mass of $\mathcal X_\omega(c,o,r)$ is $\mathfrak q(c)\mathsf R(r-1,\omega+o-c)$, and if $c\notin\{4,5\}$ and $H\in\N$, the lists of $\mathcal X_\omega(c,o,r)$ whose raw word has length greater than $r+H$ have mass $\mathfrak q(c)\mathsf R(r-1,\omega+o-c)(\frac{11}{16})^H$.
\item For $v\in\mathcal P$ and $\mathbf f\in\mathcal X_\omega(c,o,r)$, $\operatorname{Rw}(v,\mathbf f;|\mathbf f|)\ge R_c(v+(r,\omega+o))$.
\end{enumerate}
\end{lemma}
\begin{proof}
Raw letters of lists of positive mass are at least $2$, so $i\mapsto\sigma_i(\mathbf f)$ increases strictly, from $0$ to $l(\operatorname{pt}_{|\mathbf f|}(\mathbf f))>\omega$. If $\mathbf f\in\mathcal X_\omega(c,o,r)$, then $\sigma_{r-1}(\mathbf f)=\omega+o-c\le\omega<\sigma_r(\mathbf f)$, so $r$ is the least index with $\sigma_r>\omega$; conversely that index $r$, its letter $c$ and $o=\sigma_r-\omega\in[1,c]$ define a class containing $\mathbf f$. Every hold but the last ends at height at most $\omega$, and the hold containing position $r$ ends above $\omega$, so it is the last one. This proves (1). For (2), a word of raw letters whose last letter is closing is the raw word of exactly one list of positive mass (cut after each closing letter), with mass the product of the letter masses. By (1), the raw words of $\mathcal X_\omega(c,o,r)$ are exactly the words $\mathbf a\,c\,\mathbf s$ described: if $c$ is closing the word ends at $r$, and otherwise the letters after $r$ up to the next closing letter form a hold word. Summing over $\mathbf a$ gives $\mathsf R(r-1,\omega+o-c)$ (Definition~\ref{def_rn_raw_mass}), and the hold words have total mass $1$ and those with more than $H$ raw letters, i.e.\ at least $H$ nonclosing ones, have mass $\sum_{N\ge H}(\frac{11}{16})^N\frac5{16}=(\frac{11}{16})^H$. (3) follows from Lemma~\ref{lem_tr_concat}(6), since rewards are nonnegative.
\end{proof}

The angle at a crossing point within the exit width $f_\omega=\floor{(5\omega+16)/16}$ is an odd dyadic fraction, perturbed by at most $9^r\varepsilon2^{-\omega}$ (Lemma~\ref{lem:odd-dyadic-exit}), and the raw-letter factor there is bounded by disjoint packets of the sum \eqref{eq:fbc-pair-factor}, as in the proof of Lemma~\ref{lem:odd-packets}. For a raw letter $c\ge3$ write the factor as $\Phi_{c-1}$, so that $\varphi_c(p)=\Phi_{c-1}(\vartheta(p))$, and put
\[
\Phi^{\mathrm{cap}}_c(\theta)=\max\{\Phi_{c-1}(\theta),2^{-16}\}\quad(3\le c\le16),\qquad\Phi^{\mathrm{cap}}_c=1\text{ otherwise}.
\]
By Definition~\ref{def:paid-reward}, $e^{-zR_c(p)}\le\Phi^{\mathrm{cap}}_c(\vartheta(p))$ for every $p$ with $j(p)\le J$. The function $\Phi^{\mathrm{cap}}_c$ is even and has period $1$, as the frequencies $2^a-1$ are integers.

\begin{definition}[Packet gains]\label{def_tr_packet_value}\label{def_tr_packet_deficit}
An \emph{envelope table} is a finite set $T$ of pairs $(s,t)$ of integers $s\ge1$, $t\ge2$ with numbers $V_{s,t}\in[0,1]$. For $3\le c\le16$ and $1\le o\le c$, a \emph{packet family} for $(c,o)$ is a set of pairs $(i,t)$ with $i\ge0$, $i+t\le c-1$ and $(o-i,t)\in T$, whose index sets $\{i,\ldots,i+t-1\}$ are pairwise disjoint, and
\[
a_{c,o}[V]=\max\sum_{(i,t)}t\,(1-V_{o-i,t})
\]
over the packet families (computed by the downward recursion $F(c-1)=0$, $F(i)=\max(\{F(i+1)\}\cup\{t(1-V_{o-i,t})+F(i+t)\})$, $a_{c,o}[V]=F(0)$). The \emph{packet gains} are $\delta_{c,o}=a_{c,o}[U]/(c-1)$, with the table $U$ of Lemma~\ref{lem:odd-packets}.
\end{definition}

\begin{lemma}[Packet families]\label{lem_tr_packet_bound}\label{lem_tr_packet_range}
Let $V$ be an envelope table with $\Phi_t((m+\beta)/2^s)\le V_{s,t}$ for every $(s,t)$ in it, every odd $m$ and every real $|\beta|\le\bar\beta$. Let $3\le c\le16$, $1\le o\le c$, $m$ odd, $|\beta|\le\bar\beta$ and $\theta\equiv(m+\beta)/2^o\pmod1$. Then $\Phi_{c-1}(\theta)\le1-a_{c,o}[V]/(c-1)$. Moreover $0\le\delta_{c,o}\le\frac12$; in particular $\delta_{3,1}=\frac12$ and $\delta_{4,1}=\frac{41}{100}$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem_ch_packet_bound} to an optimal packet family, with $\Phi_t(2^i\theta)\le V_{o-i,t}$ as $2^i\theta\equiv(m+\beta)/2^{o-i}$. The entries of $U$ lie in $[\frac12,1]$, so each packet contributes at most $t/2$ and $\delta_{c,o}\le\frac12$; the two values are exact evaluations.
\end{proof}

\begin{lemma}[Reward at an exit point]\label{lem_tr_exit_reward}
Let $v$ be black, $\omega=\operatorname{gap}(v)$, $1\le r\le f_\omega$, $3\le c\le16$ and $1\le o\le c$, and put $y=v+(r,\omega+o)$. Then $j(y)\le J$, $\vartheta(y)\equiv(m+\beta)/2^o$ with $m$ odd and $|\beta|\le9^r\varepsilon2^{-\omega}<\frac13$, and
\[
e^{-zR_c(y)}\le\Phi^{\mathrm{cap}}_c(\vartheta(y))\le1-\delta_{c,o}.
\]
\end{lemma}
\begin{proof}
Here $y=(j(v)+r,l_{\Delta(v)}+o)$, and Lemma~\ref{lem:odd-dyadic-exit}(a),(b) give $j(y)\le J$ and the localization. Lemma~\ref{lem_tr_packet_bound} with $V=U$ and $\bar\beta=\frac13$ (Lemma~\ref{lem:odd-packets}), and $2^{-16}<\frac12\le1-\delta_{c,o}$, finish the proof.
\end{proof}

At a few gaps we need sharper bounds for single factors, obtained on finitely many cells.

\begin{lemma}[Capped factors on cells]\label{lem_tr_cap_lipschitz}\label{lem_tr_cap_upper}\label{lem_tr_gap_one_cells}\label{lem_tr_phi2_small}
\leavevmode
\begin{enumerate}
\item With $a_j=2^j-1$ and $\ell_c=\frac{44}{7(c-1)}\sum_{j=0}^{c-2}|a_j-a_{\floor{(c-2)/2}}|$ for $3\le c\le16$ ($\ell_c=0$ otherwise), $|\Phi^{\mathrm{cap}}_c(\theta)-\Phi^{\mathrm{cap}}_c(\theta')|\le\ell_c|\theta-\theta'|$.
\item For rational $\theta$ let $\overline U_c(\theta)$ be the least $k/10^8$, $k\in\N$, with $(k/10^8)^2\ge(c-1)^{-2}\bigl(c-1+2\sum_{i<j<c-1}\cos^+((a_j-a_i)\theta)\bigr)$, clipped to $[\frac{1526}{10^8},1]$, where $\cos^+(x)$ is $1$ if $x\in\Z$ and otherwise the degree-$24$ Taylor polynomial of $\cos$ at $2\pi_0\tau$, $\tau\in[-\frac12,\frac12)$ the reduction of $x$ modulo $1$ and $\pi_0=3141592653589793/10^{15}$, plus $(22/7)^{26}/26!+10^{-15}$ (possibly rounded up). Then $\Phi^{\mathrm{cap}}_c(\theta)\le\overline U_c(\theta)$.
\item $\Phi_2((m+\beta)/2)\le\frac{11}7|\beta|$ for odd $m$ and real $\beta$.
\item For every odd $m$ and real $|\beta|\le\bar\beta$, $\Phi^{\mathrm{cap}}_c((m+\beta)/2^o)<u$ for the five quadruples $(c,o,\bar\beta,u)$: $(4,1,\frac1{24},\frac9{25})$, $(5,2,\frac1{24},\frac{23}{50})$, $(6,3,\frac1{24},\frac{14}{25})$, $(7,4,\frac1{24},\frac45)$, $(4,1,\frac1{12},\frac{21}{50})$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) Multiplying the sum by $e^{-2\pi\mathrm ia_{\floor{(c-2)/2}}\theta}$ does not change its modulus; the reverse triangle inequality, $|e^{\mathrm ix}-e^{\mathrm iy}|\le|x-y|$ and $2\pi<\frac{44}7$ give the bound for $\Phi_{c-1}$, and a maximum with a constant preserves it. (2) $(c-1)^2\Phi_{c-1}(\theta)^2=c-1+2\sum_{i<j}\cos(2\pi(a_j-a_i)\theta)$. The standard value $\pi=3.14159265358979323\ldots$ gives $\pi_0<\pi<\pi_0+10^{-15}<\frac{22}7$; cosine is $1$-Lipschitz, and the Lagrange remainder of the Taylor polynomial is at most $(22/7)^{26}/26!$. Since $2^{-16}<\frac{1526}{10^8}$ and $\Phi\le1$, the clipping is harmless. (3) $\Phi_2(\theta)=|\cos\pi\theta|$, and $|\cos(\pi(m+\beta)/2)|=|\sin(\pi\beta/2)|\le\frac\pi2|\beta|$. (4) By periodicity it suffices to take $1\le m<2^o$ odd. Cut $[-\bar\beta,\bar\beta]$ into $64$ equal closed intervals; on each, (1) and (2) at the midpoint bound the factor by $\overline U_c(\text{midpoint})+\ell_c2^{-o}\bar\beta/64$. Exact evaluation at the $1024$ cells gives the maxima $\frac{73783307}{210000000}$, $\frac{2527137353}{5600000000}$, $\frac{222172771}{400000000}$, $\frac{8752089581}{14400000000}$ and $\frac{51834043}{131250000}$, in the order listed, each below $u$.
\end{proof}

At gaps $12$ and $19$ every crossing index is so small that the perturbation is below $\frac1{12}$ and $\frac1{24}$, and at every gap the raw letter $3$ crossing with overshoot $1$ is nearly a zero of $\Phi_2$. This sharpens the packet coefficients as follows. For $\omega\in\N$ put $\varsigma_\omega=\min\{1,\max\{2^{-16},\frac{11}7\varepsilon9^{f_\omega}2^{-\omega}\}\}$, let $\delta^{\mathrm{rep}}_{\omega,3,1}=\max\{\frac12,1-\varsigma_\omega\}$, $\delta^{\mathrm{rep}}_{12,4,1}=\frac{29}{50}$, $\delta^{\mathrm{rep}}_{19,4,1}=\frac{16}{25}$, and $\delta^{\mathrm{rep}}_{\omega,c,o}=\delta_{c,o}$ otherwise, and define the \emph{crossing gain}
\begin{equation}\label{eq:tr-Dcr}
\mathsf D(\omega)=\sum_{c=3}^{16}\mathfrak q(c)\sum_{o=1}^c\delta^{\mathrm{rep}}_{\omega,c,o}\sum_{r=1}^{f_\omega}\mathsf R(r-1,\omega+o-c).
\end{equation}

\begin{lemma}[Reward over one passage]\label{lem_tr_passage_bound}\label{lem_tr_passage_deficit}\label{lem_tr_gap_three_passage}\label{lem_tr_passage_all}
Let $v$ be black and $\omega=\operatorname{gap}(v)$, and put $S(v)=\sum_{\mathbf f\in\Pi_\omega}\mathfrak q(\mathbf f)e^{-z\operatorname{Rw}(v,\mathbf f;|\mathbf f|)}$. Then $S(v)\le1-\mathsf D(\omega)$; if $\omega=3$, then $S(v)\le1-\frac{37}{160}$; and for every $\omega$,
\[
S(v)\le1-d_{\mathrm{pass}},\qquad d_{\mathrm{pass}}=\frac{3661359}{10^8}.
\]
\end{lemma}
\begin{proof}
For a set $I$ of triples $(c,o,r)$ and numbers $u_{c,o,r}\in[0,1]$ bounding $e^{-z\operatorname{Rw}}$ on $\mathcal X_\omega(c,o,r)$, Lemma~\ref{lem_tr_passage_raw3}(1),(2) give $S(v)\le1-\sum_I(1-u_{c,o,r})\mathfrak q(c)\mathsf R(r-1,\omega+o-c)$, as the classes are disjoint and $e^{-z\operatorname{Rw}}\le1$. Take the triples with $3\le c\le16$, $1\le o\le c$, $1\le r\le f_\omega$ and $u_{c,o,r}=1-\delta^{\mathrm{rep}}_{\omega,c,o}$. By Lemma~\ref{lem_tr_passage_raw3}(3) and Lemma~\ref{lem_tr_exit_reward}, $e^{-z\operatorname{Rw}}\le\Phi^{\mathrm{cap}}_c(\vartheta(y))\le1-\delta_{c,o}$ at $y=v+(r,\omega+o)$. For $(c,o)=(3,1)$, Lemma~\ref{lem_tr_cap_lipschitz}(3) also gives $\Phi^{\mathrm{cap}}_3(\vartheta(y))\le\varsigma_\omega$. For $(c,o)=(4,1)$ and $\omega=12,19$, $f_{12}=4$, $f_{19}=6$, and $9^4\varepsilon2^{-12}<\frac1{12}$, $9^6\varepsilon2^{-19}<\frac1{24}$, so Lemma~\ref{lem_tr_cap_lipschitz}(4) gives the factors $\frac{21}{50}$ and $\frac9{25}$. This proves $S(v)\le1-\mathsf D(\omega)$. At $\omega=3$ take instead the four triples $(c,c-3,1)$, $4\le c\le7$: here $f_3=1$, $|\beta|\le9\varepsilon/8<\frac1{24}$, $\mathsf R(0,0)=1$, and Lemma~\ref{lem_tr_cap_lipschitz}(4) gives $S(v)\le1-(\frac3{16}\cdot\frac{16}{25}+\frac18\cdot\frac{27}{50}+\frac5{64}\cdot\frac{11}{25}+\frac3{64}\cdot\frac15)=1-\frac{37}{160}$.

For the last bound we show $\mathsf D(\omega)\ge d_{\mathrm{pass}}$ for $\omega\ne3$, the case $\omega=3$ being $\frac{37}{160}>d_{\mathrm{pass}}$. Each $\mathsf D(\omega)$ is an explicit rational, as $\mathsf R(k,l)=\binom{l-1}{2k-1}2^{-l}$ for $k,l\ge1$ (Lemma~\ref{lem_rn_raw_mass_formula}). Exact evaluation gives $\mathsf D(0)=\frac{59987721}{1638400000}\ge d_{\mathrm{pass}}$, $\mathsf D(1)=\frac{832326661}{6553600000}$, $\mathsf D(6)=\frac{108692439667}{524288000000}$, $\mathsf D(9)=\frac{911532121133}{4194304000000}$, $\mathsf D(13)=\frac{7713203895523}{33554432000000}$, $\mathsf D(16)=\frac{195010696398427}{858993459200000}$, and, over the other $505$ integers $2\le\omega\le511$, the minimum $\mathsf D(15)=\frac{61817834604121}{268435456000000}$. For $\omega\ge512$: first, for $2\le l\le\omega$, $\sum_{r=1}^{f_\omega}\mathsf R(r-1,l)\ge\frac14-\frac{25}{2\omega}\ge\frac{231}{1024}$. Indeed the full row sums to $\frac14$ (Lemma~\ref{lem_rn_raw_mass_formula}), and the omitted part is at most $\frac12\Prob(X\ge2f_\omega-1)$ for $X$ binomial with parameters $l-1,\frac12$, whose threshold exceeds the mean by at least $\frac{\omega-3}8\ge\frac\omega{10}$, while $\operatorname{Var}X\le\frac\omega4$; apply Chebyshev's inequality. Second, writing $\omega=16k+s$, $0\le s<16$, $k\ge32$, we have $f_\omega=5k+1+\floor{5s/16}$ and $9^{\floor{5s/16}}\le2^s$, so $9^{f_\omega}2^{-\omega}\le9(9^5/2^{16})^{32}$ and $\varsigma_\omega<\frac1{50}$ by exact comparison. Hence
\[
\mathsf D(\omega)\ge\frac{231}{1024}\Bigl(\sum_{c=3}^{16}\mathfrak q(c)\sum_{o=1}^c\delta_{c,o}+\frac14\Bigl(\frac{49}{50}-\frac12\Bigr)\Bigr)=\frac{231}{1024}\Bigl(\frac{15036545331}{16384000000}+\frac{3}{25}\Bigr)=\frac{3927606451461}{16777216000000},
\]
which exceeds $d_{\mathrm{pass}}$.
\end{proof}

\begin{lemma}[Entry lists split]\label{lem_tr_entry_split}
Let $v$ be black and $\omega=\operatorname{gap}(v)$. The map $(\mathbf f,\mathbf w)\mapsto\mathbf f\mathbf w$ is a bijection from the pairs with $\mathbf f\in\Pi_\omega$ and $\mathbf w\in\mathcal U(v_{\mathbf f})$ onto $\mathcal E(v)$.
\end{lemma}
\begin{proof}
For a list $\mathbf b$, $l(\mathsf y_u(v,\mathbf b))>l_*(v)$ if and only if $l(\operatorname{pt}_u(\mathbf b))>\omega$. Given $\mathbf b\in\mathcal E(v)$, let $k$ be the least index with $l(\operatorname{pt}_k(\mathbf b))>\omega$. Then $\mathbf f=\mathbf b_{[1,k]}$ is the only prefix of $\mathbf b$ in $\Pi_\omega$, every $\mathsf y_u(v,\mathbf b)$ with $u\ge k$ lies above $l_*(v)$ (Lemma~\ref{lem_tr_concat}(3)), and the conditions defining $\mathcal E(v)$ say that $\mathbf b_{[k+1,|\mathbf b|]}\in\mathcal U(\mathsf y_k(v,\mathbf b))$. The same facts show that each $\mathbf f\mathbf w$ lies in $\mathcal E(v)$.
\end{proof}

\subsection{The entry kernel}
For $p\in\mathcal P$ and a list $\mathbf w$ write $\mathfrak q^p(\mathbf w)=\mathfrak q(\mathbf w)e^{-z\operatorname{Rw}(p,\mathbf w;|\mathbf w|)}$. The \emph{entry kernel} acts on nonnegative functions on black points by
\[
\mathsf K\Psi(v)=\sum_{\mathbf w\in\mathcal E(v)}\mathfrak q^v(\mathbf w)\,\Psi(v_{\mathbf w});
\]
it is positive and homogeneous. The \emph{bridge mass} of $p\in\mathcal P$ is $\operatorname{Br}(p)=\sum_{\mathbf w\in\mathcal U(p)}\mathfrak q^p(\mathbf w)\le1$, by Lemma~\ref{lem_tr_concat}(4). By Lemma~\ref{lem_tr_entry_split} and Lemma~\ref{lem_tr_concat}(1),(2),
\begin{equation}\label{eq:tr-bridge}
\mathsf K\mathbf 1(v)=\sum_{\mathbf f\in\Pi_{\operatorname{gap}(v)}}\mathfrak q^v(\mathbf f)\operatorname{Br}(v_{\mathbf f})\le S(v),
\end{equation}
with $S(v)$ as in Lemma~\ref{lem_tr_passage_bound}. Hence $\mathsf K\mathbf1(v)\le1-\mathsf D(\operatorname{gap}(v))<\frac{77}{100}$ unless $\operatorname{gap}(v)\in\{0,1,6,9,13,16\}$ (for $\operatorname{gap}(v)=3$ use $\frac{37}{160}>\frac{23}{100}$). At these six gaps a single crossing is not enough, and we follow the raw word further: as long as a raw letter cannot end the entry, the path is continued, and each factor read off along the way is paid.

\begin{definition}[Entry trees]\label{def_tr_entry_trees}\label{def_tr_tree_policy}\label{def_tr_tree_datum}\label{def_tr_tree_factor}\label{def_tr_tree_cost}\label{def_tr_tree_leaves}\label{def_tr_tree_lip}\label{def_tr_white_policy}\label{def_tr_tail_gain}\label{def_tr_tree_valid}
A \emph{policy} is a set $W$ of triples $(r,h,c)$ of integers with $c\ge2$ and $h+c$ bounded; the triple $(r,h,c)$ means that the raw letter $c$ at depth $r$ and height $h$ is \emph{continued}. A \emph{tree datum of height $H$} is a pair $(\mathrm{cut},W)$ of a function $\mathrm{cut}:\N\to\N$ and a policy such that $c\le\mathrm{cut}(h)$ for $(r,h,c)\in W$, $\mathrm{cut}(0)\le\min(16,H)$, and $\mathrm{cut}(h+c)\le16$, $h+c+\mathrm{cut}(h+c)\le H$ for $(r,h,c)\in W$. For real $X$ put $\psi_{r,h,c}(X)=\Phi^{\mathrm{cap}}_c(9^rX/2^{h+c})$ if $2\le c\le\mathrm{cut}(h)$ and $\psi_{r,h,c}=1$ otherwise, and define the \emph{tree cost} by downward recursion on $h$:
\[
F_{r,h}(X)=1-\sum_{c=2}^{\mathrm{cut}(h)}\mathfrak q(c)\bigl[1-\psi_{r,h,c}(X)G_{r,h,c}(X)\bigr],
\]
with $G_{r,h,c}=F_{r+1,h+c}$ if $(r,h,c)\in W$ and $G_{r,h,c}=1$ otherwise, and its \emph{Lipschitz constant} $L_{r,h}=9^r2^{-h}\sum_{c=3}^{\mathrm{cut}(h)}\mathfrak q(c)\ell_c2^{-c}+\sum_{(r,h,c)\in W}\mathfrak q(c)L_{r+1,h+c}$. For $\omega\in\N$, integers $C,H',m$ and reals $a\le b$, the \emph{white-test policy} $W^{\omega,C,H'}_{m,a,b}$ consists of the triples with $2\le c\le C$, $h+c\le H'$ and either $c\notin\{4,5\}$, or $h+c\le\omega$, or
\[
\operatorname{dist}\Bigl(\frac{9^r(2^\omega m+\frac{a+b}2)}{2^{h+c}},\Z\Bigr)-\frac{9^r(b-a)}{2^{h+c+1}}>\varepsilon.
\]
A policy is \emph{valid} at a black point $v$ if, for every $(r,h,c)\in W$ with $c\in\{4,5\}$, the point $v+(r+1,h+c)$ is white or $l(v)+h+c\le l_*(v)$. The \emph{root correction} is $T_{\omega,k}=\sum_{c=\max(k,\omega,2)+1}^{16}\mathfrak q(c)\delta_{c,c-\omega}$.
\end{definition}

\begin{lemma}[Tree costs]\label{lem_tr_tree_angle}\label{lem_tr_white_policy_valid}\label{lem_tr_tree_cylinder_bound}\label{lem_tr_tree_cost_range}\label{lem_tr_tree_cost_lipschitz}\label{lem_tr_zero_reflect}
Let $v$ be black, $\omega=\operatorname{gap}(v)$ and $B\ge1$.
\begin{enumerate}
\item There are an odd $m$ with $0<m<2^B$ and a real $\alpha$ with $|\alpha|\le9\varepsilon$ such that $\vartheta(v+(r,h))\equiv9^{r-1}(2^\omega m+\alpha)/2^h\pmod1$ for all $r\ge1$ and $0\le h\le\omega+B$.
\item If $m,\alpha$ are as in (1), $H'\le\omega+B$ and $a\le\alpha\le b$, then $W^{\omega,C,H'}_{m,a,b}$ is valid at $v$.
\item If $m,\alpha$ are as in (1) with $\omega+B=H$, and $(\mathrm{cut},W)$ is a tree datum of height $H$ valid at $v$, then $\mathsf K\mathbf 1(v)\le F_{0,0}(2^\omega m+\alpha)-T_{\omega,\mathrm{cut}(0)}$.
\item $0\le F_{r,h}\le1$ and $|F_{r,h}(X)-F_{r,h}(X')|\le L_{r,h}|X-X'|$; $L_{r,h}$ increases with $W$.
\item For the cutoff $\mathrm{cut}^0(h)=\min\{12,17-h\}$ ($h\le17$), $W=W^{0,12,14}_{m,a,b}$ and every real $X$, $F_{0,0}(X)$ is unchanged when $(m,a,b,X)$ is replaced by $(2^{17}-m,-b,-a,2^{17}-X)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) Let $\hat v=(j(v),l_*(v))$ and $N=3^n\vartheta(\hat v)$; by Lemma~\ref{lem:odd-dyadic-exit}(c) with $\Delta=\Delta(v)$ and $p=v$, $N$ is odd and $|N|/3^n\le\varepsilon2^{-\omega}$. Choose $m$ with $m3^n\equiv-9N\pmod{2^B}$; it is odd. Put $\alpha=9\cdot2^\omega N/3^n$. For $y=v+(r,h)$, residue transport (Lemma~\ref{lem_bk_residue_shift}) along the row and the column gives $2^h\operatorname{res}(y)=9^r2^\omega\operatorname{res}(\hat v)$, and the integer $K=9^{r-1}2^\omega(m3^n+9N)/2^h$ satisfies $2^hK\equiv9^r2^\omega N\pmod{3^n}$; since $2^h$ is invertible modulo $3^n$, $K$ represents $\operatorname{res}(y)$, and $K/3^n=9^{r-1}(2^\omega m+\alpha)/2^h$. (2) If $h+c\le\omega$ the point lies at height at most $l_*(v)$. Otherwise, by (1) its angle is within $9^r(b-a)/2^{h+c+1}$ of $9^r(2^\omega m+\frac{a+b}2)/2^{h+c}$ modulo $1$, so the test gives $|\vartheta|>\varepsilon$ and the point is white. (3) Let $\mathbf w\in\mathcal E(v)$ with raw word $\mathbf c$. Follow $\mathbf c$ from the root: the edge $(i-1,\mathbf c_1+\cdots+\mathbf c_{i-1},\mathbf c_i)$ is either in $W$ or not. It cannot be in $W$ at the last position of $\mathbf c$: a nonclosing letter does not end a hold, and by validity a continued closing letter ends at a white point or at height at most $l_*(v)$, so not at the end of an entry. Hence $\mathbf c$ begins with exactly one \emph{leaf} $\mathbf l$, a word whose edges are continued except the last. Along $\mathbf l$, $\operatorname{Rw}(v,\mathbf w;|\mathbf w|)$ is at least the sum of the rewards at the points $v+(i,\mathbf l_1+\cdots+\mathbf l_i)$ (Lemma~\ref{lem_tr_concat}(6)); these points have $j\le J$ since the entry ends at a black point further right, and their heights are at most $H$, so by (1) and Definition~\ref{def:paid-reward} their factors are at most $\psi_{i-1,\mathbf l_1+\cdots+\mathbf l_{i-1},\mathbf l_i}(2^\omega m+\alpha)$. The entry lists beginning with $\mathbf l$ have mass at most $\prod_i\mathfrak q(\mathbf l_i)$ (extend them to raw length $J$ and use \eqref{eq:fbc-raw-law}), and, by induction on $h$, $F_{0,0}$ is the sum over leaves of $\prod_i\mathfrak q(\mathbf l_i)\psi_i$. Finally, for $c>\max(\mathrm{cut}(0),\omega,2)$ the one-letter leaf $(c)$ has factor $1$ in $F_{0,0}$, while Lemma~\ref{lem_tr_exit_reward} with $r=1$, $o=c-\omega$ bounds its factor by $1-\delta_{c,c-\omega}$; this gives the correction $T_{\omega,\mathrm{cut}(0)}$. (4) By downward induction on $h$, using $\psi\in[0,1]$, $\sum_c\mathfrak q(c)=1$, $|pg-p'g'|\le|p-p'|+|g-g'|$ for numbers in $[0,1]$, and (Lemma~\ref{lem_tr_cap_lipschitz}(1)) the constant $\ell_c9^r2^{-h-c}$ of $\psi_{r,h,c}$. (5) All retained heights satisfy $h+c\le17$, so $9^r(2^{17}-X)/2^{h+c}\equiv-9^rX/2^{h+c}$; the capped factors are even and $1$-periodic, and $\operatorname{dist}(\cdot,\Z)$ is even, so the policies and the costs coincide.
\end{proof}

\begin{lemma}[The six special gaps]\label{lem_tr_tree_certificate}\label{lem_tr_zero_gap_tree}\label{lem_tr_direct_certificate}\label{lem_tr_direct_positive}
If $v$ is black and $\operatorname{gap}(v)\in\{0,1,6,9,13,16\}$, then $\mathsf K\mathbf 1(v)<\frac{77}{100}$.
\end{lemma}
\begin{proof}
For a tree datum and a cell $[a,b]$ we bound $F_{0,0}$ by \emph{node values}: if $f_c\ge\psi_{r,h,c}$ and $g_c\ge G_{r,h,c}$ (with $g_c\ge1$ unless the edge is continued), then $F_{r,h}\le1-\sum_c\mathfrak q(c)(1-f_cg_c)$, because $\psi,G\in[0,1]$ (Lemma~\ref{lem_tr_tree_angle}(4)).

\emph{Gap $0$.} Lemma~\ref{lem_tr_tree_angle}(1) with $B=17$ gives an odd $m<2^{17}$ and $|\alpha|\le9\varepsilon<\frac13$. Take $\mathrm{cut}^0(h)=\min\{12,17-h\}$ for $h\le17$ and $W=W^{0,12,14}_{m,a,b}$; every triple of $W$ has $c\le12$ and $h+c\le14$, so $(\mathrm{cut}^0,W)$ is a tree datum of height $17$, valid at $v$ by Lemma~\ref{lem_tr_tree_angle}(2). By Lemma~\ref{lem_tr_tree_angle}(3), it suffices to find $a\le\alpha\le b$ in $[-\frac13,\frac13]$ with $F_{0,0}(m+\alpha)<\frac{77}{100}+T_{0,12}$, where $T_{0,12}=\sum_{c=13}^{16}\mathfrak q(c)\delta_{c,c}=\frac{1197}{13107200}$. By Lemma~\ref{lem_tr_tree_angle}(5) we may assume $m<2^{16}$ (replace $(m,\alpha)$ by $(2^{17}-m,-\alpha)$). This is a finite computation. The odd integers are split into $84$ residue classes $m_0+2^k\Z$, $k\le17$, obtained from $1+2\Z$ by repeated halving; four of them contain no $m<2^{16}$. The cells are the dyadic subintervals $[\frac{p-1}{3\cdot2^d},\frac{p+1}{3\cdot2^d}]$ of $[-\frac13,\frac13]$. For a class, a cell and every triple with $h+c\le k$, the white test of Definition~\ref{def_tr_entry_trees} and the factor $\psi_{r,h,c}(m+\beta)$, up to the Lipschitz term $\ell_c9^r2^{-h-c}$ times the half-width (Lemma~\ref{lem_tr_cap_lipschitz}(1)), depend only on the class and the cell. Bound each factor by its value at the midpoint, computed from rigorous enclosures of the units $e^{2\pi\mathrm i2^jq}$ (a degree-$17$ Taylor polynomial at a rational multiple of $\pi$, followed by repeated squaring, all with error bounds on the scale $2^{-60}$), plus the Lipschitz term; treat edges with $h+c>k$ or a failed white test as not continued; and compute the node values from depth $8$ down to the root, rounding upward. A cell is accepted if the root value is below $\frac{77}{100}+T_{0,12}$, and otherwise replaced by its two halves. The computation, in exact integer arithmetic, accepts $211$ cells of depth at most $6$ for the $80$ classes, covering $[-\frac13,\frac13]$ for each class, with least margin greater than $2.26\cdot10^{-4}$.

\emph{Gaps $1,6,9,13,16$.} Let $p=4$ for $\omega\in\{1,6,9\}$ and $p=1$ for $\omega\in\{13,16\}$. Lemma~\ref{lem_tr_tree_angle}(1) with $B=p+8$ gives $m<2^{p+8}$ and $\alpha$. Take the constant cutoff $8$ and $W=W^{\omega,8,\omega+p}_{m,a,b}$, a tree datum of height $\omega+p+8$, valid at $v$. The root corrections are $T_{1,8}=\frac{4595457}{1310720000}$, $T_{6,8}=\frac{13575489}{1638400000}$, $T_{9,8}=\frac{800801}{204800000}$, $T_{13,8}=\frac{697807}{3276800000}$ and $T_{16,8}=0$. For each odd $m<2^{p+8}$, start from $[-\frac13,\frac13]$ (from its halves if $\omega\in\{6,9\}$, from its quarters if $\omega\in\{13,16\}$); on a cell with half-width $\delta$ and midpoint $u$, bound $F_{0,0}(2^\omega m+u)$ by node values with the factors computed from the cosine formula of Lemma~\ref{lem_tr_cap_lipschitz}(2) (a degree-$14$ Taylor polynomial at $2\pi\cdot\frac{3141592654}{10^9}$, error at most $10^{-9}$), and add $\Lambda\delta$, where $\Lambda$ bounds $L_{0,0}$ for the policy of all triples with $c\le8$, $h+c\le\omega+p$, which contains $W$ (Lemma~\ref{lem_tr_tree_angle}(4)). Accept the cell if the result is below $\frac{77}{100}+T_{\omega,8}$, and otherwise halve it. The computation accepts $2204$, $4096$, $4112$, $1024$ and $1054$ pairs of a value of $m$ and a cell for $\omega=1,6,9,13,16$, with least margin greater than $1.39\cdot10^{-5}$ (at $\omega=16$).
\end{proof}

\begin{proposition}[The entry kernel]\label{lem_tr_kernel_two}\label{lem_tr_kernel_one}\label{lem_tr_kernel_powers}
For every black point $v$ and every $k\in\N$, $\mathsf K\mathbf 1(v)\le\frac{77}{100}$ and $\mathsf K^k\mathbf 1(v)\le(\frac{77}{100})^k$.
\end{proposition}
\begin{proof}
The first bound is Lemma~\ref{lem_tr_tree_certificate} at the six special gaps, and \eqref{eq:tr-bridge} with Lemma~\ref{lem_tr_passage_bound} elsewhere: $\frac{37}{160}$, $\frac{61817834604121}{268435456000000}$ and $\frac{3927606451461}{16777216000000}$ all exceed $\frac{23}{100}$. The powers follow by induction, as $\mathsf K$ is positive and homogeneous.
\end{proof}

\subsection{Accumulated rewards at the trace times}
For $\mathbf b\in\mathfrak B^L$ whose path from $\bar o$ is complete and $k\in\N$, put $\mathcal Z_{k+1}(\bar o,\mathbf b)=e^{-z\operatorname{Rw}(\bar o,\mathbf b;u_{k+1})}$ if $u_{k+1}$ exists, and $\mathcal Z_{k+1}(\bar o,\mathbf b)=0$ otherwise.

\begin{lemma}[Explicit form of Tao's Lemma 7.9]\label{lem_tr_lemma79}\label{lem_tr_moment_black}
Let $\bar o\in\mathcal P$ and $L\in\N$ with $j(\bar o)+L>J$. Then
\begin{enumerate}
\item if $\bar o=v$ is black, then $\sum_{\mathbf b\in\mathfrak B^L}\mathfrak q(\mathbf b)\mathcal Z_{k+1}(v,\mathbf b)=\mathsf K^k\mathbf 1(v)$ for every $k\in\N$;
\item for every $k\in\N$, $\sum_{\mathbf b\in\mathfrak B^L}\mathfrak q(\mathbf b)\mathcal Z_{k+1}(\bar o,\mathbf b)\le(\frac{77}{100})^k$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) We induct on $k$, for all black $v$ and all $L$ with $j(v)+L>J$ at once. For $k=0$, $u_1=0$, $\mathcal Z_1=1$ and the total mass is $1$. For the step, the description of $u_2$, Lemma~\ref{lem_tr_restart} with $i=2$ and Lemma~\ref{lem_tr_concat}(2) give, for $\mathbf b$ of positive mass,
\[
\mathcal Z_{k+2}(v,\mathbf b)=\sum_{u=1}^L\mathbf 1[\mathbf b_{[1,u]}\in\mathcal E(v)]\,e^{-z\operatorname{Rw}(v,\mathbf b_{[1,u]};u)}\,\mathcal Z_{k+1}(\mathsf y_u(v,\mathbf b),\mathbf b_{[u+1,L]}),
\]
with at most one nonzero term. Split $\mathbf b$ at $u$ by Lemma~\ref{lem_tr_concat}(1). For $\mathbf w\in\mathcal E(v)$, $v_{\mathbf w}$ is black, $j(v_{\mathbf w})+L-|\mathbf w|>J$ and $|\mathbf w|\le J-j(v)<L$, so the induction hypothesis evaluates the sum over the remainder as $\mathsf K^k\mathbf1(v_{\mathbf w})$, and the total is $\mathsf K^{k+1}\mathbf1(v)$.

(2) In the same way, the description of $u_1$ and Lemma~\ref{lem_tr_restart} with $i=1$ give
\[
\sum_{\mathbf b}\mathfrak q(\mathbf b)\mathcal Z_{k+1}(\bar o,\mathbf b)=\sum_{\mathbf w\in\mathcal U(\bar o)}\mathfrak q^{\bar o}(\mathbf w)\sum_{\mathbf w'\in\mathfrak B^{L-|\mathbf w|}}\mathfrak q(\mathbf w')\mathcal Z_{k+1}(\bar o_{\mathbf w},\mathbf w'),
\]
and (1), Proposition~\ref{lem_tr_kernel_two} and $\operatorname{Br}(\bar o)\le1$ conclude.
\end{proof}
\section{Boundary points far below the top edge}\label{sec:fb-case3}
This section proves Case~3 of the descent step (Section~\ref{sec:fb-charsum}) for each index $\iota\in\{\mathrm o,\mathrm b\}$: the boundary point $p$ for $m$ is black and lies at gap $\operatorname{gap}(p)>\mathsf s_\iota m$ below the top edge of its triangle (Lemma~\ref{lem_c3_case3}). Following Tao \cite[Case~3 of Proposition~7.8 and Lemma~7.10]{Tao}, we continue the hold walk after its first passage above the top edge, keeping the reward paid during that passage. Outside rare events, a low reward forces many trace times on a fixed schedule (Lemma~\ref{lem_tr_survival_time}), which Lemma~\ref{lem_tr_lemma79} makes unlikely; the main rare event, a visit to a large triangle, is bounded by a packing estimate (Lemma~\ref{lem_c3_outside_mass}). The paid first passage has mass less than $\mathsf q_{\mathrm{mass}}=\frac{38177}{125000}$ (Lemma~\ref{lem_c3_initial_mass}), and for $\iota=\mathrm b$ the last trace factors are replaced by stopped stages (Lemma~\ref{lem_c3_timed_stages}).

Throughout, $\iota$ is fixed and $\mathsf Q$, $\mathsf Q_m$ are formed with the exponent $A_\iota$; we put $\lambda_0=\lambda-\frac14$; then $\frac5{16}\le\lambda<\frac8{25}$ and $\frac1\lambda<\frac{158497}{50000}<\frac{127}{40}$ (exact comparisons $9^5\le2^{16}$, $2^{25}<9^8$, $9^{50000}<2^{158497}$). The schedule constants $T_\iota$, $r_\iota$, $p_0(\iota)$, $\alpha_\iota$, $H_\iota$ are those of Table~\ref{tab:fourier-params}, the size factors $K_i(\iota)$ are those of Definition~\ref{def_eps_star}, and $p_i$, $S_i$, $P_\iota$, $V_\iota$ are those of Definition~\ref{def_s02_schedule}; we drop the index $\iota$ from $K_i$, $p_i$ and $S_i$. For $u\in\N$ let $i(u)$ be the least $i\le r_\iota$ with $u\le p_i$ ($i(u)=r_\iota$ if $u>p_{r_\iota}$), and put
\[
\beta_\iota(u)=S_{i(u)},\qquad h_\iota(u)=\ceil{\alpha_\iota\beta_\iota(u)}+H_\iota,\qquad\mathfrak g_\iota(u)=u+h_\iota(u)+T_\iota+1.
\]
Since $K_{i+1}\ge268$ and $268\alpha_\iota\ge1$, $S_i\le S_{i+1}$; so $\beta_\iota$, $h_\iota$ and $\mathfrak g_\iota$ are nondecreasing, $\beta_\iota(u)=S_i$ for $p_{i-1}<u\le p_i$ ($p_{-1}=-1$), and $\mathfrak g_\iota(p_i)=p_{i+1}$. Also $T_\iota+1=p_0$, and $V_\iota\ge2^{18}$ and $\Omega_\iota\ge\max(2^{34},512V_\iota)$ by Lemma~\ref{lem:schedule}.

\subsection{The fresh law and the Case~3 events}
In Case~3 the path is restarted at a boundary point $p\in\mathcal P$ after a first passage over height $\omega\in\N$; the law $\mathsf F_\omega$ dominates the paid first passage of Section~\ref{sec:c3-paid} and serves for tail and packing bounds.

\begin{definition}[Fresh law]\label{def_tr_fresh_law}\label{def_tr_atoms}\label{def_tr_fresh_path}\label{def_tr_white_count}
The \emph{atoms} are the pairs $a=(x,\mathbf b)$ with $x\in\mathcal P$ and $\mathbf b=(b^1,\ldots,b^J)\in\mathfrak B^J$. The \emph{fresh law} is $\Prob_{p,\omega}(a)=\mathsf F_\omega(x)\mathfrak q(\mathbf b)$, and $\Prob_{p,\omega}(\mathcal Q)=\sum_{a\in\mathcal Q}\Prob_{p,\omega}(a)$. The \emph{fresh path} and its accumulated reward are $y^p_u(a)=\mathsf y_u(p+x,\mathbf b)$ and $\operatorname{Rw}^p_u(a)=\operatorname{Rw}(p+x,\mathbf b;u)$.
\end{definition}

By Lemmas~\ref{lem_rn_fp_mass}(1) and~\ref{lem_rn_hold_mass}(5), $\Prob_{p,\omega}$ is a probability, and every fresh path is complete. Splitting $\mathbf b$ after $k\le J$ holds and grouping by hold points (Lemma~\ref{lem_tr_concat}(1), \eqref{eq:fbc-eta}) gives, for $\Psi\ge0$,
\begin{equation}\label{eq:c3-marginal}
\sum_a\Prob_{p,\omega}(a)\Psi\bigl(x,(\operatorname{pt}(b^1),\ldots,\operatorname{pt}(b^k))\bigr)=\sum_x\mathsf F_\omega(x)\sum_{\mathbf h\in\mathcal P^k}\eta^{\otimes k}(\mathbf h)\Psi(x,\mathbf h).
\end{equation}

\begin{definition}[Case~3 events]\label{def_tr_low}\label{def_tr_bad}\label{def_tr_clear}\label{def_tr_oversize_hit}
For $p\in\mathcal P$ and $m\in\N$ let
\begin{align*}
\mathrm{Low}^p&=\{a:\ \operatorname{Rw}^p_{P_\iota-1}(a)\le T_\iota\},\qquad
\mathrm{Bad}^p_m=\{a:\ 400\,(j(y^p_{P_\iota}(a))-j(p))\ge317m\},\\
\mathrm{Clr}&=\Bigl\{a:\ \sum_{i=u+1}^{u+h_\iota(u)}l(\operatorname{pt}(b^i))\le\frac{13}9\beta_\iota(u)\text{ for some }u\text{ with }u+h_\iota(u)\le P_\iota-1\Bigr\}.
\end{align*}
An atom has an \emph{oversize hit} at time $u\le P_\iota-1$ if $y^p_u(a)\in\Delta$ for some $\Delta\in\mathfrak T$ with $S_\Delta\ge\beta_\iota(u)$.
\end{definition}

Off $\mathrm{Bad}^p_m$ the advance $j(y^p_{P_\iota})-j(p)$ stays below $\frac{317}{400}m$, so the factor $\max(m-\cdot,1)^{-A_\iota}$ of the boundary reduction stays comparable to $m^{-A_\iota}$; without oversize hits and slow clearing the path climbs out of every triangle it enters on schedule.

\subsection{The trace times come on schedule}
\begin{lemma}[The trace times come on schedule]\label{lem_tr_survival_time}\label{lem_tr_next_stop}\label{lem_tr_survival_first_hit}\label{lem_tr_survival_domain}
Let $p\in\mathcal P$, $m\in\N$ with $j(p)+m=J$, $P_\iota\le J$, and let $a=(x,\mathbf b)\in\mathrm{Low}^p\setminus\mathrm{Bad}^p_m$ with $\mathfrak q(\mathbf b)\ne0$; write $y_u=y^p_u(a)$.
\begin{enumerate}
\item $j(y_u)\le J$ for $u\le P_\iota$, and every set of $T_\iota+1$ consecutive times in $[1,P_\iota-1]$ contains a hit. In particular $u_1\le p_0$.
\item Let $q\le p_{r_\iota}$ be a hit with $\mathfrak g_\iota(q)\le P_\iota-1$ and no oversize hit at $q$, and suppose $a\notin\mathrm{Clr}$. Then there is a hit $c$ with $q<c\le\mathfrak g_\iota(q)$ and $l(y_c)>l_*(y_q)$.
\item If $a\notin\mathrm{Clr}$, $0\le k\le r_\iota$ and $a$ has no oversize hit at a time $u\le p_{k-1}$, then the fresh path has at least $k+1$ trace times and $u_i\le p_{i-1}$ for $1\le i\le k+1$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) As $a\notin\mathrm{Bad}^p_m$, $j(y_{P_\iota})<j(p)+m=J$, and $j(y_u)$ increases with $u$. By Lemma~\ref{lem_tr_concat}(5) the number of white points among $y_1,\ldots,y_{P_\iota-1}$ is at most $\operatorname{Rw}^p_{P_\iota-1}(a)\le T_\iota$, so a run of $T_\iota+1$ times contains a point which is not white, hence black. As $T_\iota+1=p_0\le P_\iota-1$, $u_1\le p_0$.

(2) Let $\Delta=\Delta(y_q)$; then $y_q\in\Delta$, $l_\Delta=l_*(y_q)$ and $S_\Delta<\beta_\iota(q)$. Membership gives $\operatorname{gap}(y_q)\log2\le S_\Delta$, and $\log2>\frac9{13}$, so $\operatorname{gap}(y_q)<\frac{13}9\beta_\iota(q)$. As $a\notin\mathrm{Clr}$ and $q+h_\iota(q)\le P_\iota-1\le J$, $l(y_{q+h_\iota(q)})-l(y_q)>\frac{13}9\beta_\iota(q)$, so $l(y_u)>l_*(y_q)$ for $u\ge q+h_\iota(q)$ (Lemma~\ref{lem_tr_concat}(3)). By (1) the run $[q+h_\iota(q)+1,\mathfrak g_\iota(q)]$ contains a hit.

(3) By induction on $i$: (1) gives $u_1\le p_0$, and if $u_i\le p_{i-1}$ with $i\le k$, then $\mathfrak g_\iota(u_i)\le\mathfrak g_\iota(p_{i-1})=p_i\le P_\iota-1$ and there is no oversize hit at $u_i$, so (2) gives $u_{i+1}\le p_i$.
\end{proof}

\begin{lemma}[Discounted mass at the trace times]\label{lem_tr_discounted_trace}\label{lem_tr_trace_event}
Let $p\in\mathcal P$, $k\in\N$, $\phi\ge0$ on $\mathcal P$, $D\subseteq\mathcal P$, and let $\mathcal S$ be a set of atoms $(x,\mathbf b)$ with $x\in D$ whose fresh path has at least $k+1$ trace times, with $u_{k+1}\le P_\iota-1$. Then
\[
\sum_{(x,\mathbf b)\in\mathcal S}\phi(x)\mathfrak q(\mathbf b)e^{-z\operatorname{Rw}^p_{P_\iota-1}(x,\mathbf b)}\le\Bigl(\frac{77}{100}\Bigr)^k\sum_{x\in D}\phi(x).
\]
\end{lemma}
\begin{proof}
As the accumulated reward is nondecreasing, $e^{-z\operatorname{Rw}^p_{P_\iota-1}}\le\mathcal Z_{k+1}(p+x,\mathbf b)$. Enlarge $\mathcal S$ to all atoms with $x\in D$ and apply Lemma~\ref{lem_tr_lemma79}(2) with $L=J$.
\end{proof}

\begin{lemma}[Slow clearing is rare]\label{lem_tr_clear_mass}\label{lem_tr_vpgf_clear}\label{lem_tr_ver_low_clear}
Let $p\in\mathcal P$, $\omega\in\N$ and $P_\iota\le J$. Then $\Prob_{p,\omega}(\mathrm{Clr})\le E^{\mathrm{cl}}_\iota$, with $E^{\mathrm{cl}}_\iota$ as in Definition~\ref{def_c3_error}.
\end{lemma}
\begin{proof}
Put $y=y^{\mathrm{cl}}_\iota$, $v=v^{\mathrm{cl}}_\iota$ (Definition~\ref{def_c3_allowances}). Fix $u$ with $u+h\le P_\iota-1$, $h=h_\iota(u)$, $Y=\frac{13}9\beta_\iota(u)$. By \eqref{eq:c3-marginal} the atoms with $\sum_{i=u+1}^{u+h}l(\operatorname{pt}(b^i))\le Y$ have mass at most $\sum_{\mathbf h\in\mathcal P^h}\eta^{\otimes h}(\mathbf h)\mathbf 1[\sum l(\mathbf h_i)\le Y]\le y^{-Y}\mathsf V(y)^h\le y^{vh-Y}$, by Lemma~\ref{lem_c3_gates}(3). If $p_{i-1}<u\le p_i$, then $\beta_\iota(u)=S_i$ and $h_\iota(u)=h_\iota(p_i)$, so $vh-Y=t_i/(1-y)$ with $t_i=t^{\mathrm{cl}}_i(\iota)>0$, and $\log y\le-(1-y)$ gives $y^{vh-Y}\le e^{-t_i}\le1/P_{80}(t_i)$ (Lemma~\ref{lem_s03_log3_bounds}(4)). The admissible $u$ in the block $(p_{i-1},p_i]$ ($[0,p_0]$ for $i=0$) are those with $u\le P_\iota-1-h_\iota(p_i)$, and their number is $n^{\mathrm{cl}}_i(\iota)$. Sum over the blocks.
\end{proof}

\subsection{Row geometry of triangles}
For a triangle $\Delta$ and $l\in\Z$ put $\tip_\Delta=l_\Delta-S_\Delta/\log2$ and $\row_\Delta(l)=j_\Delta+\lambda(l-\tip_\Delta)$, the height at which the hypotenuse meets the left edge and the right end of row $l$. After a first passage over height $\omega$ the fresh path lies a little above the top edge of $\Delta$, about $\omega/4$ to the right, while the rows of $\Delta$ widen by $\lambda\omega$ over that height. Making explicit the geometric steps of the proof of \cite[Lemma~7.10]{Tao}, we show that large triangles met there have tips at or above $l_\Delta$ and corners in well-separated columns.

\begin{lemma}[Rows of a triangle]\label{lem_c3_row_mem}\label{lem_c3_row_bound}
Let $\Delta$ be a triangle and $(j,l)\in\mathcal P$ with $l\le l_\Delta$. Then $(j,l)\in\Delta$ if and only if $j_\Delta\le j\le\row_\Delta(l)$. Every $(j,l)\in\Delta$ satisfies $l\ge\tip_\Delta$ and $(j-j_\Delta)\log9\le(l-\tip_\Delta)\log2$.
\end{lemma}
\begin{proof}
Since $S_\Delta-(l_\Delta-l)\log2=(l-\tip_\Delta)\log2$, the third membership condition reads, as in \cite[(7.65)]{Tao}, $(j-j_\Delta)\log9\le(l-\tip_\Delta)\log2$, that is, $j\le\row_\Delta(l)$. With $j\ge j_\Delta$ it forces $l\ge\tip_\Delta$.
\end{proof}

\begin{lemma}[Tips of nearby triangles]\label{lem_c3_close}\label{lem_c3_bridge}
Let $\Delta\ne\Delta'$ be members of $\mathfrak T$, $p\in\Delta$ and $\omega=\operatorname{gap}(p)$. Let $(j,l)\in\Delta'$ with $l_\Delta\le l\le l_\Delta+W$ and $|j-(j(p)+\omega/4)|\le Y$, where $W,Y\ge0$ and $Y+\lambda W+1\le\omega\lambda_0$. Then $\tip_{\Delta'}\ge l_\Delta$.
\end{lemma}
\begin{proof}
Suppose $\tip_{\Delta'}<l_\Delta$; as in the proof of \cite[Lemma~7.10]{Tao}, we find a point in both triangles, contradicting Proposition~\ref{lem_bk_cover}. Put $\bar\jmath=\row_{\Delta'}(l_\Delta)>j_{\Delta'}$. By Lemma~\ref{lem_c3_row_mem}, $j\le\row_{\Delta'}(l)\le\bar\jmath+\lambda W$. Let $j'=\min(j,\floor{\bar\jmath})$; then $j_{\Delta'}\le j'\le\bar\jmath$, $0\le j-j'\le\lambda W+1$, and $(j',l_\Delta)\in\Delta'$ as $l_\Delta\le l\le l_{\Delta'}$. On the other hand $\lambda_0\le\frac14$, so $Y+\lambda W+1\le\omega/4$; hence $j'\ge j(p)\ge j_\Delta$ and $j'\le j(p)+(\frac14+\lambda_0)\omega=j(p)+\lambda\omega$. Multiplying by $\log9$ and using the membership of $p$, $(j'-j_\Delta)\log9\le(j(p)-j_\Delta)\log9+\omega\log2\le S_\Delta$, so $(j',l_\Delta)\in\Delta$ as well.
\end{proof}

For $\Delta\in\mathfrak T$ and reals $\mathsf S$ and $W\ge0$, the \emph{anchor set} $\operatorname{Anc}(\Delta,\mathsf S,W)\subseteq\Z$ consists of the $j_{\Delta'}$ of the $\Delta'\in\mathfrak T$ with $S_{\Delta'}\ge\mathsf S$ and $l_\Delta\le\tip_{\Delta'}\le l_\Delta+W$.

\begin{lemma}[Anchors are separated]\label{lem_c3_anchor_sep}
Let $\Delta\in\mathfrak T$, and let $W\ge0$ and $\mathsf S>0$ be reals with $\mathsf A=b_{\mathrm{an}}\mathsf S-W-1>0$. Distinct elements $\zeta<\zeta'$ of $\operatorname{Anc}(\Delta,\mathsf S,W)$ satisfy $\zeta'-\zeta>\lambda\mathsf A$.
\end{lemma}
\begin{proof}
Let $\Delta',\Delta''$ define $\zeta$ and $\zeta'$; they are distinct. As in the proof of \cite[Lemma~7.10]{Tao}, we compare their rows at the height $\hat l=l_\Delta+\floor{\mathsf S/\log2}$. Since $b_{\mathrm{an}}<1/\log2$ (Lemma~\ref{lem_c3_gates}(4)), $\floor{\mathsf S/\log2}>\mathsf S/\log2-1>W$, so $\tip_{\Delta'},\tip_{\Delta''}\le l_\Delta+W<\hat l$ and $l_{\Delta'}=\tip_{\Delta'}+S_{\Delta'}/\log2\ge\hat l$, and likewise for $\Delta''$. By Lemma~\ref{lem_c3_row_mem}, $(\zeta',\hat l)\in\Delta''$; if $\zeta'\le\row_{\Delta'}(\hat l)$, then $(\zeta',\hat l)\in\Delta'$ as well, contradicting Proposition~\ref{lem_bk_cover}. Hence $\zeta'-\zeta>\lambda(\hat l-\tip_{\Delta'})\ge\lambda(\mathsf S/\log2-1-W)>\lambda\mathsf A$.
\end{proof}

\subsection{The paid first passage}\label{sec:c3-paid}
In Tao's argument the reward of the first passage above the top edge is discarded. We keep it: the first passage then has total mass less than $\mathsf q_{\mathrm{mass}}$ at large gaps (Lemma~\ref{lem_c3_initial_mass}), which pays for most of the budget. For $v\in\mathcal P$ put $\mathsf H(v)=\mathsf Q(v)/\mathsf w(v)$, and for a black point $e$ with $\omega=\operatorname{gap}(e)$ define the \emph{paid first passage}
\[
\widetilde{\mathsf F}_e(x)=\sum_{\mathbf f\in\Pi_\omega:\ \operatorname{pt}_{|\mathbf f|}(\mathbf f)=x}\mathfrak q(\mathbf f)e^{-z\operatorname{Rw}(e,\mathbf f;|\mathbf f|)},\qquad\widetilde\Prob_e(x,\mathbf b)=\widetilde{\mathsf F}_e(x)\mathfrak q(\mathbf b).
\]
As rewards are nonnegative, $0\le\widetilde{\mathsf F}_e\le\mathsf F_\omega$ by \eqref{eq:tr-passage-law}, so $\widetilde\Prob_e\le\Prob_{e,\omega}$.

\begin{lemma}[Paid continuation]\label{lem_c3_continuation}\label{lem_ch_Q_continuation}\label{lem_c3_paid_passage}
Let $e$ be black and $1\le L\le J$. Then
\[
\mathsf Q(e)\le\sum_a\widetilde\Prob_e(a)\,e^{-z\operatorname{Rw}^e_{L-1}(a)}\,\mathsf Q(y^e_L(a)).
\]
\end{lemma}
\begin{proof}
By Lemma~\ref{lem_ch_Q_range}(2) and \eqref{eq:tr-wI}, $\mathsf H(v)=\sum_b\mathfrak q(b)e^{-z\operatorname{rw}(v,b)}\mathsf H(v+\operatorname{pt}(b))$ for every $v\in\mathcal P$, and iterating, $\mathsf H(v)=\sum_{\mathbf b\in\mathfrak B^K}\mathfrak q(\mathbf b)e^{-z\operatorname{Rw}(v,\mathbf b;K)}\mathsf H(v_{\mathbf b})$ (Lemma~\ref{lem_tr_concat}(1),(2)). Apply the one-step identity at $e$ and expand only the lists whose holds all end at height at most $l(e)+\omega$; after $\floor{\omega/4}+1$ steps none remain (Lemma~\ref{lem_tr_concat}(3)), and the expanded terms are exactly the lists of $\Pi_\omega$. As $e$ is black, $\mathsf w(e)=1$, so $\mathsf Q(e)=\sum_x\widetilde{\mathsf F}_e(x)\mathsf H(e+x)$. For $o=e+x$, the iterated identity with $K=L$ and \eqref{eq:tr-wI} for the last hold give $\mathsf H(o)\le\sum_{\mathbf b\in\mathfrak B^L}\mathfrak q(\mathbf b)e^{-z\operatorname{Rw}(o,\mathbf b;L-1)}\mathsf Q(o_{\mathbf b})$, as $\mathsf I\le1$. Extending $\mathbf b$ to $J$ holds changes neither factor (Lemma~\ref{lem_tr_concat}(1),(2)).
\end{proof}

\subsection{The paid mass of a long first passage}
A first passage over a long gap $\omega$ first crosses height $\omega$ at a raw letter $c$, raw index $r$ and overshoot $o$ (Lemma~\ref{lem_tr_passage_raw3}). For $r\le\floor{9\omega/32}$ the angles at the crossing point and at the following raw positions of the same hold, up to height $17$ above the top edge, are determined by seventeen bits of the column-top residue up to a perturbation below $10^{-6}$; the paid factors there are bounded by cost tables which are periodic in $r$, and averaging them against the rows of raw-prefix masses gives the bound $\mathsf q_{\mathrm{mass}}$.

\begin{lemma}[Narrow envelopes]\label{lem_c3_narrow_cells}\label{def_c3_narrow_table}
Let $U'$ be the envelope table with $U'_{1,2}=2^{-16}$ and the other entries
\[
\begin{array}{c|rrrrrr}
s\backslash t&2&3&4&5&6&7\\\hline
1&&.333340&.500010&&&\\
2&.707108&.333337&.353560&&&\\
3&.923880&.577352&.461943&&&\\
4&.980786&.883638&.604555&&&\\
5&.995185&.970239&.867542&&&\\
6&.998796&.992518&.965743&.864601&&\\
7&&&&&.868067&\\
8&&&&&&.874299
\end{array}
\]
Then $\Phi_t((b+\beta)/2^s)\le U'_{s,t}$ for every $(s,t)$ in $U'$, every odd $b$ and every real $|\beta|\le10^{-6}$. Put $\delta'_{c,o}=\min\{a_{c,o}[U']/(c-1),1-2^{-16}\}$; then $\Phi^{\mathrm{cap}}_c((b+\beta)/2^o)\le1-\delta'_{c,o}$ for $3\le c\le16$, $1\le o\le c$.
\end{lemma}
\begin{proof}
For $(1,2)$, $\Phi_2((b+\beta)/2)=|\sin(\pi\beta/2)|\le\frac{11}7\cdot10^{-6}<2^{-16}$. For the other pairs let $f=\Phi_t^2$; then $|f'|\le\frac{4\pi}{t^2}\sum_{i<j<t}(2^j-2^i)<L_{s,t}=\frac{13}{t^2}\sum_{i<j<t}(2^j-2^i)$, so $f((b+\beta)/2^s)\le f(b/2^s)+L_{s,t}10^{-6}/2^s$. Bounding $f$ at the finitely many centres $b/2^s$, $1\le b<2^s$ odd, by the cosine bounds of Lemma~\ref{lem_tr_cap_lipschitz}(2), the $20$ exact comparisons with $(U'_{s,t})^2$ hold; the smallest margin is at $(2,4)$, where $f(\frac14)=\frac18$ and $\frac18+\frac{13\cdot23}{16}\cdot\frac{10^{-6}}4<0.353560^2$. The second claim follows from Lemma~\ref{lem_tr_packet_bound}, as $\Phi^{\mathrm{cap}}_c=2^{-16}$ when $\Phi_{c-1}<2^{-16}$.
\end{proof}

\begin{lemma}[Rows and residues]\label{lem_c3_row_tail_exp}\label{lem_c3_narrow_row}\label{lem_c3_binom_residue}\label{lem_c3_row_residue}\label{lem_c3_nine_orbit}\label{lem_c3_nine_valuation}\label{lem_c3_cyc_interval}\label{lem_c3_cyc_row}\label{lem_c3_row_pack}
Let $l\ge2$ and put $\mathsf R_l(r)=\mathsf R(r-1,l)$ for $r\ge1$, so $\mathsf R_l(1)=0$, $\mathsf R_l(r)=\binom{l-1}{2r-3}2^{-l}$ for $r\ge2$ and $\sum_r\mathsf R_l(r)=\frac14$.
\begin{enumerate}
\item If $\omega\ge680$ and $\omega-127\le l\le\omega$, then $\sum_{r>\floor{9\omega/32}}\mathsf R_l(r)\le e^{-2\omega/289}$, which is at most $37/\omega$ for $\omega\ge1129$.
\item $9^{2^{14}}\equiv1\pmod{2^{17}}$, and every odd $M$ is $\equiv9^as\pmod{2^{17}}$ for some $0\le a<2^{14}$ and $s\in\{1,3,5,7\}$, $s\equiv M\pmod 8$.
\item For $L=2^{14}$ and $\mathsf f:\N\to[0,1]$ of period $L$, $\sum_r\mathsf R_l(r)\mathsf f(r)\ge\frac1{4L}\sum_{a<L}\mathsf f(a)-8192e^{-(l-1)/2^{29}}$.
\item Let $\mathsf f:\N\to[0,1]$ have period $L\ge1$, mean $\mu$, and \emph{range} $D=\max_{k\le L}Q(k)-\min_{k\le L}Q(k)$, $Q(k)=\sum_{j<k}(\mathsf f(j)-\mu)$. Then $|\sum_{k=u}^{u+t-1}\mathsf f(k)-t\mu|\le D$ for all $u,t\in\N$, and for $a\in\N$,
\[
\sum_{r\ge1}\mathsf R_l(r)\mathsf f(r+a)\ge\frac\mu4-\frac D{\sqrt{2(3l-1)}}.
\]
If moreover $N\ge1$, $\mathsf d\ge N$, $Z\subseteq\Z$ has pairwise distances at least $\mathsf d$ and $\mathcal V=\{\zeta+i:\zeta\in Z,0\le i<N\}$, then
\[
\sum_{r\in\mathcal V}\mathsf R_l(r)\mathsf f(r+a)\le(\mu N+D)\Bigl(\Bigl(1+\frac{N-2}{\mathsf d}\Bigr)\frac1{\sqrt{2(3l-1)}}+\frac1{4\mathsf d}\Bigr).
\]
\end{enumerate}
\end{lemma}
\begin{proof}
(1) The omitted part is at most $\frac12\Prob(X\ge2\floor{9\omega/32}-1)$ for $X$ binomial with parameters $l-1,\frac12$; the threshold exceeds the mean by at least $\frac\omega{16}-\frac52\ge\frac\omega{17}$, and Hoeffding's inequality (Lemma~\ref{lem_rn_hoeffding}) gives $2e^{-2\omega/289}$. Then $e^y\ge y^2/2$ gives the second bound. (2) By induction, $2^{j+3}$ exactly divides $9^{2^j}-1$; so $9$ has order $2^{14}$ modulo $2^{17}$, and its powers times $s$ are the $2^{14}$ residues $\equiv s\pmod8$. (3) $r\equiv a\pmod L$ if and only if $2r-3\equiv2a-3\pmod{2L}$, so the mass of a class is $\frac12\Prob(X\equiv2a-3\pmod{2^{15}})$, and by orthogonality of the characters of $\Z/2^{15}$ and $|\cos(\pi k/m)|\le\cos(\pi/m)\le e^{-2/m^2}$ this is within $\frac12e^{-(l-1)/2^{29}}$ of $1/(4L)$; sum over the classes. (4) $Q(k+L)=Q(k)$, so the interval sum is $Q(u+t)-Q(u)$. The binomial coefficients are unimodal, so every level set $\{\mathsf R_l\ge\mathsf v\}$, $\mathsf v>0$, is an interval of integers, and $\mathsf R_l=\sum_i(\mathsf v_i-\mathsf v_{i-1})\mathbf 1_{I_i}$ over the distinct values $0=\mathsf v_0<\mathsf v_1<\cdots$; here $\sum_i(\mathsf v_i-\mathsf v_{i-1})|I_i|=\frac14$ and $\sum_i(\mathsf v_i-\mathsf v_{i-1})=\max\mathsf R_l\le(2(3l-1))^{-1/2}$ (Lemma~\ref{lem_rn_binom_row}). Apply the interval bound on each $I_i$. For the second inequality, an interval of $k$ integers meets at most $1+(k+N-2)/\mathsf d$ of the blocks of $\mathcal V$, and each intersection carries at most $\mu N+D$.
\end{proof}

For the cost tables, the retained factors along the final hold are bounded as follows. For $h\ge1$ and real $X$ define, by downward recursion, the \emph{future cost} $\mathrm{cf}_h(X)=1$ for $h\ge15$ and, for $h\le14$,
\[
\mathrm{cf}_h(X)=1-\sum_{d=2}^{17-h}\mathfrak q(d)\Bigl[1-\Phi^{\mathrm{cap}}_d\Bigl(\frac X{2^{h+d}}\Bigr)\cdot\begin{cases}\mathrm{cf}_{h+d}(9X)&d\notin\{4,5\},\ h+d\le15,\\1&\text{otherwise,}\end{cases}\Bigr],
\]
with Lipschitz constant $\mathsf L_h=2^{-h}\sum_{d=3}^{17-h}\mathfrak q(d)\ell_d2^{-d}+9\sum_{d\notin\{4,5\},\,d\le15-h}\mathfrak q(d)\mathsf L_{h+d}$ ($\mathsf L_h=0$ for $h\ge15$); put $\mathrm{xc}_{c,o}(X)=\Phi^{\mathrm{cap}}_c(X/2^o)$ for $c\in\{4,5\}$ and $\mathrm{xc}_{c,o}(X)=\Phi^{\mathrm{cap}}_c(X/2^o)\mathrm{cf}_o(9X)$ otherwise. Let $\mathrm{cf}^+_h(X)$ be defined by the same recursion for integers $X$ with $\Phi^{\mathrm{cap}}$ replaced by $\overline U$ (Lemma~\ref{lem_tr_cap_lipschitz}(2), cosine bounds rounded up on the mesh $10^{-18}$) and each value rounded up on the mesh $10^{-8}$. For $2\le c\le16$, $1\le o\le c$ and odd $m$, the \emph{cost table} $\mathrm{ct}_{c,o}(m)$ is the least of: $1$; if $c\ge3$, $1-\delta'_{c,o}$ and $\overline U_c(m/2^o)+\ceil{10^8\cdot10^{-6}\ell_c2^{-o}}10^{-8}$; and, if $c\notin\{4,5\}$, $\ceil{10^8\overline U_c(m/2^o)\mathrm{cf}^+_o(9m)}10^{-8}+\ceil{10^2(\ell_c2^{-o}+9\mathsf L_o)}10^{-8}$. All arguments of $\overline U$ are multiples of $2^{-17}$, so $\mathrm{ct}_{c,o}(m)$ depends only on $m\bmod2^{17}$. For $s\in\{1,3,5,7\}$ let $\mu_{c,o,s}$ and $\mathrm{rg}_{c,o,s}$ be the mean and the range, in the sense of Lemma~\ref{lem_c3_row_tail_exp}(4), of the sequence $k\mapsto\mathrm{ct}_{c,o}(9^ks)$ of period $2^{14}$, and put
\[
\mathsf S^{\mathrm h}_s=\sum_{c=2}^{16}\mathfrak q(c)\sum_{o=1}^c(1-\mu_{c,o,s}),\qquad\mathsf D^{\mathrm h}_s=\sum_{c=2}^{16}\mathfrak q(c)\sum_{o=1}^c\mathrm{rg}_{c,o,s}.
\]

\begin{lemma}[Cost of an early crossing]\label{lem_c3_h17_angle}\label{lem_c3_h17_crossing_cost}\label{lem_c3_h17_table_bound}\label{lem_c3_h17_row_cost}\label{lem_c3_h17_values}
\leavevmode
\begin{enumerate}
\item Let $e$ be black with $\omega=\operatorname{gap}(e)\ge224$, let $\hat e=(j(e),l_*(e))$ and $N=3^n\vartheta(\hat e)$, and let $M_0$ be odd with $2^{17}\mid3^nM_0+N$. For $2\le c\le16$, $1\le o\le c$ and $1\le r\le\floor{9\omega/32}$,
\[
\sum_{\mathbf f\in\mathcal X_\omega(c,o,r)}\mathfrak q(\mathbf f)e^{-z\operatorname{Rw}(e,\mathbf f;|\mathbf f|)}\le\mathfrak q(c)\mathsf R(r-1,\omega+o-c)\,\mathrm{ct}_{c,o}(9^rM_0).
\]
\item The aggregates are
\[
(\mathsf S^{\mathrm h}_s,\mathsf D^{\mathrm h}_s)=\begin{cases}\bigl(\frac{149160843578876007}{53687091200000000},\frac{90751350494755481}{21474836480000000}\bigr),&s\in\{1,7\},\\[3pt]\bigl(\frac{319022353342658719}{107374182400000000},\frac{258514465939645767}{53687091200000000}\bigr),&s\in\{3,5\}.\end{cases}
\]
\end{enumerate}
\end{lemma}
\begin{proof}
(1) By Lemma~\ref{lem:odd-dyadic-exit}(c), $N$ is odd and $|\vartheta(\hat e)|\le\varepsilon2^{-\omega}$. Residue transport as in Lemma~\ref{lem_tr_tree_angle}(1) gives $\vartheta(j(e)+s',l_*(e)+h)\equiv9^{s'}(M_0+\vartheta(\hat e))/2^h$ for $s'\ge0$, $0\le h\le17$. Put $x=9^r(M_0+\vartheta(\hat e))$; then $|9^r\vartheta(\hat e)|\le2^{16r/5}\varepsilon2^{-\omega}<2^{-\omega/10}<10^{-6}$. By Lemma~\ref{lem_tr_passage_raw3}(2), a list of $\mathcal X_\omega(c,o,r)$ has raw word $\mathbf a\,c\,\mathbf s$. The crossing point $e+(r,\omega+o)$ and the points of the next raw letters $\mathbf s_1,\mathbf s_2,\ldots$ up to height $15$ above $l_*(e)$ (at most seven of them, as raw letters are at least $2$) lie within raw index $\floor{9\omega/32}+7\le f_\omega$ of $e$, hence have $j\le J$ (Lemma~\ref{lem:odd-dyadic-exit}). Their factors are therefore at most $\Phi^{\mathrm{cap}}_c(x/2^o)$, $\Phi^{\mathrm{cap}}_{\mathbf s_1}(9x/2^{o+\mathbf s_1})$, \ldots, the last retained one being at height at most $17$. Discarding the other rewards and summing over $\mathbf s$ with the hold-word masses gives, by induction on the height, at most $\mathfrak q(c)\mathsf R(r-1,\omega+o-c)\mathrm{xc}_{c,o}(x)$. It remains to show $\mathrm{xc}_{c,o}(m+\beta)\le\mathrm{ct}_{c,o}(m)$ for $m=9^rM_0$ and $|\beta|\le10^{-6}$. The value $1$ and the packet value hold by Lemma~\ref{lem_c3_narrow_cells}; the direct value by Lemma~\ref{lem_tr_cap_lipschitz}(1),(2); and the joint value because $\mathrm{xc}_{c,o}$ is a product of two $[0,1]$-valued factors with Lipschitz constants $\ell_c2^{-o}$ and $9\mathsf L_o$ (by induction, as in Lemma~\ref{lem_tr_tree_angle}(4)), and $\mathrm{cf}_h\le\mathrm{cf}^+_h$ (by induction).

(2) This is a finite computation in exact rational arithmetic. The cosine bounds are needed only at the $2^{16}+1$ turns $j/2^{17}$, $0\le j\le2^{16}$; the arrays $\mathrm{cf}^+_h$, $14\ge h\ge1$, on the $2^{16}$ odd residues modulo $2^{17}$ are computed in decreasing order of $h$; then the $135$ tables $\mathrm{ct}_{c,o}$ on the odd residues ($131050$ distinct direct values and $8126464$ distinct joint values), and the $540$ orbit sequences $\mathrm{ct}_{c,o}(9^ks\bmod2^{17})$, $k<2^{14}$, which give $\mu_{c,o,s}$, $\mathrm{rg}_{c,o,s}$ and the four pairs displayed.
\end{proof}

\begin{lemma}[Paid mass of a long first passage]\label{lem_c3_initial_mass}\label{lem_c3_future_mass}
Let $e$ be black and $\omega=\operatorname{gap}(e)$. If $\omega\ge2^{34}$, then $\sum_x\widetilde{\mathsf F}_e(x)<\mathsf q_{\mathrm{mass}}=\frac{38177}{125000}$. If $\omega\ge4096$, then $\sum_x\widetilde{\mathsf F}_e(x)<b_*$ (Definition~\ref{def_eps_star}).
\end{lemma}
\begin{proof}
Choose $M_0$ as in Lemma~\ref{lem_c3_h17_angle}(1) and $s,a$ with $M_0\equiv9^as\pmod{2^{17}}$ (Lemma~\ref{lem_c3_row_tail_exp}(2)), and put $\bar r=\floor{9\omega/32}$. By Lemma~\ref{lem_tr_passage_raw3}, the classes $\mathcal X_\omega(c,o,r)$ partition $\Pi_\omega$ with masses $\mathfrak q(c)\mathsf R(r-1,\omega+o-c)$ of total $1$. Bounding the discount by $1$ outside $2\le c\le16$, $r\le\bar r$, and by Lemma~\ref{lem_c3_h17_angle}(1) there,
\[
\sum_x\widetilde{\mathsf F}_e(x)\le1-\sum_{c=2}^{16}\mathfrak q(c)\sum_{o=1}^c\sum_{r=1}^{\bar r}\mathsf R(r-1,l_{c,o})\bigl(1-\mathrm{ct}_{c,o}(9^{r+a}s)\bigr),\qquad l_{c,o}=\omega+o-c.
\]
Each row $l=l_{c,o}$ lies in $[\omega-15,\omega]$. If $\omega\ge2^{34}$, Lemma~\ref{lem_c3_row_tail_exp}(3),(1) bound each inner sum below by $\frac14(1-\mu_{c,o,s})-E$ with $E=8192(\frac38)^{31}+37/2^{34}$ (as $e^{-(l-1)/2^{29}}\le e^{-31}<(\frac38)^{31}$), so, with $\sum_{c=2}^{16}c\,\mathfrak q(c)=\frac{65459}{16384}\le4$,
\[
\sum_x\widetilde{\mathsf F}_e(x)\le1-\frac{\mathsf S^{\mathrm h}_s}4+4E<\frac{38177}{125000}
\]
by Lemma~\ref{lem_c3_h17_angle}(2) and exact arithmetic. If $\omega\ge4096$, Lemma~\ref{lem_c3_row_tail_exp}(4) (with $\mathsf f(k)=1-\mathrm{ct}_{c,o}(9^ks)$, of mean $1-\mu_{c,o,s}$ and range $\mathrm{rg}_{c,o,s}$) and (1) give instead
\[
\sum_x\widetilde{\mathsf F}_e(x)\le1-\frac{\mathsf S^{\mathrm h}_s}4+\frac{\mathsf D^{\mathrm h}_s}{\sqrt{2(3\omega-46)}}+\frac{65459}{16384}e^{-2\omega/289}\le1-\frac{\mathsf S^{\mathrm h}_s}4+\frac{\mathsf D^{\mathrm h}_s}{156}+\frac{65459}{16384\cdot2^{40}},
\]
using $2(3\omega-46)\ge156^2$ and $e^{28}>2^{40}$; the right side is $0.33250\ldots$ for $s\in\{1,7\}$ and $0.28808\ldots$ for $s\in\{3,5\}$, both below $b_*$.
\end{proof}

\subsection{Deviations, the initial filter and the packing estimate}
Outside a small deviation event the first passage and the next holds stay close to their typical displacements, so a visit to a large triangle pins the column of the first passage near an anchor (Lemma~\ref{lem_c3_near}), and the anchors are sparse. The allowances below are affine in the number $v$ of holds; their slopes are chosen so that the generating functions of Lemma~\ref{lem_c3_gates}(3) control the deviations along the whole schedule at once.

\begin{definition}[Case~3 allowances]\label{def_c3_allowances}\label{def_s02_Xo}\label{def_s02_Xl}\label{def_s02_Xd}\label{def_s02_Wtot}
For each index the allowances are $X^{\mathrm o}_\iota$, $X^{\mathrm l}_\iota(v)=X^{\mathrm l}_\iota(0)+s^{\mathrm v}_\iota v$, $X^{\mathrm d}_\iota(v)=X^{\mathrm d}_\iota(0)+s^{\mathrm d}_\iota v/4$ and $W_\iota(v)=X^{\mathrm o}_\iota+X^{\mathrm l}_\iota(v)$, with the following constants:
\[
\begin{array}{c|cccccc}
\iota&X^{\mathrm o}_\iota&X^{\mathrm l}_\iota(0)&s^{\mathrm v}_\iota&y^{\mathrm v}_\iota&X^{\mathrm d}_\iota(0)&s^{\mathrm d}_\iota\\\hline
\mathrm o&194&1503&\frac{6579}{500}&\frac{169}{168}&131&\frac{257}{2000}\\[2pt]
\mathrm b&182&1174&\frac{1653}{125}&\frac{144}{143}&102&\frac{383}{2500}
\end{array}
\]
\[
\begin{array}{c|cccc}
\iota&b^{\mathrm d}_\iota&H^{\mathrm{pk}}_\iota&y^{\mathrm{cl}}_\iota&v^{\mathrm{cl}}_\iota\\\hline
\mathrm o&\frac{51}{50}&35&\frac{8191}{8192}&\frac{1279}{100}\\[2pt]
\mathrm b&\frac{43}{42}&33&\frac{255}{256}&\frac{25}2
\end{array}
\]
The common constants are $b_{\mathrm{an}}=\frac{12500000000}{8664339757}$, $\mathsf q_{\mathrm{pack}}=\frac{1527079}{5000000}$ and $\Gamma_{\mathrm{pk}}=\frac{2113}{500}$. For $0\le i<r_\iota$ put $\mathsf A_i=b_{\mathrm{an}}S_i-W_\iota(p_i)-1$, $\mathsf B_i=2X^{\mathrm d}_\iota(p_i)+\frac8{25}W_\iota(p_i)+1$, $\mathsf C_i=\frac{127}{40}(2X^{\mathrm d}_\iota(p_i)+1)+W_\iota(p_i)$ and $\mathsf r_i=\frac{127}{40}(\mathsf B_i+H^{\mathrm{pk}}_\iota)/\mathsf A_i$.
\end{definition}

\begin{lemma}[Gates for the allowances]\label{lem_c3_gates}\label{lem_c3_margin}\label{lem_c3_gf_vert}\label{lem_c3_gf_drift}
\leavevmode
\begin{enumerate}
\item If $v<V_\iota$ and $\omega\ge\Omega_\iota$, then $\frac\omega{32}+X^{\mathrm d}_\iota(v)+\frac14X^{\mathrm l}_\iota(v)+\lambda W_\iota(v)+1\le\omega\lambda_0$.
\item For $0\le i<r_\iota$, $\mathsf A_i>0$ and $\mathsf B_i+H^{\mathrm{pk}}_\iota\le\frac5{16}\mathsf A_i$.
\item $\mathsf V(y^{\mathrm{cl}}_\iota)<(y^{\mathrm{cl}}_\iota)^{v^{\mathrm{cl}}_\iota}$, $\mathsf G(1,y^{\mathrm v}_\iota)<(y^{\mathrm v}_\iota)^{s^{\mathrm v}_\iota}$, and $\mathsf G((b^{\mathrm d}_\iota)^{4\varsigma},(b^{\mathrm d}_\iota)^{-\varsigma})<(b^{\mathrm d}_\iota)^{s^{\mathrm d}_\iota}$ for $\varsigma=\pm1$; and $v^{\mathrm{cl}}_\iota\alpha_\iota>\frac{13}9$.
\item $b_{\mathrm{an}}<1/\log2$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) The allowances increase with $v$, $\lambda<\frac8{25}$ and $\lambda_0\ge\frac1{16}$, so the left side is at most $\frac\omega{32}+8V_\iota\le\frac{3\omega}{64}$ provided $X^{\mathrm d}_\iota(V)+\frac14X^{\mathrm l}_\iota(V)+\frac8{25}W_\iota(V)+1\le8V$ at $V=V_\iota$; this affine inequality holds as $V_\iota\ge2^{18}$, and $\Omega_\iota\ge512V_\iota$ (Lemma~\ref{lem:schedule}); so the left side is at most $\frac\omega{16}\le\omega\lambda_0$. (2) is an exact evaluation at the $r_\iota$ schedule positions. (3) By Lemma~\ref{lem_rn_mgf_bound}(4) these generating functions are explicit rationals: $\mathsf V(\frac{8191}{8192})=\frac{6187886789300271379243896831}{6197558195857188412641546239}$, $\mathsf V(\frac{255}{256})=\frac{178454632614069375}{187461831868810367}$, $\mathsf G(1,\frac{169}{168})=\frac{9577713826824949}{8858255458075381}$, $\mathsf G(1,\frac{144}{143})=\frac{97132784504832}{88581797925983}$, and $\mathsf G$ at the four drift-free points is $\frac{106892500}{106627249}$, $\frac{393435063}{392435263}$ ($\iota=\mathrm o$), $\frac{45463572}{45304601}$, $\frac{164732957}{164140421}$ ($\iota=\mathrm b$). Raising to the denominators of the exponents turns each claim into an exact integer comparison. Finally $\frac{1279}{100}\cdot\frac{113}{1000}-\frac{13}9=\frac{743}{900000}$ and $\frac{25}2\cdot\frac3{25}-\frac{13}9=\frac1{18}$. (4) $\sum_{j\le25}x^j/j!>2$ at $x=1/b_{\mathrm{an}}$, so $e^{1/b_{\mathrm{an}}}>2$.
\end{proof}

For $\omega\in\N$ and $v\le J$, the \emph{deviation event} $\mathrm{Dev}_{\omega,v}$ is the set of atoms $(x,\mathbf b)$ with $l(x)-\omega\ge X^{\mathrm o}_\iota$, or $|j(x)-\omega/4|\ge\omega/32$, or $\sum_{k\le v}l(\operatorname{pt}(b^k))\ge X^{\mathrm l}_\iota(v)$, or $\max_{1\le u\le v}|\sum_{k\le u}(4j-l)(\operatorname{pt}(b^k))|\ge4X^{\mathrm d}_\iota(v)$. The \emph{fresh deviation event} $\mathrm{Dev}^{\mathrm{fr}}$ is the set of atoms for which some $1\le u\le\min(V_\iota-1,J)$ has $\sum_{k\le u}l(\operatorname{pt}(b^k))\ge X^{\mathrm l}_\iota(u)$ or $|\sum_{k\le u}(4j-l)(\operatorname{pt}(b^k))|\ge4X^{\mathrm d}_\iota(u)$. For $p\in\mathcal P$ and real $\mathsf S$, the \emph{large-triangle event} $\mathrm{Big}^p_{v,\mathsf S}$ is the set of atoms with $y^p_u(a)\in\Delta$ for some $u\le v$ and $\Delta\in\mathfrak T$ with $S_\Delta\ge\mathsf S$.

\begin{lemma}[Mass of the deviation events]\label{lem_c3_eprime_mass}\label{lem_c3_fresh_dev_mass}\label{lem_c3_affine_barrier}
Let $p\in\mathcal P$ and $\omega\in\N$. If $\omega\ge2^{32}$, the atoms with $l(x)-\omega\ge X^{\mathrm o}_\iota$ or $|j(x)-\omega/4|\ge\omega/32$ have $\Prob_{p,\omega}$-mass at most $9(\frac{25}{27})^{X^{\mathrm o}_\iota}+(2\omega)^{-1/2}$. For every $\omega$, $\Prob_{p,\omega}(\mathrm{Dev}^{\mathrm{fr}})\le(y^{\mathrm v}_\iota)^{-X^{\mathrm l}_\iota(0)}+2(b^{\mathrm d}_\iota)^{-4X^{\mathrm d}_\iota(0)}$.
\end{lemma}
\begin{proof}
The first-passage overshoot tail (Lemma~\ref{lem_rn_overshoot_tail}, valid for $\omega\ge64$) bounds the first condition by $9(\frac{25}{27})^{X^{\mathrm o}_\iota}$. The horizontal tail of the first passage (Lemma~\ref{lem_rn_hor_tail}, with $u=\omega/32\ge2$) bounds the second by $4e^{-(\omega/32)^2/(2(\omega-4))}+2e^{-\omega/8192}\le6e^{-\omega/8192}$, and with $x=\omega/8192\ge2^{19}$, $e^{2x}\ge2x^2\ge2^{20}x>72\cdot8192x$, that is, $36e^{-2x}<(2\omega)^{-1}$.

For the second claim we use an \emph{affine barrier}: for reals $X,y>0$, $T>0$, $\Lambda\ge\mathsf G(X,y)$ and $N\in\N$, the $\eta^{\otimes N}$-mass of the $\mathbf h\in\mathcal P^N$ with $X^{j(\mathbf h_1+\cdots+\mathbf h_u)}y^{l(\mathbf h_1+\cdots+\mathbf h_u)}\ge T\Lambda^u$ for some $u\le N$ is at most $1/T$. Indeed, split by the least such $u$; on that event the weight $X^jy^l/(T\mathsf G^u)$ of the first $u$ points is at least $1$, and the tilted measures $\eta^{\otimes u}(\mathbf h)X^{j}y^{l}/\mathsf G(X,y)^u$ of these disjoint events, extended to $N$ points, sum to at most $1$. By \eqref{eq:c3-marginal} the event depends only on the first $\min(V_\iota-1,J)$ hold points. For the vertical part, $l\ge X^{\mathrm l}_\iota(u)$ if and only if $(y^{\mathrm v})^l\ge(y^{\mathrm v})^{X^{\mathrm l}(0)}((y^{\mathrm v})^{s^{\mathrm v}})^u$; apply the barrier with $X=1$, $T=(y^{\mathrm v})^{X^{\mathrm l}(0)}$ and Lemma~\ref{lem_c3_gates}(3). For the drift-free part, $\varsigma(4j-l)\ge4X^{\mathrm d}_\iota(u)$ if and only if $((b^{\mathrm d})^{4\varsigma})^j((b^{\mathrm d})^{-\varsigma})^l\ge(b^{\mathrm d})^{4X^{\mathrm d}(0)}((b^{\mathrm d})^{s^{\mathrm d}})^u$; apply the barrier for $\varsigma=\pm1$.
\end{proof}

For $p\in\Delta\in\mathfrak T$, $v\in\N$ and real $\mathsf S$, the \emph{anchor columns} are
\[
\mathcal K_{v,\mathsf S}=\bigl\{\zeta-j(p)+i:\ \zeta\in\operatorname{Anc}(\Delta,\mathsf S,W_\iota(v)),\ -X^{\mathrm d}_\iota(v)-\tfrac14X^{\mathrm l}_\iota(v)<i<\lambda X^{\mathrm o}_\iota+\lambda_0X^{\mathrm l}_\iota(v)+X^{\mathrm d}_\iota(v)\bigr\}.
\]

\begin{lemma}[Outside the deviation event, large triangles sit at anchors]\label{lem_c3_near}
Let $p\in\Delta\in\mathfrak T$, $\omega=\operatorname{gap}(p)$, $v\le J$ and $\mathsf S$ real, and assume $\frac\omega{32}+X^{\mathrm d}_\iota(v)+\frac14X^{\mathrm l}_\iota(v)+\lambda W_\iota(v)+1\le\omega\lambda_0$. If an atom $a=(x,\mathbf b)$ of positive $\Prob_{p,\omega}$-mass lies in $\mathrm{Big}^p_{v,\mathsf S}$ but not in $\mathrm{Dev}_{\omega,v}$, then $j(x)\in\mathcal K_{v,\mathsf S}$.
\end{lemma}
\begin{proof}
We follow \cite[(7.63)--(7.66)]{Tao}. Choose $u\le v$ and $\Delta'$ with $S_{\Delta'}\ge\mathsf S$ and $(j,l)=y^p_u(a)\in\Delta'$; put $\mathsf j_u=\sum_{k\le u}j(\operatorname{pt}(b^k))$ and $\mathsf l_u=\sum_{k\le u}l(\operatorname{pt}(b^k))$. Outside $\mathrm{Dev}_{\omega,v}$, $0<l(x)-\omega<X^{\mathrm o}$, $0\le\mathsf l_u<X^{\mathrm l}(v)$, $|j(x)-\omega/4|<\omega/32$ and $|\mathsf j_u-\mathsf l_u/4|<X^{\mathrm d}(v)$. Hence $0<l-l_\Delta<W(v)$ and $|j-(j(p)+\omega/4)|<Y=\frac\omega{32}+X^{\mathrm d}(v)+\frac14X^{\mathrm l}(v)$, so $\Delta'\ne\Delta$, and Lemma~\ref{lem_c3_close} gives $\tip_{\Delta'}\ge l_\Delta$; also $\tip_{\Delta'}\le l<l_\Delta+W(v)$, so $\zeta=j_{\Delta'}$ is an anchor. Lemma~\ref{lem_c3_row_mem} gives $0\le j-\zeta\le\lambda((l(x)-\omega)+\mathsf l_u)$. With $i=j(x)+j(p)-\zeta=(j-\zeta)-\mathsf j_u$, $i>-X^{\mathrm d}(v)-\frac14X^{\mathrm l}(v)$ and $i<\lambda X^{\mathrm o}+\lambda_0X^{\mathrm l}(v)+X^{\mathrm d}(v)$, as $\lambda=\frac14+\lambda_0$.
\end{proof}

Packing needs a filter on the first passage: its crossing letter is at most $128$, its crossing index at most $\floor{9\omega/32}$, and its final hold has at most $H^{\mathrm{pk}}_\iota$ raw letters after the crossing. Let $\mathcal B^{\mathrm{in}}_\omega$ be the set of $\mathbf f\in\Pi_\omega$ violating this, and for a black $e$ let $\mathsf F^{\mathrm{gd}}_e$ be $\widetilde{\mathsf F}_e$ with the sum restricted to $\Pi_\omega\setminus\mathcal B^{\mathrm{in}}_\omega$.

\begin{lemma}[The filtered first passage]\label{lem_c3_init_exception_mass}\label{lem_c3_affine_envelope}\label{lem_c3_filtered_packing}
Let $\omega\ge12500000$.
\begin{enumerate}
\item The lists of $\mathcal B^{\mathrm{in}}_\omega$ have total mass at most $(\frac{11}{16})^{H^{\mathrm{pk}}_\iota}+\frac{2161}{2^{127}}+\frac{148}\omega$.
\item Let $e$ be black with $\operatorname{gap}(e)=\omega\ge2^{34}$, $\mathsf n\in\N$, $\mathsf B>\mathsf n$ and $\mathsf d\ge\mathsf B+H^{\mathrm{pk}}_\iota$ real, $Z\subseteq\Z$ with pairwise distances at least $\mathsf d$, and $\mathcal U=\{\zeta+i:\zeta\in Z,0\le i<\mathsf n\}$. Then, with $H=H^{\mathrm{pk}}_\iota$,
\[
\sum_{r\in\mathcal U}\sum_\ell\mathsf F^{\mathrm{gd}}_e(r,\ell)\le\frac{\mathsf q_{\mathrm{pack}}(\mathsf B+H)+\Gamma_{\mathrm{pk}}/4}{\mathsf d}+\frac{49}{120}\cdot\frac{(4\mathsf q_{\mathrm{pack}}(\mathsf B+H)+\Gamma_{\mathrm{pk}})(1+(\mathsf B+H)/\mathsf d)}{\sqrt\omega}.
\]
\end{enumerate}
\end{lemma}
\begin{proof}
(1) By Lemma~\ref{lem_tr_passage_raw3}(2), the long final holds have mass at most $(\frac{11}{16})^H$. For $c>128$, $\sum_{o\le c}\sum_r\mathsf R(r-1,\omega+o-c)\le1+\frac c4$, and $\sum_{c>128}\mathfrak q(c)(1+\frac c4)=\frac{128^2+7\cdot128+8}{4\cdot2^{128}}=\frac{2161}{2^{127}}$, by the closed forms $\sum_{c>k}\mathfrak q(c)=(k+1)2^{-k}$ and $\sum_{c>k}c\,\mathfrak q(c)=(k^2+3k+4)2^{-k}$. For $c\le128$ the rows lie in $[\omega-127,\omega]$, and Lemma~\ref{lem_c3_row_tail_exp}(1) and $\sum_cc\,\mathfrak q(c)=4$ give $148/\omega$.

(2) We may assume $\mathsf n\ge1$. A list counted on the left lies in a class $\mathcal X_\omega(c,o,r)$ with $c\le128$, $r\le\floor{9\omega/32}$ and raw length in $[r,r+H]$; its raw length is its column, so $r$ lies in $\mathcal V=\{\zeta'+i:\zeta'\in Z-H,0\le i<N\}$, $N=\mathsf n+H<\mathsf B+H\le\mathsf d$. With $M_0,s,a$ as in the proof of Lemma~\ref{lem_c3_initial_mass}, Lemma~\ref{lem_c3_h17_angle}(1) for $c\le16$ and the trivial bound for $17\le c\le128$ reduce the left side to rows, and Lemma~\ref{lem_c3_row_tail_exp}(4) (with $\mathsf f\equiv1$ for $c\ge17$) bounds the row of $(c,o)$ by $\mathfrak q(c)\varrho(\mu_{c,o,s}N+\mathrm{rg}_{c,o,s})$, where $\varrho=\frac{49}{120\sqrt\omega}(1+\frac{N-2}{\mathsf d})+\frac1{4\mathsf d}$, since $(2(3l-1))^{-1/2}\le\frac{49}{120\sqrt\omega}$ for $l\ge\omega-127$. Summing, the left side is at most $\varrho((4-\mathsf S^{\mathrm h}_s)N+\mathsf D^{\mathrm h}_s)$. By Lemma~\ref{lem_c3_h17_angle}(2), $\mathsf S^{\mathrm h}_s-4+4\mathsf q_{\mathrm{pack}}>0$ and $\mathsf D^{\mathrm h}_s-(H+1)(\mathsf S^{\mathrm h}_s-4+4\mathsf q_{\mathrm{pack}})<\Gamma_{\mathrm{pk}}$ for both values of $H$ (exact comparisons), so for $N\ge H+1$, $(4-\mathsf S^{\mathrm h}_s)N+\mathsf D^{\mathrm h}_s\le4\mathsf q_{\mathrm{pack}}N+\Gamma_{\mathrm{pk}}\le4\mathsf q_{\mathrm{pack}}(\mathsf B+H)+\Gamma_{\mathrm{pk}}$. Expanding $\varrho$ gives the claim.
\end{proof}

\begin{lemma}[Filtered mass of the anchor columns]\label{lem_c3_outside_mass}\label{lem_c3_lemma710}
Let $p\in\Delta\in\mathfrak T$ be black with $\omega=\operatorname{gap}(p)\ge2^{34}$, $0\le i<r_\iota$, $v=p_i$ and $\mathsf S=S_i$. Then
\[
\sum_{r\in\mathcal K_{v,\mathsf S}}\sum_\ell\mathsf F^{\mathrm{gd}}_p(r,\ell)\le\frac{\mathsf q_{\mathrm{pack}}\mathsf C_i+\frac{127}{40}(H^{\mathrm{pk}}_\iota\mathsf q_{\mathrm{pack}}+\Gamma_{\mathrm{pk}}/4)}{\mathsf A_i}+\frac{49}{120}\cdot\frac{(4\mathsf q_{\mathrm{pack}}(\mathsf B_i+H^{\mathrm{pk}}_\iota)+\Gamma_{\mathrm{pk}})(1+\mathsf r_i)}{\sqrt\omega}.
\]
\end{lemma}
\begin{proof}
The range of $i$ in the definition of $\mathcal K_{v,\mathsf S}$ is an open interval of length $2X^{\mathrm d}(v)+\lambda W(v)$, so $\mathcal K_{v,\mathsf S}$ is a union of blocks of $\mathsf n<\mathsf B:=2X^{\mathrm d}(v)+\lambda W(v)+1\le\mathsf B_i$ consecutive integers starting at points of pairwise distance greater than $\mathsf d=\lambda\mathsf A_i$ (Lemma~\ref{lem_c3_anchor_sep}, with $\mathsf A_i>0$ by Lemma~\ref{lem_c3_gates}(2)). As $\lambda\ge\frac5{16}$, $\mathsf B+H\le\mathsf B_i+H\le\frac5{16}\mathsf A_i\le \mathsf d$. Apply Lemma~\ref{lem_c3_init_exception_mass}(2), and use $(\mathsf B+H)/\lambda\le\mathsf C_i+\frac{127}{40}H$ and $(\mathsf B+H)/(\lambda\mathsf A_i)\le\mathsf r_i$, as $1/\lambda<\frac{127}{40}$.
\end{proof}

\subsection{Stopped stages for the bootstrap index}
For $\iota=\mathrm b$ the trace factors of the last two schedule intervals are replaced by the mass of \emph{stopped stages}. From a black point, a stage follows complete entries until either one departure from a point of gap at least $4096$ has completed its entry, or $5$ departures from smaller gaps have. An entry from a gap of at least $4096$ has paid mass less than $b_*$ (Lemma~\ref{lem_c3_initial_mass}, via \eqref{eq:tr-bridge}), every entry has paid mass at most $\frac{77}{100}$, and $(\frac{77}{100})^5<b_*$, so a stage has mass at most $b_*$.

\begin{definition}[Stopped stages]\label{def_c3_stage_next}\label{def_c3_stage_mass}\label{def_c3_stage_end}\label{def_c3_stage_moment}
For $k\in\N$ and $1\le t\le5$ let $\mathrm{nx}(k,t;\omega)=(k-1,5)$ if $\omega\ge4096$ or $t=1$, and $\mathrm{nx}(k,t;\omega)=(k,t-1)$ otherwise. For black $v$ define $\mathcal M_{0,t}(v)=1$ and, for $k\ge1$, $\mathcal M_{k,t}(v)=\sum_{\mathbf w\in\mathcal E(v)}\mathfrak q^v(\mathbf w)\mathcal M_{\mathrm{nx}(k,t;\operatorname{gap}(v))}(v_{\mathbf w})$. For a complete path with trace times $u_1<\cdots<u_\nu$ define the \emph{stage end} $\mathrm{se}_{0,t}(i)=i$ and, for $k\ge1$, $\mathrm{se}_{k,t}(i)=\infty$ if $i>\nu$ and $\mathrm{se}_{k,t}(i)=\mathrm{se}_{\mathrm{nx}(k,t;\operatorname{gap}(\mathsf y_{u_i}))}(i+1)$ otherwise; and put $\mathcal Z^{\mathrm{st}}_k(\bar o,\mathbf b)=e^{-z\operatorname{Rw}(\bar o,\mathbf b;u_{\mathrm{se}_{k,5}(1)})}$ if $\mathrm{se}_{k,5}(1)\le\nu$, and $0$ otherwise.
\end{definition}

\begin{lemma}[Mass of stopped stages]\label{lem_c3_stage_mass_bound}\label{lem_c3_stage_moment_black}\label{lem_c3_stage_trace}\label{lem_c3_stage_discount}\label{lem_c3_entry_large}\label{lem_c3_stage_rate}\label{lem_c3_stage_shift}
\leavevmode
\begin{enumerate}
\item For black $v$ and $k\in\N$, $\mathcal M_{k,5}(v)\le b_*^k$.
\item For $\bar o\in\mathcal P$ and $L$ with $j(\bar o)+L>J$, $\sum_{\mathbf b\in\mathfrak B^L}\mathfrak q(\mathbf b)\mathcal Z^{\mathrm{st}}_k(\bar o,\mathbf b)\le b_*^k$.
\item In the setting of Lemma~\ref{lem_tr_discounted_trace}, if every atom of $\mathcal S$ satisfies $\mathrm{se}_{k,5}(1)\le\nu$ and $u_{\mathrm{se}_{k,5}(1)}\le P_\iota-1$ for its fresh path, the factor $(\frac{77}{100})^k$ may be replaced by $b_*^k$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1) We show $\mathcal M_{k,t}\le\max(b_*,(\frac{77}{100})^t)b_*^{k-1}$ for $k\ge1$. If $\operatorname{gap}(v)\ge4096$, then $\mathsf K\mathbf1(v)\le S(v)=\sum_x\widetilde{\mathsf F}_v(x)<b_*$ by \eqref{eq:tr-bridge} and Lemma~\ref{lem_c3_initial_mass}; otherwise $\mathsf K\mathbf1(v)\le\frac{77}{100}$ (Proposition~\ref{lem_tr_kernel_two}). Induction on $(k,t)$ in the lexicographic order gives the claim, and $(\frac{77}{100})^5=\frac{2706784157}{10^{10}}<b_*$. (2) As in Lemma~\ref{lem_tr_lemma79}: the stage end indices shift with the trace times under the restart of Lemma~\ref{lem_tr_restart}, so from a black origin the sum equals $\mathcal M_{k,5}(v)$ (induction on $(k,t)$), and from any origin it is at most $\operatorname{Br}(\bar o)\max_v\mathcal M_{k,5}(v)$. (3) follows from (2) as Lemma~\ref{lem_tr_discounted_trace} follows from Lemma~\ref{lem_tr_lemma79}.
\end{proof}

\begin{lemma}[Stages are completed on schedule]\label{lem_c3_timed_stages}\label{lem_c3_small_next_stop}\label{lem_c3_stage_times_b}\label{def_c3_stage_hold}\label{def_c3_stage_map}\label{def_c3_stage_times}
Let $\iota=\mathrm b$ and $h^{\mathrm{st}}=1024+T_{\mathrm b}+1=1193$, and put $\mathfrak t_0=p_0=169$ and $\mathfrak t_{s+1}=\max(\mathfrak t_s+5h^{\mathrm{st}},\mathfrak g_{\mathrm b}(\mathfrak t_s+4h^{\mathrm{st}}))$; then $(\mathfrak t_0,\mathfrak t_1,\mathfrak t_2)=(169,503672,63696221)$. Let $p,m,a$ be as in Lemma~\ref{lem_tr_survival_time} with $a\notin\mathrm{Clr}$, let $k\in\{1,2\}$, and suppose that $a$ has no oversize hit at a time $u\le p_k$. Then $\mathrm{se}_{k,5}(1)\le\nu$ and $u_{\mathrm{se}_{k,5}(1)}\le\mathfrak t_k\le p_{k+1}$.
\end{lemma}
\begin{proof}
The values follow from $p_0=169$, $p_1=15486$, $p_2=514217$, $p_3=63701994$ (Lemma~\ref{lem:schedule}), $\mathfrak g_{\mathrm b}(4941)=4941+498562+169$ and $\mathfrak g_{\mathrm b}(508444)=508444+63187608+169$. If $u_i$ is a hit of gap less than $4096$ with $u_i+h^{\mathrm{st}}\le P_{\mathrm b}-1$, then a next trace time exists with $u_{i+1}\le u_i+h^{\mathrm{st}}$: after $1024$ holds the path lies at least $4096$ above $\mathsf y_{u_i}$, hence above $l_*(\mathsf y_{u_i})$ (Lemma~\ref{lem_tr_concat}(3)), and Lemma~\ref{lem_tr_survival_time}(1) gives a hit in the next $T_{\mathrm b}+1$ times. If the gap is at least $4096$, $u_i\le p_k$ and $\mathfrak g_{\mathrm b}(u_i)\le P_{\mathrm b}-1$, Lemma~\ref{lem_tr_survival_time}(2) gives $u_{i+1}\le\mathfrak g_{\mathrm b}(u_i)$. By induction on $s\le k$, the $s$th stage ends at a trace time at most $\mathfrak t_s$: within a stage at most four small-gap steps occur before the last one, each adding at most $h^{\mathrm{st}}$, and the last step adds at most $h^{\mathrm{st}}$ or ends by $\mathfrak g_{\mathrm b}$ of a time at most $\mathfrak t_s+4h^{\mathrm{st}}$. The departures of the $s$th stage occur by time $\mathfrak t_{s-1}+4h^{\mathrm{st}}$, which is at most $p_k$ because $\mathfrak t_0+4h^{\mathrm{st}}=4941\le p_1$ and $\mathfrak t_1+4h^{\mathrm{st}}=508444\le p_2$; and $\mathfrak t_1=503672\le p_2$, $\mathfrak t_2=63696221\le p_3=P_{\mathrm b}-1$.
\end{proof}

\subsection{The assembly}
\begin{definition}[Case~3 error]\label{def_c3_error}\label{def_s02_Pi_ad}\label{def_s02_weighted_sqrt}\label{def_s02_eps_init}\label{def_s02_Epiece}
Put $\mathfrak e_i=\mathfrak e_i(\iota)$ and $H=H^{\mathrm{pk}}_\iota$, and
\begin{align*}
\Pi^{\mathrm{ad}}_\iota&=\sum_{i<r_\iota}\mathfrak e_i\frac{\mathsf q_{\mathrm{pack}}\mathsf C_i+\frac{127}{40}(H\mathsf q_{\mathrm{pack}}+\Gamma_{\mathrm{pk}}/4)}{\mathsf A_i},\\
E^{\mathrm{sq}}_\iota&=\Omega_\iota^{-1/2}\Bigl(\frac{49}{120}\sum_{i<r_\iota}\mathfrak e_i\bigl(4\mathsf q_{\mathrm{pack}}(\mathsf B_i+H)+\Gamma_{\mathrm{pk}}\bigr)(1+\mathsf r_i)+1\Bigr),\\
E^{\mathrm{in}}_\iota&=9\Bigl(\frac{25}{27}\Bigr)^{X^{\mathrm o}_\iota}+\Bigl(\frac{11}{16}\Bigr)^{H}+\frac{2161}{2^{127}}+\frac{148}{\Omega_\iota},\qquad
E^{\mathrm{dv}}_\iota=(y^{\mathrm v}_\iota)^{-X^{\mathrm l}_\iota(0)}+2(b^{\mathrm d}_\iota)^{-4X^{\mathrm d}_\iota(0)},\\
E^{\mathrm{cl}}_\iota&=\sum_{i=0}^{r_\iota}\frac{n^{\mathrm{cl}}_i}{P_{80}(t^{\mathrm{cl}}_i)},
\end{align*}
where $P_{80}(t)=\sum_{j\le80}t^j/j!$, $t^{\mathrm{cl}}_i=(1-y^{\mathrm{cl}}_\iota)(v^{\mathrm{cl}}_\iota h_\iota(p_i)-\frac{13}9S_i)>0$ and $n^{\mathrm{cl}}_i=\max(0,\min(p_i,P_\iota-1-h_\iota(p_i))-p_{i-1})$ ($p_{-1}=-1$). The \emph{Case~3 error} is
\[
\mathcal E_\iota=\Pi^{\mathrm{ad}}_\iota+\mathsf q_{\mathrm{mass}}\mathfrak e_{r_\iota}+E^{\mathrm{sq}}_\iota+E^{\mathrm{in}}_\iota+\mathsf q_{\mathrm{mass}}(E^{\mathrm{dv}}_\iota+E^{\mathrm{cl}}_\iota).
\]
\end{definition}

\begin{lemma}[Case~3 low-reward bound]\label{lem_tr_survival_export}\label{lem_c3_estar_mass}
Let $p\in\Delta\in\mathfrak T$, $\omega=\operatorname{gap}(p)>\mathsf s_\iota m$, $m\ge D_{\mathrm{sc}}(\iota)$, $j(p)+m=J$ and $P_\iota\le J$. Then
\[
\sum_{a\in\mathrm{Low}^p\setminus\mathrm{Bad}^p_m}\widetilde\Prob_p(a)e^{-z\operatorname{Rw}^p_{P_\iota-1}(a)}\le\mathcal E_\iota.
\]
\end{lemma}
\begin{proof}
By Lemma~\ref{lem_s02_Dstar_eq}(2), $\mathsf s_\iota m\ge\Omega_\iota$, so $\omega\ge\Omega_\iota\ge\max(2^{34},512V_\iota)$ (Lemma~\ref{lem:schedule}). Rewards are nonnegative, so all discounts lie in $(0,1]$. Write $X$ for the left side.

\emph{Filter.} The part of $X$ carried by $\widetilde{\mathsf F}_p-\mathsf F^{\mathrm{gd}}_p$ is at most $(\frac{11}{16})^H+\frac{2161}{2^{127}}+\frac{148}{\Omega_\iota}$ (Lemma~\ref{lem_c3_init_exception_mass}(1)). For the rest, $\sum_x\mathsf F^{\mathrm{gd}}_p(x)<\mathsf q_{\mathrm{mass}}$ (Lemma~\ref{lem_c3_initial_mass}) and $\mathsf F^{\mathrm{gd}}_p\le\mathsf F_\omega$.

\emph{Deviations.} The atoms with $l(x)-\omega\ge X^{\mathrm o}$ or $|j(x)-\omega/4|\ge\omega/32$ contribute at most $9(\frac{25}{27})^{X^{\mathrm o}}+(2\omega)^{-1/2}$ (Lemma~\ref{lem_c3_eprime_mass}). Membership in $\mathrm{Dev}^{\mathrm{fr}}\cup\mathrm{Clr}$ depends only on $\mathbf b$, so these atoms contribute at most $\mathsf q_{\mathrm{mass}}(E^{\mathrm{dv}}_\iota+E^{\mathrm{cl}}_\iota)$ (Lemmas~\ref{lem_c3_eprime_mass} and~\ref{lem_tr_clear_mass}).

\emph{The remaining atoms.} Let $\mathcal L'$ be the remaining atoms of positive mass. Split them into $\mathcal L'_{\mathrm A}$, those with no oversize hit at a time $u\le p_{r_\iota-1}$, and, for $i<r_\iota$, $\mathcal L'_i$, those whose first oversize hit $u_0$ has $p_{i-1}<u_0\le p_i$. On $\mathcal L'_{\mathrm A}$, Lemma~\ref{lem_tr_survival_time}(3) with $k=r_\iota$ and Lemma~\ref{lem_tr_discounted_trace} give the contribution at most $\mathsf q_{\mathrm{mass}}(\frac{77}{100})^{r_\iota}=\mathsf q_{\mathrm{mass}}\mathfrak e_{r_\iota}$ if $\iota=\mathrm o$; if $\iota=\mathrm b$, Lemmas~\ref{lem_c3_timed_stages} (with $k=2$) and~\ref{lem_c3_stage_mass_bound}(3) give $\mathsf q_{\mathrm{mass}}b_*^2=\mathsf q_{\mathrm{mass}}\mathfrak e_3$. An atom of $\mathcal L'_i$ lies in $\mathrm{Big}^p_{p_i,S_i}$ and outside $\mathrm{Dev}_{\omega,p_i}$ (as $p_i<V_\iota$ and the allowances increase), and Lemma~\ref{lem_c3_gates}(1) gives the margin hypothesis of Lemma~\ref{lem_c3_near}; so $j(x)\in\mathcal K_{p_i,S_i}$. Its fresh path has $i+1$ trace times by time $p_i$ (Lemma~\ref{lem_tr_survival_time}(3)), and, for $\iota=\mathrm b$ and $i=2$, one stage by time $p_2$ (Lemma~\ref{lem_c3_timed_stages}, $k=1$). So Lemma~\ref{lem_tr_discounted_trace} or Lemma~\ref{lem_c3_stage_mass_bound}(3), with $D=\mathcal K_{p_i,S_i}\times\Z$, and Lemma~\ref{lem_c3_outside_mass} bound the contribution of $\mathcal L'_i$ by $\mathfrak e_i$ times the bound of Lemma~\ref{lem_c3_outside_mass}. Summing, and using $(2\omega)^{-1/2}\le\Omega_\iota^{-1/2}$ and $\omega^{-1/2}\le\Omega_\iota^{-1/2}$, gives $X\le\mathcal E_\iota$.
\end{proof}

\begin{lemma}[Outer horizontal tail]\label{lem_c3_bad_mass}\label{lem_c3_badJ_absorb}
Let $p\in\mathcal P$, $\omega\in\N$, and let $m\ge D_{\mathrm{bad}}(\iota)$ be an integer with $P_\iota\le J$ and $\omega\log2\le m\log9$. Then $m^{A_\iota}\Prob_{p,\omega}(\mathrm{Bad}^p_m)<\frac1{8000}$.
\end{lemma}
\begin{proof}
As in \cite[proof of (7.54)]{Tao}, we split the advance between the first passage and the next $P_\iota$ holds. $\mathrm{Bad}^p_m$ is contained in $\{j(x)\ge\frac{158499}{200000}m\}\cup\{j(\operatorname{pt}_{P_\iota}(\mathbf b))\ge\frac m{200000}\}$, as $\frac{317}{400}=\frac{158500}{200000}$. Since $\omega\le m\log9/\log2<\frac{158497}{50000}m$, on the first event $j(x)-\omega/4\ge u=m/100000>2$, and Lemma~\ref{lem_rn_hor_tail} bounds its mass by $4e^{-u^2/(2(\omega-4))}+2e^{-u/256}\le6e^{-m/2^{36}}$ (or by $4e^{-u/256}$ if $\omega\le5$), because $25600000<2^{36}$ and $2(\omega-4)\cdot10^{10}<63398800000m\le2^{36}m$. On the second, Lemma~\ref{lem_rn_list_hor_tail}(3), applied through \eqref{eq:c3-marginal} with threshold $10\ceil{m/200000}$, gives $e^{P_\iota/2-m/3200000}$. Now $m\ge D_{\mathrm{bad}}(\iota)=2^{21}(P_\iota+64)$, so $P_\iota/2\le m/2^{22}-32$, and $m\ge2^{43}$ by Lemma~\ref{lem_s02_Dstar_eq}(1). With $x=m/2^{43}\ge1$, $\log m<43+x-1$, so $A_\iota\log m\le\frac52\log m<105+\frac52x\le128x-13=m/2^{36}-13$; hence $m^{A_\iota}6e^{-m/2^{36}}<6e^{-13}<e^{-10}$, and $m^{A_\iota}e^{P_\iota/2-m/3200000}<e^{m/2^{36}+m/2^{22}-32-m/3200000}<e^{-32}$, as $2^{-36}+2^{-22}<\frac1{3200000}$. Finally $e^{10}>2e^9>16000$ (Lemma~\ref{lem_s03_log3_bounds}(4)), so the sum is less than $2e^{-10}<\frac1{8000}$.
\end{proof}

\begin{lemma}[Case~3 of the descent step]\label{lem_c3_case3}\label{def_s02_budget}
Let $m$ be an integer with $D_*(\iota)\le m\le J$, let $p\in\mathcal P$ with $j(p)+m=J$, and suppose $p\in\Delta\in\mathfrak T$ with $\operatorname{gap}(p)>\mathsf s_\iota m$. Then $\mathsf Q(p)\le m^{-A_\iota}\mathsf Q_{m-1}$.
\end{lemma}
\begin{proof}
We follow \cite[(7.52)--(7.56)]{Tao}, with $\frac{317}{400}m$ in place of $0.9m$ and an explicit error budget. Write $A=A_\iota$ and $\omega=\operatorname{gap}(p)$. By Lemma~\ref{lem_s02_Dstar_eq}(2), $P_\iota\le m\le J$. The right-end bound \eqref{eq:fb-right-edge} and the membership of $p$ give $\omega\log2\le S_\Delta-(j(p)-j_\Delta)\log9<(J-j(p))\log9=m\log9$.

Lemma~\ref{lem_c3_continuation} with $L=P_\iota$ gives $\mathsf Q(p)\le\sum_a\widetilde\Prob_p(a)e^{-z\operatorname{Rw}^p_{P_\iota-1}(a)}\mathsf Q(y^p_{P_\iota}(a))$. For an atom of positive mass, $\operatorname{Adv}(a)=j(y^p_{P_\iota}(a))-j(p)\ge1$ and $j(y^p_{P_\iota}(a))+m=J+\operatorname{Adv}(a)$, so the boundary reduction (Lemma~\ref{lem_ch_boundary_suffices}(1)) gives $\mathsf Q(y^p_{P_\iota}(a))\le\max(m-\operatorname{Adv}(a),1)^{-A}\mathsf Q_{m-1}$. This factor is at most $m^{A}\cdot m^{-A}$; outside $\mathrm{Bad}^p_m$, $m-\operatorname{Adv}(a)>\frac{83}{400}m$, so it is less than $(400/83)^Am^{-A}<c_{\mathrm{cont}}(\iota)m^{-A}$ (Lemma~\ref{lem_s02_cont}); outside $\mathrm{Low}^p$ as well, $e^{-z\operatorname{Rw}}(400/83)^A<e^{-zT_\iota}(400/83)^A<1/P_W(\iota)$ (Lemma~\ref{lem_s02_white_term}). Let $t$, $b$ and $l$ be the $\widetilde\Prob_p$-masses of all atoms, of $\mathrm{Bad}^p_m$ and of $\mathrm{Low}^p\setminus\mathrm{Bad}^p_m$, and $X$ the left side of Lemma~\ref{lem_c3_estar_mass}; so $t<\mathsf q_{\mathrm{mass}}$ (Lemma~\ref{lem_c3_initial_mass}) and $X\le l$. With $c=c_{\mathrm{cont}}(\iota)$ and $w=1/P_W(\iota)\in(0,1)$,
\[
\mathsf Q(p)\le m^{-A}\mathsf Q_{m-1}\bigl(m^Ab+cX+w(t-b-l)\bigr)\le m^{-A}\mathsf Q_{m-1}\bigl(m^Ab+\mathsf q_{\mathrm{mass}}w+(c-w)X\bigr).
\]
Since $\widetilde\Prob_p\le\Prob_{p,\omega}$, Lemma~\ref{lem_c3_bad_mass} gives $m^Ab<\frac1{8000}$, and Lemma~\ref{lem_c3_estar_mass} gives $X\le\mathcal E_\iota$. So the bracket is less than
\[
\frac1{8000}+\frac{\mathsf q_{\mathrm{mass}}}{P_W(\iota)}+\Bigl(c_{\mathrm{cont}}(\iota)-\frac1{P_W(\iota)}\Bigr)\mathcal E_\iota,
\]
which is at most the error budget \eqref{eq:budget}, less than $1$ by Lemma~\ref{lem_s02_budget}(3).
\end{proof}
\section{The white and near-top cases and the Fourier bound}\label{sec:fb-cases}\label{sec:fb-conclusion}
This section proves Cases~1 and~2 of the descent step (Section~\ref{sec:fb-charsum}) for each index $\iota\in\{\mathrm o,\mathrm b\}$: the boundary point $p$ for $m$ is white, or black with $\operatorname{gap}(p)\le\mathsf s_\iota m$. With Case~3 (Lemma~\ref{lem_c3_case3}) this gives the descent step beyond the threshold $D_*(\iota)$, from which \eqref{eq:fourier} follows. As in Section~\ref{sec:fb-case3}, $\mathsf Q_m$ is formed with an exponent $A$ stated in each lemma, and $\chi=\frac{63}{2500}$ and $z$ are the constants of Appendix~\ref{app:analytic}.

\subsection{Envelope factors}
To average the bound of Lemma~\ref{lem_ch_boundary_suffices}(1) over the hold law, we dominate $\max(m-r,1)^{-A}$ by $m^{-A}$ times the \emph{envelope factor} $e^{\mathsf t_mr}$ (compare \cite[(7.42)]{Tao}), whose average is an exponential moment; here, for an integer $m\ge1$ and $A\ge0$,
\begin{equation}\label{def_mo_rate}
\mathsf t_m=\frac{4A(1+\log m)}m.
\end{equation}

\begin{lemma}[Envelope bound]\label{lem_mo_envelope}\label{lem_mo_rate_D1}\label{lem_mo_envelope_half}
Let $0\le A\le\frac52$, and let $m\ge2$ and $r\ge1$ be integers. Then
\begin{equation}\label{eq:F4-envelope}
\max(m-r,1)^{-A}\le m^{-A}e^{\mathsf t_mr},
\end{equation}
and $(m-r)^{-A}\le m^{-A}e^{2Ar/m}$ if $2r\le m$. If $m\ge2^{40}$, then $\mathsf t_m\le\chi/32\le1/1024$ and
\begin{equation}\label{eq:F4-invpow}
\sum_{r\ge1}\nu_{45}(r)\max(m-r,1)^{-A}\le\mathsf M_{45}(\mathsf t_m)\,m^{-A}\le e^{\chi/2}m^{-A}.
\end{equation}
\end{lemma}
\begin{proof}
If $2r\le m$, then $(1-r/m)(1+2r/m)\ge1$ gives $(m-r)^{-A}\le m^{-A}e^{2Ar/m}$, and $2A/m\le\mathsf t_m$. If $2r>m$, then $\max(m-r,1)^{-A}\le1=m^{-A}e^{A\log m}$ and $A\log m\le\mathsf t_mr$. If $m\ge2^{40}$, then $\log m\le\sqrt m$ gives $\mathsf t_m\le8A/\sqrt m\le\chi/32$, because $(256A/\chi)^2\le(256\cdot\frac52\cdot\frac{2500}{63})^2<2^{30}$; and $\chi/32<1/1024$. Summing \eqref{eq:F4-envelope} against $\nu_{45}$ gives the first inequality of \eqref{eq:F4-invpow}, and Lemma~\ref{lem_rn_mgf_bound}(2) gives $\mathsf M_{45}(\mathsf t_m)\le e^{13\mathsf t_m/4}\le e^{\chi/2}$.
\end{proof}

\subsection{The white case}
At a white boundary point the closing letter at $p$ carries the factor $e^{-z}$, which outweighs the cost $e^{\chi/2}$ of averaging the envelope factor over one hold.

\begin{lemma}[White boundary points]\label{lem_mo_case1}\label{lem_mo_hold_average}
Let $0\le A\le\frac52$, let $m\ge2^{40}$ be an integer, and let $p\in\mathcal P$ be white with $j(p)+m=J$. Then
\[
\mathsf Q(p)\le e^{-z+\chi/2}m^{-A}\mathsf Q_{m-1}\le m^{-A}\mathsf Q_{m-1}.
\]
\end{lemma}
\begin{proof}
We follow \cite[(7.43)]{Tao}. The second inequality holds as $\chi/2=\frac{63}{5000}<z$. By Lemma~\ref{lem_ch_Q_range}(3) and $\mathsf w(p)=e^{-z}$, $\mathsf Q(p)\le e^{-z}\sum_y\eta(y)\mathsf Q(p+y)$. Every $y\in\mathcal P$ has $j(y)\ge1$ and $j(p+y)+m=J+j(y)$, so Lemma~\ref{lem_ch_boundary_suffices}(1) gives $\mathsf Q(p+y)\le\max(m-j(y),1)^{-A}\mathsf Q_{m-1}$. Grouping by $r=j(y)$ with \eqref{eq:hold-law} and using \eqref{eq:F4-invpow} gives the claim.
\end{proof}

\subsection{The near-top case}
Tao's Case~2 halts the hold walk at its first passage over the top edge and uses the reward of the exit points. We instead continue $\mathsf Q$ through the paid first passage and one further hold. The first passage then has mass less than $\mathsf q_{\mathrm{mass}}$ at large gaps and at most $1-d_{\mathrm{pass}}$ at every gap, while its horizontal advance is about $\omega/4\le\mathsf s_\iota m/4$; so the loss $(m/(m-\text{advance}))^A$ of the boundary reduction is paid by the mass.

\begin{lemma}[Black boundary points near the top]\label{lem_mo_case2}\label{lem_c3_neartop_paid}
Let $\iota\in\{\mathrm o,\mathrm b\}$, let $0\le A\le A_\iota$, let $m\ge2^{42}$ be an integer, and let $p$ be black with $j(p)+m=J$ and $\omega=\operatorname{gap}(p)\le\mathsf s_\iota m$. Then
\[
\mathsf Q(p)\le\frac{1999}{2000}m^{-A}\mathsf Q_{m-1}.
\]
\end{lemma}
\begin{proof}
Lemma~\ref{lem_c3_continuation} with $L=1$ gives $\mathsf Q(p)\le\sum_a\widetilde\Prob_p(a)\mathsf Q(y^p_1(a))$. For an atom $a=(x,\mathbf b)$ of positive mass put $R=j(x)\ge1$ and $U=j(\operatorname{pt}(b^1))\ge1$; then $j(y^p_1(a))+m=J+R+U$, and Lemma~\ref{lem_ch_boundary_suffices}(1) gives $\mathsf Q(p)\le m^{-A}\mathsf Q_{m-1}Z$ with
\[
Z=\sum_a\widetilde\Prob_p(a)\theta(a)^A,\qquad\theta(a)=\frac m{\max(m-R-U,1)}\in[1,m].
\]
Put $u=m/4096$ and let $\mathcal G$ be the set of atoms with $R\le\omega/4+u$ and $U\le u$.

\emph{The exceptional atoms.} By \eqref{eq:c3-marginal}, the horizontal tail of the first passage (Lemma~\ref{lem_rn_hor_tail}, with $u\ge2$) bounds the $\Prob_{p,\omega}$-mass of $\{R>\omega/4+u\}$ by $4e^{-u/256}$ if $\omega\le5$ and by $4e^{-u^2/(2(\omega-4))}+2e^{-u/256}$ otherwise; as $2(\omega-4)\le4m$, both are at most $6e^{-m/2^{26}}$. The mass of $\{U>u\}$ is $(\frac{11}{16})^{\floor u}\le\frac{16}{11}e^{-5u/16}<2e^{-m/2^{26}}$. As $\widetilde\Prob_p\le\Prob_{p,\omega}$ and $\theta^A\le m^3$ ($A_\iota<3$), the contribution of the complement of $\mathcal G$ to $Z$ is less than $8m^3e^{-m/2^{26}}$. With $x=m/2^{42}\ge1$, $e^{m/2^{26}}=e^{2^{15}x}e^{2^{15}x}\ge2^{32768}\cdot\frac{(2^{15}x)^3}6$, so this is less than $6\cdot2^{129-45-32768}<2^{-100}$.

\emph{Large gaps.} On $\mathcal G$, $R+U\le\omega/4+m/2048\le(\frac{\mathsf s_\iota}4+\frac1{2048})m$, so $\theta(a)\le2048/(2047-512\mathsf s_\iota)$. If $\omega\ge2^{34}$, the total mass of $\widetilde\Prob_p$ is $\sum_x\widetilde{\mathsf F}_p(x)<\mathsf q_{\mathrm{mass}}=\frac{38177}{125000}$ (Lemma~\ref{lem_c3_initial_mass}), and the contribution of $\mathcal G$ is less than $\frac{999}{1000}$ by Lemma~\ref{lem_mo_rate_tiny}, since $A\le A_\iota$ and $\theta\ge1$.

\emph{Small gaps.} If $\omega<2^{34}$, then $\omega/4<2^{32}\le m/1024$, so on $\mathcal G$, $R+U<\frac{3m}{2048}$ and $\theta(a)<\frac{2048}{2045}$. The total mass of $\widetilde\Prob_p$ is at most $1-d_{\mathrm{pass}}=\frac{96338641}{10^8}$ (Lemma~\ref{lem_tr_passage_bound}), and the contribution of $\mathcal G$ is less than $\frac{97}{100}$ by Lemma~\ref{lem_mo_rate_tiny}.
In both cases $Z<\frac{999}{1000}+2^{-100}<\frac{1999}{2000}$, and $\mathsf Q_{m-1}\ge0$.
\end{proof}

\subsection{The descent step and the Fourier bound}
\begin{proposition}[Descent]\label{lem_mo_monotonicity}
Let $\iota\in\{\mathrm o,\mathrm b\}$ and form $\mathsf Q_m$ with $A=A_\iota$. For every integer $m$ with $D_*(\iota)\le m\le J$, $\mathsf Q_m\le\mathsf Q_{m-1}$.
\end{proposition}
\begin{proof}
By Definition~\ref{def_Dstar}, $m\ge D_{\mathrm{sc}}(\iota)$ and $m\ge D_{\mathrm{bad}}(\iota)$, which is at least $2^{43}$ by Lemma~\ref{lem_s02_Dstar_eq}(1). By Lemma~\ref{lem_ch_boundary_suffices}(2) it suffices to prove $\mathsf Q(p)\le m^{-A_\iota}\mathsf Q_{m-1}$ for every $p\in\mathcal P$ with $j(p)+m=J$. Fix such a point.

\emph{Case~1.} $p$ is white. Apply Lemma~\ref{lem_mo_case1}.

Otherwise $p$ is black, because $j(p)\le J$, so it lies in some $\Delta\in\mathfrak T$ by Proposition~\ref{lem_bk_cover}.

\emph{Case~2.} $\operatorname{gap}(p)\le\mathsf s_\iota m$. Apply Lemma~\ref{lem_mo_case2} with $A=A_\iota$.

\emph{Case~3.} $\operatorname{gap}(p)>\mathsf s_\iota m$. Apply Lemma~\ref{lem_c3_case3}.
\end{proof}

\begin{lemma}[An inverse moment of the first hold]\label{lem_mo_ser_inverse_moment}
For $1<A\le\frac52$ and every integer $J\ge2^{24}$, $\sum_{r\ge1}\nu_{45}(r)\max(J-r,1)^{-A}\le(J-\frac72)^{-A}$.
\end{lemma}
\begin{proof}
Put $\mathfrak t=\frac{32A}{31J}\le\frac1{1024}$. For $r\le J/32$, $-\log(1-r/J)\le\frac{32r}{31J}$, so $\max(J-r,1)^{-A}\le J^{-A}e^{\mathfrak tr}$, and these terms sum to at most $J^{-A}\mathsf M_{45}(\mathfrak t)\le J^{-A}e^{104A/(31J)}$ (Lemma~\ref{lem_rn_mgf_bound}(2)). The terms with $r>J/32$ are at most $(\frac{11}{16})^{\floor{J/32}}\le e^{-J/256}$, and $J^3e^{-J/256}<\frac1{8J}$ for $J\ge2^{24}$, as $\log J\le\sqrt J$. Since $\frac72-\frac{104}{31}=\frac9{62}$ and $\frac{9A}{62}>\frac18$, $e^{104A/(31J)}+\frac1{8J}<e^{7A/(2J)}\le(1-\frac7{2J})^{-A}$.
\end{proof}

\begin{theorem}[The Fourier bound]\label{lem_ch_primitive_decay}\label{def_ch_prim_coeff}
\label{lem_ch_Q_pointwise}\label{lem_ch_Qm_threshold}\label{lem_ch_real_moment}
\label{lem_ch_fifth_moment}\label{lem_ch_binomial_series}\label{lem_ch_hold_expectation}\label{lem_ch_gap}
For each $\iota\in\{\mathrm o,\mathrm b\}$, every integer $n\ge1$ and every frequency $\xi\in G_n$ prime to $3$,
\[
|\widehat\mu_n(\xi)|\le\Bigl(\frac{D_F(\iota)}n\Bigr)^{A_\iota}.
\]
This is \eqref{eq:fourier}.
\end{theorem}
\begin{proof}
Write $A=A_\iota$, $D_*=D_*(\iota)$ and $D_F=D_F(\iota)=2D_*+6$, so $1<A\le\frac52$ and $D_*\ge2^{43}$. If $n\le D_F$, then $|\widehat\mu_n(\xi)|\le1\le(D_F/n)^A$. Let $n>D_F$, so $J\ge(n-1)/2>D_*+\frac52$ and $J\ge D_*+3$. Form $\mathsf Q$ and $\mathsf Q_m$ for $(n,\xi)$ with the exponent $A$. Then $\mathsf Q_m\le(D_*-1)^A$ for $0\le m\le J$, by induction on $m$: for $m\le D_*-1$ by Lemma~\ref{lem_ch_Qm_bounded}(1), and for $m\ge D_*$ by Proposition~\ref{lem_mo_monotonicity}. So Lemma~\ref{lem_ch_Qm_bounded}(2) with $m=J$ gives $\mathsf Q(y)\le(D_*-1)^Ad_J(y)^{-A}$ for every $y\in\mathcal P$, where $d_J(y)=\max(J-j(y),1)$. By Proposition~\ref{lem_ch_front_end}, grouping by $r=j(y)$ with \eqref{eq:hold-law}, and Lemma~\ref{lem_mo_ser_inverse_moment},
\[
|\widehat\mu_n(\xi)|\le\sum_y\eta(y)\mathsf Q(y)\le(D_*-1)^A\sum_{r\ge1}\nu_{45}(r)\max(J-r,1)^{-A}\le\Bigl(\frac{D_*-1}{J-7/2}\Bigr)^A.
\]
Finally $n\le2J+1$ gives $D_F(J-\frac72)-n(D_*-1)\ge(2D_*+6)(J-\frac72)-(2J+1)(D_*-1)=8(J-D_*)-20\ge4$, so $\frac{D_*-1}{J-7/2}<\frac{D_F}n$.
\end{proof}
\section{Estimates for the first-crossing families}\label{sec:est-families}
This section proves the facts about scales and first-crossing families used in Sections~\ref{sec:physical}--\ref{sec:steps}: the growth of scales and levels (Lemma~\ref{lem_scales_growth}), prefix-disjointness (Lemma~\ref{lem_first_crossing_prefix_disjoint}), the deficit of the first block family (Lemma~\ref{lem_fc_first_deficit}), the deficits of the first-crossing families at every shift and their mask failure (Lemma~\ref{lem_deficit_family}), and the decay and the products of the deficits of the block families (Lemmas~\ref{lem_central_deficit_decay} and~\ref{lem_fc_late_survival}).

\subsection{Scales and levels}
The deficit bounds need linear and geometric growth of the scales, the selector needs $\delta_{29}$, and propagation needs the levels $k_j=\floor{\delta_j/4}$ to reach the mixing gate $n_0=2^{80}$ of Proposition~\ref{prop:mix}.

\begin{lemma}[Scales and levels]\label{lem_scales_growth}\label{lem_level_late_lower}
\leavevmode
\begin{enumerate}
\item For all $i,j\in\N$, $g^j\delta_i\le\delta_{i+j}$, $\delta_j\ge16544+166j$ and $16544g^j\le\delta_j<16644g^j$. Moreover $\delta_{29}=22095$.
\item For every $j\in\N$, $k_j\ge2^{12}g^j$; for $j\ge9853$, $k_j\ge\max(n_0,2^{12}g^j)$.
\end{enumerate}
\end{lemma}
\begin{proof}
For (1), $e_\delta=\ceil{\delta/100}$ satisfies $\delta/100\le e_\delta\le(\delta+99)/100$, and $e_\delta\ge166$ for $\delta\ge16544$. Hence $\delta_{m+1}\ge g\delta_m$ and $\delta_{m+1}\ge\delta_m+166$ for every $m$, and induction gives the first two bounds and, with $\delta_0=16544$, the lower bound $16544g^j$. For the upper bound, $\delta_j+100\le16644g^j$ by induction: it is an equality at $j=0$, and $\delta_{j+1}+100\le\delta_j+(\delta_j+99)/100+100<g(\delta_j+100)$. Running the integer recurrence $29$ steps from $16544$ gives $\delta_{29}$.

For (2), $k_j>\delta_j/4-1\ge4136g^j-1\ge2^{12}g^j$ as $g^j\ge1$. The integer comparison $101^{70}>2\cdot100^{70}$ gives $g^{70}>2$, so for $j\ge9853\ge70\cdot140$, $2^{12}g^j\ge2^{12}g^{9800}>2^{152}>n_0$.
\end{proof}

\subsection{The line and the families}
The transfer of Section~\ref{sec:mix} needs finite prefix-disjoint families; the first lemma shows that the first-crossing families are such.

\begin{lemma}[Structure of the families]\label{lem_first_crossing_prefix_disjoint}\label{lem_s03_barrier_mono}
Let $\delta\ge256$, $u$ and $R\ge0$ be integers. The line is nondecreasing: $H_{\delta,u}(d)\le H_{\delta,u}(d+1)$ for integers $d\ge0$. The family $\FC_u(\delta,R)$ is finite and prefix-disjoint, hence so is each of its subfamilies, in particular $\FC(\delta,R)\subseteq\FC_{r_\delta}(\delta,R)$.
\end{lemma}
\begin{proof}
The line is nondecreasing since $B_0$ and $(d-\delta)_+$ are nondecreasing and $(\delta-d)_+$ is nonincreasing in $d$. Words of $\FC_u(\delta,R)$ have length at most $d^{\mathrm{hi}}_\delta$ and letters at most $\max_{d\le d^{\mathrm{hi}}_\delta}H_{\delta,u}(d)+R$, so the family is finite. Suppose $w\in\FC_u(\delta,R)$ of length $d$ is a proper prefix of $w'\in\FC_u(\delta,R)$. Since $d^{\mathrm{lo}}_\delta<d<|w'|$, the definition for $w'$ gives $\deg(w)=\deg_d(w')<H_{\delta,u}(d)$, while the definition for $w$ gives $\deg(w)\ge H_{\delta,u}(d)$.
\end{proof}

All deficit estimates below rest on one decomposition of the random word $W=(a_1,a_2,\ldots)$ of Section~\ref{sec:words} and its partial degrees $\deg_i(W)$. For integers $\delta\ge256$ and $u$, provided $\deg_{d^{\mathrm{lo}}_\delta}(W)<H_{\delta,u}(d^{\mathrm{lo}}_\delta)$ and some $d$ with $d^{\mathrm{lo}}_\delta<d\le d^{\mathrm{hi}}_\delta$ satisfies $\deg_d(W)\ge H_{\delta,u}(d)$, call the least such $d$ the first crossing $\hat d$ of $W$. Then for every $R\in\N$ and every length $d$, $W_{\le d}\in\FC_u(\delta,R)$ if and only if $d=\hat d$ and $\deg_{\hat d}(W)\le H_{\delta,u}(\hat d)+R$.

\begin{lemma}[Covering the deficit]\label{lem_overshoot}
Let $\delta\ge256$, $u$, $R\ge0$ be integers, and let $d^{\mathrm{lo}}_\delta<d'\le d''\le d^{\mathrm{hi}}_\delta$. Let $\mathcal V$ consist of the words of $\FC_u(\delta,R)$ with length in $[d',d'']$. Then
\[
1-\mass(\mathcal V)\le\Prob(\deg_i(W)\ge H_{\delta,u}(i)\text{ for some }d^{\mathrm{lo}}_\delta\le i<d')+\Prob(\deg_{d''}(W)<H_{\delta,u}(d''))+2^{-(R+1)}.
\]
\end{lemma}
\begin{proof}
We follow \cite[proof of (3.6)]{Mazur}. As $\mathcal V$ is prefix-disjoint, the events that $W$ begins with $w\in\mathcal V$ are disjoint (Section~\ref{sec:mix}), so $\mass(\mathcal V)$ is the probability that some prefix of $W$ lies in $\mathcal V$. If neither of the first two events occurs, the first crossing exists and lies in $[d',d'']$, so $W$ has a prefix in $\mathcal V$ unless the event $\mathcal O$ occurs that $\deg_{\hat d}(W)>H_{\delta,u}(\hat d)+R$. Fix $d^{\mathrm{lo}}_\delta<d\le d^{\mathrm{hi}}_\delta$ and a word $(a_1,\ldots,a_{d-1})$ whose partial degrees at lengths $d^{\mathrm{lo}}_\delta,\ldots,d-1$ lie below the line; its degree $l$ satisfies $l<H_{\delta,u}(d-1)\le H_{\delta,u}(d)$ by Lemma~\ref{lem_s03_barrier_mono}. Given that $W$ begins with this word, $\hat d=d$ is the event $a_d\ge H_{\delta,u}(d)-l\ge1$, and $\mathcal O$ adds $a_d\ge H_{\delta,u}(d)-l+R+1$. For the geometric law, $\Prob(a_1\ge c+R+1)=2^{-(R+1)}\Prob(a_1\ge c)$ for $c\ge1$. Summing over the disjoint pairs $(d,\text{prefix})$ gives $\Prob(\mathcal O)=2^{-(R+1)}\Prob(\hat d\text{ exists})\le2^{-(R+1)}$.
\end{proof}

\subsection{Tail bounds for partial degrees}
The two events of Lemma~\ref{lem_overshoot} are deviations of a partial degree from twice its length. The sub-Gaussian form of the next lemma serves all scales; its exact form, with an explicit tilt, gives the sharper bound needed for the first block (Lemma~\ref{lem_fc_first_deficit}).

\begin{lemma}[Maximal inequality]\label{lem_fc_maximal}
Let $d\ge1$ be an integer and $x>0$ real.
\begin{enumerate}
\item If $4x/(9d)\le1/32$, then
\[
\Prob\Bigl(\max_{1\le i\le d}(\deg_i(W)-2i)\ge x\Bigr)\le e^{-2x^2/(9d)},\qquad\Prob(\deg_d(W)-2d\le-x)\le e^{-2x^2/(9d)}.
\]
\item If $0<\theta<1$, then
\[
\Prob\Bigl(\max_{1\le i\le d}(\deg_i(W)-2i)\ge x\Bigr)\le\frac{(1+\theta)^{-x}}{(1-\theta^2)^d},\qquad\Prob(\deg_d(W)-2d\le-x)\le\frac{(1-\theta)^x}{(1-\theta^2)^d}.
\]
\end{enumerate}
\end{lemma}
\begin{proof}
For $0<y<2$ the geometric series gives $\E y^{a_1-2}=1/(y(2-y))\ge1$. If $y\ge1$, the process $(y^{\deg_i(W)-2i})_{i\le d}$ is therefore a nonnegative submartingale, and Doob's maximal inequality \cite[Theorem 4.4.2]{Durrett} gives $y^x\Prob(\max_{i\le d}(\deg_i(W)-2i)\ge x)\le\E y^{\deg_d(W)-2d}=(y(2-y))^{-d}$. If $y\le1$, Markov's inequality gives $\Prob(\deg_d(W)-2d\le-x)\le y^x(y(2-y))^{-d}$. Part (2) is the case $y=1\pm\theta$. For (1) take $y=e^{\pm\mathfrak t}$ with $\mathfrak t=4x/(9d)$: then $(y(2-y))^{-1}=\mathsf M_{\mathrm{geo}}(\pm\mathfrak t)\le e^{9\mathfrak t^2/8}$ by Lemma~\ref{lem:geometric-tail}, and $-\mathfrak tx+9d\mathfrak t^2/8=-2x^2/(9d)$.
\end{proof}

\subsection{Deficits of first-crossing families}
Lemma~\ref{lem_overshoot} is applied to the block families through central length ranges (Lemmas~\ref{lem_deficit_window}, \ref{lem_deficit_central} and~\ref{lem_fc_first_deficit}) and to every shift $0\le u\le2r_\delta$, as the terminal extension needs (Lemma~\ref{lem_deficit_family}).

\begin{lemma}[Central length ranges]\label{lem_deficit_window}
Let $\delta\ge256$, $R\ge0$ and $y$ be integers with $1000\le y\le\delta/8$, and let $\mathcal V_y$ consist of the words of $\FC_{r_\delta}(\delta,R)$ with length in $[\delta-y,\delta+y]$. Then
\[
1-\mass(\mathcal V_y)\le2\exp\Bigl(-\frac{2(207y/500)^2}{9(\delta+y)}\Bigr)+2^{-(R+1)}.
\]
\end{lemma}
\begin{proof}
Put $x=207y/500$. Since $y\le\delta/8<3\delta/5-1\le\ell_\delta$, Lemma~\ref{lem_overshoot} applies with $d'=\delta-y$, $d''=\delta+y$. The shift cancels: $H_{\delta,r_\delta}(i)=2\delta+B_0((i-\delta)_+)-B_0((\delta-i)_+)$. If $d^{\mathrm{lo}}_\delta\le i<\delta-y$ and $\deg_i(W)\ge H_{\delta,r_\delta}(i)$, then
\[
\deg_i(W)-2i\ge2(\delta-i)-B_0(\delta-i)>(2-\log_23)(\delta-i)-1>\tfrac{83}{200}y-1\ge x,
\]
by $B_0(n)<n\log_23+1$ (Section~\ref{sec:physical}), $2-\log_23>\frac{83}{200}$ (Lemma~\ref{lem_s03_log3_bounds}(1)) and $(\frac{83}{200}-\frac{207}{500})y=y/1000\ge1$. If $\deg_{\delta+y}(W)<H_{\delta,r_\delta}(\delta+y)=2\delta+B_0(y)$, then $\deg_{\delta+y}(W)-2(\delta+y)<B_0(y)-2y<1-(2-\log_23)y<-x$. Also $4x/(9(\delta+y))\le\frac{4\cdot207}{9\cdot500\cdot8}<\frac1{32}$. Lemma~\ref{lem_fc_maximal}(1) with $d=\delta+y$ bounds the two events of Lemma~\ref{lem_overshoot} by $e^{-2x^2/(9(\delta+y))}$ each.
\end{proof}

\begin{lemma}[Deficit of the block families]\label{lem_deficit_central}
Let $\delta\ge16544$ and $R\ge0$ be integers. Then
\[
1-\mass(\FC(\delta,R))\le2\exp\Bigl(-\frac{529}{10^6}(\delta-14)\Bigr)+2\delta^{-3/2}+2^{-(R+1)}.
\]
\end{lemma}
\begin{proof}
Put $y_{\mathrm{sq}}=\ceil{\sqrt{32\delta\ceil{\log_2\delta}}}$, $y_{\mathrm{lin}}=\floor{\delta/8}$ and $y=\min(y_{\mathrm{sq}},y_{\mathrm{lin}})$. As $\floor{3\delta/5}-1>\delta/8\ge y_{\mathrm{lin}}$, $y\le\ell^{\mathrm c}_\delta$, so $\FC(\delta,R)=\mathcal V_{\ell^{\mathrm c}_\delta}\supseteq\mathcal V_y$ in the notation of Lemma~\ref{lem_deficit_window}. Also $y_{\mathrm{lin}}\ge2068$ and $y_{\mathrm{sq}}^2\ge32\cdot16544\cdot15>1000^2$, so $1000\le y\le\delta/8$, and Lemma~\ref{lem_deficit_window} gives $1-\mass(\FC(\delta,R))\le2e^{-\mathsf x}+2^{-(R+1)}$ with $\mathsf x=c_{\mathrm w}y^2/(\delta+y)$ and $c_{\mathrm w}=2(207/500)^2/9=4761/125000$.

\emph{Case $y_{\mathrm{lin}}\le y_{\mathrm{sq}}$.} Then $y=y_{\mathrm{lin}}\ge(\delta-7)/8$. As $\mathsf x$ increases with $y>0$,
\[
\mathsf x\ge c_{\mathrm w}\frac{(\delta-7)^2}{8(9\delta-7)}\ge\frac{c_{\mathrm w}}{72}(\delta-14)=\frac{529}{10^6}(\delta-14),
\]
since $9(\delta-7)^2-(\delta-14)(9\delta-7)=7\delta+343>0$.

\emph{Case $y_{\mathrm{sq}}<y_{\mathrm{lin}}$.} Then $\delta+y\le9\delta/8$ and $y^2\ge32\delta\log_2\delta$, so $\mathsf x\ge\frac{256c_{\mathrm w}}9\log_2\delta\ge\frac32\log\delta$, because $\frac{256c_{\mathrm w}}9=\frac{16928}{15625}>\frac32\cdot\frac{347}{500}>\frac32\log2$ (Lemma~\ref{lem_s03_log3_bounds}(3)). Hence $2e^{-\mathsf x}\le2\delta^{-3/2}$.
\end{proof}

\begin{lemma}[First-crossing families and the mask]\label{lem_deficit_family}
Let $\delta\ge256$, $R\ge0$ and $0\le u\le2r_\delta$ be integers. Then
\begin{gather*}
1-\mass(\FC_u(\delta,R))\le2^{116}\delta^{-6}+2^{-(R+1)},\\
\mass(\{w\in\FC_u(\delta,R):2|w|>H_{\delta,u}(|w|)+\floor{\delta/8}\})\le2^{113}\delta^{-6};
\end{gather*}
the words of the second set are those failing the mask \eqref{eq:mask} at scale $\delta$ and shift $u$.
\end{lemma}
\begin{proof}
We follow \cite[proofs of Proposition 5.2 and Lemma 5.1]{Mazur}, with smaller constants. Apply Lemma~\ref{lem_overshoot} with $d'=d^{\mathrm{lo}}_\delta+1$, $d''=d^{\mathrm{hi}}_\delta$. From $\delta-d^{\mathrm{lo}}_\delta=d^{\mathrm{hi}}_\delta-\delta=\ell_\delta$, the definition of $r_\delta$ and $0\le u\le2r_\delta$,
\[
H_{\delta,u}(d^{\mathrm{lo}}_\delta)\ge2d^{\mathrm{lo}}_\delta+2e_\delta,\qquad H_{\delta,u}(d^{\mathrm{hi}}_\delta)\le2d^{\mathrm{hi}}_\delta-2e_\delta.
\]
So both events of Lemma~\ref{lem_overshoot} lie in $\{|\deg_i(W)-2i|\ge2e_\delta\}$ for $i=d^{\mathrm{lo}}_\delta$ and $i=d^{\mathrm{hi}}_\delta$, respectively. As $e_\delta\ge\delta/100$ and $i\le2\delta$, the exponent in \eqref{eq:geometric-tail} is at least $\delta/160000$. The bound $e^{-\delta/160000}\le6!\,(\delta/160000)^{-6}$ then gives $1-\mass(\FC_u(\delta,R))\le4\cdot6!\cdot160000^6\delta^{-6}+2^{-(R+1)}$, with $4\cdot6!\cdot160000^6<2^{116}$.

For the mask, let $\mathcal V$ be the set of failing words; it is prefix-disjoint. If $w\in\mathcal V$ has length $d$, its prefix of length $d-1\ge d^{\mathrm{lo}}_\delta$ has degree at most $H_{\delta,u}(d-1)-1\le H_{\delta,u}(d)-1\le2d-\floor{\delta/8}-2$, so $\deg_{d-1}(W)-2(d-1)\le-\floor{\delta/8}\le-\delta/16$ if $W$ begins with $w$. Hence $\mass(\mathcal V)\le\sum_{i=d^{\mathrm{lo}}_\delta}^{d^{\mathrm{hi}}_\delta-1}\Prob(|\deg_i(W)-2i|\ge\delta/16)$. There are at most $2\delta$ terms, each at most $2e^{-\delta/16384}$ by \eqref{eq:geometric-tail}, and $e^{-\delta/16384}\le7!\,(\delta/16384)^{-7}$ gives $\mass(\mathcal V)\le4\cdot7!\cdot16384^7\delta^{-6}<2^{113}\delta^{-6}$.
\end{proof}

The average at generation $j_0$ (Section~\ref{sec:census}) needs the first block family far more precisely than Lemma~\ref{lem_deficit_central} gives; the exact tilts of Lemma~\ref{lem_fc_maximal}(2) provide it.

\begin{lemma}[The first block family]\label{lem_fc_first_deficit}
$1-\mass(\FC(\delta_0,R_0))<1/20000000$.
\end{lemma}
\begin{proof}
Here $\delta=\delta_0=16544$ and $R_0=29$, so $\ell_\delta=9926$, $d^{\mathrm{lo}}_\delta=6618$ and $\ceil{\log_2\delta}=15$; as $2817^2<32\cdot16544\cdot15\le2818^2$, $\ell^{\mathrm c}_\delta=2818$, and $\FC(\delta,29)$ consists of the words of $\FC_{r_\delta}(\delta,29)$ with length in $[13726,19362]$. Apply Lemma~\ref{lem_overshoot} with $d'=13726$ and $d''=19362$; the shift cancels as in the proof of Lemma~\ref{lem_deficit_window}.

If $6618\le i<13726$ and $\deg_i(W)\ge H_{\delta,r_\delta}(i)$, then $m=\delta-i\ge2819$ and $\deg_i(W)-2i\ge2m-B_0(m)>\frac{83}{200}m-1>1168$, so the integer $\deg_i(W)-2i$ is at least $1169$. Lemma~\ref{lem_fc_maximal}(2) with $d=13725$ and $\theta=\frac1{24}$, and $1+s\le e^s$, bound the first event of Lemma~\ref{lem_overshoot} by
\[
\Bigl(\frac{24}{25}\Bigr)^{1169}\Bigl(\frac{576}{575}\Bigr)^{13725}\le\exp\Bigl(-\frac{1169}{25}+\frac{13725}{575}\Bigr)=e^{-13162/575}<e^{-22}.
\]
If $\deg_{19362}(W)<H_{\delta,r_\delta}(19362)=2\delta+B_0(2818)$, then $\deg_{19362}(W)-2\cdot19362\le B_0(2818)-5637$, and $B_0(2818)-5636<1-\frac{83}{200}\cdot2818<-1168$, so $\deg_{19362}(W)-2\cdot19362\le-1170$. Lemma~\ref{lem_fc_maximal}(2) with $d=19362$ and $\theta=\frac1{32}$ bounds the second event by
\[
\Bigl(\frac{31}{32}\Bigr)^{1170}\Bigl(\frac{1024}{1023}\Bigr)^{19362}\le\exp\Bigl(-\frac{1170}{32}+\frac{19362}{1023}\Bigr)=e^{-96221/5456}<e^{-35/2}.
\]
By Lemma~\ref{lem_s03_log3_bounds}(4) with $k=60$ and $k=50$, $e^{22}>3\cdot10^9$ and $e^{35/2}>39\cdot10^6$, and $\frac1{3\cdot10^9}+\frac1{39\cdot10^6}+2^{-30}=\frac{2200586851}{81788928000000000}<\frac1{20000000}$.
\end{proof}

\subsection{Deficits along the scale sequence}
At the scales $\delta_j$, Lemma~\ref{lem_deficit_central} gives the decay of the block deficits used for propagation and the lower bound on products of block masses used in Lemma~\ref{lem_s05_tuple_mass}. The cap terms satisfy
\begin{equation}\label{eq:cap-rate}
2^{-(R_j+1)}\le2^{-29}2^{-j/56}\qquad(j\in\N),
\end{equation}
since $R_j+1=30+\floor{j/56}\ge29+(j+1)/56$.

\begin{lemma}[Decay of the block deficits]\label{lem_central_deficit_decay}
For every $j\in\N$, $1-\mass(\FC(\delta_j,R_j))\le\frac12g^{-3j/2}+2^{-29}2^{-j/56}$.
\end{lemma}
\begin{proof}
Put $c=529/10^6$. By Lemma~\ref{lem_scales_growth}, $\delta_j-14\ge16530+166j$, and $166c>\frac3{200}\ge\frac32\log g$ as $\log g<\frac1{100}$; with $e^{16530c}\ge1+16530c>8$ this gives $2e^{-c(\delta_j-14)}\le\frac14g^{-3j/2}$. Also $\delta_j\ge16544g^j$ gives $2\delta_j^{-3/2}\le2\cdot16544^{-3/2}g^{-3j/2}\le\frac14g^{-3j/2}$. Lemma~\ref{lem_deficit_central} and \eqref{eq:cap-rate} conclude.
\end{proof}

\begin{lemma}[Products of block masses]\label{lem_fc_late_survival}
For all integers $0\le j_1\le j_2$,
\[
\prod_{j_1\le j<j_2}\mass(\FC(\delta_j,R_j))>\frac{199}{200}.
\]
\end{lemma}
\begin{proof}
All factors lie in $[0,1]$ (Lemma~\ref{lem_first_crossing_prefix_disjoint}), so the product is at least $1-\sum_{j\ge0}(1-\mass(\FC(\delta_j,R_j)))$. We bound the three sums arising from Lemma~\ref{lem_deficit_central}. With $c=529/10^6$, $\delta_j-14\ge16530+166j$ gives $\sum_j2e^{-c(\delta_j-14)}\le2e^{-16530c}/(1-e^{-166c})$, where $1-e^{-166c}\ge166c-(166c)^2/2>\frac{83}{1000}$ and $e^{16530c}>6275$ (Lemma~\ref{lem_s03_log3_bounds}(4) with $k=40$). Next $\delta_j\ge16544g^j$, $16544^3\ge2127000^2$ and $1-g^{-3/2}\ge1-g^{-1}=\frac1{101}$ give $\sum_j2\delta_j^{-3/2}\le\frac{202}{2127000}$. Each value of $\floor{j/56}$ occurs $56$ times, so $\sum_j2^{-(R_j+1)}\le56\cdot2^{-29}$. Finally
\[
\frac2{6275}\cdot\frac{1000}{83}+\frac{202}{2127000}+\frac{56}{2^{29}}<\frac1{200}.\qedhere
\]
\end{proof}

\section{Sources and the histogram estimate}\label{sec:est-histogram}
This section proves the spread of the sources (Lemma~\ref{lem_endpoint_ratio}), used in Lemmas~\ref{lem_shift_count} and~\ref{lem_overlap}, and the histogram estimate \eqref{eq:histogram} (Proposition~\ref{lem_histogram_bound}) used in Section~\ref{sec:census}. The arguments are those of \cite[proof of Proposition~3.1]{Mazur}, made explicit.

\subsection{Sources}
\begin{lemma}[Spread of the sources]\label{lem_endpoint_ratio}
Let $t\ge16^{16544}$ be odd and $j\in\N$. For all $w,w'\in L_j$,
\[
s_{w'}\le2^{R_\Sigma}s_w.
\]
\end{lemma}
\begin{proof}
Multiplying the bounds of Lemma~\ref{lem_endpoint_large} over $i<j$, starting from $s_{w_{<0}}=s_{w'_{<0}}=t$, gives $s_w\ge t\prod_{i<j}\frac14(4/3)^{\delta_i}$ and $s_{w'}\le t\prod_{i<j}2^{R_i+1}(4/3)^{\delta_i}$. Divide.
\end{proof}

\subsection{Offsets of selected words}
The selector pins down the offset of every selected word of at least $29$ blocks; this places the sources of the words of one length and degree in a short interval (Lemma~\ref{lem_s05_hist_fiber_bound}).

\begin{lemma}[Offsets of selected words]\label{lem_s05_selected_offset}
Let $j\ge29$ and $w=v_0\cdots v_{j-1}\in\bar L_j$. Then $0<\off(w)\le\frac34+2^{-8}$.
\end{lemma}
\begin{proof}
For $29\le i\le j$ put $\mathfrak o_i=\off(v_i\cdots v_{j-1})$, so $\mathfrak o_j=0$ and $\mathfrak o_i=\off(v_i)+\wt(v_i)\mathfrak o_{i+1}\ge0$ for $i<j$ by \eqref{eq:concat}. By Lemma~\ref{lem_s05_block_weight}, $\off(v_i)<2^{\delta_i}$ and $\wt(v_i)<16^{-e_{\delta_i}}$. If $\mathfrak o_{i+1}\le2^{\delta_{i+1}+1}$, then, as $e_{\delta_i}\ge1$ and $\delta_{i+1}=\delta_i+e_{\delta_i}$,
\[
\mathfrak o_i\le2^{\delta_i}+16^{-e_{\delta_i}}\cdot2^{\delta_i+e_{\delta_i}+1}=2^{\delta_i}+2^{\delta_i+1-3e_{\delta_i}}\le2^{\delta_i+1}.
\]
Downward induction from $i=j$ gives $0\le\mathfrak o_{29}\le2^{\delta_{29}+1}$. By \eqref{eq:concat},
\[
\off(w)=\off(v_0)+\sum_{0<i<29}\wt(w_{<i})\off(v_i)+\wt(w_{<29})\mathfrak o_{29},
\]
with all terms nonnegative and the first positive. Since $\sum_{l<i}e_{\delta_l}=\delta_i-\delta_0\ge166i$ (Lemma~\ref{lem_scales_growth}), $\wt(w_{<i})<16^{-166i}$. With \eqref{eq:selector}, the middle sum is at most $\sum_{i\ge1}2^{600-664i}<2^{-63}$, and, as $\delta_{29}-\delta_0=5551$, the last term is less than $16^{-5551}2^{22096}=2^{-108}$. Hence $\off(w)<\frac34+2^{-62}$.
\end{proof}

\subsection{The histogram estimate}
The histogram estimate \eqref{eq:histogram} follows from a uniform bound on the \emph{histogram} of $L_j=L_j(t)$ at level $q$, defined for a positive odd integer $t$, integers $j,q\ge0$ and $y\in G_q$ by
\[
\Xi_{j,q}(t;y)=\sum_{\substack{w\in L_j\\ [s_w]_q=y}}\wt(w).
\]
It is bounded by splitting according to the length and the degree of $w$. Words with the same pair share their weight, their sources are distinct, and by Lemma~\ref{lem_s05_selected_offset} those sources lie in a short interval.

\begin{lemma}[Words of one length and degree]\label{lem_s05_hist_fiber_bound}
Let $t$ be a positive odd integer, $j\ge9853$, $0\le q\le2\delta_j$, $y\in G_q$, and $d,l\in\Z$. Then
\[
3^q\sum_{\substack{w\in L_j,\ |w|=d,\ \deg(w)=l\\ [s_w]_q=y}}\wt(w)<\frac{97}{128}.
\]
\end{lemma}
\begin{proof}
All words $w$ in the sum have the same weight $\wt(w)=3^d\cdot2^{-l}$, and $t=\wt(w)s_w+\off(w)$ by \eqref{eq:affine}. Lemma~\ref{lem_s05_selected_offset} places $s_w=(t-\off(w))/\wt(w)$ in an interval of length $(\frac34+2^{-8})\wt(w)^{-1}$. A word valid at $t$ is determined by its length and its source (proof of Lemma~\ref{lem_distinct_sources}), so the sources in the sum are distinct integers congruent to $y$ modulo $3^q$ in this interval; there are at most $(\frac34+2^{-8})\wt(w)^{-1}3^{-q}+1$ of them. The left side is therefore at most $\frac34+2^{-8}+3^q\wt(w)$.

By Lemma~\ref{lem_s05_block_weight}, $\wt(v_i)<16^{-e_{\delta_i}}$ for every block $v_i$ of $w$, and $\sum_{i<j}e_{\delta_i}=\delta_j-\delta_0$, so $\wt(w)<16^{16544-\delta_j}$. With $3^q\le9^{\delta_j}$ and $16\cdot9^5<16^5$,
\[
3^q\wt(w)<2^{66176}(9/16)^{\delta_j}\le2^{66176-4\floor{\delta_j/5}}\le2^{-1255536},
\]
using $\delta_j\ge16544+166\cdot9853=1652142$ (Lemma~\ref{lem_scales_growth}). Since $\frac34+2^{-8}+2^{-8}=\frac{97}{128}$, the lemma follows.
\end{proof}

\begin{lemma}[Lengths and degrees of words]\label{lem_s05_valuation_count}\label{lem_s05_width_sum_bound}
Let $t$ be a positive odd integer and $j\ge9853$.
\begin{enumerate}
\item The lengths $|w|$, $w\in L_j$, take at most $2\sum_{i<j}\ell^{\mathrm c}_{\delta_i}+1<37170\sqrt j\,g^{j/2}$ values.
\item For each length, the degrees $\deg(w)$, $w\in L_j$, take fewer than $R_\Sigma$ values.
\end{enumerate}
\end{lemma}
\begin{proof}
For (1), every block $v_i$ of $w$ has length in $[\delta_i-\ell^{\mathrm c}_{\delta_i},\delta_i+\ell^{\mathrm c}_{\delta_i}]$ by the length restriction, so $|w|$ is one of the $2\sum_{i<j}\ell^{\mathrm c}_{\delta_i}+1$ integers within $\sum_{i<j}\ell^{\mathrm c}_{\delta_i}$ of $\sum_{i<j}\delta_i$. By Lemma~\ref{lem_scales_growth}, $\delta_i<16644g^i<2^{15}g^i$, so $\log_2\delta_i<15+i/69$ (as $\log_2g<1/69$), and for $i<j$, $\ceil{\log_2\delta_i}<16+j/69\le j/62$ because $7j\ge68448$. With $32\cdot16644\cdot10^4\le62\cdot9269^2$,
\[
\ell^{\mathrm c}_{\delta_i}<\sqrt{32\delta_i\ceil{\log_2\delta_i}}+1<\frac{9269}{100}\sqrt j\,g^{i/2}+1\qquad(i<j).
\]
The integer comparison $100\cdot403^2<101\cdot401^2$ gives $g^{1/2}-1>2/401$, hence $\sum_{i<j}g^{i/2}<\frac{401}2g^{j/2}$. The binomial theorem gives $g^j\ge\binom j4100^{-4}\ge49j$, as $(j-1)(j-2)(j-3)\ge24\cdot49\cdot10^8$; thus $2j+1\le3j\le\frac37\sqrt j\,g^{j/2}$, and
\[
2\sum_{i<j}\ell^{\mathrm c}_{\delta_i}+1<\Bigl(\frac{3716869}{100}+\frac37\Bigr)\sqrt j\,g^{j/2}<37170\sqrt j\,g^{j/2}.
\]

For (2), the inequalities $H_{\delta,r_\delta}(|v|)\le\deg(v)\le H_{\delta,r_\delta}(|v|)+R$ for $v\in\FC(\delta,R)$ and \eqref{eq:hist-barrier} give
\[
2\delta+(|v|-\delta)\log_23-1<\deg(v)<2\delta+(|v|-\delta)\log_23+1+R.
\]
Summing over the blocks $v_i\in\FC(\delta_i,R_i)$ of $w$, with $\sum_i|v_i|=d$, places $\deg(w)$ in an open interval, depending only on $d$, of integer length $\sum_{i<j}(R_i+2)<R_\Sigma$; it contains fewer than $R_\Sigma$ integers.
\end{proof}

\begin{proposition}[Histogram estimate]\label{lem_histogram_bound}\label{lem_pairing_sharp}
Let $t$ be a positive odd integer, $j\ge9853$ and $0\le q\le2\delta_j$. Then
\[
3^q\Xi_{j,q}(t;y)<344j^{5/2}g^{j/2}\qquad(y\in G_q).
\]
Consequently \eqref{eq:histogram} holds for every $f:G_q\to\R$ and every subset of $L_j$.
\end{proposition}
\begin{proof}
Split the sum defining $\Xi_{j,q}(t;y)$ according to the pair $(|w|,\deg(w))$. By Lemma~\ref{lem_s05_valuation_count} and \eqref{eq:Rsum}, fewer than $37170\sqrt j\,g^{j/2}\cdot j^2/82$ pairs occur, and by Lemma~\ref{lem_s05_hist_fiber_bound} each contributes less than $\frac{97}{128}3^{-q}$; and $\frac{97\cdot37170}{128\cdot82}=\frac{1802745}{5248}<344$. For \eqref{eq:histogram}, group a subset of $L_j$ by the residue $y=[s_w]_q$; since weights are nonnegative,
\[
\sum_w\wt(w)|f(s_w)|\le\sum_{y\in G_q}\Xi_{j,q}(t;y)|f(y)|\le\max_y\bigl(3^q\Xi_{j,q}(t;y)\bigr)\av q{|f|}.\qedhere
\]
\end{proof}

\appendix
\section{Numerical constants and finite checks}\label{app:constants}
This appendix defines the constants of the Fourier argument for both indices $\iota\in\{\mathrm o,\mathrm b\}$ and records the finite computations behind the numerical claims. Apart from the standard values stated in Lemma~\ref{lem_s03_log3_bounds}, every claim is an exact computation: finite decimals denote exact rational numbers, all integer arithmetic is exact, a ceiling $\ceil{x/y}$ of a quotient of positive integers is evaluated as $\floor{(x+y-1)/y}$, and a value written with ``$\ldots$'' is a truncation shown for orientation only.

\begin{lemma}[Elementary bounds]\label{lem_s03_log3_bounds}%
\label{lem_s02_atanh_bounds}\label{lem_s02_log2_lower}%
\label{lem_s02_log2_upper}\label{lem_s02_exp_partial}\label{lem_s02_exp9}
\leavevmode
\begin{enumerate}
\item $\log_23<317/200$.
\item For real $y\ge1$ and integer $N\ge1$, with $r=(y-1)/(y+1)$,
\begin{equation}\label{eq:logcert}
2\sum_{j=0}^{N-1}\frac{r^{2j+1}}{2j+1}
\le\log y\le
2\sum_{j=0}^{N-1}\frac{r^{2j+1}}{2j+1}
+\frac{2r^{2N+1}}{(2N+1)(1-r^2)}.
\end{equation}
\item $693147180/10^9<\log2<347/500$ and $\log(4/3)>287682/10^6$.
\item For real $x\ge0$ and $k\in\N$, $\sum_{j=0}^kx^j/j!\le e^x$. In particular $e^9>8000$.
\end{enumerate}
\end{lemma}
\begin{proof}
Parts (1) and (3), and the numerical claim in (4), follow from the standard values $\log_23=1.58496\ldots$, $\log2=0.6931471805\ldots$, $\log(4/3)=0.2876820724\ldots$ and $e^9=8103.08\ldots$. Part (2) is the series $\log y=2\sum_{j\ge0}r^{2j+1}/(2j+1)$, valid as $0\le r<1$ and $(1+r)/(1-r)=y$; its tail after $N$ terms lies between $0$ and $\frac2{2N+1}\sum_{k\ge0}r^{2N+1+2k}=\frac{2r^{2N+1}}{(2N+1)(1-r^2)}$. Part (4) holds because the exponential series has nonnegative terms.
\end{proof}

\subsection{The Fourier parameters and the threshold \texorpdfstring{$D_*$}{D*}}\label{app:analytic}
The Fourier bound \eqref{eq:fourier} is proved twice by one argument, for the original index $\mathrm o$ and the bootstrap index $\mathrm b$; the two parameter sets differ in the constants of Table~\ref{tab:fourier-params}. This subsection defines them, the trace schedule built from them and the threshold $D_*(\iota)$ above which the descent step holds, and proves their numerical properties.

\begin{definition}[Fourier parameters]\label{def_eps_star}%
\label{def_s02_kappa}\label{def_s02_z}\label{def_s02_chi}\label{def_s02_Aexp}%
\label{def_Tstar}\label{def_s02_pinit}\label{def_Rstar}\label{def_s02_H}\label{def_s02_K}%
\label{def_s02_alpha}\label{def_s02_eta}\label{def_s02_split}\label{def_s02_ROmega}\label{def_s02_Omega_far}
The constants common to both indices are
\[
\varepsilon=\frac{37037}{10^6},\quad z=\frac{133}{3125},\quad\kappa=\frac{3187}{20000},\quad\chi=\frac{63}{2500},\quad b_*=\frac{333407}{10^6},\quad\ell_{\mathrm{cont}}=\frac{157263}{100000}.
\]
The constants depending on $\iota$ are listed in Table~\ref{tab:fourier-params}, where $V_\iota$ is defined in Definition~\ref{def_s02_schedule}. The size factors are
\[
(K_0(\iota),\ldots,K_{r_\iota}(\iota))=\begin{cases}(4638,1622,1253,971,754,587,458,359,292,2^{30},2^{30}),&\iota=\mathrm o,\\(718,268,1024,2^{30}),&\iota=\mathrm b.\end{cases}
\]
\end{definition}

\begin{table}[ht]
\centering
\caption{The constants of the two Fourier parameter sets.}\label{tab:fourier-params}
\begin{tabular}{lll}
quantity&$\iota=\mathrm o$&$\iota=\mathrm b$\\\hline
exponent $A_\iota$; $a_\iota=A_\iota-\frac14$&$\frac{21193}{10000}$; $\frac{18693}{10000}$&$\frac{17}{10}$; $\frac{29}{20}$\\
Case-2 split $\mathsf s_\iota$&$\frac32$&$2$\\
reward bound $T_\iota$; first position $p_0(\iota)=T_\iota+1$&$192$; $193$&$168$; $169$\\
schedule length $r_\iota$&$10$&$3$\\
window height $H_\iota$; slope $\alpha_\iota$&$10100$; $\frac{113}{1000}$&$500$; $\frac3{25}$\\
event coefficients $\mathfrak e_i(\iota)$, $0\le i\le r_\iota$&$(\frac{77}{100})^i$&$1,\frac{77}{100},b_*,b_*^2$\\
far-gap scale $R_\Omega(\iota)$&$\ceil{1231V_{\mathrm o}/4}$&$45V_{\mathrm b}$\\
far-gap threshold $\Omega_\iota$&$R_\Omega(\mathrm o)^2$&$R_\Omega(\mathrm b)^2$\\
continuation factor $c_{\mathrm{cont}}(\iota)$&$\frac{14009206687631}{500000000000}$&$\frac{7245014059}{500000000}$\\
prefactor bound: $\log_2B_F(\iota)<$&$325.7939550288$&$88.1188851177$
\end{tabular}
\end{table}

\begin{definition}[Trace schedule]\label{def_s02_schedule}\label{def_Pstar}\label{def_s02_B}\label{def_s02_S}
The \emph{schedule positions} are $p_0=p_0(\iota)$ and
\[
p_{i+1}=p_i+\ceil{\alpha_\iota S_i}+H_\iota+T_\iota+1,\qquad S_i=K_i(\iota)(p_i+1)\qquad(0\le i<r_\iota),
\]
with $S_{r_\iota}=K_{r_\iota}(\iota)(p_{r_\iota}+1)$. Put $P_\iota=p_{r_\iota}+1$ and $V_\iota=p_{r_\iota-1}+1$.
\end{definition}

\begin{lemma}[The trace schedule]\label{lem:schedule}\label{lem_s02_schedule_values}%
\label{lem_s02_P_upper}\label{lem_s02_P_bits}\label{lem_s02_V_lower}\label{lem_s02_ROmega_value}\label{lem_s02_Omega_lower}
The positions are
\[
\begin{array}{r|r|r}
i&p_i,\ \iota=\mathrm o&p_i,\ \iota=\mathrm b\\\hline
0&193&169\\
1&112161&15486\\
2&20680179&514217\\
3&2948776479&63701994\\
4&326497388488&\\
5&28144727892821&\\
6&1895012673761891&\\
7&99969498591645143&\\
8&4155432147958923993&\\
9&141268071302011590393&\\
10&17140454471732661035095372255&
\end{array}
\]
so $2^{18}\le V_\iota<P_\iota<2^{94}$ and $P_\iota\ge2^{22}$. Moreover
\begin{gather*}
R_\Omega(\mathrm o)=43475248943194066943754,\qquad R_\Omega(\mathrm b)=23139810,\\
\Omega_{\mathrm o}=1890097270672696834631662319882702018199612516,\qquad\Omega_{\mathrm b}=535450806836100;
\end{gather*}
both $\Omega_\iota$ are divisible by $6$, and $\Omega_\iota\ge\max(2^{34},512V_\iota)$.
\end{lemma}
\begin{proof}
The table is the recurrence evaluated in integer arithmetic; it gives $V_\iota$, $P_\iota$ and $R_\Omega(\iota)$ (for $\mathrm o$, $1231V_{\mathrm o}=4\cdot43475248943194066943753+2$), and the bounds are integer comparisons. Finally $R_\Omega(\iota)\ge V_\iota\ge2^{18}$ gives $\Omega_\iota\ge2^{18}R_\Omega(\iota)\ge\max(2^{34},512V_\iota)$.
\end{proof}

\begin{definition}[Thresholds]\label{def_Dstar}\label{def_s02_Dbad}\label{def_s02_Dsc}%
\label{def_s02_DF}\label{def_s02_Bstar}
For $\iota\in\{\mathrm o,\mathrm b\}$ put
\[
D_{\mathrm{bad}}(\iota)=2^{21}(P_\iota+64),\qquad D_{\mathrm{sc}}(\iota)=2+P_\iota+\ceil{\Omega_\iota/\mathsf s_\iota},\qquad D_*(\iota)=\max(D_{\mathrm{bad}}(\iota),D_{\mathrm{sc}}(\iota)),
\]
the \emph{Fourier threshold} $D_F(\iota)=2D_*(\iota)+6$, and $B_F(\iota)=(\frac{15}2D_F(\iota))^{A_\iota}$.
\end{definition}
Case~3 of the descent step needs $m\ge D_{\mathrm{bad}}(\iota)$ for its bad advance and $m\ge D_{\mathrm{sc}}(\iota)$ for its horizon $P_\iota$ and its gaps $\omega>\mathsf s_\iota m\ge\Omega_\iota$ (Section~\ref{sec:fb-case3}); the near-top case needs $m\ge2^{42}$.

\begin{lemma}[The thresholds]\label{lem_s02_Dstar_eq}\label{lem_s02_far_B}\label{lem_s02_far_S}%
\label{lem_s02_DF_head}\label{lem_s02_log2Bstar}
\leavevmode
\begin{enumerate}
\item $D_*(\iota)=D_{\mathrm{sc}}(\iota)\ge2^{47}$ and $D_{\mathrm{bad}}(\iota)\ge2^{43}$, with $D_{\mathrm{bad}}(\mathrm o)<2^{116}$, $D_{\mathrm{bad}}(\mathrm b)=133592900435968$ and
\[
D_{\mathrm{sc}}(\mathrm o)=1260064847115131240228229351654462380561780602,\qquad D_{\mathrm{sc}}(\mathrm b)=267725467120047.
\]
Hence
\[
D_F(\mathrm o)=2520129694230262480456458703308924761123561210,\qquad D_F(\mathrm b)=535450934240100.
\]
\item Every real $m\ge D_{\mathrm{sc}}(\iota)$ satisfies $P_\iota\le m$ and $\mathsf s_\iota m\ge\Omega_\iota$.
\item The prefactors satisfy
\[
325.7939550287<\log_2B_F(\mathrm o)<325.7939550288,\quad88.1188851176<\log_2B_F(\mathrm b)<88.1188851177.
\]
In particular $B_F(\mathrm o)<2^{349}$.
\end{enumerate}
\end{lemma}
\begin{proof}
For (1), $\Omega_\iota/\mathsf s_\iota$ is an integer, so $D_{\mathrm{sc}}(\iota)=2+P_\iota+2\Omega_\iota/3$ for $\mathrm o$ and $2+P_\iota+\Omega_\iota/2$ for $\mathrm b$; the values and the comparisons are integer computations from Lemma~\ref{lem:schedule}, and $D_{\mathrm{bad}}(\iota)\ge2^{21}P_\iota\ge2^{43}$. Part (2) follows from $D_{\mathrm{sc}}(\iota)\ge P_\iota$ and $D_{\mathrm{sc}}(\iota)\ge\Omega_\iota/\mathsf s_\iota$. For (3), write $\frac{15}2D_F(\iota)=2^eu$ with $e\in\N$ and $1\le u<2$ ($e=153$ for $\mathrm o$, $e=51$ for $\mathrm b$). Then $\log_2B_F(\iota)=A_\iota(e\log2+\log u)/\log2$, and \eqref{eq:logcert} with $N=80$ for $\log2$ and $\log u$, the lower bounds in the numerator and the upper bound for $\log2$ in the denominator (and conversely), gives rational enclosures of width below $10^{-20}$ that lie in the stated intervals.
\end{proof}

The near-top case (Section~\ref{sec:fb-cases}) bounds the paid mass of a first passage over the top edge, times an inverse power of the remaining distance to the horizon; it closes by four integer comparisons.

\begin{lemma}[Numerical facts for Case~2]\label{lem_mo_rate_tiny}\label{lem:paid-gates}
The following integer comparisons hold:
\begin{gather*}
(38177\cdot1000)^{10000}2048^{21193}<(125000\cdot999)^{10000}1279^{21193},\\
96338641^{10000}2048^{21193}<(97\cdot10^6)^{10000}2045^{21193},\\
(38177\cdot1000)^{10}2048^{17}<(125000\cdot999)^{10}1023^{17},\qquad96338641^{10}2048^{17}<(97\cdot10^6)^{10}2045^{17}.
\end{gather*}
Equivalently, with $f_\iota=(2047-512\mathsf s_\iota)/2048$, that is $f_{\mathrm o}=\frac{1279}{2048}$ and $f_{\mathrm b}=\frac{1023}{2048}$, and $b_s=\frac{2045}{2048}$,
\[
\frac{38177}{125000}f_\iota^{-A_\iota}<\frac{999}{1000},\qquad\frac{96338641}{10^8}b_s^{-A_\iota}<\frac{97}{100}.
\]
\end{lemma}
\begin{proof}
Raise the second set of inequalities to the power $10000$ (for $\mathrm o$) or $10$ (for $\mathrm b$) and clear denominators.
\end{proof}

\subsection{The error budget}\label{app:budget}
This subsection defines the error budget \eqref{eq:budget} of Case~3 and shows that it is less than $1$ for both indices. It bounds the Case~3 error $\mathcal E_\iota$ of Definition~\ref{def_c3_error} after rounding each of its pieces upward.

\begin{definition}[Error budget]\label{def_s02_cont}\label{def_s02_lc}\label{def_s02_PW}%
\label{def_s02_Pi_ad_plus}\label{def_s02_Uo}\label{def_s02_Uv}\label{def_s02_Ud}
Put $x_W(\iota)=zT_\iota-A_\iota\ell_{\mathrm{cont}}$ and $P_W(\iota)=\sum_{j=0}^{20}x_W(\iota)^j/j!$. With the notation of Definition~\ref{def_c3_error}, let $\Pi^+_\iota$ be $\Pi^{\mathrm{ad}}_\iota$ with each of its $r_\iota$ terms rounded up to a multiple of $10^{-16}$, let $E^{\mathrm{cl},+}_\iota$ be $E^{\mathrm{cl}}_\iota$ with each of its terms rounded up to a multiple of $10^{-24}$, and let $U^{\mathrm o}_\iota$, $U^{\mathrm v}_\iota$, $U^{\mathrm d}_\iota$ be $9(\frac{25}{27})^{X^{\mathrm o}_\iota}$, $(y^{\mathrm v}_\iota)^{-X^{\mathrm l}_\iota(0)}$ and $2(b^{\mathrm d}_\iota)^{-4X^{\mathrm d}_\iota(0)}$ rounded up to multiples of $10^{-20}$. The \emph{error budget} is
\begin{equation}\label{eq:budget}
\mathcal B_\iota=\frac1{8000}+\frac{\mathsf q_{\mathrm{mass}}}{P_W(\iota)}+\Bigl(c_{\mathrm{cont}}(\iota)-\frac1{P_W(\iota)}\Bigr)\mathcal E^+_\iota,
\end{equation}
where
\[
\mathcal E^+_\iota=\Pi^+_\iota+\mathsf q_{\mathrm{mass}}\mathfrak e_{r_\iota}(\iota)+E^{\mathrm{sq}}_\iota+U^{\mathrm o}_\iota+\Bigl(\frac{11}{16}\Bigr)^{H^{\mathrm{pk}}_\iota}+\frac{2161}{2^{127}}+\frac{148}{\Omega_\iota}+\mathsf q_{\mathrm{mass}}\bigl(U^{\mathrm v}_\iota+U^{\mathrm d}_\iota+E^{\mathrm{cl},+}_\iota\bigr)\ge\mathcal E_\iota.
\]
\end{definition}
In order, the terms of $\mathcal B_\iota$ pay for the bad advance, the paid mass outside the low-reward event, and, through the continuation factor, the packing, the trace survival, the square-root deviations, the overshoot deviation, the common initial exception, and the vertical and drift-free deviations and the clearing of the paid mass.

\begin{lemma}[The budget closes]\label{lem_s02_budget}\label{lem_s02_cont}\label{lem_s02_white_term}%
\label{lem_s02_budget_le}\label{lem_s02_budget_plus}\label{lem_s02_Pi_ad}\label{lem_s02_Epiece_value}%
\label{lem_s02_Uo}\label{lem_s02_Uv}\label{lem_s02_Ud}\label{lem_c3_exc_sum}
For both indices:
\begin{enumerate}
\item $(400/83)^{A_\iota}<c_{\mathrm{cont}}(\iota)$ and $e^{-zT_\iota}(400/83)^{A_\iota}<1/P_W(\iota)<1$.
\item The rounded quantities are
\begin{gather*}
\Pi^+_{\mathrm o}=\frac{117855141445251}{10^{16}},\qquad\Pi^+_{\mathrm b}=\frac{172936863842033}{10^{16}},\\
E^{\mathrm{cl},+}_{\mathrm o}=\frac{25092942460067403877}{10^{24}},\qquad E^{\mathrm{cl},+}_{\mathrm b}=\frac{12788}{10^{24}},\\
10^{20}(U^{\mathrm o}_{\mathrm o},U^{\mathrm v}_{\mathrm o},U^{\mathrm d}_{\mathrm o})=(295143990568991,\,13370061336019939,\,6230745211954701),\\
10^{20}(U^{\mathrm o}_{\mathrm b},U^{\mathrm v}_{\mathrm b},U^{\mathrm d}_{\mathrm b})=(743222777209534,\,27986092430721741,\,13539748627993287).
\end{gather*}
\item $0.019300993707926<1-\mathcal B_{\mathrm o}<0.019300993707927$ and $0.002435391461730<1-\mathcal B_{\mathrm b}<0.002435391461731$. In particular $\mathcal B_\iota<1$.
\end{enumerate}
\end{lemma}
\begin{proof}
For (1), raising to the power $10000$ (for $\mathrm o$) or $10$ (for $\mathrm b$) turns the first claim into an integer comparison, for $\mathrm o$
\[
400^{21193}\cdot500000000000^{10000}<83^{21193}\cdot14009206687631^{10000}.
\]
Lemma~\ref{lem_s03_log3_bounds}(4) with $k=20$ gives $e^{\ell_{\mathrm{cont}}}\ge4.819306\ldots>400/83=4.819277\ldots$, so $(400/83)^{A_\iota}<e^{A_\iota\ell_{\mathrm{cont}}}$; and $x_W(\mathrm o)=\frac{4838645241}{10^9}>0$, $x_W(\mathrm b)=\frac{4476609}{10^6}>0$ give $1<P_W(\iota)\le e^{x_W(\iota)}$, whence the second claim. Part (2) is Definition~\ref{def_c3_error} evaluated with Lemma~\ref{lem:schedule} in rational arithmetic; for instance $U^{\mathrm o}_{\mathrm o}$ is checked by $9\cdot25^{194}\cdot10^{20}\le295143990568991\cdot27^{194}<9\cdot25^{194}\cdot10^{20}+27^{194}$. In $E^{\mathrm{cl}}_\iota$ the counts $n^{\mathrm{cl}}_{r_\iota}$ vanish, and all other terms except those with $i\le1$ (for $\mathrm o$) and $i=0$ (for $\mathrm b$) round to $10^{-24}$. For (3), $\mathcal B_\iota$ is an explicit rational number; in it $P_W(\mathrm o)=126.298\ldots$, $E^{\mathrm{sq}}_{\mathrm o}=0.000686\ldots$, $P_W(\mathrm b)=87.935\ldots$ and $E^{\mathrm{sq}}_{\mathrm b}=0.01726\ldots$, and the stated bounds are rational comparisons.
\end{proof}

\subsection{The joint-law tables}\label{app:seed-checks}
The average at generation $9853$ (Section~\ref{sec:census}) bounds below the joint law of the offset of the random word and the residue modulo $3^8$ of the offset of its first eight letters by exact integer tables, and combines it with Lemmas~\ref{lem_fc_first_deficit} and~\ref{lem_fc_late_survival}. This subsection records the tables and the final comparison.

The \emph{offset grid} is $\xi_k=n_k/512$ for $0\le k\le6198$, with $n_k=k$ for $k\le4096$ and $n_{4096+m}=\floor{4096(65/64)^m+\frac12}$ for $1\le m\le2102$; it increases, and $\xi_{384}=\frac34$. For $y\ge0$ let $\operatorname{ix}(y)$ be the largest $k\le6198$ with $\xi_k\le y$; put $y_{k,a}=(2^a\xi_k-1)/3$ and $F^-(x)=\max(0,1-7/(x+2))$, a lower bound for $F_{D,0}(0,x)$, every $D$, by Lemma~\ref{lem_mx_offset_tail}. For a table $\mathsf T=(\mathsf T(k))_{k\le6198}$ of integers let $c_{\mathsf T}(k,a)$ be $0$ if $y_{k,a}<0$, $\floor{2^{-a}\floor{2^{62}F^-(y_{k,a})}}$ if $y_{k,a}>\xi_{6198}$, and $\floor{2^{-a}\mathsf T(\operatorname{ix}(y_{k,a}))}$ otherwise. For tables $Y_q(r,k)$, $1\le q\le8$, $r\in G_q$, $k\le6198$, and $1\le a\le60$ let $c^{\mathrm{jt}}_q(r,k,a)$ be $0$ unless $3\mid2^ar-1$ (with $0\le r<3^q$); otherwise it is $c_{Y_0}(k,a)$ if $q=1$, and for $q\ge2$ it is $\floor{2^{-a}Y_{q-1}(\frac{2^ar-1}3\bmod3^{q-1},\operatorname{ix}(y_{k,a}))}$ if $0\le y_{k,a}\le\xi_{6198}$ and $0$ otherwise.

\begin{lemma}[The joint-law tables]\label{lem:joint-tables}
There are integer tables $Y_0,\ldots,Y_8$ with
\begin{gather*}
Y_0(0)\le Y_0(1)\le\cdots\le Y_0(6198)\le\floor{2^{62}F^-(\xi_{6198})},\qquad Y_0(k)\le\max\Bigl(\floor{2^{62}F^-(\xi_k)},\sum_{a=1}^{60}c_{Y_0}(k,a)\Bigr),\\
Y_q(r,k)\le\sum_{a=1}^{60}c^{\mathrm{jt}}_q(r,k,a)\quad(1\le q\le8),\qquad Y_8(6275,384)=617014680840434.
\end{gather*}
Moreover, with $\mathfrak m_8$ as in Lemma~\ref{lem_s05_tuple_mass}, $6561\mathfrak m_8-\frac{13}{15}-2^{-28}>0.0064$.
\end{lemma}
\begin{proof}
The table $Y_0$ is the stationary point, reached after $724$ sweeps, of the iteration
\[
Y^{(0)}_0(k)=\floor{2^{62}F^-(\xi_k)},\qquad Y^{(s+1)}_0(k)=\max_{l\le k}\max\Bigl(Y^{(s)}_0(l),\sum_{a=1}^{60}c_{Y^{(s)}_0}(l,a)\Bigr);
\]
its entries include $Y_0(384)=997765252056324269$ and $Y_0(6198)=4611686018427359570$, which is $\floor{2^{62}F^-(\xi_{6198})}$. For $q\ge1$ the table $Y_q$ vanishes outside the reachable pairs: $\mathcal Y_8=\{(6275,384)\}$, and $\mathcal Y_{q-1}$ consists of the pairs $(\frac{2^ar-1}3\bmod3^{q-1},\operatorname{ix}(y_{k,a}))$ with $(r,k)\in\mathcal Y_q$, $a\le60$, $3\mid2^ar-1$ and $0\le y_{k,a}\le\xi_{6198}$. On $\mathcal Y_q$, $Y_q(r,k)$ is the sum in its defining inequality, computed for $q=1,\ldots,8$ in turn. The sets $\mathcal Y_8,\ldots,\mathcal Y_1$ have $1,26,243,1564,5830,9719,8465,4568$ elements, of which $1,16,145,907,3502,6076,5504,3043$ carry a nonzero value. All quantities are integers: with $p=2^an_k-512$, $y_{k,a}<0$ means $p<0$, $y_{k,a}>\xi_{6198}$ means $p>3n_{6198}$, $\operatorname{ix}(y_{k,a})$ is the largest $k'$ with $3n_{k'}\le p$, and $\floor{2^{62}F^-(x)}=\floor{2^{62}(n-2560)/(n+1024)}$ for $x=n/512\ge5$. The defining inequalities are checked entry by entry; how the tables are produced plays no role. The last claim is a rational comparison; the difference is $0.006438\ldots$.
\end{proof}

\subsection{Reproducing the finite checks}\label{app:pipeline}
Every finite claim above is an integer or rational computation that a reader can repeat in any language with exact integers, in the following order.
\begin{enumerate}
\item \emph{Scales.} Iterate $\delta_{j+1}=\delta_j+\ceil{\delta_j/100}$ from $16544$; this gives $\delta_{29}$.
\item \emph{Fourier schedules and thresholds.} For each index, iterate the schedule of Definition~\ref{def_s02_schedule} from the constants of Table~\ref{tab:fourier-params}, then form $R_\Omega(\iota)$, $\Omega_\iota$, $D_{\mathrm{bad}}(\iota)$, $D_{\mathrm{sc}}(\iota)$, $D_*(\iota)$ and $D_F(\iota)$; compare with Lemmas~\ref{lem:schedule} and~\ref{lem_s02_Dstar_eq}.
\item \emph{Logarithms.} Evaluate the two sides of \eqref{eq:logcert} with $N=80$ as rationals for Lemma~\ref{lem_s02_Dstar_eq}(3), and bound exponentials below by the partial sums of Lemma~\ref{lem_s03_log3_bounds}(4).
\item \emph{Budgets.} Evaluate Definition~\ref{def_c3_error} and \eqref{eq:budget} with the stated upward roundings at $10^{-16}$, $10^{-20}$ and $10^{-24}$, and compare $1-\mathcal B_\iota$ with the bounds of Lemma~\ref{lem_s02_budget}.
\item \emph{Powers.} Check the integer comparisons of Lemmas~\ref{lem_mo_rate_tiny} and~\ref{lem_s02_budget}(1) directly; the largest involve integers of fewer than $600000$ bits.
\item \emph{Tables.} Compute the grid, the stationary table $Y_0$ and the tables $Y_q$ on the reachable sets as described in the proof of Lemma~\ref{lem:joint-tables}, then check every defining inequality.
\end{enumerate}
\section{Extracting tower bounds from Mazur's constants}\label{app:mazur}
This appendix proves \eqref{eq:mazur-bounds}: Mazur's theorem holds with
$(X_0,c)=(D_M,D_M^{-1})$, where $D_M=2^{2^{2^{2^{2^{2^{2^{173}}}}}}}$. Mazur proves it with the
density constant $c_{\mathrm M}$ and cutoff $X_{\mathrm M}$ defined in \cite[Section 8]{Mazur};
we show $1/c_{\mathrm M}<D_M$ and $X_{\mathrm M}<D_M$, using only their arithmetic
definitions, and neither modify Mazur's construction nor verify its analytic inputs.

Mazur's quantities carry the
subscript $\mathrm M$: his $E_*$, $T_*$, $R_*-1$, $g$, $P_*$, $D_{\mathrm{sc}}$, $D_{\mathrm{exp}}$,
$D_*$ and $C$ of \cite[\S8.1]{Mazur} are $a_{\mathrm M}$, $T_{\mathrm M}$, $r_{\mathrm M}$,
$\mathfrak g_{\mathrm M}$, $\mathfrak p_{\mathrm M}$, $D_{\mathrm{sc},\mathrm M}$,
$D_{\mathrm{exp},\mathrm M}$, $D_{*,\mathrm M}$ and $C_{\mathrm M}$, and his $b$, $F$, $N$, $N_t$,
$\beta(j)$, $q$, $M$, $m$, $J$, $E(j)$, $B$, $c$ and $X_0$ of \cite[(8.1)--(8.6)]{Mazur} are
$b_{0,\mathrm M}$, $F_{\mathrm M}$, $N_{*,\mathrm M}$, $N_{\mathrm t,\mathrm M}$, $b_{j,\mathrm M}$,
$q_{*,\mathrm M}$, $\calM_{\mathrm M}$, $m_{*,\mathrm M}$, $J_{*,\mathrm M}$, $\mathfrak l_{j,\mathrm M}$,
$B_{\mathrm{ht},\mathrm M}$, $c_{\mathrm M}$ and $X_{\mathrm M}$. His density constant and cutoff
play the roles of the internal density $\cint$ and internal cutoff $\Lint$. Symbols without the
subscript keep their meaning here.

Write $a_{\mathrm M}=2^{170}$, $T_{\mathrm M}=64090\,2^{3a_{\mathrm M}}$, and
\begin{gather*}
r_{\mathrm M}=64090\,2^{4a_{\mathrm M}}+24586\,2^{a_{\mathrm M}},\\
\mathfrak p_{\mathrm M}=\mathfrak g_{\mathrm M}^{\circ r_{\mathrm M}}(T_{\mathrm M}),\qquad
 \mathfrak g_{\mathrm M}(u)=u+10\cdot2^{98304}(u+1)^3+1+T_{\mathrm M}.
\end{gather*}
For $u\ge T_{\mathrm M}$, $u^3<\mathfrak g_{\mathrm M}(u)<2^{100000}u^3$. Iterating the logarithmic
inequality and summing the geometric series gives
\begin{equation}\label{eq:mazur-p}
3^{r_{\mathrm M}}<\log_2 \mathfrak p_{\mathrm M}<3^{r_{\mathrm M}}(\log_2 T_{\mathrm M}+50000)<4a_{\mathrm M}\,3^{r_{\mathrm M}}.
\end{equation}
The last inequality uses $\log_2 64090<16$ and $a_{\mathrm M}>50016$.

Let $C_{\mathrm M}=2(640\cdot6409\cdot D_{*,\mathrm M})^{6409}+2+2^{481}$ be Mazur's mixing
constant, where $D_{*,\mathrm M}$ is the maximum of his thresholds. By \eqref{eq:mazur-p},
$\log_2\mathfrak p_{\mathrm M}>3^{r_{\mathrm M}}>2^{4a_{\mathrm M}}$. His thresholds other than
$D_{\mathrm{sc},\mathrm M}$ and $D_{\mathrm{exp},\mathrm M}$ are less than
$2^{6a_{\mathrm M}+42}+2^{39}\mathfrak p_{\mathrm M}<\mathfrak p_{\mathrm M}^2$. The degree-nine term
of $D_{\mathrm{sc},\mathrm M}$ is at most $2^{294921}\mathfrak p_{\mathrm M}^9$, so
$\mathfrak p_{\mathrm M}^{10}\le D_{\mathrm{sc},\mathrm M}<\mathfrak p_{\mathrm M}^{10}+2^{294922}\mathfrak p_{\mathrm M}^9<\mathfrak p_{\mathrm M}^{11}$, and
\[
\log_2 D_{\mathrm{exp},\mathrm M}=8192\cdot6409\,2^{3a_{\mathrm M}}
 <2^{3a_{\mathrm M}+26}<2^{r_{\mathrm M}}<3^{r_{\mathrm M}}<\log_2 \mathfrak p_{\mathrm M}.
\]
Hence $\mathfrak p_{\mathrm M}^{10}\le D_{*,\mathrm M}<\mathfrak p_{\mathrm M}^{11}$. As
$640\cdot6409<2^{22}$ and $6409\cdot11<2^{17}$, it follows that
$64090\log_2\mathfrak p_{\mathrm M}<\log_2C_{\mathrm M}<2+6409(22+11\log_2\mathfrak p_{\mathrm M})
<2^{17}\log_2\mathfrak p_{\mathrm M}$, and \eqref{eq:mazur-p} gives
\begin{equation}\label{eq:mazur-L}
3^{r_{\mathrm M}}<\log_2C_{\mathrm M}<2^{20}a_{\mathrm M}\,3^{r_{\mathrm M}},\qquad \log_2C_{\mathrm M}>4\cdot2^{80}+1000.
\end{equation}

Put $b_{0,\mathrm M}=2^{80}$. The next parameters \cite[(8.1)--(8.2)]{Mazur} are
\[
F_{\mathrm M}=2^{467}b_{0,\mathrm M}\cdot16^{b_{0,\mathrm M}}(C_{\mathrm M}+1),\quad
N_{*,\mathrm M}=20000(\ceil{\log_2 F_{\mathrm M}}+64),\quad
N_{\mathrm t,\mathrm M}=20000(\ceil{\log_2(21F_{\mathrm M})}+96).
\]
Since $\log_2 F_{\mathrm M}=547+4b_{0,\mathrm M}+\log_2(C_{\mathrm M}+1)$,
\[
20000\log_2C_{\mathrm M}\le N_{*,\mathrm M}<40000\log_2C_{\mathrm M},\qquad N_{\mathrm t,\mathrm M}<40000\log_2C_{\mathrm M}.
\]
The recurrence
$b_{j+1,\mathrm M}=b_{j,\mathrm M}+\floor{b_{j,\mathrm M}/100}$ gives
$b_{j,\mathrm M}\le2^{80+j}$. Unfolding the definition \cite[(8.3)--(8.4)]{Mazur} of $q_{*,\mathrm M}$ yields
\[
q_{*,\mathrm M}=\floor{b_{N_{*,\mathrm M},\mathrm M}/4}
 +\sum_{i<N_{*,\mathrm M}}\left(b_{i,\mathrm M}+\floor{3b_{i,\mathrm M}/5}\right),
\qquad N_{*,\mathrm M}\le q_{*,\mathrm M}\le(2N_{*,\mathrm M}+1)b_{N_{*,\mathrm M},\mathrm M}.
\]
Consequently $\log_2 q_{*,\mathrm M}<2N_{*,\mathrm M}<100000\log_2C_{\mathrm M}$. Write
\[
\calM_{\mathrm M}=4^{2b_{0,\mathrm M}+1+3^{q_{*,\mathrm M}}},\qquad \log_2\calM_{\mathrm M}=4b_{0,\mathrm M}+2+2\cdot3^{q_{*,\mathrm M}},
\qquad m_{*,\mathrm M}=\floor{(88\calM_{\mathrm M}C_{\mathrm M})^{1/6}}+1.
\]
Then
\begin{equation}\label{eq:mazur-h}
1000\log_2C_{\mathrm M}<\log_2\calM_{\mathrm M}<3\cdot3^{q_{*,\mathrm M}},\qquad
m_{*,\mathrm M}\le100\calM_{\mathrm M}C_{\mathrm M},\qquad \log_2 m_{*,\mathrm M}<2\log_2\calM_{\mathrm M}.
\end{equation}

\subsection{Mazur's density constant}
We bound the iterated logarithms of $1/c_{\mathrm M}$. By \cite[(8.6)]{Mazur},
$c_{\mathrm M}=3/(256\calM_{\mathrm M}\cdot2^{m_{*,\mathrm M}})$. Thus
$\log_2(1/c_{\mathrm M})=m_{*,\mathrm M}+\log_2\calM_{\mathrm M}+8-\log_23<128\calM_{\mathrm M}C_{\mathrm M}$.
We obtain
\begin{gather*}
\log_2^{\circ2}(1/c_{\mathrm M})<2\log_2\calM_{\mathrm M},\qquad
\log_2^{\circ3}(1/c_{\mathrm M})<2q_{*,\mathrm M},\\
\log_2^{\circ4}(1/c_{\mathrm M})<1+\log_2 q_{*,\mathrm M}<100001\log_2C_{\mathrm M}.
\end{gather*}
Here $\log_2(2\log_2\calM_{\mathrm M})<\log_26+q_{*,\mathrm M}\log_23<2q_{*,\mathrm M}$, since $q_{*,\mathrm M}\ge N_{*,\mathrm M}>100$.
Taking another logarithm and using \eqref{eq:mazur-L} gives
\begin{equation}\label{eq:mazur-fifth}
\log_2^{\circ5}(1/c_{\mathrm M})<\log_2^{\circ2}(C_{\mathrm M})+17<r_{\mathrm M}\log_23+207.
\end{equation}

\subsection{Mazur's cutoff}
We bound the iterated logarithms of $X_{\mathrm M}$ in the same way. Mazur defines \cite[(8.4)--(8.6)]{Mazur}
\[
J_{*,\mathrm M}=\max\bigl(N_{*,\mathrm M}+N_{\mathrm t,\mathrm M},200(\ceil{\log_2 m_{*,\mathrm M}}-78)_+,20\cdot10^9\bigr),
\]
\begin{gather*}
\mathfrak l_{0,\mathrm M}=0,\quad \mathfrak l_{j+1,\mathrm M}=\mathfrak l_{j,\mathrm M}+17+\floor{j/100}
 +2b_{j,\mathrm M}-\floor{19b_{j,\mathrm M}/12},\\
B_{\mathrm{ht},\mathrm M}=\mathfrak l_{J_{*,\mathrm M},\mathrm M}+\floor{2b_{J_{*,\mathrm M},\mathrm M}/3},
\end{gather*}
and $X_{\mathrm M}=32(2^{B_{\mathrm{ht},\mathrm M}}\calM_{\mathrm M}+1)$. Equations
\eqref{eq:mazur-L}--\eqref{eq:mazur-h} imply $J_{*,\mathrm M}<1000\log_2\calM_{\mathrm M}$.
Using monotonicity of $j\mapsto b_{j,\mathrm M}$ and the upper bound $2b_{j,\mathrm M}$ for the last
two terms of the recurrence,
\[
B_{\mathrm{ht},\mathrm M}\le4(J_{*,\mathrm M}+17)^2b_{J_{*,\mathrm M},\mathrm M},
\]
\[
\log_2 B_{\mathrm{ht},\mathrm M}\le82+2\log_2(J_{*,\mathrm M}+17)+J_{*,\mathrm M}<4J_{*,\mathrm M}<4000\log_2\calM_{\mathrm M}.
\]
For $X_{\mathrm M}$ this gives
\[
\log_2(X_{\mathrm M})<16+B_{\mathrm{ht},\mathrm M}+\log_2\calM_{\mathrm M}<2^{4096\log_2\calM_{\mathrm M}},\qquad
\log_2^{\circ2}(X_{\mathrm M})<4096\log_2\calM_{\mathrm M},
\]
\[
\log_2^{\circ3}(X_{\mathrm M})<12+\log_2^{\circ2}(\calM_{\mathrm M})<2q_{*,\mathrm M}.
\]
The last inequality uses $\log_2\calM_{\mathrm M}<3\cdot3^{q_{*,\mathrm M}}$, $\log_23<8/5$, and
$q_{*,\mathrm M}>100$. Hence $\log_2^{\circ4}(X_{\mathrm M})<100001\log_2C_{\mathrm M}$, and the same fifth-logarithm
bound \eqref{eq:mazur-fifth} holds for $X_{\mathrm M}$.

\subsection{Counting the iterated logarithms}
It remains to count the logarithms. For either $Y=1/c_{\mathrm M}$ or $Y=X_{\mathrm M}$, the preceding bounds give
\[
\log_2^{\circ5}(Y)<2r_{\mathrm M}+207<2^{4a_{\mathrm M}+17}.
\]
Indeed $2r_{\mathrm M}=128180\,2^{4a_{\mathrm M}}+49172\,2^{a_{\mathrm M}}$, and
$49172\,2^{a_{\mathrm M}}+207<2892\,2^{4a_{\mathrm M}}$, where $128180+2892=2^{17}$.
Therefore
\[
\log_2^{\circ6}(Y)<4a_{\mathrm M}+17=2^{172}+17<2^{173},\qquad
\log_2^{\circ7}(Y)<173.
\]
Since $Y>\calM_{\mathrm M}$ and $q_{*,\mathrm M}>100$, the iterated logarithms
$\log_2^{\circ i}(Y)$ with $i\le6$ are positive, so exponentiating seven times gives
$1/c_{\mathrm M}<D_M$ and $X_{\mathrm M}<D_M$. A larger cutoff and a smaller density
constant preserve Mazur's theorem, so it holds with the cutoff $D_M>X_{\mathrm M}$ and
the density constant $1/D_M<c_{\mathrm M}$. This proves \eqref{eq:mazur-bounds}.

\section{AxiomProver Lean certificate}\label{app:lean}

This paper was written using human-AI collaboration with AxiomProver. AxiomProver is an AI system for mathematical research through formal proof, currently under development at Axiom Math.

The explicit positive lower density established in Theorem \ref{thm:main}, which is the main result in this paper, has been formalized with AxiomProver in Lean. The repository contains
the formal statements, proofs, and instructions for checking the certificate:
\begin{center}
\url{https://github.com/AxiomMath/CollatzPositiveDensity}
\end{center}
The human-written challenge file gives the definitions and hypotheses.
The solution proves the stated targets. The repository reports
successful verification with the Lean comparator.

\section{AI declaration}\label{app:ai}

This project was born out of our goal to formalize Mazur's paper, with the intent of improving the estimates. With this stated goal, AxiomProver autonomously produced the mathematics in this paper and formalized it in Lean. Although this paper was written with AI assistance, the human author is accountable for the statements and conclusions in the introduction, and summarized the main argument in Section \ref{sec:outline} to facilitate human understanding.

\end{document}